\documentclass[11pt]{article}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage[english]{babel}
\usepackage[T1]{fontenc}
\usepackage{iftex}
\ifXeTeX
\DeclareFontShape{T1}{lmr}{m}{it}{<->ec-lmri10}{}
\fi
\usepackage[cmex10]{amsmath}
\usepackage{amssymb,amsthm,mathtools}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\usepackage{booktabs,longtable,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{needspace,etoolbox}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\newcommand{\DocumentShortTitle}{Generation and indexing near functional digraphs}
\makeatletter
\def\ps@research{%
  \def\@oddhead{\small\itshape\DocumentShortTitle\hfil\upshape\leftmark}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\thepage\hfil}%
  \let\@evenfoot\@oddfoot
  \let\@mkboth\markboth}
\renewcommand{\sectionmark}[1]{\markboth{\thesection}{}}
\makeatother
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\Cyc}{\operatorname{Cyc}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\Aut}{\operatorname{Aut}}
\pretocmd{\section}{\Needspace{6\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\pretocmd{\paragraph}{\Needspace{4\baselineskip}}{}{}
\BeforeBeginEnvironment{theorem}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{lemma}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{proposition}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{corollary}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{proof}{\Needspace{4\baselineskip}}
\hypersetup{pdfauthor={Nuutti Kuosa},pdftitle={Technical appendices: Companion to Generation and indexing near functional digraphs},pdfsubject={Complete proofs, cost analyses and additional examples}}
\newcommand{\mainref}[1]{\ref*{#1}}
\makeatletter
\@namedef{r@sec:response-indexing}{{M-4}{19}{}{}{}}
\@namedef{r@thm:response-indexing}{{M-4.1}{20}{}{}{}}
\@namedef{r@thm:response-nearlinear}{{M-3.2}{13}{}{}{}}
\@namedef{r@thm:response-quadratic}{{M-3.1}{13}{}{}{}}
\makeatother

\renewcommand{\DocumentShortTitle}{Technical appendices}
\title{Technical appendices\\[1ex]
\large Companion to Generation and indexing near functional digraphs}
\author{Nuutti Kuosa}
\date{30 November 2026}
\makeatletter
\renewcommand*{\l@section}{\@dottedtocline{1}{0em}{3.4em}}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{3.4em}{4.2em}}
\renewcommand*{\@pnumwidth}{2.2em}
\renewcommand*{\@tocrmarg}{3.2em}
\makeatother
\begin{document}
\maketitle
\section*{Reading guide and conventions}

This proof companion supports \emph{Generation and indexing near functional
digraphs}. Sections~\mbox{S-A--S-H} and their theorem references are local to
this document. References prefixed M- point to the separate main note.
Each document has its own bibliography.

The companion can be read by topic. For the generation result (E4),
start with the reductions in S-B and the worked search-tree example in
S-G, then follow the construction in S-C. For the indexing result (E6),
read the weighted-alphabet interfaces in S-D before the finite-slot
construction in S-E and its undirected extension in S-F. The numerical
ranking example in S-G illustrates how these interfaces fit together.
S-H supplies the detailed literature comparisons and the precise scope
of the answers to the original paper.

\paragraph{Algorithmic vocabulary.}
Generation lists one representative of each isomorphism class. Ranking
assigns an object its position in a prescribed order; unranking recovers
the object from that position. An \emph{oracle} is a specified subroutine
whose input, output and cost are stated explicitly. An \emph{implicit
alphabet} supplies such subroutines for its letters without listing all
letters. An \emph{output fibre} is the collection of outputs associated
with one search state. Its nonemptiness matters when bounding the time
between consecutive outputs.

\paragraph{Conventions.}
Graphs denote isomorphism classes, even when represented by labelled
adjacency lists. Directed graphs have no parallel arcs; opposite arcs
are permitted and loops are allowed unless excluded. A loop counts
once in each degree; connected means weakly connected. Functional
graphs have outdegree one, partial functional graphs outdegree at most
one. Undirected input graphs are simple and loopless. The parameters are
$e_+(G)=\sum_v\max\{d^+(v)-1,0\}$ and
$\kappa(G)=\sum_C\max\{|E(C)|-|V(C)|,0\}$, respectively.
Trees and unicyclic components have zero $\kappa$; net excess cannot
replace it. Empty graphs are excluded from connected classes.

Full delay includes initialization, exhaustion and empty classes.
Generation normally counts $\Theta(\log(n+2))$-bit words; the
linear-bit result explicitly uses packed or streamed output. CAT
means constant amortized time: the total update time is bounded per
output on average. Here it counts visits to the specified mutable
representation, not full copies, and is distinct from worst-case delay.
Indexing uses bit operations, fresh preprocessing and the stated
canonical order. Supplied caps are normalized; reading long input
encodings is additional. $O_k$ hides a factor depending on $k$.

\paragraph{Different constructions use different cores and orders.}
Generation's terminal simple graphs have a $4k$ bound under the
loop-permitting reductions and a different $5k$ loopless bound.
The unsuppressed positive-component part $H$ can be arbitrarily large.
Indexing instead uses intrinsic multikernels, allowing parallel arcs
and loops. Its final order compares whole canonical decoration vectors;
the preliminary weak-type block order is different. The background is
one final slot, without an outer size key. Vertex-decoration weights
include kernel roots, so decoration weights already sum to $n$.

\begin{center}\small
\begin{tabular}{@{}lp{.79\textwidth}@{}}
\toprule
Route & Contents and principal dependency\\\midrule
S-A & Classical functional generation; linear-bit and actual-array CAT
contracts; restrictions and DPT-order comparisons.\\
S-B & Canonical reductions, complete $4k$ equality classification,
projected rays and quadratic full delay.\\
S-C & Rooted batches, positive components and nonempty background fibres;
the nearly linear theorem is for the possibly disconnected class.\\
S-D & Weighted-cycle, multiset and recursive-tree indexing oracles.\\
S-E & Typed finite-slot prefixes, directed kernels and explicit bit costs.\\
S-F & Signed actions, bracelets, free trees and the full undirected
background; read its cost ledger after the oracle proofs.\\
S-G & Worked examples, including a complete numerical graph rank.\\
S-H & Source comparisons, original-paper repairs and later literature.\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Result labels.}
E1 denotes linear delay with linear working bits (Section~\ref{sec:linear-bit-functional});
E2 denotes in-place necklace support (Section~\ref{sec:inplace-necklaces});
E3 denotes actual-array maintenance
(Sections~\mbox{\ref{sec:rotation-adjacency-cat}--\ref{sec:partial-adjacency-cat}});
E4 denotes exact-excess generation
(Sections~\ref{app:reductions}--\ref{app:nearlinear});
E5 denotes the $4k$ equality classification (Section~\ref{sec:four-k-equality});
E6 denotes parameterized indexing
(Sections~\ref{app:weighted}--\ref{app:undirected-index}).

The proofs, oracle contracts and cost ledgers are needed together.
Finite checks cover their recorded cases; they do not establish an
asymptotic bound or historical priority. These labels do not represent
six independent claims of novelty.
Reference implementations and recorded checks are available in the
\href{https://github.com/nuuttikuosa/mathematics-research-artifacts/tree/functional-digraphs-r21/functional-digraphs}{versioned reproduction package}.

\normalsize
\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\clearpage
\appendix
\renewcommand{\thesection}{S-\Alph{section}}

\normalsize
\section{Classical constructions and functional-digraph algorithms}
\label{app:functional}
\subsection{Classical constructions and their exact consequences}
\label{sec:clsresp-classical}

Functional digraphs are a meeting point of tree generation,
necklaces, multisets and word factorization. These connections
substantially predate DPT~\cite{DPT2024}. This section identifies
what they imply, including the required representation and cost model.
A consequence proved here from old ingredients is distinguished from
a theorem explicitly stated in an earlier publication.

Every weak component of a functional digraph consists of one directed
cycle with rooted in-trees attached to its vertices. Let $\mathcal T$
be the class of unlabelled rooted trees, weighted by vertex count.
At the level of isomorphism classes,
\begin{equation}
 \mathcal C=\operatorname{Cyc}(\mathcal T),\qquad
 \mathcal F=\operatorname{MSET}(\mathcal C).
 \label{eq:clsresp-specification}
\end{equation}
Here a cycle is quotiented by rotation, not reflection. Reversing an
asymmetric cyclic tree word need not give an isomorphic digraph.
Write $F_n=|\mathcal F_n|$.

For generation, a visit exposes the current mutable representation.
Writing a fresh $n$-entry copy at every visit costs $\Omega(n)$ and is
charged separately. CAT means a complete run takes
$O(n+\#\text{outputs})$ operations. Full delay includes the time before
the first output and after the last. Indexing instead charges bit
operations on potentially large integers. These are different contracts.

\subsubsection{The mapping-pattern antecedent}

The June 2003 cycle report of Mart\'inez and Molinero explicitly lists
random mapping patterns in the form
\eqref{eq:clsresp-specification}~\cite[Table~2, p.~5]{MM2003}.
Its later pages combine multiset iteration with fixed-content
necklaces and accommodate nested component iterators. The published
cycle chapter and generic iteration framework are direct algorithmic
antecedents, not merely counting identities.
\cite{MM2004,MMGeneric2003,MM2005}
Conventional representations are an explicit concern in Molinero's
thesis, pp.~131--132; its cycle construction uses a component pool and
an ordering word, pp.~144--146.~\cite{Molinero2005}
Thi\'ery's implementation account also records unlabelled cycle,
Lyndon-word and set iterators.~\cite[Chapter~3, Section~6]{thiery}
Thus neither nesting nor mutable representations should be portrayed
as absent from the older framework.

Model questions remain before importing a simultaneous resource bound.
The 2003 generic report excludes count-table preprocessing and
construction of the first iterator state from its cost model; the
thesis includes a first-object term but uses its stated
structural-operation model.~\cite[Section~2.2]{MMGeneric2003}
\cite[pp.~137--140]{Molinero2005}
The final 2005 journal article was not available in full for this comparison,
so theorem numbers and conventions are not transferred to it from
other versions.

Conversely, an old rank field or unranking call proves no negative
result. Local cursors, termination flags, copyable states and shared
handles may replace such operations in a specialization. The cycle
report already has delta-node updates. A fair comparison must charge
physical copies, restricted restarts, active states and individual
gaps; it cannot assume that an old abstract operation necessarily
reconstructs an entire object. A broad claim that CAT generation of
mapping patterns had not previously been considered therefore needs
correction. The exact ordinary-word/full-delay/space contract requires
a separate proof.

\subsubsection{A pre-DPT quadratic-delay composition}

The following deduction supplies such a proof at DPT's quadratic
delay scale. It uses Beyer--Hedetniemi's tree iterator and the
Sawada--Williams fixed-content successor, both published before DPT.
\cite{BH1980,SW2021}
This is a composition established here, not an attribution of the
combined theorem to a source that does not state it.

\begin{proposition}
\label{prop:clsresp-old-quadratic}
Connected and arbitrary functional digraphs on $n$ vertices can be
generated up to isomorphism with $O(n^2)$ full delay and $O(n)$ words
of $\Theta(\log(n+2))$ bits by composing these earlier algorithms.
Numerical component ranks and counting tables are unnecessary.
The order is the order of this construction.
\end{proposition}
\begin{proof}
A rooted forest of size $s$ is a rooted tree of size $s+1$ with an
auxiliary root removed. The Beyer--Hedetniemi level-sequence successor
uses two backward scans and one suffix rewrite, hence $O(s)$
worst-case time and $O(s)$ state; it is reproduced in Wright et al.,
Section~3, p.~541.~\cite{WROM1986}
The first and last sequences are explicit, so initialization and
termination have the same bound.

After deleting the auxiliary root, the canonically ordered root
subtrees occupy contiguous blocks. Comparing adjacent blocks finds
equal-tree runs in $O(s)$ time: every block is scanned at most twice.
Give these runs local symbol names. For this content, the
Sawada--Williams rule makes at most $s$ adjacent-swap attempts,
each with an $O(s)$ necklace test, hence takes $O(s^2)$ worst-case
time.~\cite[Equation~(2)]{SW2021}
Start its cyclic order at the sorted word and finish when it returns
there; a one-necklace content returns on the first step. Every forest
has at least one necklace. Unique forest multisets and rotation
classes prove completeness without duplicates or empty blocks.
The connected iterator is explicit and copyable in $O(s)$ time
and space.

For a partition $n=\sum_s r_s s$, represent the $r_s$ components of
size $s$ by a nondecreasing tuple of connected iterator states.
Advance its rightmost nonfinal entry and copy the advanced state
to the entries following it. This is combinations with repetition
in iterator order; no numerical rank comparison is needed.
Final-state tests, advances and copies in a carry cost $O(r_s s^2)$.
Take products over the distinct sizes and enumerate outer integer
partitions with a linear scan/rewrite successor.
\cite{Kelleher2005}
No factor is empty: every positive size has a directed cycle.
Thus one full gap costs at most
\[
                 O\!\left(\sum_s r_s s^2\right)\le O(n^2),
             \qquad \sum_s r_s s=n.
\]
All current states, one scratch state and the partition use $O(n)$
words. Partition changes and explicit graph decoding cost $O(n)$.
The same accounting covers initialization and exhaustion.
\end{proof}

This shows a direct polynomial-delay route among older ingredients.
It does not show that the precise combined theorem was previously
published, that this copied-state construction is CAT, or that it
visits DPT's particular order.

\subsubsection{Weighted necklaces and the word--multiset identity}

Let $\mathcal A=\bigsqcup_{j\ge1}\mathcal A_j$ be a positive-weight
alphabet with finite grades, and put
$A(z)=\sum_{j\ge1}|\mathcal A_j|z^j$.
Burnside's lemma gives the standard length-$K$, weight-$n$ count
\begin{equation}
 C_{n,K}=\frac1K\sum_{d\mid\gcd(n,K)}
       \varphi(d)[z^{n/d}]A(z)^{K/d}.
 \label{eq:clsresp-cycle-count}
\end{equation}
Weight and content are different restrictions. A content fixes
each individual letter's multiplicity; weight permits many contents.
A forest has at most $n$ distinct tree types, so its content is
explicit even when the entire tree alphabet below size $n$ is
exponentially large.

A fixed-content CAT generator is classical.~\cite{Sawada2003}
This total-work guarantee is distinct from the worst-case successor
used in Proposition~\ref{prop:clsresp-old-quadratic}. Composing it
with a forest iterator requires paying for new content arrays and
equal-tree bookkeeping. Two CAT subroutines do not, merely by being
nested, establish a CAT bound for their composition.

The stronger word identity comes from Lyndon factorization and
primitive cycle roots. The bijection between multisets of aperiodic
cycles and words is classical.~\cite{DK1982}
Related ornament formulations emphasize periodicity.
\cite{Steinhardt2010}
Fix a total order on $\mathcal A$. Every necklace has a unique
primitive Lyndon root $L$ and exponent $r\ge1$. For each $r$,
concatenate these roots, with their component multiplicities,
in nonincreasing order. The resulting word $W_r$ has exactly this
Chen--Fox--Lyndon factorization. Conversely, factor $W_r$ and
replace each factor $L$ by the component $L^r$. This proves
\begin{equation}
 \operatorname{MSET}(\operatorname{Cyc}(\mathcal A))_n
 \longleftrightarrow
 \left\{(W_r)_{r\ge1}:\sum_{r\ge1}r\,\operatorname{wt}(W_r)=n\right\}
 \label{eq:clsresp-cfl-bijection}
\end{equation}
at total weight $n$. The tuple is finitely supported. If $G_n$ counts
the left-hand class for this alphabet, then
\[
                   \sum_{n\ge0}G_nz^n
                     =\prod_{r\ge1}\frac1{1-A(z^r)}.
\]
The exponent $r$ records repetition of a primitive word, not cycle
length. For example, with tree letters $a<b$ of weights $1,2$,
$W_1=aba$ and $W_2=a$ factor as $(ab)(a)$ and $(a)$.
They encode cyclic words $ab,a,aa$, of total weight six.

The identity does not prescribe cheap updates. Here is a precise
consequence for the rooted-tree alphabet, with enough of its proof
to make that distinction concrete. For this statement order trees
by size, then by their canonical Beyer--Hedetniemi level sequences.

\begin{proposition}[A CAT word-code composition]
\label{prop:clsresp-cfl-code}
Representation \eqref{eq:clsresp-cfl-bijection} for functional
digraphs has a count-free iterator using $O(n)$ words, total time
$O(n+F_n)$ and $O(n)$ full delay. Its current code can be decoded
into a target array in $O(n)$ additional time. CAT concerns the
code, not repeated decoding.
\end{proposition}
\begin{proof}
Let $t_s=|\mathcal T_s|$, and let $a_m$ count ordered forests of
weight $m$. For each composition $s_1+\cdots+s_q=m$, iterate the
product of the rooted-tree catalogues of these sizes.
The complete Beyer--Hedetniemi run costs $O(s+t_s)$.
Sizes one and two have one tree; $t_s\ge s-1$ for $s\ge2$,
by the path and distinct broom trees. Keep one-object factors
fixed. Each other factor's complete run costs a constant times
its number of outputs.

In their Cartesian product, complete runs of successive factors
form a geometric tail, since every factor has at least two
outputs. A composition therefore costs
$O(m+\prod_i t_{s_i})$, including first and final operations.
Summing gives $O(m2^{m-1}+a_m)$. The first values are
$a_0,\ldots,a_5=1,1,2,5,13,35$, using
$t_1,\ldots,t_5=1,1,2,4,9$. Concatenation gives
$a_{5q+b}\ge35^q a_b$, $0\le b<5$: positive weights uniquely
identify the cuts at cumulative weights $5,10,\ldots$.
Since $35>2^5$, $m2^{m-1}=O(a_m)$. Ordered forests have
complete-run cost $O(m+a_m)$.

The vectors $(m_r)$ with $\sum_r r m_r=n$ are integer partitions.
For each, iterate the ordered-forest catalogues of weights $m_r$.
Weights zero and one have fixed factors. For $m\ge2$,
$a_m\ge2^{m-1}\ge m$, so the same product argument costs
$O(n+\prod_r a_{m_r})$. As $p(n)\le2^{n-1}$,
$n2^{n-1}=O(a_n)$ by the preceding bound, and $a_n\le F_n$,
total time is $O(np(n)+F_n)=O(n+F_n)$.
Every block is nonempty. Sizes reset or advanced in a carry sum
to at most $n$, giving linear full delay and space. Only levels,
indices and sizes bounded by $O(n)$ are stored; counts occur solely
in the analysis.

To decode, assign ordered integer names to the current tree codes
by linear integer-string sorting, or by a linear integer suffix
array followed by size bucketing.~\cite{KSB2006}
Their total length is $O(n)$. Apply Duval factorization to the
row words.~\cite{Duval1983}
Expand each factor in row $r$ into $r$ copies and connect roots
cyclically. Exactly $n$ vertices are created, so decoding is linear.
\end{proof}

This product argument uses runs starting at the first object,
not arbitrary suffixes of a CAT iterator. Linear decoding at
every visit does not preserve a CAT total for adjacency arrays.
Maintaining actual targets needs another argument: physical tree
occurrences must remain identified, cycle-closing arcs must be
changed, and periodic copies must be charged.
Linear total Lyndon-factor changes over rotations occur in
Badkobeh et al.'s 2024 paper and its 2026 extension.
\cite{BBK2024,BBIK2026}
They are an ingredient, not a theorem about the entire nested
functional-graph traversal. General deamortization also requires
its incremental or subinstance hypotheses; a final complete-run
CAT bound alone does not supply them.~\cite{CS2026}

\subsubsection{Polynomial indexing: a closure with real hypotheses}

Generation and indexing are distinct. The polynomial-bit consequence
below does not generate all smaller trees, components or graphs.
Its ingredients include large-alphabet necklace indexing, threshold
automata and weighted counting.
\cite{KKS2016,KRR2016,Adamson2021}
Sections~\ref{sec:weighted-cycle-oracle}
and~\ref{sec:indexing-composition} give the full oracle construction
and its recursive application; the argument here identifies the
connection with earlier methods.

Assume the positive-weight grades $\mathcal A_j$ have polynomial-bit
count/rank/unrank oracles, with polynomial count and encoding lengths
up to weight $n$. Order letters by weight, then grade rank. Each grade
is an ordinal interval, permitting aggregate threshold counts without
listing letters. Positivity bounds every word length by $n$.

A concrete route is a weighted adaptation of Kopparty--Kumar--Saks'
large-alphabet construction, Section~2.2.5.~\cite{KKS2016}
Encode an ordinal in $b=\max(1,\lceil\log_2 Q\rceil)$ bits, with
$Q=\sum_{j\le n}|\mathcal A_j|$. A trie of the $O(n)$ weight-interval
boundaries determines its weight with polynomially many states;
reject ordinals at least $Q$, add an accumulated-weight counter,
and reject overflow.
Rotations remain rotations by whole $b$-bit letters: their
construction retains bit-position residues for this alignment.
Intersect the threshold program with the weight counter, retaining
the periodic-word corrections. A $d$-fold repetition has root weight
$n/d$, and a nonintegral target contributes zero. The resulting
program is polynomial in $n$, the length and $b$. Binary-search
unranking uses numerical tokens and decodes only final letters.

The alignment matters: binary encodings $a=00,b=01,c=10$ send the
distinct letter necklaces $ab,ac$ to $0001,0010$, which are equivalent
under arbitrary bit rotation but not under two-bit-block rotation.
An unrestricted binary-necklace quotient would therefore be wrong.

This is a closure deduction from old methods, not a new general
necklace-indexing principle. Adamson's weighted and Diophantine
algorithms use an explicit finite alphabet; substituting exponentially
many tree symbols into a bound polynomial in alphabet size would not
prove the same conclusion.~\cite[Chapter~7]{Adamson2021}
The corrected KRR extended manuscript is the version used in our
comparison; the present deduction does not use its formerly incorrect
de Bruijn word-location argument.~\cite{KRR2016}

The multiset closure is particularly transparent. Let $b_j(L)$ count
weight-$j$ letters whose ordinal is at least $L$. Then
\begin{equation}
 M(R,L)=[z^R]\prod_{j=1}^{R}(1-z^j)^{-b_j(L)}.
 \label{eq:clsresp-mset-tail}
\end{equation}
Each factor has coefficient $\binom{b_j(L)+h-1}{h}$ at $z^{jh}$,
with $h\le R/j$. Its upper argument may be exponential, but the
integer bit lengths and lower arguments are polynomial.
For a sorted multiset's next letter $x\ge L$, precisely
$M(R,L)-M(R,x)$ continuations begin with a smaller letter.
These differences give rank; monotone numerical searches give
unrank. No explicit alphabet catalogue is used.

Apply this first to
\[
            t_s=[z^{s-1}]\prod_{j<s}(1-z^j)^{-t_j}.
\]
Only smaller tree counts occur. A tree is ranked through its root's
multiset of subtrees. Actual children are recursively decoded only
after their numeric tokens are selected, so there are $O(n)$ actual
recursive calls rather than calls at every search trial.
Then apply the cycle closure to $\mathcal T$, and the multiset
closure to its components. The bounds $t_s\le4^s$ and $F_s\le s^s$
ensure polynomial count bit lengths throughout. Thus trees, connected
functional graphs and arbitrary functional graphs admit
polynomial-bit count/rank/unrank in these specified recursive orders.
Rooted-tree indexing also has direct predecessors.
\cite{MSN2019}

This does not index DPT's reverse-search visiting order or imply CAT,
linear delay or linear word space. Resource-marked versions require
another check: a fixed number of counters gives a polynomial table,
whereas a number growing with a parameter may introduce
$n^{\Theta(k)}$ work.

\subsubsection{Restrictions and Gray transitions: the metric matters}

Height and degree restrictions on rooted trees are classical.
\cite{Li1996,LR1999}
Their use for functional graphs must account for the cycle root:
an indegree cap $D$ permits $D-1$ tree children there and $D$
children at a noncycle vertex. Fixed-grammar constants are not
automatically uniform when height, degree and the exact number
of forest roots are all supplied as input.

One restriction has a direct old solution. A component of cycle
length $K$ and depth at most one is a cyclic sequence of stars of
sizes $s_1,\ldots,s_K$. The map
\[
       (s_1,\ldots,s_K)\longmapsto
       10^{s_1-1}10^{s_2-1}\cdots10^{s_K-1}
\]
is a bijection with binary necklaces of length $n$ and density $K$.
Fixed-density CAT generation therefore gives code-level CAT for this
class.~\cite{RS1999,SW2013}
An additional indegree cap is the cyclic zero-run bound $D-1$.
Intersecting two known CAT classes is not automatically CAT, and
maintaining a star adjacency representation still needs a cost proof.

Likewise, a Gray code requires a stated edit metric. Arbitrary
transpositions, linear or circular adjacent transpositions, prefix
shifts and changed graph targets are different operations.
Wang--Savage's fixed-density necklace Gray code uses transpositions;
it is not a circular-adjacent-swap theorem.~\cite{WS1996}
When one symbol occurs once, anchoring it identifies the remaining
necklace with a multiset word, hence a linear extension of disjoint
chains. Pruesse--Ruskey then gives a cyclic at-most-two-adjacent-swap
CAT listing after preprocessing.~\cite{PR1994}
This is a short application of their theorem, not a new necklace
Hamiltonicity result.

More generally, Sekanina's tree-cube mechanism supplies a cyclic
ordering with at most three tree edges between successive vertices
of a finite connected change graph.
\cite{Sekanina1963,Sekanina1971}
Choose a spanning tree. One alternating traversal outputs even-depth nodes on entry and
odd-depth nodes on exit. But an exponentially large class graph is
not an explicit input graph: efficient parent/child queries and
a space analysis remain necessary.

For functional graphs, redirecting a nonself target to its own
source decreases the number of nonself targets. Choosing this
operation on a canonical representative gives an invariant parent
with the all-self-loop class as its unique root. A parent edge can
be realized on the current labelled array by testing redirections.
The classical traversal can therefore be lifted without replacing
that live array by a freshly relabelled canonical one. Its final
parent step restores the unique all-self-loop array, supplying exact
labelled cyclic closure. This is a concrete application of an old
mechanism; its query costs must be proved before asserting a delay.

Fleischner's square theorem requires two-connectivity.
\cite{Fleischner1974}
The entire one-target functional class graph does not satisfy it:
the all-self-loop class has only one neighbour when $n\ge2$.
A two-target cyclic listing consequently needs a separate structural
argument and a consistent labelled lift. Neither CAT alone nor a
quotient-distance statement supplies those conclusions.

\subsection{Elementary linear-delay refinements of two reverse-search trees}
\label{sec:elementary-linear}

We refine child selection in two existing reverse-search trees: the
functional-digraph tree of Defrain, Porreca and Timofeeva~\cite{DPT2024}
and the first-inversion tree of Sawada and Williams~\cite{SW2023}.
The parent rules and the underlying objects are not new. Reverse search
means that every nonroot object has a deterministic parent, and that we
enumerate objects by traversing the resulting rooted tree. The expensive
step here is finding the next valid child: a short edit can require a
comparison of long canonical codes. We show that all but a constant
number of these comparisons can be settled by a run-length threshold.
This gives explicit worst-case bounds, including first output and
exhaustion, and implementations without catalogues or saved ancestor paths.

The broad existence bounds must be placed carefully in the literature.
Sawada--Williams already give a fixed-content successor with quadratic
worst-case time~\cite{SW2021}; their later first-inversion tree is the
one used below~\cite{SW2023}. Combining their shift-based successor
with Kociumaka's constant-fragment string queries~\cite{Koc2016} gives
an alternative linear-time, linear-word successor. The same string
queries also yield a linear-word refinement of the original DPT child
scan; Section~\ref{sec:koc-dpt-comparison} supplies the reduction rather
than attributing it to either source. The useful features of the
elementary proofs are their explicit thresholds, their implementation,
and the interfaces they make explicit. No priority claim
for the broad linear-delay existence bound follows from this section.

The distinction can be stated at the level of individual claims.
The linear-word existence bounds have short derived comparisons from
published tools. The single-boundary child lemmas below instead
describe a particular order and avoid those tools' linear-size index.
They expose the local structure needed for further space refinements;
this appendix establishes the word-space bounds stated below. These exact interfaces, rather
than a new reverse-search principle, are the possible separate
contribution; their bibliographic priority is not asserted.

All bounds count operations on words of $O(\log n)$ bits. A complete
functional-digraph code occupies $O(n)$ words. A necklace of length $K$
uses integer symbol ranks $0,\ldots,c-1$, where $c\le K$. Input storage
and output copies retained by the caller are distinguished from the
iterator's working space.
Here \emph{full delay} bounds initialization to the first output,
every interval between outputs, and the final exhaustion test. A
\emph{stateless cursor} receives the current canonical object but no
saved traversal history; it still uses the stated temporary workspace.

\subsubsection{The DPT tree: a single uncertain run boundary}

The code of an unordered rooted tree is its number of vertices followed
by the codes of its immediate subtrees in nondecreasing lexicographic
order. Write $\tau=(1)$ for the trivial tree. A connected functional
digraph is encoded by the lexicographically least rotation of the sequence
of trees attached to its directed cycle. Thus a component code
$C=(T_1,\ldots,T_k)$ of total size $n$ contains exactly $n$ integer
entries inside its tree codes and at most $n$ tree references.
For example, the three-vertex star has code $(3,1,1)$, whereas the
three-vertex path has code $(3,2,1)$. Their first unequal entries give
the star the smaller code. A cycle decorated by such trees is an
ordered sequence only up to rotation, which is why a merge must pass
both a local tree-order test and a global rotation test.

For rooted trees $A,B$, let $A\mathbin{\star}B$ attach $B$ as the last
immediate subtree of the root of $A$. It is a valid sorted tree code
exactly when $A$ is trivial or the last immediate subtree of $A$ has code
at most $B$. The two inverse candidates at adjacent cycle positions are
\[
 L_i(C)=(T_1,\ldots,T_{i-1},T_i\star T_{i+1},T_{i+2},\ldots,T_k),
 \qquad
 R_i(C)=(T_1,\ldots,T_{i-1},T_{i+1}\star T_i,T_{i+2},\ldots,T_k).
\]
The DPT parent detaches the last immediate subtree of the first
nontrivial tree and replaces that tree by the two resulting parts in
nondecreasing order. Its output is already canonical~\cite{DPT2024}.
Each parent step increases the cycle length by one; the unique root is
the pure $n$-cycle and the depth of $C$ is $n-k$.

Fix a noncyclic canonical parent $C$ with $k\ge2$ trees. Let $r<k$ be
the number of initial trivial trees, let $X=T_{r+1}$, and let $M$ be the
largest run of trivial trees in the suffix $(T_{r+2},\ldots,T_k)$,
with $M=0$ for an empty suffix. A canonical nonconstant cyclic word cannot
end in its minimum symbol: that final run could be joined to the initial
run to obtain a smaller rotation. Consequently these are precisely the
later minimum-symbol runs that matter below.

\begin{lemma}[Possible DPT child positions]
\label{lem:elem-dpt-positions}
Every child of $C$ is an accepted $L_i(C)$ or $R_i(C)$ with
$i\le\min(r+1,k-1)$. For $1\le i\le r-1$ the two orientations coincide
as abstract codes; denote their common value by $D_i$. The remaining
possibilities are the valid, canonical, nonduplicated members of
\[
 L_r, R_r, L_{r+1}, R_{r+1},
\]
with nonexistent indices omitted. For position $r+1$, the two original
tree codes must additionally occur in nondecreasing order.
\end{lemma}

\begin{proof}
If a child's first nontrivial tree is at position $i$, its parent agrees
with it before $i$, and all those earlier trees are trivial. Hence
$i-1\le r$. Detaching the last immediate subtree reverses one of the
two stated merges. Since the parent sorts the two detached parts,
recovering the given parent requires their nondecreasing order. This
condition is automatic when the first part is trivial. At a fixed
position, equal input parts give only one abstract child. Local tree
validity and canonicity then suffice: detaching the appended last subtree
recovers exactly the two original parts.\end{proof}

\begin{lemma}[One uncertain trivial-merge boundary]
\label{lem:elem-dpt-boundary}
Put
\[
 q=\max\{\lceil r/2\rceil,M+1\}.
\]
Among the indices $1\le i\le r-1$, $D_i$ is noncanonical for $i<q$
and canonical for $i>q$. Only $D_q$, if it exists, requires a canonicity
test. In particular the accepted $D_i$ form a final interval.
\end{lemma}

\begin{proof}
The merge replaces two adjacent trivial trees by the two-vertex tree.
The initial trivial run has length $a=i-1$; the remainder of the former
initial run has length $b=r-i-1$. The largest other trivial run has length
$M$. A canonical word must begin with a longest minimum-symbol run,
so a necessary condition is
\[
 i-1\ge r-i-1,\qquad i-1\ge M.
\]
These inequalities are exactly $i\ge\lceil r/2\rceil$ and $i\ge M+1$.
Thus $i<q$ is impossible. If $i>q$, then $a>b$ and $a>M$; the initial
run is uniquely longest, and every noninitial rotation is larger.
The boundary $i=q$ may tie one or more other runs and is decided by an
ordinary linear canonicity test. The conclusion includes the cases in
which the interval is empty.\end{proof}

When $r=0$ or $r=1$, there are no $D_i$ candidates. When the parent is
the pure $k$-cycle, all its two-trivial merges describe the same child,
whose code is $(\tau,\ldots,\tau,(2,1))$ with $k-2$ trivial trees.
A one-tree component has no children. These cases require no exception
to the complexity bound.

As a small example, take $C=(\tau,\tau,\tau,\tau,(3,1,1))$.
Then $r=4$, $M=0$ and $q=2$. The merge $D_1$ fails, $D_3$ is
guaranteed to pass, and only $D_2$ needs inspection. It is
$(\tau,(2,1),\tau,(3,1,1))$ and passes because the competing
singleton-starting rotation next encounters $(3,1,1)>(2,1)$.
The threshold therefore replaces a sequence of full rotation tests.

Fix the child order used in the elementary implementation to be
\[
 D_1,D_2,\ldots,D_{r-1},L_r,R_r,L_{r+1},R_{r+1},
\]
after omitting rejected and duplicate candidates. We call this the
\emph{position order}. It is generally different from the original
DPT convention of trying all $L_i$ before all $R_i$. Both orders
enumerate the same classes, but give different successor functions;
the four-target argument below uses the position order.

\begin{proposition}[Linear DPT queries]
\label{prop:elem-dpt-queries}
Parent, first child, next child, last child and previous child can each
be computed in $O(n)$ worst-case time and $O(n)$ working space, using
only the current parent and, for a sibling query, the current child.
The child and sibling operations use the position order just specified;
a supplied sibling bound must be an actual child of the supplied parent.
\end{proposition}

\begin{proof}
Compute $r$ and $M$ by indexing the existing tree sequence, without copying
a suffix for every rejected index. Lemma~\ref{lem:elem-dpt-boundary}
skips all indices below $q$ in one step. A forward query needs at most
the boundary test and the next guaranteed $D_i$; a reverse query likewise
needs at most one boundary test. The exceptional list has at most four
members. An existing child's first nontrivial tree, followed by one
unmerge, recovers its position and orientation, so either scan can resume
without a stored child list.

All candidate input trees are already valid. To validate $A\star B$,
scan only the immediate-subtree boundaries of $A$ and compare its last
subtree to $B$. No recursive validation is necessary. The scan, the
comparison, an unmerge, and construction of one candidate each cost
$O(n)$.

For a linear canonicity test, flatten the component as
$0T_1\,0T_2\cdots0T_k$. Its length is $n+k\le2n$. Its least rotation
begins at a zero, hence at a tree boundary. Tree codes are prefix-free:
different sizes differ in their first entry, and equal sizes give equal
code lengths. Thus comparisons between zero-separated rotations agree
with comparisons between tree sequences. A standard linear least-rotation
algorithm decides canonicity in $O(n)$ time and space.
The minimum-rotation primitive itself is standard~\cite{Duval1983}.

Only constantly many candidates, code slices, concatenations, and flat
words are formed in one query, each of size $O(n)$. Temporary nesting has
constant depth. The bounds include unsuccessful queries and all boundary
cases. In particular, the argument is a bound on actual scans and copies,
not a count that treats variable-length tuple operations as constant time.
\end{proof}

\subsubsection{Alternating output without an ancestor stack}

The following elementary traversal fact will be used twice. An ordered
rooted tree is listed by depth-first search, outputting even-depth
vertices on entry and odd-depth vertices on exit. Let $P(v)$ denote the
parent, $F(v)$ the first child, and $S(v)$ the next sibling; missing
vertices are denoted by $\bot$.

\begin{lemma}[Stateless alternating successor and predecessor]
\label{lem:elem-alternating}
If depth parity, parent, first/last child and next/previous sibling can
be computed from the current vertex in time $T$ and space $W$, the
alternating listing has stateless successor and predecessor in $O(T)$
time and $O(W)$ space. Consecutive outputs are at tree distance at most
three. A three-edge transition consists of a crossing between consecutive
siblings and one additional edge incident with one of those siblings.
\end{lemma}

\begin{proof}
After output at an even vertex $v$, first try $u=F(v)$. If it exists,
the next output is $F(u)$ when that child exists and otherwise $u$.
If $F(v)=\bot$, the next output is $S(v)$ when it exists and otherwise
$P(v)$. After output at an odd vertex $v$, if $u=S(v)$ exists, the next
output is $F(u)$ when it exists and otherwise $u$. If $S(v)=\bot$, put
$p=P(v)$; the next output is $S(p)$ when it exists and otherwise $P(p)$.
A missing result means exhaustion. These cases follow directly from
entry output at even depths and exit output at odd depths. They make
only a constant number of the stated queries.

For a predecessor, interchange even and odd, first and last, and next
and previous in the same cases. The root has no predecessor. Reading the
short paths in these formulas proves the distance bound and the stated
form of the three-edge case. Only the current vertex and a constant
number of temporary query results are retained.\end{proof}

\begin{theorem}[Connected and arbitrary functional digraphs]
\label{thm:elem-dpt-linear}
The unrestricted connected $n$-vertex functional digraphs can be listed
up to isomorphism with $O(n)$ worst-case delay and $O(n)$ working space.
The successor and predecessor of a canonical connected code are stateless
with the same bounds. All, possibly disconnected, $n$-vertex functional
digraphs also admit $O(n)$ delay and $O(n)$ working space.
\end{theorem}

\begin{proof}
For connected codes, parity is $(n-k)\bmod2$ and can be recovered in
$O(n)$ time. Apply Proposition~\ref{prop:elem-dpt-queries} and
Lemma~\ref{lem:elem-alternating}. Constructing the initial $n$-cycle and
detecting exhaustion both fit $O(n)$.

For arbitrary graphs enumerate nondecreasing integer partitions of $n$.
In a partition prefix with remaining sum $R$ and lower bound $a$, the
possible next parts are $a,\ldots,\lfloor R/2\rfloor$, followed by $R$.
Every such branch has a completion. A depth-first leaf iterator stores
an $O(n)$-deep stack of constant-size integer records; between leaves it
traverses $O(n)$ edges, each with constant-time next-child control.
Thus partitions have $O(n)$ delay and space, including copying a partition.

For a fixed partition with $p_i$ parts of size $i$, enumerate
$p_i$-element multisets of connected size-$i$ codes in the fixed connected
listing order. To advance a multiset, try positions from right to left;
after advancing one position, fill the later positions with that new code.
No numerical ranks are required. Immutable code references may be shared.
The cost is $O(p_i i)$. Product carries and resets therefore cost
\[
 \sum_i O(p_i i)=O(n),
\]
and the component states occupy $O(n)$ words. Every size has a connected
component, so every partition contributes an output. The transition to a
new partition also costs $O(n)$ and creates no empty-product gap.
\end{proof}

The explicit-output bound is optimal if every output's $n$ integer entries
must be written. It does not assert that an implicit local-change
description requires $\Omega(n)$ time.

\subsubsection{Fixed content: an elementary one-boundary LCP lemma}

A necklace here is the lexicographically least word in a rotation
class; its \emph{content} specifies how many times each ordered symbol
occurs. We keep that content fixed. The goal is not to sort or rank
all necklaces, but to navigate a particular reverse-search listing.
For two words, $\operatorname{LCP}$ denotes the number of equal initial
symbols before their first mismatch, capped at their common length.

Let $w=w_0\cdots w_{K-1}$ be a necklace. Its first descent index is
\[
 d=\min\{i<K-1:w_i>w_{i+1}\},
\]
with $d=K-1$ when $w$ is nondecreasing. Let $r$ be its initial run length
of the minimum symbol $w_0$, and let $v_i$ exchange $w_i,w_{i+1}$.
Sawada and Williams prove that exchanging the first descent of a necklace
leaves a necklace~\cite[Lemma~9 in the author manuscript]{SW2023}.
Accordingly, the first-inversion parent needs no canonical rotation.
Each parent step removes exactly one inversion, so its root is the
nondecreasing word of the fixed content and its depth is the inversion
number.

\begin{lemma}[All inverse positions]
\label{lem:elem-necklace-positions}
The children of $w$ are precisely the canonical $v_i$ satisfying either
\begin{align*}
 &i<d,\qquad w_i<w_{i+1}; \tag{A}\label{eq:elem-case-A}\\
 &i=d+1<K-1,\qquad w_i<w_{i+1},\qquad w_d\le w_{i+1}. \tag{B}\label{eq:elem-case-B}
\end{align*}
Different accepted indices give different children.
\end{lemma}

\begin{proof}
The child's first descent must be the pair exchanged to obtain $w$.
Thus the pair in $w$ is an ascent. If $i<d$, the preceding prefix is
nondecreasing, and swapping the ascent preserves the preceding comparison
because $w_{i-1}\le w_i<w_{i+1}$; its first descent is exactly $i$.
Index $i=d$ is a descent of $w$ and cannot qualify. For $i>d+1$, the
earlier descent at $d$ survives unchanged. At $i=d+1$, that descent is
repaired exactly when $w_d\le w_{d+2}$, giving (B). These are all
possibilities. The first descent of an accepted child uniquely recovers
its index, proving distinctness.\end{proof}

Case (A) has at most one ascent with minimum left symbol: $i=r-1$.
We test this candidate separately. All its remaining candidates satisfy
$r\le i<d$ and $w_i>w_0$. Write
\[
 L_j=\operatorname{LCP}(w,\operatorname{rot}_j(w)),\qquad
 L=\max_{d<j<K}L_j,
\]
where $L_j\le K$ and an empty maximum is zero.

\begin{lemma}[One uncertain LCP boundary]
\label{lem:elem-necklace-lcp}
For a case-(A) ascent with $r\le i<d$, $v_i$ is noncanonical if $i<L$
and canonical if $i>L$. Only the single position $i=L$ requires a
canonicity test.
\end{lemma}

\begin{proof}
The swap at $i\ge r$ leaves the leading run of $r$ minimum symbols
unchanged. A rotation starting at $1\le j<r$ has only $r-j$ leading
minimum symbols and is therefore greater. A rotation starting at
$r\le j\le d$ begins with a symbol greater than the minimum; this is
still true at either swapped position. Consequently only starts $j>d$
can compete.

Fix such a start. As $i<d<j$, the edits in $\operatorname{rot}_j(v_i)$
occur at positions
\[
 q=K+i-j>i\quad\hbox{and}\quad q+1<K.
\]
Thus that rotation agrees with $\operatorname{rot}_j(w)$ through position
$i$. The word $v_i$ agrees with $w$ before $i$ and increases position $i$
from $a=w_i$ to $b=w_{i+1}>a$.

If $L_j<i$, the strict comparison $w<\operatorname{rot}_j(w)$ is already
settled before either compared word is edited. This rotation cannot
invalidate $v_i$. If $L_j>i$, including an equal rotation with $L_j=K$,
the rotation still has $a$ at the first changed position $i$, whereas
$v_i$ has $b$. It is therefore strictly smaller than $v_i$. Only $L_j=i$
leaves a comparison to resolve. Taking the maximum over all relevant
starts proves the lemma. Starts with nonminimum first symbol have $L_j=0$
and do not affect the conclusion.\end{proof}

The uncertain equality case is real. For example, $w=01203$ has $L=1$
and its swap at $i=1$ is canonical; $w=01202$ has the same boundary but
its swap there is not canonical. Periodic words are included: a nontrivial
equal rotation gives $L=K$, rejecting every high-symbol predescent ascent.

\begin{proposition}[Linear necklace child queries]
\label{prop:elem-necklace-queries}
First/next and last/previous child in the first-inversion tree can be
found in $O(K)$ worst-case time and $O(K)$ space. Each query makes at most
three ordinary linear canonicity tests.
\end{proposition}

\begin{proof}
Compute the Z-array of $ww$, of length $2K$. Then
$L_j=\min(K,Z[j])$ for $1\le j<K$, and $L$ is obtained by one maximum
scan. Both computations are linear. Order children by their swap indices.
For a forward query, first test $i=r-1$ if it is eligible and has not
already been passed. Then scan ascent positions at least
$\max(r,L,\text{previous index}+1)$ and below $d$. At $i=L$ perform
one canonicity test; the first ascent with $i>L$ is guaranteed to be a
child. Finally test the single case-(B) candidate. Reverse this order
for a backward query. The first descent of an existing child recovers
its index in a linear scan.

The full tests occur only at the minimum-run boundary, the LCP boundary,
and the case-(B) position. There are constantly many copied candidate
words. The Z-array, doubled word, and least-rotation buffers occupy
$O(K)$ words, and an empty or exhausted query has the same bound.
\end{proof}

\begin{lemma}[Linear inversion parity]
\label{lem:elem-inversion-parity}
For a length-$K$ word on dense ranks $0,\ldots,c-1$, $c\le K$, inversion
parity can be computed in $O(K)$ time and space.
\end{lemma}

\begin{proof}
Count each symbol and form its prefix count. Send the occurrence at
position $i$ to its position $p_i$ in a stable sorted word:
\[
 p_i=\#\{j:w_j<w_i\}+\#\{j<i:w_j=w_i\}.
\]
Counting and prefix sums construct the permutation $p$ in linear time.
Equal-symbol pairs contribute inversions to neither $w$ nor $p$, and
every unequal-symbol pair has the same comparison in both, so
$\operatorname{inv}(p)=\operatorname{inv}(w)$. A permutation on $K$
positions has sign $(-1)^{K-c(p)}$, where $c(p)$ is its number of cycles.
A visited array counts those cycles in $O(K)$ time and space.
\end{proof}

\begin{theorem}[Linear fixed-content delay]
\label{thm:necklace-linear}
Fixed-content necklaces of length $K$ admit an explicit canonical-word
listing with $O(K)$ worst-case delay and $O(K)$ working space, including
initialization and exhaustion. Its successor and predecessor are stateless
with the same bounds. Consecutive canonical words differ by at most
three adjacent transpositions.
The listing is the alternating traversal of the first-inversion tree
with children ordered by swap index; it is not a lexicographic or
cool-lex successor claim.
\end{theorem}

\begin{proof}
Parent is a linear first-descent scan followed by one swap. Combine
Proposition~\ref{prop:elem-necklace-queries},
Lemma~\ref{lem:elem-inversion-parity}, and
Lemma~\ref{lem:elem-alternating}. No search stack is retained even though
the first-inversion tree can have quadratic depth. Its root is constructed
from the content in $O(K)$ time. Every tree edge is one adjacent
transposition of the actual canonical words, so the distance conclusion
of Lemma~\ref{lem:elem-alternating} gives the final assertion. Empty
content and single-word classes are handled directly.\end{proof}

The broad linear-word bound also follows from a different combination
of known tools. In the shift rule of~\cite{SW2021}, each of the $O(K)$
candidate words is a concatenation of at most four substrings of the
current word. Kociumaka's linear preprocessing, constant-fragment
comparison and minimum-rotation queries~\cite[CPM version, Observation~18 and
Theorem~23]{Koc2016} test one such candidate in constant time. Scanning
the candidates thus implements that published successor in $O(K)$
time and $O(K)$ words. This derived bound concerns the shift rule's
order; it neither proves the three-adjacent-swap claim in our order
nor supplies constant auxiliary workspace. Conversely, a CAT listing
alone would not prove an $O(K)$ bound on every individual gap or a
cursor starting at an arbitrary supplied word.

\begin{corollary}[Using a forest's own canonical order]
\label{cor:elem-forest-integration}
Suppose forests of total size $n$ with prescribed tree count $k$ and
maximum height $h$ are generated with $O(n)$ delay and space in a
canonical recursive tree order. Then connected functional digraphs with
those prescribed parameters admit the same bounds when their output
codes use that recursive order.
Here the forest presents its roots in sorted order with explicit
canonical codes of total length $O(n)$, and a comparison scans these
codes in time linear in the inspected entries.
\end{corollary}

\begin{proof}
The forest roots are already sorted. Compare adjacent root codes and
assign dense symbols to equal-code blocks. The sum of lengths read by
these comparisons is $O(n)$, because each root participates in at most
two comparisons. The symbol multiplicities sum to $K=k\le n$.
Theorem~\ref{thm:necklace-linear} generates their cyclic arrangements
with $O(K)$ delay; expansion into complete tree codes costs $O(n)$.
Every forest has at least one arrangement, so forest changes incur one
linear forest step, one linear symbol-map construction, and bounded
necklace initialization. No conversion to the different DPT tree order
is part of this assertion.\end{proof}

\subsubsection{Four target changes in a labelled realization}

The next statement concerns the unrestricted DPT listing of
Theorem~\ref{thm:elem-dpt-linear}. A target change means a vertex $v$ for
which the function value $f(v)$ changes; changing one target can delete
one directed edge and insert another.

\begin{proposition}[Four-target realization]
\label{prop:elem-four-targets}
The connected isomorphism classes in that listing admit sequential
representatives $f_1,\ldots,f_N$ on one fixed labelled vertex set such that
\[
 \bigl|\{v:f_t(v)\ne f_{t+1}(v)\}\bigr|\le4.
\]
Their consecutive directed edge sets have symmetric difference at most
eight. This is a bound on changes, not an $O(1)$ successor-time assertion.
\end{proposition}

The present proposition concerns the original DPT listing. It does not
assert optimality of its number of changed targets, or identify a different
Gray order with a fast successor.
Generic lifting of a three-edge tree traversal, with at most two
target edits per edge, would give only six target edits. The bound
four therefore uses the order-specific support overlaps proved below;
it does not follow from the tree-cube argument alone. No claim that
four is optimal, or historically new for this particular order, is
made here.

\begin{proof}
Let a labelled parent have cycle roots $a_1,\ldots,a_k$. Realize $L_i$
by retaining $a_i$ on the cycle and attaching $a_{i+1}$ below it; its
changed-target support is contained in $\{a_i,a_{i+1}\}$. Realize $R_i$
by attaching $a_i$ below $a_{i+1}$. The target of $a_i$ was already
$a_{i+1}$, so only its predecessor changes target: the support is contained
in $\{a_{i-1}\}$. Predecessor indices are cyclic. The same bounds hold
for inverse unmerges; short cycles can only reduce the supports.

For two trivial trees, always use the $R_i$ realization of the common
abstract child $D_i$. Unmerge its two-vertex tree by placing the detached
trivial root before the retained root. Thus every $D_i$ edge changes at
most one target. All other equal-part merges may retain their ordinary
$L$ orientation.

Consider consecutive siblings under a parent with $r$ leading trivial
trees. Their accepted $D_i$ form a consecutive final interval, followed
by the accepted members of $L_r,R_r,L_{r+1},R_{r+1}$. Consecutive
$D_i,D_{i+1}$ have support union at most two. The only crossings that
can require a three-root union are
\[
\begin{array}{c|c}
\text{crossing}&\text{support union}\\ \hline
D_{r-1}\longrightarrow L_r&\{a_{r-2},a_r,a_{r+1}\}\\
L_r\longrightarrow R_r&\{a_{r-1},a_r,a_{r+1}\}\\
L_r\longrightarrow L_{r+1}&\{a_r,a_{r+1},a_{r+2}\}\\
R_r\longrightarrow L_{r+1}&\{a_{r-1},a_{r+1},a_{r+2}\}\\
L_{r+1}\longrightarrow R_{r+1}&\{a_r,a_{r+1},a_{r+2}\}.
\end{array}
\]
Every displayed union contains the first nontrivial root of both
siblings. In the first row that root is $a_r$ in both, by our $R$
realization of $D_{r-1}$. In the remaining rows the pairs of first roots
are respectively $(a_r,a_{r+1})$, $(a_r,a_{r+1})$,
$(a_{r+1},a_{r+1})$, and $(a_{r+1},a_{r+2})$.

There is one gap to exclude: $D_{r-1}\longrightarrow L_{r+1}$ could
have a three-root union missing the earlier sibling's first nontrivial
root. But if $D_{r-1}$ is canonical, its initial trivial run has length
$r-2$, so $M\le r-2$. In $L_r$ the initial run has length $r-1$ and
is uniquely longest. Its merge is a valid tree because the first input
tree is trivial. Hence $L_r$ is accepted and prevents the gap. All other
possible skipped-special crossings have union size at most two. The
$r=0$ case has only $L_1,R_1$, and a pure cycle has a single child.

A three-edge alternating transition consists of one such sibling crossing
and one additional parent--child edge by Lemma~\ref{lem:elem-alternating}.
If the crossing's support has size at most two, the extra edge adds at
most two targets. Otherwise use a three-root union from the table.
An extra $R$ or $D$ edge adds at most one target. An extra nontrivial $L$
edge involves the first nontrivial root of its parent, by
Lemma~\ref{lem:elem-dpt-positions}. That root is already in the displayed
crossing union, so at most $3+2-1=4$ targets are involved. The argument
works on either end of the crossing. Transitions of one or two tree edges
also satisfy the four-target bound.

Finally, the labels are consistent throughout this construction. When an
unmerge has several isomorphic choices for its last immediate subtree,
choose any deterministic actual labelled copy. The newly obtained labelled
parent may differ from a previously visited representative of the same
abstract parent, but reversing the chosen merge recovers the current
labelled child exactly. Every crossing analysis is made relative to this
current labelled parent. No vertex is renamed, and no saved historical
representative is needed. This proves the asserted sequential realization.
\end{proof}

The proposition does not compare freshly preorder-numbered DPT outputs;
such renumbering can cause many irrelevant target differences. It also
does not claim a cyclic closing transition to the initial labelled
representative. Arbitrarily pruning the child list can remove $L_r$ in
the gap argument, so the unrestricted hypothesis is substantive.

\subsubsection{A signed obstruction to one adjacent swap}

The method in this subsection is the classical signed version of
orbit averaging. The point is its specialization to rotation-invariant
inversion parity and the resulting explicit family of obstructions,
not a new form of Burnside's lemma.

For a word $w$ of positive content $\mathbf c=(c_1,\ldots,c_s)$ and
length $K$, write $\epsilon(w)=(-1)^{\operatorname{inv}(w)}$. Moving
its first symbol $a$ to the end changes inversion parity by $K-c_a$.
Consequently $\epsilon$ is rotation-invariant exactly when
\begin{equation}
 c_a\equiv K\pmod2\quad\hbox{for every occurring symbol }a.
 \label{eq:elem-parity-invariant}
\end{equation}
In particular this holds when all multiplicities are even.

For a vector of nonnegative multiplicities $\mathbf b$, put
\[
 A(\mathbf b)=\frac{(\sum_a b_a)!}{\prod_a b_a!},\qquad
 B(\mathbf b)=\sum_{a<b}b_a b_b,
\]
and define
\[
 Q(\mathbf b)=
 \begin{cases}
 0,&\text{if at least two }b_a\text{ are odd},\\
 \displaystyle\frac{\lfloor\sum_a b_a/2\rfloor!}
 {\prod_a\lfloor b_a/2\rfloor!},&\text{otherwise}.
 \end{cases}
\]

\begin{proposition}[Signed Burnside formula]
\label{prop:elem-signed-burnside}
Assume~\eqref{eq:elem-parity-invariant}, and let $E,O$ count respectively
even and odd necklaces of content $\mathbf c$. With $g=\gcd(c_1,\ldots,c_s)$,
\[
 E-O=\frac1K\sum_{q\mid g}\varphi(q)
 (-1)^{\binom q2 B(\mathbf c/q)}
 \begin{cases}
 A(\mathbf c/q),&q\text{ even},\\
 Q(\mathbf c/q),&q\text{ odd}.
 \end{cases}
\]
\end{proposition}

\begin{proof}
First, $Q(\mathbf b)$ is the signed sum of all linear words of content
$\mathbf b$. Pair positions $(1,2),(3,4),\ldots$ and swap the first
unequal pair. This is a sign-reversing involution. Surviving words have
equal symbols in every pair, and possibly one final unpaired symbol.
They exist exactly when at most one multiplicity is odd. Their inversion
parity is even, since interactions between pairs contribute multiples of
four and interactions with the final symbol contribute multiples of two.
Counting their pair blocks gives the displayed value of $Q$.

A rotation of order $q$ fixes precisely the words $u^q$, and only if
$q$ divides every $c_a$. Its base word has content $\mathbf b=\mathbf c/q$.
Within and between its copies,
\[
 \operatorname{inv}(u^q)=q\operatorname{inv}(u)+\binom q2 B(\mathbf b).
\]
Thus the signed fixed-word sum is the summand's sign factor times
$A(\mathbf b)$ for even $q$, or $Q(\mathbf b)$ for odd $q$. There are
$\varphi(q)$ rotations of order $q$. Since the sign is constant on each
orbit, applying Burnside's averaging argument separately to positive
and negative weights proves the formula.\end{proof}

\begin{corollary}[An infinite adjacent-swap obstruction]
\label{cor:elem-one-swap-obstruction}
For every integer $m\ge1$, necklaces of binary content $(4,4m)$ cannot
be listed once each so that consecutive necklaces differ by one cyclically
adjacent transposition, even when a noncyclic listing is allowed and
representatives may be chosen freely.
\end{corollary}

\begin{proof}
The length is $K=4(m+1)$ and the only relevant rotation orders are
$q=1,2,4$. The signed contributions for $q=1$ and $q=2$ are both
$\binom{2m+2}{2}=(m+1)(2m+1)$. The $q=4$ contribution, including
$\varphi(4)=2$, is $2(m+1)$. Hence
\[
 E-O=\frac{2(m+1)(2m+1)+2(m+1)}{4(m+1)}=m+1>1.
\]
A nontrivial adjacent transposition changes inversion parity. A cyclic
boundary transposition has the same property after rotation, because
parity is rotation-invariant here. Thus the necklace adjacency graph is
bipartite with parts of sizes $E,O$. A Hamilton path can alternate between
parts only when their sizes differ by at most one, a contradiction.
For $(4,4)$ specifically, there are six even and four odd necklaces.
\end{proof}

This obstruction concerns \emph{adjacent} transpositions. It does not
exclude Gray codes by arbitrary transpositions, shifts, two adjacent
transpositions, or bounded changes of a functional digraph's outgoing
targets. Small Hamilton-path certificates in the square of the necklace
adjacency graph are useful evidence for a two-swap question, but they do
not establish a theorem for all contents. Similarly, the three-swap
listing of Theorem~\ref{thm:necklace-linear} and the four-target
realization of Proposition~\ref{prop:elem-four-targets} do not by themselves
give an implicit loopless generator: the search computations proved here
remain linear in the code length.

\subsection{Stateless cursors for disconnected functional digraphs}
\label{sec:arbitrary-cursor}

The connected successor and predecessor also give stateless cursors for
the complete graph listing.  The input convention is essential: the
components are already ordered first by size and then, within each
equal-size block, by the connected generator's order. The cursor does
not perform this normalization as part of its input contract.
For the original DPT child order, a separate linear normalization is
proved in Theorem~\ref{thm:dpt-linear-original-normalization}.
That theorem must not be used silently with the elementary position
order, since the two connected listings can order equal-sized
components differently. The cursor below works with either order
once the component list and connected queries use the same convention.

This is a direct cursor refinement of the multiset-product construction
in~\cite{DPT2024}, not a new decomposition of functional graphs. Its
extra interface requirement is that the next or previous object can
be recovered from the supplied ordered representation, without saved
carry state. It does not accept an arbitrarily ordered target array
and silently assume that the generation-order normalization is free.

One can think of an equal-size block as a nondecreasing list of
catalogue indices, although the algorithm never computes these
indices. For example, the successor of $(1,1,3)$ is $(1,1,4)$ when
index $4$ exists; if $3$ is the last index, it is $(1,2,2)$.
Equality and a connected successor suffice to make this change.

\begin{proposition}[Disconnected successor and predecessor]
\label{prop:arbitrary-cursor}
Given the current graph in this multiset-product representation, its
successor or predecessor can be computed in $O(n)$ time and $O(n)$
working words without retaining state from earlier outputs.  The same
holds for a fixed restriction whose connected objects, at every feasible
size, form an ancestor-closed subtree of the chosen reverse-search tree,
provided its child and sibling queries retain the stated linear bounds
and its feasible component sizes form $\{\lambda,\lambda+1,\ldots,n\}$.
The restrictions and child order are fixed parameters of the cursor,
and every supplied component belongs to that restricted catalogue.
\end{proposition}

\begin{proof}
The first connected code of size $i$ is its pure cycle.  By the
alternating traversal, the last code is the last child of that root,
or the root itself if it has no child.  Both codes can be obtained in
$O(i)$ time, also after parent-closed pruning.  In the unrestricted
case the last code is the cycle with $i-2$ trivial trees and one
two-vertex tree when $i\ge2$.

For a successor, inspect components from right to left.  At the first
component with a connected successor, replace it and the later entries
of its equal-size block by that successor.  Fully exhausted later
size blocks are reset to their first connected codes.  This is the
usual lexicographic successor of nondecreasing catalogue positions,
with the rightmost size block changing fastest.

For a predecessor, a component cannot be decreased if it equals its
immediate predecessor in the same size block.  Otherwise, if its
connected predecessor exists, use it and reset every later position
to its size class's last code.  If it differs from the preceding
component, decreasing its catalogue index by one cannot cross the
lower bound imposed by that preceding component.  This uses code
equality, not comparisons of unknown catalogue ranks.  The rightmost
eligible change gives the lexicographic predecessor.

Each component is queried at most once in either carry scan.  Code
comparisons, resets and copies are charged to the involved component
sizes, whose sum is $n$.  The full product step therefore costs $O(n)$.

When the product is exhausted, advance its nondecreasing size
partition.  For the next partition, keep the prefix before its last
two parts $a\le b$, set $R=a+b$ and $\ell=a+1$, and repeatedly append
$\ell$ while $R\ge2\ell$, subtracting it from $R$; append the final
remainder.  A one-part partition has no successor.

For the previous partition, scan positions $j$ from right to left and
let $R$ be the sum of the scanned suffix.  Its lower bound is the
preceding part, or $\lambda$ at the first position.  The largest
feasible smaller pivot is
\[
 a=\min\{p_j-1,\lfloor R/2\rfloor\}.
\]
If $a$ reaches the lower bound, replace the suffix by $(a,R-a)$ and
stop.  This is the greatest possible smaller first part, followed by
the greatest lexicographic completion, a single remaining part.
No predecessor exists if every pivot fails.  Both partition operations
use one scan and rebuild of at most $n$ entries.  Initialize every new
component at its first code for a forward transition, or its last code
for a backward transition.  This also costs $O(n)$.

The empty graph is handled separately.  No information other than the
current graph, the restriction parameters and linear temporary buffers
is required.  Termination costs the same as a failed carry and partition
scan, proving the stated bounds.
\end{proof}

\subsection{A narrowly scoped in-place necklace support result}
\label{sec:inplace-necklaces}

This section supplies the support needed by
Corollary~\ref{cor:succinct-tree-necklaces}. It is not an additional
headline novelty claim. The first-inversion parent is due to
Sawada--Williams~\cite{SW2023}, its inverse-child characterization is
Lemma~\ref{lem:elem-necklace-positions}, and the single uncertain
boundary is Lemma~\ref{lem:elem-necklace-lcp}. We remove the stored
Z-array from that particular child selector and retain the inversion
parity as part of the iterator state. The current mutable word remains
part of the output storage; it is not constant-sized memory.

The necessary constant-space string task has an older general solution:
Rytter's constant-space KMP admits the maximum-prefix adaptation proved
below~\cite{Rytter2003}. Accordingly, the elementary scan is an explicit
specialized implementation, not a new general string-matching bound.
It is useful here because its comparison charges extend directly to
tree letters of unequal weights. No stateless parity reconstruction,
wider-cell assumption, or separate Gray-code theorem is needed for
the application in this note.

\begin{lemma}[A capped threshold without a Z array]
\label{lem:capped-lcp}
Let $w$ be a nonconstant canonical necklace of length $K$, let $d$ be
its first descent, indexed from zero, and let $r$ be its initial run of
the minimum letter. If there is no descent, set $d=K-1$ and
$\widehat L=0$: there are then no starts $j>d$. The constant word is
handled directly and has no children. When a descent exists, the value
\[
 \widehat L=\min\left(d,\max_{d<j<K}
             \operatorname{LCP}(w,\operatorname{rot}_j(w))\right)
\]
can be computed in $O(K)$ time and $O(1)$ auxiliary words using only
symbol comparisons and scalar index arithmetic.
\end{lemma}

\begin{proof}
Every run of the minimum letter outside the initial run has length at
most $r$; otherwise rotating to that run would produce a smaller word.
Also the last letter of $w$ is greater than its minimum.  A terminal
minimum run would join the initial run under rotation and give the same
contradiction.  Since a descent exists, $r\le d$, and the prefix
$w[0..d-1]$ is nondecreasing.

Start at $j=d+1$.  Compare the prefix with the suffix beginning at $j$
until the first mismatch or until $d$ letters have matched, obtaining
length $\ell$; stop also at the physical end $j+\ell=K$.
Record the largest length seen. If $\ell=d$, return
$d$ immediately.  Otherwise advance $j$ by $\max(1,\ell)$ and repeat
while $j<K$.

No wrapped comparison is needed.  If a match reached the end of the
word before $r$ positions, its last matched symbol would be the
minimum, contradicting the last-letter property.  After $r$ positions,
the nondecreasing prefix has symbols strictly greater than the minimum,
so the first wrapped symbol would mismatch.  Thus the ordinary suffix
comparison gives exactly the required capped cyclic match.

Consider a start skipped by an advance of $\ell>1$.  If $\ell<r$,
the current match is a complete minimum run of length $\ell$, and
every later start inside it has a shorter match.  If $\ell\ge r$,
starts in its first $r$ positions leave fewer than $r$ minimum letters
and hence have shorter matches.  Every other skipped position has a
nonminimum letter, since it matched the nondecreasing prefix beyond
its initial minimum run; its match length is zero.  Therefore no
skipped start can improve the recorded maximum.

Successful comparisons are charged to advances of $j$.  Each iteration
has at most one failed comparison and advances by at least one.  There
are at most $2K$ symbol comparisons, a constant number of scalar
indices, and no stored array of prefix-match lengths.
\end{proof}

For example, in $w=01203$ the first descent is at $d=2$. The only
later start with a positive match is $j=3$, matching the single zero,
so $\widehat L=1$. No match beyond two symbols could affect the
ordinary inverse swaps, whose indices are strictly smaller than $d$.

Replace $L$ by $\widehat L$ in the ordinary-child rule.  If the actual
$L\ge d$, every ordinary child index $i<d$ is rejected by either value.
If $L<d$, the values agree.  The minimum-run boundary and exceptional
postdescent candidate are unchanged.  The child selector therefore
remains correct and uses at most three full canonicality tests.

\begin{theorem}[In-place fixed-content listing]
\label{thm:inplace-necklaces}
Given the alphabet in increasing order with its positive multiplicities,
and word-sized ordered symbol ranks with constant-time access and
comparison, all fixed-content necklaces of length $K$ can be generated
on a $\Theta(\log(K+2))$-bit word RAM with $O(K+1)$
worst-case full delay and $O(1)$ auxiliary words beyond the current
mutable output word and the read-only input.  The state consists of
that word, its depth-parity bit, and a constant number of control
indices.  Successive outputs can be obtained by at most three adjacent
transpositions, with intermediate words retained only in the same
output buffer.  This is a stateful listing theorem, not a stateless
constant-workspace parity-computation theorem.
The content is supplied as an ordered list of occurring symbols and
positive counts, whose length is at most $K$. Resumption at a supplied
word requires its correct inversion-parity bit; no arbitrary parity
value is allowed. Empty content is a single exceptional empty word.
\end{theorem}

\begin{proof}
Construct the sorted root in $O(K+1)$ time; the empty word is
a separate one-output class.  Its inversion parity is zero.
Use Lemma~\ref{lem:capped-lcp} for the ordinary-child threshold.  To
test an exceptional or boundary candidate at index $i$, present the
least-rotation algorithm with a virtual word: accesses at $i,i+1$
read the opposite input position, and every other access is unchanged.
This view has constant-size state and constant-time symbol access.
The scalar least-rotation scan consequently tests the candidate in
$O(K)$ time and constant auxiliary space, without copying it.
This read-only least-rotation primitive is classical; see
Duval~\cite{Duval1983} and the explicit modern interface in
\cite[Fact~2.5]{BCS2024}. The improvement here is the bounded number
of tests, not a new minimum-rotation algorithm.
Use a scan that returns the leftmost minimum, or compare its returned
rotation with the candidate: periodic canonical words must be accepted
even when another minimum shift exists.
Return only the chosen swap index, or failure, and apply a selected
swap directly to the mutable word.

The parent likewise scans for the first descent and swaps its adjacent
letters.  When moving from a child to its parent to seek a sibling,
remember the old first-descent index in one word.  In the child order
this is exactly the index after which the next inverse swap is sought;
no copy of the old child is required.  Each parent or child edge swaps
unequal letters and toggles the depth-parity bit.

Use the alternating-depth traversal from the elementary successor
proof, carrying this parity bit instead of recomputing inversion
parity.  At an even-depth output, descend once and, if possible, a
second time; if the first descent is impossible, ascend to the parent
and try the next sibling.  At an odd-depth output, seek its next sibling
and then that sibling's first child; if no sibling exists, ascend once
more and seek the next sibling of its parent.  These cases are the
same successor rule as before and require at most three actual tree
edges.  Failed child selections cost $O(K)$, and there are only
constantly many per output.  The predecessor uses the symmetric
last-child and previous-sibling rule.  Initialization and termination
also take $O(K)$ time.  The traversal stores no ancestor path.

All indices and counters are bounded by $K$, so they fit in a constant
number of $\Theta(\log(K+2))$-bit words.  The current word may occupy $K$
ordinary symbol cells, or be packed into $O(K\log(\sigma+1)+\log(K+2))$ bits
for an alphabet of size $\sigma\le K$.  The claimed auxiliary space
excludes this output buffer.  Retaining copies of previous outputs is
the consumer's storage, and is not required by the generator.
\end{proof}

\paragraph{Cursor contract and a small boundary example.}
Symbols are ordered word-sized ranks with constant-time access and
comparison. The read-only positive-multiplicity list is needed only
to construct the sorted root; subsequent queries require the current
word, its correct parity bit and constant-size control state. An
arbitrary word with a guessed parity bit is not a valid resumption
state. A failed terminal advance is not a visit and may leave the
mutable buffer at an ancestor. A consumer retaining old outputs must
copy them into its own storage.

The equality case in the child threshold must still be tested.
The canonical words $01202$ and $01203$ both have $L=1$, but their
swaps at index one are respectively noncanonical and canonical.
For the periodic word $0101$, an equal nontrivial rotation gives
$L=K$, so every ordinary predescent candidate is rejected. Periodic
words themselves remain valid canonical inputs.

\begin{lemma}[The maximum-prefix task from constant-space KMP]
\label{lem:rytter-prefix-maximum}
For read-only words $P,T$, the largest length of a prefix of $P$
occurring at a full-window start in $T$ can be computed
in $O(|P|+|T|)$ time and $O(1)$ additional words. In particular, for
a word $w$ of length $K$ and $0\le d<K$, the value
\[
       \max_{d<j<K}\operatorname{LCP}(w,\operatorname{rot}_j(w))
\]
has an $O(K+1)$-time, $O(1)$-additional-word algorithm. Here the
full-window starts in the first assertion are all starts at which
a length-$|P|$ window fits, not an arbitrary noncontiguous subset.
\end{lemma}
\begin{proof}
Use Rytter's \texttt{Constant-Space-KMP2}, with its cached approximate
period and linear-time constant-space period routine
\cite[Section~5, Theorem~3, and Section~6, Lemma~5]{Rytter2003}.
After matching $j$ letters at a current start $i$, and before its
shift, update one extra register $M\gets\max(M,j)$. A full match
permits immediate return of $|P|$.

For $j>0$ the algorithm shifts either by the shortest period $p\le j/2$
of $P[0:j]$, or by $\lceil j/2\rceil$ when there is no such short
period. At $j=0$ it advances one position. If a skipped start $i+s$
matched more than $j$ letters, the overlap with the current match
would imply $P[t]=P[s+t]$ for $0\le t<j-s$. Thus $s$ would be a
period of $P[0:j]$. In the periodic branch $0<s<p$ contradicts
minimality. In the other branch $0<s<\lceil j/2\rceil$ would be a
short period, also a contradiction. Every skipped start therefore
has match length at most the $j$ already recorded in $M$.
The original cached-period algorithm and its running-time analysis
are unchanged apart from a constant-time update per iteration.

For the displayed cyclic problem use $P=w$ and the virtual text
$(ww)[d+1:2K-1]$, with zero-based half-open interval notation.
Its $K-d-1$ full-window starts are precisely the desired rotations.
An access at position $t$ returns $w[(d+1+t)\bmod K]$ without a
copied doubled word. The empty start set is handled directly.
If one wants the maximum over all suffix starts of a general text,
append $|P|-1$ virtual copies of a fresh sentinel instead; this
makes exactly those starts full-window starts without lengthening
a real match. Empty words are handled separately.
\end{proof}

\paragraph{What remains specific to this implementation.}
The preceding lemma is a short deduction from a published string
algorithm, not a result attributed verbatim to Rytter. It already
gives the uncapped maximum without requiring a canonical input word.
The child-boundary characterization and its integration into the
full-delay iterator remain separate from that old string primitive.
Even a direct scan of all inverse adjacent swaps, tested through
virtual views and classical least rotation, gives $O(K^2)$ full delay
and constant auxiliary words in the same child order. Standard
alternating traversal then has the same bounded-edge transition
property. These are derived comparisons; they are not asserted as
theorems stated in the cited necklace papers. The purpose of the present
support result is the linear-cost child selector and its compatibility
with the packed tree-letter application, not a new general Gray-code
or constant-space string principle.

\paragraph{Comparison with the cool-lex algorithms.}
The relevant full sources distinguish three algorithms, not one
constant-space necklace iterator. In the inspected WADS author version,
the direct necklace successor is equation~(2), p.~5, and its stated
implementation takes $O(K^2)$ time; Section~3, Algorithm~1 and
Theorem~1, pp.~7--9, improve the \emph{amortized} time by recursion
\cite{SW2021}. The inspected Algorithmica author manuscript makes the
same distinction in Section~4.2, equation~(8), pp.~13--16, and
Section~4.4, Algorithm~1 and Theorem~14, pp.~18--20
\cite{SW2023}. These locators refer to the 14- and 27-page author
PDFs, respectively, not to final journal pagination.

The recursive implementation has a concrete full-delay obstruction.
Take distinct symbols $1,\ldots,K$ and initialize the word to
$12\cdots K$, as prescribed. Before its first visit, the optimized
\texttt{COOL} routine moves $K$ successively leftwards while keeping
the unique minimum $1$ first. It therefore makes $K-2$ successful
necklace tests before the first unsuccessful test and visit. The
recognizer printed in the Algorithmica author's Appendix~B scans all
$K-1$ later positions on each of these successful tests. Consequently
this implementation takes $\Theta(K^2)$ time before its first output
and has $\Theta(K)$ simultaneously live recursive frames. This is a
direct analysis of the displayed implementation; it neither contradicts
its amortized theorem nor rules out a different initialization or a
further optimization. In particular, changing recursive syntax to an
explicit stack would not give constant auxiliary space.

The direct cool-lex successor instead uses a single symbol shift.
With virtual membership tests and an in-place shift it admits a
constant-auxiliary-space implementation of its stated quadratic bound.
A shift need not be a bounded number of adjacent transpositions: for
distinct symbols the cyclic transition from $12\cdots K$ is to
$1K23\cdots(K-1)$, which requires $K-2$ such transpositions. Thus
the move guarantee in Theorem~\ref{thm:inplace-necklaces} concerns
the stated alternating traversal, not the old cool-lex order.
The iterative $O(K)$-time update in the author's Section~2.3,
Theorem~7 and Appendix~A outputs a \emph{universal-cycle symbol};
Section~3, Theorem~8 outputs a \emph{multiset permutation}.
Neither is a next-necklace bound. Likewise, the loopless prefix-shift
discussion in Section~4.2 initially concerns all multiset permutations.

All space comparisons must exclude the same current output buffer.
A linked-list representation of that buffer can make a known shift
cheap, but its links do not disappear from a packed-bit application;
nor can a separate recursion stack be declared output storage. The
WADS appendix's recognizer even stores a doubled word, whereas the
later author manuscript's Appendix~B recognizer uses scalar indices;
the recursive stack remains in both. Word-sized tree ranks would make
symbol comparisons constant time but would themselves require an
array of ranks. Without that array, the weighted bound needed here
requires its own charge to tree-code lengths. The capped scan above
advances by at least the matched length, so every scanned suffix
occurrence receives only constantly many comparison charges. Together
with the weighted canonicality tests used in
Corollary~\ref{cor:succinct-tree-necklaces}, this supplies the required
$O(n)$ cost when the tree weights sum to $n$.

The checked cool-lex implementations therefore do not already supply
this particular full-delay and auxiliary-space contract. The local
parent, the generic traversal principle and the string primitives have
the credited antecedents, and historical priority of their present
combination is not established. E2 serves only as the explicit
implementation support needed by the packed fixed-tree-multiset
corollary. A CAT bound for a complete listing~\cite{Sawada2003} alone
does not imply that cursor guarantee.

\subsection{Linear full delay with linear working bits}
\label{sec:linear-bit-functional}

The linear-word implementation can be made to use linear working bits.
The additional argument is about the whole live state, including
temporary copies and index construction. It is not a new succinct-tree
data structure. Nor does it retain the correspondence between vertex
names in two successive outputs.

\begin{theorem}[Compact functional-digraph generation]
\label{thm:linear-bit-functional}
On the deterministic word RAM used for static balanced-parenthesis
navigation, with words of $\Theta(\log(n+2))$ bits, all connected
functional digraphs on $n\ge1$ vertices can be generated up to
isomorphism with $O(n)$ full delay and $O(n)$ working bits. The same
bounds hold for arbitrary functional digraphs of size $n$; the empty
graph is handled separately.

Working space includes the current packed representation, temporary
buffers, all navigation structures and their construction workspace.
An output may expose the packed representation, or stream the $n$
outgoing targets in freshly assigned preorder labels. The recipient's
stored output copies are additional. An $n$-word target array and a
persistent labelling across successive outputs are not maintained.

Connected objects use the elementary position order of
Proposition~\ref{prop:elem-dpt-queries}. Equal-size components use that
same connected listing order. No numerical ranks or conversion to the
original all-left-then-all-right DPT order are required.
\end{theorem}

\paragraph{Published navigation primitive.}
Navarro--Sadakane's static construction supplies matching parentheses,
enclosing parentheses, and open/close rank and select in constant time.
For a balanced-parenthesis representation of an $s$-node ordinal tree,
both its representation and its construction workspace use $O(s)$ bits,
and construction takes $O(s)$ time
\cite[Theorem~1.1, Table~I and Section~5.3, p.~A:20]{NS2014}.
The universal tables are included in the construction bounds. We use
only this static result: after a committed change we may rebuild.

\begin{lemma}[One local index at a time]
\label{lem:linear-bit-local-words}
For $1\le s\le n$, the preceding construction and its operations can
be simulated on the physical $\Theta(\log(n+2))$-bit RAM with the same
asymptotic operation count and $O(s+\log(n+2))$ live bits. This includes
alignment padding and a constant number of physical-word registers.
\end{lemma}
\begin{proof}
Choose logical words of $w_s=\Theta(\log(s+2))$ bits as in the static
construction, with constants sufficient to address its $O(s)$-bit
memory. Pack the logical memory into consecutive physical words.
A logical cell intersects a constant number of physical words.
Its read or write therefore uses a constant number of shifts, masks
and accesses. Logical arithmetic is evaluated in physical registers
and truncated to its logical width where the RAM convention requires
it. This preserves the usual arithmetic, Boolean, shift and comparison
instructions at constant overhead. The same simulation applies to
the constructor's temporary logical memory and universal tables.
Only a constant number of physical registers and end padding are
additional, costing $O(\log(n+2))$ bits. Small constant values of $s$
can be handled directly. The simulation is used for one component
and a constant number of its candidates at a time, never as one
physical-word allocation per component.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:linear-bit-functional}]
For a connected graph, concatenate the balanced-parenthesis words of
the trees in its canonical cyclic DPT order. The result has $2n$ bits.
An enclosing virtual-root pair turns the forest into an ordinal tree
without changing the asymptotic size. If $p$ is the opening position
of a real vertex, its subtree size is
\[
       \bigl(\operatorname{findclose}(p)-p+1\bigr)/2.
\]
Open-select finds a vertex by its preorder ordinal. Thus every scalar
entry of a DPT tree code is accessible in constant time without an
array of subtree sizes. The virtual root contributes one fixed offset
to open-ranks and selects and is never treated as a real vertex.

For cyclic comparisons, represent the virtual scalar word
$0T_1\,0T_2\cdots0T_k$ by a delimiter bitmap of length $n+k$.
A non-delimiter's zero-rank gives its real preorder ordinal, so the
preceding operation supplies the corresponding subtree size.
Ordinary bitmap rank/select can use the same static tree primitive:
for a bitmap $D$ of length $m$ with $r$ ones, map one to an opening
and zero to a closing parenthesis and wrap it as
\[
       (^{m+1}\;D\;)^{2r+1}.
\]
Its proper prefixes have positive excess and its total excess is zero;
its length is $2m+2r+2$. Fixed rank/select offsets recover the bitmap
operations. All stored words and indices therefore use $O(n)$ bits.

Use a constant-workspace scalar least-rotation scan on this virtual
word. Each scalar access costs constant time, and a complete test
costs $O(n)$. Equal minimum rotations must be accepted. DPT tree codes
are prefix-free, so zero-delimited scalar comparisons agree with the
ordered-tree comparisons required by the canonical component code.
The BP word itself is not substituted for the DPT comparison order.

The run quantities $r,M,k$ are obtained by scans with constant-size
control state. Lemmas~\ref{lem:elem-dpt-positions} and
\ref{lem:elem-dpt-boundary} leave only a constant number of candidates
for any first/next/last/previous child query. To merge adjacent trees
$A,B$ with $B$ appended as the root's last child, replace their BP
words by $A$ without its last close, followed by $B$, followed by that
close. An inverse split is the corresponding constant-fragment edit.
Matching-open locates the last child; streamed subtree-size codes
verify its order. Copying a candidate into a packed buffer, rebuilding
its static indices, and testing its canonical form each cost $O(n)$.
Only constantly many such buffers and constructions coexist.

The parent-tree depth parity is $(n-k)\bmod2$. The stateless
alternating traversal of Lemma~\ref{lem:elem-alternating}, using the
established alternating-output principle~\cite{Uno2003}, calls only
constantly many of these queries per output. It stores no ancestor
stack. The pure directed $n$-cycle supplies the first state in $O(n)$
time, and the same bounded-query rule detects exhaustion.

For a disconnected graph, concatenate all component BP words in one
packed buffer and mark component boundaries in another packed bitmap.
The component sizes are half their interval lengths. Components have
nondecreasing sizes; equal-size components have nondecreasing ranks
in the connected listing, although these numerical ranks are never
stored or computed.

Within a fixed size partition, try components from right to left.
For a size-$s$ component, extract its interval, build just its local
indices, and invoke the connected successor. On success, copy the
successor to the later positions of the same size block. Reset a size
block to repeated directed cycles only after that entire block has
been exhausted. Boundary scans follow the same component intervals.
The queried components are disjoint, hence their sizes sum to at most
$n$. Exhausted blocks and the successfully overwritten block suffix
are also disjoint and have total size at most $n$. Thus queries,
copies and resets together cost $O(n)$ per product step.
Lemma~\ref{lem:linear-bit-local-words} makes the local constructions
valid even when many components are tiny. Their temporary buffers
are reused, so the global live space remains $O(n)$ bits.

The boundary bitmap also replaces an integer-partition stack.
For a partition with at least two parts and final parts $a\le b$,
retain its earlier prefix and put $R=a+b$, $\ell=a+1$.
Append $\ell$ repeatedly while $R\ge2\ell$, subtracting it each time,
and finally append the remaining $R$. This is the lexicographically
next nondecreasing partition: its penultimate position is the
rightmost feasible pivot, and the new suffix is the least feasible
completion. A one-part partition has no successor.
Boundary scans and initialization of the new components take $O(n)$
time. Every partition has a nonempty component product, because pure
cycles exist at every positive size. Consequently partition changes
and the final exhaustion gap satisfy the same delay bound.

Finally, targets can be streamed without a target array. A nonroot
vertex points to its enclosing vertex; a forest root points to the
next forest root, with cyclic wraparound. Open-rank gives the fresh
preorder numbers. For multiple components, add the accumulated sizes
of earlier components. Build temporary navigation for each component
once, stream it, and discard that index. The total time is
$O(\sum s_i)=O(n)$, using one offset counter and linear live bits.
\end{proof}

\paragraph{The boundary of the claim.}
Compact functional-graph labels and the separation between graph
structure and original vertex names are older results
\cite{Konyagin2016,Munro2012}. A direct scan of all DPT candidate merges
with the same packed interface already yields an $O(n^2)$-full-delay,
$O(n)$-bit comparison. It uses a constant number of candidate buffers,
retains the next accepted code by an extremum scan, and uses the same
stack-free traversal and partition product. This is a deduction from
published ingredients, not an earlier published theorem attributed
to either source~\cite{DPT2024,NS2014}. The narrower contribution here
is the compatibility of the bounded candidate count with the entire
linear-bit state and all output gaps. Historical priority of that
combined contract is not established.

The adjective compact in this subsection means $O(n)$ bits. It does
not assert an entropy-optimal leading constant. The $\Omega(n)$
full-state bound follows already from a binary family of rooted trees.
For $n=4q+4+r$, with $0\le r\le3$, begin with a rooted path of size
$4+r$ and repeat $q$ times the operation of attaching the
previous tree and either of the two three-vertex rooted trees to a
new root. Each step adds four vertices, and the unequal child sizes
make every binary choice recoverable. Adding a loop at the final root
gives exponentially many connected functional-digraph classes.
This is not an auxiliary-space lower bound with a large free output
buffer, or a linear-time lower bound for emitting a packed bit string.

The reference checks do not implement the packed RAM or measure its
claimed asymptotic storage. Those checks use ordinary arrays and small
catalogues to verify finite transition identities. The theorem is
a theoretical composition with the published static constructor.

\subsubsection{Packed cyclic arrangements of a fixed tree multiset}
The unrestricted theorem above does not depend on
Section~\ref{sec:inplace-necklaces}.
The following fixed-multiset refinement does: weighted tree comparisons
require the elementary scan, not just a unit-cost string oracle.

\begin{corollary}[A fixed multiset of rooted trees]
\label{cor:succinct-tree-necklaces}
Suppose a nonempty multiset of rooted trees, of total size $n$, is given as a
packed forest whose trees and child lists are already in DPT order.
All cyclic arrangements of that multiset, up to rotation, can be
generated with $O(n)$ full delay and $O(n)$ working bits, including
the mutable current-forest output buffer.
\end{corollary}
\begin{proof}
Apply the stateful fixed-content traversal of
Theorem~\ref{thm:inplace-necklaces}, regarding whole rooted trees as
letters. Store only the packed forest and the root-delimiter index
described above, together with its maintained parity bit. Root selection
is constant time: select a delimiter, use rank to obtain the root's
preorder ordinal, and select its opening parenthesis. No array of
integer alphabet ranks or pointers to all roots is needed.

A comparison of two root-tree letters streams their DPT codes and
costs $O(\min(|A|,|B|))$. Thus adjacent-letter scans, including finding
the first descent, cost $O(n)$ in total. The capped-LCP scan of
Lemma~\ref{lem:capped-lcp} also has a weighted linear bound. Its
successful matches consume disjoint intervals of tail trees. Each
failed comparison is charged to the next unmatched tail tree, which
can be revisited at most once as the following scan start. Since each
comparison costs at most a constant times that tail tree's size, all
comparisons cost $O(n)$, even when tree sizes vary substantially.

The at most three boundary or exceptional canonicality tests use the
flattened DPT word and static navigation, each in $O(n)$ time and bits.
Swapping two adjacent whole trees copies a constant number of packed
intervals and rebuilds the indices at the same cost. There are at most
three such committed swaps per output. The sorted initial forest has
parity zero; the maintained bit eliminates a separate inversion-parity
array. This proves initialization, successor and termination bounds.

The assumption on the initial forest is explicit. This corollary does
not claim a linear-bit conversion of an arbitrary ordered forest to
DPT order, or a linear-bit implementation of the outer restricted
forest generators. It describes the fixed-multiset cyclic-arrangement
stage with an already sorted packed input.
\end{proof}

\subsection{Actual adjacency maintenance through rotation orbits}
\label{sec:rotation-adjacency-cat}

This section gives a further composition of established primitives and a
charging argument developed here.  The maintained output is an
array of outgoing targets on a fixed set of \(n\) vertex labels.  The labels
need not be canonical, and the visiting operation exposes the current
array; copying or printing all \(n\) entries at every visit costs
\(\Theta(n)\) per output.  No historical priority claim is made.

The generic CAT framework of Mart\'inez and Molinero already
addresses mapping patterns and nested cycles~\cite{MM2003,MM2004,MMGeneric2003}.
The thesis explicitly envisages maintaining a conventional representation
through the iterator data~\cite[pp.~131--132]{Molinero2005}. Thus maintaining
an actual graph is not a previously absent goal. The result below is a
synthesis with a complete ordinary-word and mutable-array contract:
physical repeated copies, forest rebuilds, product carries, initialization
and final exhaustion are all charged. The source comparison has not
established historical priority for this simultaneous contract. In
particular, the old nested and copyable iterators must not be ruled out
merely because their descriptions also use ranks or counting tables.

The cost model changed between source versions. The 2003 generic report
excludes count-table preprocessing and first-object construction from
its iteration cost~\cite[Section~2.2]{MMGeneric2003}. The later thesis
includes an explicit first-object term in total cost, while retaining
unit-cost nonrecursive steps and excluding \texttt{Count}-table costs
\cite[pp.~137--138]{Molinero2005}. Matching all the physical update,
word-storage and full-gap guarantees here would still require a separate
implementation accounting. We do not claim that such an adaptation of
the older framework is impossible or necessarily difficult.

We use the linear-delay, linear-space fixed-content necklace iterator
proved earlier in this work.  Its initialization, each successor, and its
termination test take \(O(K)\) time for content of length \(K\).
We also use the rooted-tree iterator of Beyer and Hedetniemi on \(m+1\)
vertices~\cite{BH1980}: deleting its auxiliary root enumerates all unordered
rooted forests of total size \(m\). Its published amortized bound is stronger
than the bound needed here. For clarity, its \emph{worst-case} \(O(m)\)
successor bound follows directly from the level-sequence rule reproduced
in~\cite[Section~3, p.~541]{WROM1986}: two backward scans locate the pivot
and the source block, and one forward pass overwrites a suffix by periodic
copies of that block. Each scan or pass visits at most \(m+1\) cells.
Initialization and the final-star termination test are linear as well.
The construction below does not assume constant amortized time for either
the necklace or rooted-tree iterator.

\paragraph{The string primitive and its exact scope.}
We use the factor-stack implementation in the proof of
Badkobeh--Bannai--I--K\"oppl's Theorem~3~\cite[Theorem~3, p.~9]{BBIK2026},
not just its statement about factor counts. It supplies \(O(p)\) interval
insertions and deletions for a primitive Lyndon word of length \(p\);
the update mechanism is recalled in the proof below. Both Lyndon trees
are constructible in linear time; the left-tree construction works in the
letter-comparison model~\cite{BC2022}. We only apply the primitive-Lyndon
case. The more expensive update bound for the bijective
Burrows--Wheeler transform itself is irrelevant: that transform pays for
factor lengths, whereas our representation changes only factor boundaries.
The result already appears as Theorem~4.1 in the 24 June 2024
preprint of the SPIRE 2024 paper \cite{BBK2024}; here we use the detailed
proof in the journal extension published on 3 July 2026.

\subsubsection{A weighted word and its mutable graph}

Let \(\mathcal T\) be the alphabet of unlabelled rooted trees, the weight of
a letter being its number of vertices. Throughout this section, \(K\)
counts tree occurrences in a word, \(m\) is their total vertex weight,
\(p\) is the number of distinct rotations of one necklace, and \(r\)
is the repetition exponent assigned to a component. These four quantities
play different roles in the charging arguments.  Put
\[
 T(z)=\sum_{m\ge1}t_m z^m,\qquad
 A(z)=\frac1{1-T(z)}=\sum_{m\ge0}a_m z^m.
\]
Thus \(a_m\) counts ordered forests, including \(a_0=1\).
Choose a deterministic total order on the tree types present in any one content.
For a word \(w\), its Chen--Fox--Lyndon factorization is the nonincreasing
sequence of Lyndon words whose concatenation is \(w\).
Turn each factor into a directed cycle of its rooted-tree letters, with
every nonroot tree vertex pointing towards its parent.

The resulting connected components have primitive cyclic sequences of
rooted trees.  Conversely, choose the least rotation of each primitive
cycle word and concatenate these Lyndon representatives in nonincreasing
order.  These maps are inverse.  They preserve the multiset of letters.
Consequently the order on the alphabet may be chosen separately for each
content, provided that it remains fixed throughout that content.
This freedom avoids comparisons of large rooted-tree objects during the
string operations.  The tree types of one forest receive integer names
once, in \(O(m)\) time, by scanning its canonical equal-root blocks.
One can alternatively use one global tree order.

For a positive integer \(r\), replace each factor \(L\) by the single cycle
whose cyclic tree word is \(L^r\).  We call this the expanded row with
index \(r\).  Its total size is \(rm\).  The integer \(r\) records the
maximal repetition exponent of every component in that row, because \(L\)
is primitive.

\begin{lemma}[A rotation block]\label{lem:rotation-block-adjacency}
Let \(w=L^q\) be a least-rotation necklace representative of length \(K\),
where \(L\) is primitive and \(p=|L|\), so that \(K=qp\).
For any fixed \(r\ge1\), the expanded graphs associated with the \(p\)
distinct rotations of \(w\) can be maintained in \(O(rK)\) total time
after the internal rooted-tree arcs have been initialized.
The space is \(O(rK)\) words in addition to the internal tree storage,
and each individual transition costs \(O(rK)\).
\end{lemma}

\begin{proof}
Compute \(p\) and \(L\) by a linear-time period algorithm.
The word \(L\) is Lyndon.  For \(0<s<p\), write \(L=P_sS_s\).
Then
\[
 \operatorname{CFL}(S_sL^{q-1}P_s)
   =\operatorname{CFL}(S_s)\,L^{q-1}\,
      \operatorname{CFL}(P_s).                 \tag{RA0}\label{eq:rotation-cfl-cut}
\]
Indeed, the last factor of a proper suffix \(S_s\) is a proper Lyndon
suffix of \(L\), and is therefore larger than \(L\).
All preceding factors are at least as large.
The first factor of a proper prefix \(P_s\) is a proper prefix of \(L\),
and is smaller than \(L\); all subsequent factors are no larger.
The displayed concatenation is therefore a nonincreasing sequence of
Lyndon words, proving~\eqref{eq:rotation-cfl-cut} by uniqueness. At \(s=0\) the factors are the
\(q\) copies of \(L\).

Assign the physical occurrences of each tree letter to the positions of
\(w\) once, using occurrence lists.  This costs \(O(K)\), and copies no
internal tree.  Keep \(q-1\) groups of \(r\) copies of \(L\) permanently
wired as \(q-1\) cycles \(L^r\).  Use the remaining \(r\) copies as the
active group.  In that group, maintain the factor intervals of \(S_s\)
and \(P_s\) on their original position intervals in \(L\).
Equation~\eqref{eq:rotation-cfl-cut} proves that these physical choices yield the correct
unlabelled graph at every cut.  They need not coincide with the occurrence
assignment obtained by physically rotating the whole word.

We spell out the interval events. The right Lyndon tree recursively splits
a Lyndon word before its longest proper Lyndon suffix; the left tree splits
after its longest proper Lyndon prefix. Their relevant subtrees give the
suffix and prefix factorizations~\cite[Theorem~4.1 and Appendix~B]{BBK2024}.
Store each subtree by its two endpoints. Initially the suffix stack contains
the whole word and the prefix stack is empty. To remove the first suffix
letter, pop its first factor and descend its leftmost path, pushing the
right children in traversal order. To append the next prefix letter, start
at its leaf and climb while the current node is a right child, popping
the left sibling at each step; push the final node. The stack tops are,
respectively, the first suffix factor and last prefix factor. These are
the updates in~\cite[proof of Theorem~3, p.~9]{BBIK2026}.
Once a suffix node is popped, the new cut lies after its first position,
so that interval cannot return. A prefix node is inserted only at the
cut immediately after its last letter, which occurs once. Thus each node enters
and leaves its stack at most once. The two trees have \(2p-1\) nodes each, hence \(O(p)\) total
events. Traversed edges are charged to these pushes and pops. Record the
deleted and inserted intervals for each cut in \(O(p)\) scratch space;
this also permits the physical update order specified next.

Here is an explicit update rule.  Number the positions of \(L\) from
\(0\) to \(p-1\), and its active copies from \(0\) to \(r-1\).
For a factor interval \([i,j]\), every interior root points to the next
position in the same copy.  Its last root, at position \(j\) in copy
\(c\), points to position \(i\) in copy \(c+1\bmod r\).
These arcs form exactly one cycle with tree word \(L[i..j]^r\).
On deleting an interval from a factor stack, restore the outgoing target
of its last root in each copy to the default next position in that copy
(with cyclic wrap at position \(p-1\)).  On inserting an interval, install
the \(r\) closing arcs just described.  Perform all deletions before the
insertions at one cut.  At a visit the intervals partition the positions,
so every default wrap that is not an actual cycle arc has been overridden.
Transient states during one update need not themselves be visited.

The order matters for these restore/install operations, already for
\(L=ab\), \(q=r=1\). Initially the interval \([0,1]\) closes the
two-cycle \(a\to b\to a\). After the cut the factors \(b,a\) require
the two loops \(a\to a\) and \(b\to b\). Installing these loops
before deleting \([0,1]\) would then restore the default target
\(b\to a\), overwriting the new loop at \(b\). Deleting first avoids
this collision. This is a requirement of the specified operations,
not a lower bound on other update implementations.

The Lyndon-tree traversal quoted above creates and deletes \(O(p)\)
intervals in total.  Each event costs \(O(r)\), and the initial wiring
of the \(q\) groups costs \(O(rK)\).  The two trees and their stacks use
\(O(p)\) words.  The actual root-target array uses \(rK\) words.
No traversal of the vertices inside a factor is needed.
Since \(p\le K\), both the total and the individual-transition bounds
follow.  For \(p=1\) there is just one rotation, handled directly.
\end{proof}

\subsubsection{Charging all necklace initializations}

For a small rotation block take $L=ab$ with $a<b$ and $q=2$.
At cut zero, $abab$ factors as $(ab)(ab)$; at the other distinct cut,
$baba$ factors as $(b)(ab)(a)$.  One copy of $ab$ stays fixed, while
the active copy changes from one factor to two.  For row index $r=3$,
these factors describe cycles $(ab)^3,(ab)^3$ at the first visit and
$b^3,(ab)^3,a^3$ at the second.  Only the closing root arcs change;
the attached trees keep their internal arcs and physical vertex slots.

Concatenation at a prescribed total-weight cut is injective, giving
\[
                 a_{u+v}\ge a_u a_v.             \tag{RA1}\label{eq:rotation-supermult}
\]
There is at least one rooted tree of each positive size; distinct
compositions of \(j\) therefore give distinct words, whence
\(a_j\ge2^{j-1}\) for \(j\ge1\).
Let \(Q_j\) count primitive words of total weight \(j\), and let \(S_m\)
be the sum of the numbers of letters over all necklaces of total
weight \(m\), with one representative of each rotation class.
A primitive necklace represented by \(L\) has \(|L|\) primitive rotations.
Grouping necklaces by their maximal repetition exponent gives the exact
identity
\[
 S_m=\sum_{q\mid m}q Q_{m/q}.                    \tag{RA2}\label{eq:rotation-necklace-mass}
\]
For \(q=1\), the summand is at most \(a_m\).
For \(q\ge2\), \eqref{eq:rotation-supermult} gives
\[
 \frac{qQ_{m/q}}{a_m}
 \le \frac{q}{a_{m-m/q}}
 \le q\,2^{1-m/2}.
\]
There are at most \(m\) divisors and \(q\le m\), so
\[
             S_m\le a_m(1+m^2 2^{1-m/2})=O(a_m). \tag{RA3}\label{eq:rotation-necklace-charge}
\]
The constants are absolute.  In particular even highly periodic necklaces
may be initialized in \(O(K)\) time; no per-content CAT assumption is
being smuggled into this estimate.

There are \(t_{m+1}\) unordered rooted forests of weight \(m\).
The remaining setup cost is \(O(m t_{m+1})\).
We record explicitly the classical analytic fact used to pay it.
The rooted-tree square-root expansion of P\'olya and Otter, in the
normalization of \cite[Proposition VII.5 and equation (52)]{FS2009}, is
\[
 T(z)=1-b(1-z/\rho)^{1/2}+O(1-z/\rho),\qquad b>0.
\]
Singularity analysis, including uniqueness of the dominant singularity,
therefore yields
\[
 t_m\sim\frac{b}{2\sqrt\pi}\rho^{-m}m^{-3/2},
 \qquad
 a_m\sim\frac1{b\sqrt\pi}\rho^{-m}m^{-1/2}.
\]
The second estimate follows by applying the same transfer to
\(A(z)=1/(1-T(z))\).  Thus
\[
        \frac{m t_{m+1}}{a_m}\longrightarrow\frac{b^2}{2\rho},
        \qquad m t_{m+1}=O(a_m).                \tag{RA4}\label{eq:rotation-forest-charge}
\]
This proof invokes the classical rooted-tree asymptotic theorem
\cite{Otter1948}; it does not claim a new elementary proof of~\eqref{eq:rotation-forest-charge}.
Finitely many small \(m\) are included by increasing the constant.

\begin{lemma}[Complete expanded row]\label{lem:rotation-expanded-row}
For fixed \(m\ge1\) and \(r\ge1\), all \(a_m\) expanded row graphs
can be visited exactly once with their actual target arrays maintained,
in \(O(r a_m)\) total time, \(O(rm)\) words, and \(O(rm)\) full delay.
Initialization, reset, and final termination each cost \(O(rm)\).
\end{lemma}

\begin{proof}
Enumerate the unordered rooted forests of weight \(m\), using the
auxiliary-root tree iterator.  For each forest, allocate immutable
physical tree blocks, classify its equal root types, and initialize
all \(r\) copies of its internal parent arcs in \(O(rm)\) time.
Enumerate the necklaces of its root multiset with the \(O(K)\)-delay
fixed-content iterator.  For each necklace, assign occurrence pointers
and run Lemma~\ref{lem:rotation-block-adjacency}.
Rotation classes partition all words of this content; the contents
partition all words of weight \(m\).  The CFL bijection proves uniqueness
of the row graphs, also when the alphabet order varies between contents.

Including initialization and termination of every inner iterator, the
total work is
\[
        O\bigl(rm t_{m+1}+rS_m\bigr)=O(r a_m)
\]
by \eqref{eq:rotation-necklace-charge}--\eqref{eq:rotation-forest-charge}.
A forest transition, a necklace transition, or a cut update
costs at most \(O(rm)\).  Every forest contains a necklace, and every
necklace contains a rotation, so transitions between these blocks do not
skip a chain of empty output blocks.  The same bound applies before the
first and after the last output.

Only one forest, one necklace, its two Lyndon trees and factor stacks,
and the actual expanded graph are stored.  Their total size is \(O(rm)\).
A reset rebuilds just that state in \(O(rm)\).
The empty row \(m=0\) is the unique empty graph.
\end{proof}

\subsubsection{All components and all repetition exponents}

There is one remaining amortization issue.  Row $r$ costs $O(r a_m)$,
not $O(a_m)$ with a common constant independent of $r$.  A bare appeal
to closure of CAT under products would therefore miss a replication
factor. Equations~\eqref{eq:rotation-partition-ratio}--\eqref{eq:rotation-global-charge}
below pay for that factor over the outer
partition choices; the per-gap proof separately sums the physical row
sizes $rm_r$.  Total time and worst-case delay use different charges.

Every nonempty cyclic tree word is uniquely a power \(L^r\) of a primitive
necklace.  Group the graph components by \(r\), and apply the inverse CFL
bijection inside each group.  This gives a tuple of tree words
\((W_1,W_2,\ldots)\) with
\[
                  \sum_{r\ge1}r\,\mathrm{wt}(W_r)=n.       \tag{RA5}\label{eq:rotation-size-partition}
\]
This classical multiset-of-cycles/word decomposition is the combinatorial
content of
\[
  \sum_{n\ge0}F_nz^n
       =\prod_{r\ge1}A(z^r)
       =\prod_{r\ge1}\frac1{1-T(z^r)};
\]
see \cite{DK1982,Steinhardt2010}.  The preceding rotation construction
changes how these words are visited and how their graphs are maintained.

For completeness we give the global product charging argument.
The first six ordered-forest counts are
\[
             a_0,a_1,\ldots,a_5=1,1,2,5,13,35.
\]
By \eqref{eq:rotation-supermult}, with \(\beta=35^{1/5}>2\),
there is an absolute \(c>0\) such that
\[
                         a_j\ge c\beta^j\quad(j\ge0).       \tag{RA6}\label{eq:rotation-exponential-growth}
\]
An outer partition is a sequence \(\mathbf{m}=(m_1,m_2,\ldots)\)
with \(\sum r m_r=n\).  Put \(P(\mathbf{m})=\prod_r a_{m_r}\).
Equation~\eqref{eq:rotation-supermult} implies
\[
 \frac{P(\mathbf{m})}{a_n}
 \le \prod_{r\ge2}\frac1{a_{(r-1)m_r}}.                     \tag{RA7}\label{eq:rotation-partition-ratio}
\]
For \(r\ge2\), define
\[
 B_r=\sum_{j\ge0}\frac1{a_{(r-1)j}}.
\]
Equation~\eqref{eq:rotation-exponential-growth} implies
\(B_r-1=O(\beta^{-(r-1)})\), and hence
\(B:=\prod_{r\ge2}B_r<\infty\).
For prescribed \(m_r\), \(r\ge2\), the remaining \(m_1\) is forced
whenever feasible. Extending~\eqref{eq:rotation-partition-ratio}
to all choices of those coordinates gives
\[
                       a_n\le F_n\le B a_n.               \tag{RA8}\label{eq:rotation-count-comparison}
\]
More importantly, mark one nonempty row.  The contribution of \(r=1\)
is at most \(F_n\); that of all \(r\ge2\) is bounded by
\[
 a_n B\sum_{r\ge2}\frac r{B_r}
              \sum_{j\ge1}\frac1{a_{(r-1)j}}=O(a_n),       \tag{RA9}\label{eq:rotation-marked-row-charge}
\]
since the final series converges geometrically.  Consequently
\[
 \sum_{\mathbf{m}:\,\sum r m_r=n}
   P(\mathbf{m})\sum_{r:m_r>0} r = O(F_n).              \tag{RA10}\label{eq:rotation-global-charge}
\]
All these inequalities concern counting only; the algorithm stores no
large counting integers.

\begin{theorem}[Actual-adjacency CAT for all functional digraphs]
\label{thm:rotation-all-functional-cat}
Using Theorem~\ref{thm:necklace-linear}, or its published-tool alternative
described there, all unlabelled functional digraphs on
\(n\ge1\) vertices can be generated with the actual outgoing-target array
maintained in \(O(n+F_n)\) total word-RAM time and \(O(n)\) words.
No connectedness restriction is imposed; \(F_n\) counts all classes.
At each visit the targets are present in the same ordinary mutable
length-\(n\) array.
Initialization, each gap between visits, and final termination take
\(O(n)\) worst-case time.  Word size \(\Theta(\log(n+2))\) suffices.
The empty graph at \(n=0\) is a separate constant-time one-output case.
\end{theorem}

\begin{proof}
Enumerate the integer partitions in~\eqref{eq:rotation-size-partition}.
For one outer partition, take
the ordinary nested Cartesian product of its expanded row iterators.
Reserve a disjoint segment of \(rm_r\) physical vertex labels for row
\(r\), and add the segment offset to every local outgoing target.
The actual global target array is the union of these disjoint row arrays.
Initialize or rebuild all segments in \(O(n)\) time at an outer-partition
boundary.

A complete pass through row \(r\), including its reset and end detection,
costs \(O(r a_{m_r})\) by Lemma~\ref{lem:rotation-expanded-row}.
If it is repeated for each choice of the slower factors, its total
contribution is at most \(O(rP(\mathbf{m}))\): the omitted faster-factor
counts are all at least one.  Summing over nonempty rows and then outer
partitions is \(O(F_n)\) by~\eqref{eq:rotation-global-charge}.
Outer-partition setup costs \(O(np(n))\), where \(p(n)\) is the partition
number. The elementary bound \(p(n)\le2^{n-1}\), together with
\eqref{eq:rotation-exponential-growth} and
\(\beta>2\), gives \(np(n)=O(a_n)=O(F_n)\).
Initialization at \(n=0\), and fixed small values, are handled directly.

For a single product successor, every failed factor is ended and reset
at most once, and one factor is advanced successfully.  By the full
row-delay bounds its cost is
\[
                          O\left(\sum_r rm_r\right)=O(n).
\]
The terminal product pass and outer partition successor have the same
bound.  Every partition defines a nonempty product, because every
\(a_m\) is positive.  Thus no empty blocks invalidate the bound at outer
transitions, at the first visit, or after the final visit.

The row states occupy \(O(\sum_r rm_r)=O(n)\) words, as does the maintained
target array.  Each stored value is an index, tree depth, symbol name,
pointer, or counter bounded by a polynomial in \(n\).
The construction uses no rank oracle, no exponentially large table, and
no unbounded-precision arithmetic during generation.
\end{proof}

\paragraph{What is and is not asserted.}
The theorem pays for finding the changed arcs as well as writing them.
It does not separately establish CAT for the connected class or for
additional restrictions. Rotation cuts change the number of CFL factors,
and hence the number of components; filtering connected visits has no
full-delay guarantee from this proof alone.
It does not require comparison of newly changing long Lyndon factors:
the two static Lyndon trees locate all factor events in a rotation block.
It provides constant amortized work for a mutable array interface;
serializing a fresh length-\(n\) copy at every output remains linear per
output.  The visiting order differs from the DPT order and from the
composition order of the earlier CFL-code generator.  It is not a
constant-change Gray code: a transition may change \(O(n)\) targets.
The claim is a composition and analysis of the stated primitives.
\paragraph{A published CAT backend also suffices for total work.}
For the total-time bound alone, the fixed-content primitive can instead
be Sawada's published CAT iterator~\cite{Sawada2003}.
Choose the alphabet order of each content so that a most frequent letter
is largest.  An explicit resumable stack implementation uses \(O(K)\)
words and \(O(K+N_F)\) work for that content, where \(N_F\) is its
number of necklaces.  Over the forest contents, this cost is absorbed
by \(O(m t_{m+1}+S_m)=O(a_m)\); the rotation initialization and sweep
costs are unchanged.  Thus actual-adjacency CAT does not depend on the
new linear-delay necklace primitive.  The additional \(O(n)\) worst-case
full-delay guarantee requires a linear-delay necklace interface: a total
CAT bound alone does not control an individual gap.  The elementary
implementation used here supplies that interface.  It is not its only
possible source: combining the Sawada--Williams successor with
Kociumaka's constant-fragment minimal-rotation queries is a separate
deduction from published ingredients \cite{SW2021,Koc2016}.  Neither
deduction should be confused with an earlier paper explicitly stating
the present graph-generation theorem.
Thus the primitive's elementary implementation and its precise memory
interface are separate questions from the graph theorem's provenance.
The classical word--cycle correspondence, rooted-tree asymptotics, and
the 2024 all-rotation factorization result already supply its principal
ingredients.  What is verified here is their particular composition,
including the replication charge and full-delay accounting.  A failure
to locate this exact combination is not a proof that it is the first one.

\subsubsection{An alternative implementation of the factor events}
The same factor events can be implemented without materializing both
binary trees. A linear
integer-alphabet suffix-array construction gives suffix ranks, and a
monotone stack gives the next smaller suffix positions.  The identity
\[
  \text{longest Lyndon prefix length at }i=\operatorname{nss}(i)-i
\]
is \cite[Lemma 8]{BCEN2022}.  It locates the successive pieces when the
first suffix factor is refined.  The prefix side uses the longest Lyndon
suffix table of \cite{BC2022}, merging the previous prefix factors into
the newly determined final factor.  These are implementations of the
same right/left factor-stack events used in
Lemma~\ref{lem:rotation-block-adjacency}, not new string theorems.

For a complete sweep including the unvisited closing transition back to
the initial wiring, the core makes exactly \(K+4p-3\) root-assignment
callbacks: \(K\) initialization assignments, \(p-1\) suffix refinements,
\(p\) new singleton-prefix closures, and two assignments for each of
the \(p-1\) prefix merges.  A callback carries an explicit closing-arc
flag, so the integrator can direct that arc to the next physical copy
when \(r>1\).  It must not infer the flag from the numeric order of
physical vertex identifiers, since occurrence pools need not follow the
current word order.

\subsection{Actual-adjacency CAT for partial functions}
\label{sec:partial-adjacency-cat}

The same maintained-array guarantee extends to partial functions.  Here an
undefined outgoing value is represented by $-1$; loops are allowed at the
vertices whose values are defined.

This is a product corollary of the preceding implementation theorem,
not a new structural decomposition: the specification
$\operatorname{MSET}(\mathcal T+\operatorname{CYC}(\mathcal T))$
already lies within the generic multiset--cycle framework
\cite{MM2003,MM2004}.  The proof accounts explicitly for forest updates,
restarted functional iterators and one shared array.

\begin{corollary}
\label{cor:partial-adjacency-cat}
Let $P_n$ be the number of isomorphism classes of partial functions on
$n\ge1$ vertices, equivalently simple digraphs of outdegree at most one.
They admit an iterator maintaining an ordinary mutable length-$n$
out-neighbor array, with total time $O(n+P_n)$, full worst-case delay
$O(n)$, and $O(n)$ working words. The empty function at $n=0$ is
a separate constant-time one-output case. Copying the array at every
notification is an observer cost.
The word-RAM model and inclusion of initialization and termination are
those of Theorem~\ref{thm:rotation-all-functional-cat}.
\end{corollary}

\begin{proof}
Every weak component of a partial function is either a rooted in-tree whose
root has undefined value, or an ordinary connected functional digraph.
Let $k$ be the total number of vertices in the former components and put
$m=n-k$.  This split is intrinsic, so isomorphism classes are precisely
pairs consisting of an unordered rooted forest on $k$ vertices and an
ordinary functional graph on $m$ vertices.

Write $t_s$ for the number of rooted trees on $s$ vertices and $F_m$ for
ordinary functional graph classes.  Adding an auxiliary root above all
forest roots gives a bijection with rooted trees on $k+1$ vertices.
Consequently, with $U_k=t_{k+1}$,
\[
             P_n=\sum_{k=0}^n U_k F_{n-k}.
\]
For each $k$, enumerate the sink forests with the mutable
Beyer--Hedetniemi iterator on $k+1$ vertices~\cite{BH1980}.  Its parent
array uses auxiliary vertex~1 and real vertices $2,\ldots,k+1$.
The actual sink-forest array occupies positions $0,\ldots,k-1$:
a real vertex $v$ has value $-1$ when its parent is~1, and otherwise
has value $\operatorname{parent}(v)-2$.  Maintain a parent index together with every level-sequence cell.
In the repeated suffix block of a BH transition, an old parent before
the copied block remains unchanged, while a parent inside the block is
translated by the same displacement as its child. Thus parent maintenance
adds constant work per changed suffix cell, preserving the published
total suffix charge. Update precisely the corresponding real entries.
This also preserves the \emph{worst-case} bound: locating the two block
boundaries and rewriting the suffix each require at most \(k+1\) steps
in the BH successor rule~\cite[Section~3, p.~541]{WROM1986}. No parent is
recovered by a fresh backward search from every rewritten vertex.
No full forest copy is made at each visit.  Initialization and the
complete forest pass cost $O(k+U_k)$ and use $O(k)$ words.

For one forest, run the actual-adjacency iterator of
Theorem~\ref{thm:rotation-all-functional-cat} on the remaining $m$
vertices as the fastest product factor.  Its target entries occupy
positions $k,\ldots,n-1$ in the \emph{same} mutable array, and its
target values include the offset~$k$.  Restart this factor from its
first graph whenever the forest advances.  Its complete run, including
initialization, restart and termination, costs $O(m+F_m)$.

For $k\ge1$, the distinct-height broom trees give $U_k=t_{k+1}\ge k$;
also $U_0=1$.  For $m\ge1$, $F_m\ge m$: for each cycle length
$1,\ldots,m$, take that cycle and attach all remaining vertices as
leaves at one cycle vertex.  These are pairwise nonisomorphic because
their cycle lengths differ; $F_0=1$.  Thus the forest pass costs
$O(U_k)$ and every restarted functional pass costs $O(F_m)$.
The complete fixed-$k$ product costs $O(U_kF_m)$, besides a conservative
$O(n)$ cost for constructing the block.

Summing gives $O(P_n+n^2)$, and the polynomial setup is absorbed without
any counting asymptotic.  The ordinary functional classes already contain
all disjoint unions of cycles of lengths one, two and three.  Independently
choose the number of two-cycles in
$0,\ldots,\lfloor n/4\rfloor$ and the number of three-cycles in
$0,\ldots,\lfloor n/6\rfloor$, filling the remaining vertices with loops.
These choices use at most $n$ vertices and are distinct, so
\[
 P_n\ge F_n\ge
  (\lfloor n/4\rfloor+1)(\lfloor n/6\rfloor+1)>n^2/24
 \quad(n\ge1).
\]
This proves the total bound $O(n+P_n)$; $n=0$ is immediate.

There are no empty blocks: each $k$ has at least one forest and every
functional factor has at least one output.  An advance consists of one
functional successor, possibly one BH successor and one functional reset,
or construction of the next $k$ block.  These take $O(m)+O(k)=O(n)$
time, including the first and final operations.  The one actual target
array, sink-forest state and functional-factor state together use $O(n)$
words.  No rank table or count oracle is used.
\end{proof}

\paragraph{Scope.}
This is an unrestricted partial-function result.  It does not automatically
add exact sink counts, component counts, height bounds or degree bounds to
the CAT guarantee.

\subsection{An alternative linear DPT scan from substring queries}
\label{sec:koc-dpt-comparison}

This section explains why the broad $O(n)$-delay, $O(n)$-word bound
should not carry the main novelty claim. The DPT candidate list has
only $O(n)$ members. Each candidate changes a constant number of
substrings of the parent code. A published data structure can test
these virtual words after one linear preprocessing step. This is a
derived combination of~\cite{DPT2024,Koc2016}, not a claim that either
paper explicitly states the combined result.
Accordingly this section is a strengthened prior-art comparison,
with a proof of the composition. It does not certify that the
composition was previously published, and its bound should not be
presented as a newly discovered general delay guarantee.

A \emph{fragment} is a substring specified by its two endpoints in
one fixed text $X$. An $h$-fragment word concatenates $h$ such
substrings without copying their contents. For polynomially bounded
integer alphabets, Kociumaka constructs a deterministic linear-size
index in linear time~\cite[CPM version, Theorem~1]{Koc2016}. Its fragment operations
compare two $h$-fragment words in $O(h)$ time and find a minimum
rotation of an $h$-fragment word in $O(h^2)$ time
\cite[CPM version, Observation~18 and Theorem~23]{Koc2016}. We use these established
operations only for bounded $h$. The index occupies words, not bits.
Constant-size fragment descriptions are not constant auxiliary space:
the background index remains linear in the text length. It is rebuilt
for each query on a new parent, and that construction time is included.

\begin{proposition}[Original-order DPT child queries]
\label{prop:koc-dpt-queries}
On the deterministic word RAM with $\Theta(\log(n+2))$-bit words,
first/last-child and next/previous-child queries in the original DPT
order (increasing $L_i$, then increasing $R_i$) take $O(n)$ time and
$O(n)$ working words. The input is a canonical connected code of size
$n$; a next/previous query additionally receives one of its actual
children. No previously constructed index is required.
\end{proposition}

\begin{proof}
Write the parent as $C=(T_1,\ldots,T_k)$ and flatten it as
\[
 P=0\,\operatorname{code}(T_1)\,0\,\operatorname{code}(T_2)
       \cdots0\,\operatorname{code}(T_k).
\]
The zero delimiter is smaller than every tree-code entry. A minimum
rotation starts at a delimiter, and comparisons of these rotations
agree with comparisons of the root-tree sequences: distinct tree
codes are prefix-free, since their first entries specify their lengths.
The length of $P$ is $n+k\le2n$.

In one linear scan record the interval of each root code, the interval
of its last child if present, and the first nontrivial root. Immediate
children are found by jumping by their subtree-size headers; the
total number of visited children is at most $n$. Form the base text
$X$ by appending to $P$ the adjacent sums $|T_i|+|T_{i+1}|$ and the
residual headers $|T_i|-|\operatorname{lastchild}(T_i)|$. Append the
supplied child word too if this is a sibling query. These texts and
metadata have total length $O(n)$ over $\{0,\ldots,n\}$. Build the
index once on $X$.

Consider adjacent trees $A,B$. The left merge has code
\[
 (|A|+|B|)\;\operatorname{code}(A)[1:]\;
                  \operatorname{code}(B),
\]
where $[1:]$ deletes the old size header; the right merge interchanges
$A,B$ in this formula. Together with the unchanged prefix and suffix,
this is at most five fragments of $X$. Even a chain with many vertices
is described by the same bounded number of endpoints.

There are three tests. First, the local tree order is valid exactly
when the old last child of the host tree is at most the appended tree,
with no condition for a trivial host. This is one substring comparison;
all other child lists are unchanged. Second, find a minimum rotation
of the candidate and compare it with the candidate itself. Equality
is the correct test: a periodic word can have several minimum shifts,
so insisting that a returned shift equal zero would be incorrect.
The returned rotation is itself a constant-fragment word.

Third, compute the candidate's DPT parent virtually and compare it
with $P$. The candidate's first nontrivial root is either the new merge
or the old first nontrivial root, decided from the two stored indices.
In the first case, the last child is precisely the appended tree,
so the unmerge recovers old $A,B$. In the second case, its last child
is an unchanged substring and its root remainder is its old body
prefix with the precomputed residual size header. Order the two
detached parts by a constant-fragment comparison and substitute them
at this root. The full parent is still a bounded-fragment word (at
most ten fragments suffice), so its equality with $P$ costs $O(1)$.
The fact that this unmerge is already canonical is DPT's parent
lemma, not an additional rotation assumption.

Each test therefore costs $O(1)$ after the common preprocessing.
Scan the $2(k-1)$ candidates in the specified original order and omit
the duplicate $R_i$ when $A=B$. No other accepted duplicates occur.
Indeed an accepted merge must be at the child's first nontrivial
root: otherwise unmerging an earlier unchanged root would strictly
decrease the first differing size header and could not return $C$.
This identifies the merge position uniquely. At that position, equal
valid left and right merges have equal last-child codes, forcing $A=B$.

For a sibling query, find the supplied child by equality with its
appended word and take the next accepted candidate; reverse the scan
for a previous-child query. Finding its position does not compare
copied length-$n$ words at every trial. Materialize only the selected
result, in $O(n)$ time. The metadata, one index and a constant number
of output buffers take $O(n)$ words. The cases $k=1$, a pure cycle,
and unsuccessful queries satisfy the same bound.
\end{proof}

\begin{corollary}[A derived linear-word alternative]
\label{cor:koc-dpt-delay}
The original DPT alternating connected listing has $O(n)$ full delay
and stateless $O(n)$ successor/predecessor using $O(n)$ words. Its
disconnected multiset-product listing has the same full-delay and
space bounds when represented in its corresponding component order.
\end{corollary}
\begin{proof}
The parent takes $O(n)$ time and depth parity is $(n-k)\bmod2$.
Lemma~\ref{lem:elem-alternating} uses only constantly many parent,
child and sibling queries, each covered by the proposition. The pure
cycle initializes the listing in $O(n)$ time. In the disconnected
product, the component sizes touched by one carry and reset sum to
at most $n$; a partition change also takes $O(n)$ and leads to a
nonempty block. These facts also bound exhaustion.
\end{proof}

The fragment-index algorithm uses $O(n)$ working words and preserves
the original child order: all $L_i$ followed by all $R_i$, each in increasing
$i$. It establishes neither constant auxiliary space nor $O(n)$ working bits.
The four-target realization in Proposition~\ref{prop:elem-four-targets}
instead concerns the position order
$D_1,\ldots,D_{r-1},L_r,R_r,L_{r+1},R_{r+1}$.
That proof therefore supplies no four-target guarantee for the original-order
listing established here. The elementary threshold remains useful because
it avoids the linear background index and limits full candidate tests to
a constant number.

The accompanying fragment experiment checks all $26{,}880$ connected
classes through size twelve against an independent inverse-parent
universe. It materializes the queried words deliberately. Thus it
checks the reduction's headers, endpoints, periodic comparisons and
accepted-child sets; it is not an implementation of Kociumaka's index,
a timing proof, or evidence of bibliographic priority.

\subsection{Linear-delay generation under cycle and depth restrictions}
\label{rl:section}

We give explicit linear-space constructions for several restricted classes
of functional digraphs.  The choice of representation is part of the
statement.  We use a recursive order of rooted trees, rather than requiring
the particular tree-code order of \cite{DPT2024}.  For prescribed numerical
parameters the resulting delay is linear, including initialization and
exhaustion.  For an arbitrary set of accepted component parameters, we
separate quadratic preprocessing from the subsequent linear delay.

The decomposition into tree multisets, cyclic arrangements and component
multisets is classical, including the generic iterator framework of
Mart\'inez and Molinero \cite{MM2003,MM2004}.  Restricted rooted-tree and
partition generation also have substantial earlier literature
\cite{Li1996,LR1999,RJ1976}.  The proof obligation here is the particular
uniform worst-case interface under simultaneous restrictions.  It has
three parts: a shape-independent completion test, constant-time selection
of the next nonempty size--height class, and a copyable state whose size
is proportional to the generated object.  None follows merely from a
CAT bound or from testing restrictions on an unrestricted stream.

Throughout this section, a functional digraph has one outgoing arc at each
vertex.  A connected component consists of a directed cycle with a rooted
tree attached at every cycle vertex; tree arcs point towards their roots.
The \emph{depth} of a component is the maximum distance to its cycle, and
the depth of a nonempty graph is the maximum of its component depths.
We write $n$ for the number of vertices, $k$ for a component's cycle length,
and $h$ for its depth.  For a possibly disconnected graph, $K$ denotes the
total number of cyclic vertices and $m$ its number of components.

Time is measured on a word RAM with $\Theta(\log(n+2))$-bit words.
When a shared index serves all sizes up to a larger cap $N$, the word
size is instead $\Theta(\log(N+2))$; the local state still occupies
$O(n)$ such words.  Numerical parameters are word-sized.  Unless
preprocessing is explicitly separated, delay includes the time before the
first output and after the last output.  Working space excludes a read-only
input and outputs retained by a consumer.  The current output itself has
linear size and may be included in the workspace bound.  Empty graphs are
handled separately when a maximum depth is prescribed.

\subsubsection{A canonical order and the necklace interface}
\label{rl:representation}

For a rooted tree $T$, let $|T|$ and $\operatorname{ht}(T)$ denote its size
and height.  Define its order recursively by comparing
\[
 \bigl(|T|,\operatorname{ht}(T),\text{the nondecreasing sequence of children of }T\bigr)
\]
lexicographically.  The children are themselves compared in the same
recursive order.  A tree is encoded by the preorder sequence of pairs
$(|T_v|,\operatorname{ht}(T_v))$, with children in this order.  Subtree sizes
delimit every child code, so the encoding is unambiguous.  Comparing two
such preorder encodings gives precisely the recursive tree order: different
sizes or heights are decided at the root, while equal root classes are
decided by the first different child.  Equal root sizes give equal code
lengths, so no unresolved proper-prefix case occurs.  Consequently this
is a canonical rooted-tree representation of $2|T|$ words.

A multiset of rooted trees is represented by its nondecreasing sequence in
this order.  A connected functional digraph is represented by the least
rotation of its sequence of rooted-tree codes.  As in the usual
tree-decorated-cycle description of functional digraphs
\cite{DPT2024}, two such components are isomorphic if and only if their
sequences agree up to rotation.  Reflections are not identified.
For a disconnected graph we output its multiset of canonical components
as a list in the deterministic order of the decomposition used below.
Uniqueness follows from that decomposition; we perform no additional
comparison sort of the entire graph.  This is the output contract of the
construction itself.  The separate normalization in
Theorem~\ref{thm:dpt-linear-original-normalization} can convert the graph
to the original DPT whole-graph code in linear time and linear words,
preserving these worst-case delay and word-space bounds.  This observation
does not preserve a CAT total, constant auxiliary space, or a bit-space
bound for a different generator.

We use the following precise interface of
Theorem~\ref{thm:necklace-linear}.  Given positive multiplicities
$c_0,\ldots,c_{q-1}$ with sum $k$, the canonical fixed-content necklaces on
the ordered alphabet $0,\ldots,q-1$ are generated exactly once.  First
output, successor, and exhaustion each take $O(k)$ time.  A state consists
of $O(k)$ explicitly stored words and can be copied in $O(k)$ time.
A stateless successor is more than sufficient.  This is a worst-case
interface, not a constant-amortized-time assertion.  The first-inversion
structure underlying that theorem is due to Sawada and Williams
\cite{SW2023}.

\begin{lemma}[Linear alphabet construction]
\label{rl:alphabet}
Given a nondecreasing forest of total size $n$ in the recursive tree order,
its distinct tree alphabet, multiplicities, and the correspondence from
symbols to tree codes can be constructed in $O(n)$ time and space.
\end{lemma}
\begin{proof}
The root-tree codes have total length $n$ pairs.  Compare adjacent codes
and start a new alphabet block precisely when they differ.  A comparison
costs at most the sum of the two code lengths, and every code participates
in at most two comparisons.  Thus all equality tests, code copying, and
block bookkeeping cost $O(n)$.  The codes are already sorted in the required
alphabet order, so no sorting is needed.  The multiplicities sum to the
number of roots, which is at most $n$.
\end{proof}

\subsubsection{Exact forest feasibility}
\label{rl:forest-feasibility}

The forest generator uses size and height classes before recursively
choosing the shapes within a class.  A tree class $(a,g)$ is nonempty
exactly when
\begin{equation}
\label{rl:tree-class}
 (a,g)=(1,0)\quad\hbox{or}\quad a\ge2,\quad 1\le g\le a-1.
\end{equation}
The second case is realized by a path of length $g$ from the root, with
the remaining vertices added as leaves of the root.

Let $y$ be an admissible lower-bound tree of size $s$ and height at most
$b$.  We ask for a nondecreasing sequence of exactly $j$ trees, all at
least $y$, with total size $R$ and heights at most $b$.  A Boolean flag
$\eta$ specifies whether some tree must have height exactly $b$.
Write $\Phi_b(R,j,s,\eta)$ for feasibility.  Despite its definition using
$y$, the answer depends only on $s$ and the displayed parameters.

\begin{lemma}[Forest feasibility]
\label{rl:phi}
Negative remainders are infeasible.  For $R\ge0$,
\begin{align}
 \Phi_b(R,0,s,\eta)
  &\iff R=0\ \hbox{and}\ \neg\eta,\label{rl:phi-empty}\\
 \Phi_0(R,j,s,\eta)
  &\iff s=1\ \hbox{and}\ R=j \qquad (j\ge1),\label{rl:phi-zero}\\
 \Phi_b(R,j,s,\eta)
  &\iff \begin{aligned}[t]
       &js\le R\ \hbox{and}\\
       &\bigl(\neg\eta\ \hbox{or}\ s\ge b+1\ \hbox{or}\
       R-(j-1)s\ge\max(s+1,b+1)\bigr),\quad b,j\ge1.
       \end{aligned}\label{rl:phi-positive}
\end{align}
If the number of trees is unrestricted, write
$\Phi_b^*(R,s,\eta)=\bigvee_{j\ge0}\Phi_b(R,j,s,\eta)$.  Then
\begin{align}
 \Phi_b^*(0,s,\eta)&\iff\neg\eta,\label{rl:phi-star-empty}\\
 \Phi_0^*(R,s,\eta)&\iff s=1\qquad(R>0),\label{rl:phi-star-zero}\\
 \Phi_b^*(R,s,\eta)&\iff R\ge s\ \hbox{and}\
                  (\neg\eta\ \hbox{or}\ R\ge b+1)
                  \qquad(R,b>0).\label{rl:phi-star-positive}
\end{align}
All these tests take constant time.
\end{lemma}
\begin{proof}
The empty case is immediate.  Height zero permits only the one-vertex
tree, proving~\eqref{rl:phi-zero}.  Suppose $b,j\ge1$.  Every tree has size
at least $s$, so $R\ge js$ is necessary.  If no maximum height is required,
take $j-1$ copies of $y$ and one tree of size $R-(j-1)s$.  When this last
size equals $s$, use another copy of $y$; when it is larger, a star has
height at most $b$ and exceeds $y$ by size.  Sorting the chosen trees
therefore gives a valid sequence.

Now require height $b$.  If $s\ge b+1$, a height-$b$ tree of size $s$
exists.  It exceeds $y$ by height when $\operatorname{ht}(y)<b$; when
$\operatorname{ht}(y)=b$, use $y$ itself.  Any surplus size can be put
into this tree by adding root leaves, retaining height $b$.  If $s\le b$,
a height-$b$ tree must have size at least $b+1>s$.  The other $j-1$ trees
require at least $(j-1)s$ vertices.  This proves the necessary inequality
in the final alternative of~\eqref{rl:phi-positive}, and the path-with-root-
leaves construction proves sufficiency.  These arguments do not depend
on the shape of $y$.

For unrestricted length, the case $R=0$ and the height-zero case are
already settled.  When $R,b>0$, any nonempty sequence needs $R\ge s$;
requiring height $b$ also needs $R\ge b+1$.  Conversely a single tree
of size $R$ can be chosen at least $y$, with height $b$ if required,
by the preceding constructions.  This proves the starred formulas.
\end{proof}

\subsubsection{Tied generation and constant-time class selection}
\label{rl:tied-search}

For example, take height bound $b=2$, three remaining roots, and a
lower tree $y$ of size two.  If height two is required, total size six
is impossible: three copies of the two-vertex path have height one.
Total size seven is possible, using sizes $(2,2,3)$ and making the last
tree a three-vertex path.  This is the surplus alternative in
\eqref{rl:phi-positive}.  The test depends on the lower tree's size,
not on a costly search through possible shapes.

There are two mutually recursive tasks.  A tree task generates all trees
of a given nonempty class $(a,g)$, possibly subject to being at least a
reference tree $Y$ of that same class.  A sequence task generates a
nondecreasing forest with remaining size $R$, root count $j$ (or $*$),
height bound $b$, and requirement flag $\eta$.  It has a previous tree as
a lower bound and may be tied to a reference sequence of the same total
size and satisfying the same constraints.  A tie means that all earlier
trees equal the corresponding reference trees.

At a sequence position, use the next reference tree as the lower bound
if the sequence is tied, and otherwise use its previous tree.  If neither
exists, the lower class is $(1,0)$.  For a candidate class $(a,g)$ at least
this lower class, test the tail using
\begin{equation}
\label{rl:tail-test}
 \Phi_b(R-a,j-1,a,\eta\mathbin{\wedge}(g<b))
 \quad\hbox{or}\quad
 \Phi_b^*(R-a,a,\eta\mathbin{\wedge}(g<b)).
\end{equation}
If the test succeeds, enumerate trees of class $(a,g)$ above the lower
tree when the classes agree, and without a reference when the class is
strictly larger.  Append the selected tree and recurse on the tail.
The tie remains exactly when that tree equals the reference tree.
A nontrivial tree task is a sequence task for its children, with total
size $a-1$, unrestricted child count, bound $g-1$, and a required maximum
height $g-1$.  The children of $Y$, when present, are the reference sequence.

\begin{lemma}[Correctness and absence of dead branches]
\label{rl:no-dead-ends}
The mutually recursive construction generates exactly the requested trees
and forests in recursive lexicographic order, without repetitions.  Every
visited search branch has an output completion.  A tree task with a
same-class reference $Y$ outputs $Y$ first and only strictly larger trees
afterwards.
\end{lemma}
\begin{proof}
Proceed by induction on total size.  The one-vertex tree and empty
sequence cases are immediate.  Every nontrivial tree is uniquely its
sorted child sequence, and every nonempty sequence is uniquely its first
tree followed by its tail.  Thus the displayed choices are disjoint and
exhaust all valid objects, in the stated order.

In a free sequence, Lemma~\ref{rl:phi} shows that feasibility of the tail
depends on the selected tree's size, not its shape.  Hence every tree
returned by an accepted class has a tail completion.  In a tied sequence,
if the selected tree is strictly larger than the corresponding reference,
the tie is released and the same argument applies.  If it equals the
reference tree, the reference tail itself is a completion.  A valid
same-class reference tree provides a valid reference child sequence, so
the induction also applies inside a tree task.  There are therefore no
dead branches hidden inside an accepted class.

The reference object is feasible and is the least object admitted by its
lower bound.  It is consequently the first output of a referenced task.
All later outputs are strictly larger, by uniqueness.  A tied sequence
cannot end before its reference while remaining equal: both have the same
total size and all trees have positive size.
\end{proof}

It remains to avoid scanning quadratically many size--height classes at
a sequence position.  For a fixed candidate size $a$, valid heights form
$\{0\}$ when $a=1$ and $[1,\min(b,a-1)]$ when $a\ge2$.  All candidates
with $g<b$ have the same test~\eqref{rl:tail-test}; only $g=b$ clears the
maximum-height requirement.

\begin{lemma}[Constant-time next class]
\label{rl:class-jump}
Given a sequence state, a non-strict lower class $L=(s,g_0)$ and an optional
strict previous-class bound $A=(a_0,g_1)$, its next feasible class can be
found, or its absence certified, in $O(1)$ word operations.
\end{lemma}
\begin{proof}
Cases $R\le0$ and $j=0$ have no next class.  For $b=0$, the only possible
class is $(1,0)$; it is feasible exactly when $j=*$ or $j=R$, and it must
satisfy the two class bounds.  Suppose henceforth that $b\ge1$.

Set $M=\max(1,s,a_0)$, omitting $a_0$ when $A$ is absent.  At size $M$,
intersect the valid height interval with $g\ge g_0$ if $M=s$ and
$g>g_1$ if $M=a_0$.  At most two tests are needed: the smallest remaining
height below $b$, and the possible endpoint $b$.  If either succeeds,
return the smaller feasible class.  Otherwise all later candidates have
size $a\ge M+1$, so neither bound imposes any further height restriction.

For a fixed tail requirement $\nu$, ignore temporarily whether the
candidate height exists.  The possible candidate sizes form the following
sets, where intervals with reversed endpoints are empty:
\begin{align*}
 j=1:\quad &
 \mathcal I_0=\{R\},\qquad \mathcal I_1=\varnothing;\\
 2\le j<\infty:\quad &
 \mathcal I_0=[1,\lfloor R/j\rfloor],\\
 &\mathcal I_1=
 [1,\min\{b,\lfloor(R-b-1)/(j-1)\rfloor\}]
 \ \cup\ [b+1,\lfloor R/j\rfloor];\\
 j=*:\quad &
 \mathcal I_0=[1,\lfloor R/2\rfloor]\ \cup\ \{R\},\\
 &\mathcal I_1=[1,\min\{\lfloor R/2\rfloor,R-b-1\}].
\end{align*}
For finite $j\ge2$, the required-height condition from Lemma~\ref{rl:phi}
is
\[
 ja\le R,\qquad
 a\ge b+1\quad\hbox{or}\quad
 R-(j-1)a\ge\max(a+1,b+1).
\]
For $a\le b$, the last maximum is $b+1$, and
$R\ge(j-1)a+b+1$ already implies $R\ge ja$.  For $a\ge b+1$, only
$ja\le R$ remains.  This proves the two-interval formula.  For $j=*$,
a nonempty tail needs $R-a\ge a$ and, if required, $R-a\ge b+1$;
the empty tail is permitted exactly at $a=R$ with $\nu=0$.

For submaximal candidate heights use $\mathcal I_\eta$.  If $b=1$,
such a height exists only at $a=1$; if $b\ge2$, it exists at every
$a\ge1$, with smallest value $0$ at $a=1$ and $1$ otherwise.
For the candidate height $g=b$, use $\mathcal I_0$ and restrict to
$a\ge b+1$.  Intersect each of these at most four intervals with
$a\ge M+1$ and the relevant height-existence domain, take its smallest
element, and compare the resulting at most four classes.  This is a
constant number of arithmetic operations, including exhaustion.
\end{proof}

\begin{theorem}[Linear-delay exact forests]
\label{rl:forest-linear}
Forests of total size $n$, exactly $k$ roots and exact maximum height $h$
can be generated in $O(n)$ worst-case delay and $O(n)$ workspace.  The
state is explicit and can be copied in $O(n)$ time.
\end{theorem}
\begin{proof}
Flatten the recursive construction into preorder decisions.  A complete
output chooses one size--height token per vertex and a constant number of
sequence-opening and sequence-closing controls per vertex.  Its decision
path has length $O(n)$.  By Lemma~\ref{rl:no-dead-ends}, every visited
branch has an output completion.  Between consecutive leaves, and before
the first and after the last leaf, depth-first traversal therefore crosses
$O(n)$ decision/control edges.  Lemma~\ref{rl:class-jump} implements the
next choice or exhaustion at a decision in constant time.

Two implementation details are essential.  First, store the current
preorder tokens in two length-$n$ arrays.  A reference is an index into
an already completed earlier sibling subtree, which stays unchanged
while the later subtree is being filled.  No growing prefix tuple is
copied.  Second, do not compare a completed tree with its reference.
By Lemma~\ref{rl:no-dead-ends}, the first output of a referenced tree
task is exactly its reference, and all subsequent outputs are greater.
A one-bit first-output flag therefore updates the caller's tie in
constant time.

An explicit interpreter stores a constant-size record for each active
tree or sequence continuation, with array indices rather than copied
subtrees.  There are $O(n)$ such records: one tree record per selected
vertex and at most a constant number of associated sequence records.
A free list reuses finished records, so memory does not accumulate with
the number of outputs.  The resume stack contains record indices only.
All transitions have constant cost apart from the already bounded class
query.  Copying the token arrays, record pool, free list, and resume stack
takes $O(n)$ time and space.  This is an explicit-data snapshot, not an
assumption that language-level generator objects can be copied.
Finally, writing the current forest code costs $O(n)$ and fits the delay.
\end{proof}

\begin{corollary}[A prescribed connected component class]
\label{rl:fixed-connected}
Connected $n$-vertex functional digraphs with exact cycle length $k$ and
exact depth $h$ have $O(n)$ worst-case delay and $O(n)$ workspace in the
recursive-order representation.  Their states can be copied in $O(n)$ time.
\end{corollary}
\begin{proof}
Generate the forests of Theorem~\ref{rl:forest-linear}, construct their
alphabets by Lemma~\ref{rl:alphabet}, and generate all necklaces of the
resulting content through the stated necklace interface.  Every forest
has at least one necklace.  Thus a forest transition consists of one
necklace exhaustion, one forest successor, one alphabet construction,
and one necklace initialization, altogether $O(n)$.  Inside a forest,
the necklace cost is $O(k)\le O(n)$, and expanding symbols to tree codes
costs $O(n)$.  Each component determines its tree multiset and necklace,
so there are no repetitions.  All simultaneously live arrays and states
occupy $O(n)$ words and have explicit snapshots.
\end{proof}

\subsubsection{A one-dimensional index for arbitrary allowed part sizes}
\label{rl:partitions}

We next need integer partitions with parts in an arbitrary prescribed set
$S\subseteq[1,N]$.  Multiply restricted partition generation has a long
history; for example, Riha and James allow prescribed part sets and
multiplicity restrictions \cite{RJ1976}.  We give the following elementary
index because the required simultaneous delay and space bounds follow
directly from it.  We make no novelty claim for the max--min dynamic
programming principle.

For $R>0$, let $M[R]$ be the largest possible minimum part among
$S$-partitions of $R$, and put $M[R]=0$ when no such partition exists.
Set $M[0]=N+1$, a feasibility sentinel for the empty partition.

For instance, with $S=\{3,5\}$ we have $M[10]=5$ from $(5,5)$ and
$M[11]=3$ from $(3,3,5)$.  A remainder of eleven can therefore be
completed with minimum three, but not minimum four.  The scalar $M[R]$
answers every lower-bound query for that same remainder; no separate
table indexed by both $R$ and the lower bound is needed.

\begin{lemma}[Maximum-minimum index]
\label{rl:maxmin}
The array $M[0],\ldots,M[N]$ is computed by
\begin{equation}
\label{rl:maxmin-recurrence}
 M[R]=\max_{\substack{a\in S\\a\le R}}
                 \min\{a,M[R-a]\}\qquad(1\le R\le N),
\end{equation}
where a maximum over the empty set is zero.  Preprocessing takes
$O(N|S|+N)$ time and $O(N)$ space.  For positive $R$, a completion with
all parts at least $L$ exists if and only if $M[R]\ge L$.
\end{lemma}
\begin{proof}
Appending a part $a$ to a partition of $R-a$ changes its minimum to the
minimum of $a$ and the former minimum.  Conversely, remove any part
from a partition of $R$.  Sorting the resulting multiset does not change
its minimum.  Maximizing these two observations gives
\eqref{rl:maxmin-recurrence}.  A zero entry for an unreachable remainder
cannot produce a false positive.  Increasing $R$ permits ordinary
one-dimensional dynamic programming with at most $|S|$ candidates per
entry.  Membership in $S$ can be stored in a length-$N$ Boolean array.
The threshold statement is exactly the definition of $M$.
Moreover, if $R>0$ and $M[R]>0$, then $M[R]$ is itself an allowed part
and is the first part of some feasible nondecreasing partition.
\end{proof}

\begin{theorem}[Linear-delay prescribed-part partitions]
\label{rl:partition-linear}
After the preprocessing of Lemma~\ref{rl:maxmin}, all nondecreasing
$S$-partitions of any target $n\le N$ can be generated in lexicographic
order with $O(n)$ worst-case delay, including first output and exhaustion
after preprocessing.  The index occupies $O(N)$ words and can be shared
between all target sizes; a current partition occupies $O(n)$ words.
\end{theorem}
\begin{proof}
First consider the lexicographically least completion of remainder $R$
with lower bound $L$.  The empty remainder has the empty completion.
For positive $R$, fail immediately if $M[R]<L$.  Otherwise scan
$a=L,L+1,\ldots$ for the first value satisfying
\begin{equation}
\label{rl:part-choice}
 a\in S,\qquad M[R-a]\ge a.
\end{equation}
A choice exists by $a=M[R]$.  Append the smallest such $a$ and continue
with remainder $R-a$ and lower bound $a$.  The test is exact, so the
greedy construction is the lexicographically first completion.  A
successful scan checks at most $a$ integers, even though its starting
point can be greater than one.  Summing the chosen parts over the
descent gives exactly the original remainder $R$.  Thus all candidate
checks during a complete descent cost $O(R)$, rather than $O(R^2)$.

Now let $p=(p_0,\ldots,p_{\ell-1})$ be the current partition, and let
$R_i=\sum_{j=i}^{\ell-1}p_j$.  A replacement of the suffix at pivot $i$
by a partition whose first part exceeds $p_i$ exists exactly when
\begin{equation}
\label{rl:pivot}
 M[R_i]>p_i.
\end{equation}
Necessity follows from the definition of $M$.  For sufficiency, a
partition attaining minimum $M[R_i]$ is the required witness.  Scan
pivots from right to left, accumulating their suffix sums; each failed
pivot costs constant time by~\eqref{rl:pivot}.  At the first successful
pivot, scan $a=p_i+1,p_i+2,\ldots$ for the first choice satisfying
\eqref{rl:part-choice}, and complete $R_i-a$ by the preceding greedy
routine with lower bound $a$.  The replacement scan costs at most $a$,
and the completion costs $O(R_i-a)$.  All pivot work and output copying
therefore cost $O(n)$.  If every pivot fails, the current partition is last.

The rightmost feasible pivot, smallest feasible replacement and smallest
completion give the immediate lexicographic successor.  Positive
fixed-sum partitions cannot be proper prefixes of one another, so
varying the number of parts creates no exception.  Candidate loops are
entered only at positive remainders; $M[0]$ is consulted only to accept
an exactly exhausted suffix.  It is never selected as an actual part.
\end{proof}

\subsubsection{Arbitrary component-wise restrictions}
\label{rl:arbitrary-P}

Let $P$ be a stable read-only set of accepted pairs $(k,h)$, supplied by
constant-time membership queries.  Every component, rather than only
the whole graph, must satisfy $P$.

\begin{lemma}[Component existence and shared row metadata]
\label{rl:component-sizes}
A connected component of size $i$ with exact $(k,h)$ exists precisely when
\[
 h=0\ \hbox{and}\ i=k,
 \qquad\hbox{or}\qquad
 h\ge1\ \hbox{and}\ i\ge k+h.
\]
Consequently the allowed component sizes up to $N$ are
\begin{equation}
\label{rl:allowed-sizes}
 S=\{k:(k,0)\in P\}\ \cup\ [q,N],
 \qquad q=\min\{k+h:(k,h)\in P,\ h>0\},
\end{equation}
where the interval is empty if the minimum does not exist or exceeds $N$.
In $O(N^2)$ queries and $O(N)$ words, one can prepare metadata that lets
a size-$i$ connected iterator, for any $i\le N$, move between its nonempty
accepted $(k,h)$ classes in $O(i)$ time per move, including first class
and exhaustion.
\end{lemma}
\begin{proof}
At depth zero all vertices are cyclic.  At positive depth $h$, a longest
path to the cycle uses $h$ transient vertices in addition to the $k$
cyclic vertices, proving necessity.  For sufficiency attach a path of
length $h$ to one cycle vertex and add surplus vertices as root leaves.
This also proves~\eqref{rl:allowed-sizes}.

For each $k\le N$, store the bit for $(k,0)\in P$ and the least positive
accepted height $\mu_k$ with $k+\mu_k\le N$, or an infinity marker.
A scan of the relevant input triangle takes $O(N^2)$ queries and stores
only $O(N)$ words.  These row minima do not depend on $i$.
At size $i$, a positive-height row is nonempty exactly when
$\mu_k\le i-k$; the zero-height case is possible only at $k=i$.
Thus empty rows are skipped by their metadata.  Inside a nonempty row,
scan subsequent heights only up to $i-k$ to find the next accepted one.
Between successive nonempty pairs there is at most one residual row
scan of length $i$ and one scan of at most $i$ row minima.  The same
bound covers first pair and exhaustion, with no list of all pairs stored.
\end{proof}

\begin{lemma}[Multisets from copyable catalogues]
\label{rl:catalogue-composition}
Suppose a size-$i$ component catalogue has $O(i)$ worst-case delay and
an explicitly copyable $O(i)$-word state.  For a size partition
$n=\sum_i p_i i$, all products of $p_i$-element component multisets can
be generated in $O(n)$ delay and $O(n)$ space, including initialization
and exhaustion, provided each used catalogue is nonempty.
\end{lemma}
\begin{proof}
The deterministic output order of a catalogue defines a total order;
numeric ranks and a stored component table are unnecessary.  Represent a
$p_i$-element multiset by $p_i$ nondecreasing catalogue states.  To
advance, try positions from right to left.  When one state advances,
copy it to every later position.  A complete carry, including failed
exhaustion tests and state copies, costs $O(p_i i)$.  Initializing or
resetting the multiset has the same cost.  Cartesian-product carries
over all sizes cost at most
\[
 \sum_i O(p_i i)=O(n).
\]
Stored states have that same total size.  Shared read-only metadata is
kept once, and immutable current code buffers may be shared safely.
Mutable token arrays and continuation records are copied explicitly.
This is the ordinary combination-with-repetition order, so every
component multiset and product occurs exactly once.
\end{proof}

\begin{theorem}[Arbitrary accepted component pairs]
\label{rl:arbitrary-linear}
Let $P$ be a read-only constant-time membership set of pairs $(k,h)$.
For $n$-vertex functional digraphs whose every component satisfies $P$,
both the connected and disconnected classes admit $O(n^2)$ preprocessing,
$O(n)$ worst-case delay thereafter, and $O(n)$ additional workspace.
The output uses the recursive-order representation.  One size-$N$ index
can serve all target sizes $n\le N$, with $O(N)$ shared metadata and
$O(n)$ local iterator state.
\end{theorem}
\begin{proof}
Prepare the row metadata of Lemma~\ref{rl:component-sizes}.  Combining
its $O(i)$ pair transitions with Corollary~\ref{rl:fixed-connected}
gives an $O(i)$-delay accepted connected catalogue at every size $i$.
The local state is $O(i)$ and explicit; all catalogues share the same
row metadata and membership input.

Compute $S$ from~\eqref{rl:allowed-sizes} and prepare its maximum-minimum
index.  This adds $O(N|S|+N)\le O(N^2)$ preprocessing and $O(N)$ shared
words.  Generate the $S$-partitions of $n$ by
Theorem~\ref{rl:partition-linear}, and for each partition generate its
component multisets by Lemma~\ref{rl:catalogue-composition}.  Every
$S$-partition has a graph, so a partition transition consists only of
one product exhaustion, one linear partition successor, and one linear
product initialization.  It therefore costs $O(n)$.

Every graph determines its component-size partition and, within each
size, its component multiset.  The construction is consequently exhaustive
and has no isomorphic repetitions.  The two shared indices occupy
$O(N)$ words; all local states and current output total $O(n)$.
For $N=n$ this is the asserted linear additional workspace.
\end{proof}

\begin{proposition}[The preprocessing distinction is necessary]
\label{rl:oracle-lower-bound}
In the arbitrary membership-oracle model, an inclusive first-output or
empty-class certification bound of $o(n^2)$ is impossible in general.
\end{proposition}
\begin{proof}
There are $\Theta(n^2)$ feasible positive pairs $(k,h)$ with $k+h\le n$.
An oracle can reject every pair, or accept exactly one unqueried feasible
pair.  In the latter case an accepted connected $n$-vertex component
exists.  Until all relevant queries are resolved, an algorithm cannot
distinguish an empty output class from that nonempty class.  The same
argument applies to disconnected generation because that component is
itself an accepted graph.  Thus the separated preprocessing statement
must not be presented as linear delay including all pre-output work.
\end{proof}

\begin{corollary}[One common exact pair, without preprocessing]
\label{rl:fixed-disconnected}
When every component must have the same prescribed exact $(k,h)$,
disconnected $n$-vertex graphs have $O(n)$ delay and $O(n)$ space,
including initialization and exhaustion, with no quadratic preprocessing.
\end{corollary}
\begin{proof}
If $h=0$, the only allowed component size is $k$, giving the single size
partition of repeated $k$ when $k$ divides $n$.  If $h>0$, all component
sizes are at least $L=k+h$.  Such partitions have a direct linear-time
successor.  The smallest partition of $R\ge L$ with minimum at least
$L$ is $L$ repeated $\lfloor R/L\rfloor-1$ times, followed by
$L+(R\bmod L)$.  At a suffix pivot with total $R$ and current part $x$,
put $a=x+1$.  If $R\ge2a$, choose $a$ and the smallest completion of
$R-a$ with minimum $a$; otherwise the only possible larger first part
is the one-part suffix $R$.  The rightmost pivot with $R>x$ is used.
All scans and writes cost $O(n)$.  Apply
Lemma~\ref{rl:catalogue-composition} with the fixed-pair connected
catalogues.  No input-pair or max--min preprocessing is needed.
\end{proof}

\begin{corollary}[An exact global depth with arbitrary $P$]
\label{rl:global-P}
The class in Theorem~\ref{rl:arbitrary-linear} may additionally be
restricted to exact global maximum depth $H$, retaining $O(n^2)$
preprocessing, $O(n)$ subsequent delay, and $O(n)$ workspace.
\end{corollary}
\begin{proof}
For $H>0$, split a graph uniquely into its components below height $H$
and its nonempty multiset of components of height exactly $H$.  Prepare
shared indices for the two restrictions $P\cap\{h<H\}$ and
$P\cap\{h=H\}$.  For each size split $a+(n-a)$ with $n-a>0$, the two
max--min arrays decide in constant time whether both graph catalogues
are nonempty; their zero entries use the empty-partition sentinel.
Scanning to the next feasible size split costs at most $O(n)$.
The product of its two catalogues has next/reset cost and state size
$O(a)+O(n-a)=O(n)$.  Every visited product is nonempty and the split is
intrinsic, so the construction is duplicate-free.  For $H=0$, use only
the depth-zero restriction.  A constant number of size-$n$ indices still
costs $O(n^2)$ preprocessing and $O(n)$ words.
\end{proof}

\subsubsection{Simultaneous vertex, cycle, component and height parameters}
\label{rl:joint-parameters}

The arbitrary-$P$ result does not by itself impose additional totals of
cyclic vertices or components.  Without an extra arbitrary $P$, these
totals have a more direct structure.  Let $\mathcal B(n,K,m,b)$ be the
class with $n$ vertices, $K$ cyclic vertices, $m$ components and every
component depth at most $b$.  Let $\mathcal E(n,K,m,b)$ require every
component depth exactly $b$.

For nonempty graphs and $b\ge1$, $\mathcal B$ is nonempty exactly when
$1\le m\le K\le n$; $\mathcal E$ additionally requires
$n-K\ge bm$.  For $b=0$, both are cycle unions and require $n=K$.
The empty graph is admitted exactly at $n=K=m=0$.  Necessity follows
from one cycle per component and at least $b$ transient vertices per
positive-depth component.  Sufficiency follows by assigning cycle
lengths and attaching paths with surplus root leaves.

\begin{lemma}[Resource partitions]
\label{rl:resource-partitions}
The following two structural families have $O(n)$ worst-case delay and
$O(n)$ state: partitions of $K\le n$ into exactly $m$ positive parts,
and nonnegative vectors $d_1,\ldots,d_m$ satisfying
$\sum_j w_jd_j=T\le n$, when $w_j\ge1$ and $w_m=1$.
\end{lemma}
\begin{proof}
For fixed-length partitions, a remaining sum $R$ with $q$ parts of
minimum $L$ is feasible exactly when $qL\le R$.  Its smallest completion
is $L$ repeated $q-1$ times followed by $R-(q-1)L$.  A successor scans
rightmost pivots; at pivot $i$, put $a=p_i+1$ and accept precisely when
$(m-i)a$ does not exceed its suffix sum.  Fill the suffix by the displayed
smallest completion.  This costs $O(m)\le O(n)$, including exhaustion.

For the weighted vectors, start with all nonfinal entries zero and final
entry $T$.  In lexicographic order, choose $d_j$ from zero through the
largest value compatible with the remaining budget.  Every prefix has
a completion because the final weight is one.  Explicitly, scan from
right to left for the first nonfinal coordinate whose later coordinates
contain budget at least $w_j$.  Increase $d_j$ by one, set the later
nonfinal coordinates to zero, and put their remaining budget in $d_m$.
If none exists, the vector is last.  Suffix budgets are accumulated in
one scan; resetting the suffix takes another, giving $O(m)$ time and
$O(m)$ state.  No infeasible branch is traversed.
\end{proof}

\begin{theorem}[Per-component depth constraints with prescribed totals]
\label{rl:resource-linear}
Both $\mathcal B(n,K,m,b)$ and $\mathcal E(n,K,m,b)$ have $O(n)$
worst-case delay and $O(n)$ workspace, including initialization and
exhaustion, in the recursive-order representation.  States are explicit
and copyable in $O(n)$ time.
\end{theorem}
\begin{proof}
Handle infeasible and empty cases by the preceding arithmetic tests.
Partition $K$ into the $m$ cycle lengths.  Within a group of equal cycle
length $k$, of multiplicity $r$, put the transient counts in nondecreasing
order $t_1\le\cdots\le t_r$.  For $b\ge1$, set baseline $D=0$ for
$\mathcal B$ and $D=b$ for $\mathcal E$, and write uniquely
\[
 t_j=D+\sum_{\ell=1}^{j}d_\ell,\qquad d_\ell\ge0.
\]
The group's transient total is
$rD+\sum_{\ell=1}^{r}(r-\ell+1)d_\ell$.  Across all groups this gives
$m$ weights, each group contributing $r,r-1,\ldots,1$, and total budget
$n-K-mD$.  The final weight is one.  Lemma~\ref{rl:resource-partitions}
generates both the cycle partition and these delta vectors in linear
delay, and every resulting type $(k,t)$ is feasible.

For a type of total size $i=k+t$, the exact-depth catalogue is given by
Corollary~\ref{rl:fixed-connected}.  For the bounded-depth catalogue,
if $t=0$ its sole feasible depth is zero; if $t>0$ its feasible depths
are exactly $1,\ldots,\min(b,t)$.  Visit these nonempty exact-depth
catalogues in order.  Each transition and the local state cost $O(i)$;
no dense $(k,h)$ scan is introduced.  For repeated identical types take
component multisets and then their Cartesian product.  The argument of
Lemma~\ref{rl:catalogue-composition}, now indexed by types rather than
only sizes, gives total cost and state $\sum i=n$.

Cycle-length multisets and, within each equal cycle length, transient-size
multisets are intrinsic graph data.  Equal-type component multisets are
the remaining choices.  The decomposition is therefore bijective.
All structural choices have outputs, so a structural successor adds
only $O(n)$ initialization to the linear catalogue delay.  For $b=0$
all transient counts vanish and only the fixed-length cycle partition
is needed.  Copying all scalar vectors and component states costs $O(n)$.
\end{proof}

\begin{theorem}[An exact global depth with prescribed totals]
\label{rl:joint-linear}
Nonempty functional digraphs with prescribed $n$ vertices, $K$ cyclic
vertices, $m$ components and exact global maximum depth $H$ have
$O(n)$ worst-case delay and $O(n)$ workspace, including initialization
and exhaustion, in the recursive-order representation.
\end{theorem}
\begin{proof}
For $H=0$, require $n=K$ and use the cycle-union case of
Theorem~\ref{rl:resource-linear}.  Suppose $H\ge1$, put $T=n-K$, and
split uniquely into low components of depth below $H$ and high components
of depth exactly $H$.  Let $q$ be the number of high components, $r$
their cyclic vertices and $s$ their total vertices.  Necessarily
\[
 1\le q\le\min\{m,\lfloor T/H\rfloor\}.
\]
If $q=m$, the low graph is empty and the only split is $(r,s)=(K,n)$.
If $q<m$, choose
\[
 q\le r\le K-(m-q).
\]
For $H=1$, the low graph consists of cycles, so $s=r+T$ is forced.
For $H\ge2$, choose
\[
 r+Hq\le s\le r+T.
\]
The corresponding product is
\[
 \mathcal B(n-s,K-r,m-q,H-1)
 \ \times\ \mathcal E(s,r,q,H).
\]
Every displayed product is nonempty.  The high part has at least $q$
cyclic vertices and $Hq$ transient vertices.  For $H\ge2$, the low
positive depth bound permits every nonnegative transient count; for
$H=1$, the chosen value of $s$ makes its transient count zero.
The cycle-count interval ensures enough cyclic vertices for its $m-q$
components.  Conversely every graph of global height $H$ determines
exactly one such $(q,r,s)$ and one pair of factors.

The integer intervals can be traversed with constant scalar work per
new split, and there are no empty split blocks.  The two catalogue
costs and states from Theorem~\ref{rl:resource-linear} add to
$O(s)+O(n-s)=O(n)$.  Product carries and resets satisfy the same bound.
This proves the delay, space, exhaustion and uniqueness statements.
\end{proof}

Theorems~\ref{rl:arbitrary-linear} and~\ref{rl:joint-linear} describe
different extensions.  We have not proved the same linear-delay bound
for an arbitrary common $P$ imposed simultaneously with all totals
$K,m,H$.  The output convention remains the recursive order defined
above; the separate linear normalizer supplies the original DPT code
when needed.  These distinctions isolate the remaining parameter-combination
questions from the constructions proved here.

\subsection{Linear conversion to the DPT tree and component codes}
\label{sec:rl-dpt-conversion}

The recursive order used by our forest iterator need not be the
lexicographic tree order of~\cite{DPT2024}.  This distinction does not impose
a quadratic cost on the output.  We give a linear conversion for rooted
trees and connected components.  The precise scope of the assertion about
disconnected graphs is stated below.
The underlying method is the classical bottom-up ranking of rooted
trees~\cite{AHU1974}. What needs checking here is the \emph{particular}
order imposed by DPT's size codes, and the total cost of sorting
variable-length signatures. An arbitrary isomorphism-invariant tree
rank would preserve equality but need not preserve that order.

For example, a three-vertex star and a three-vertex path have DPT codes
$(3,1,1)$ and $(3,2,1)$. A forest iterator is free to put the path
first under a different recursive order. The conversion must recover
the displayed numerical lexicographic comparison without writing a
complete code for every intermediate subtree.

Write $C(T)$ for the DPT code of a rooted tree: its first integer is
$|T|$, and the remainder is the concatenation of the codes of its children
in nondecreasing lexicographic order.  Thus $C(T)$ has exactly $|T|$
positive integer entries.  In particular, no two distinct valid tree codes
are in a proper-prefix relation: equal first entries imply equal lengths.
Consequently, comparing two sequences of tree codes lexicographically is
equivalent to comparing their concatenations, up to the usual
proper-prefix case for the sequences themselves.

\begin{lemma}[Linear DPT forest conversion]
\label{lem:rl-dpt-forest-conversion}
An arbitrary ordered rooted forest on $n$ vertices, represented by its
preorder subtree sizes or by adjacency lists, can be converted to the DPT
codes of all its roots in $O(n)$ time and $O(n)$ words.  At the same cost
one can assign dense integer ranks to the roots which preserve equality
and lexicographic order of these codes.  The root codes may be returned
in their original order, or grouped in nondecreasing DPT order with
multiplicities.
The input is a valid forest; when adjacency lists are used, its roots
and parent--child orientation are supplied or obtained by one traversal.
\end{lemma}

\begin{proof}
The empty forest is immediate; assume $n>0$.  Parse the input into child
lists, parent pointers, and depth layers $V_0,\ldots,V_D$, placing all
forest roots at depth zero.  For preorder subtree sizes $s_v$, the children
of the vertex at position $v$ are found by starting at $v+1$ and repeatedly
advancing by the subtree size at the current position, until reaching
$v+s_v$.  Every forest edge is visited once.  Depth layers and all subtree
sizes can likewise be obtained in linear time from adjacency lists.

First compress the size labels \emph{separately within each depth layer}.
This is done by one global radix sort of the $n$ pairs $(d(v),s_v)$:
stable counting sort first by size in $\{1,\ldots,n\}$ and then by depth
in $\{0,\ldots,D\}$.  Scanning the result gives a dense rank
$a_v\in\{0,\ldots,|V_{d(v)}|-1\}$ which preserves the numerical order
of subtree sizes within each layer.  Both counting sorts together take
$O(n)$ time and words.  In particular, we do not clear an alphabet of
size $n$ separately at every depth.

Process the layers from $D$ down to zero.  Suppose that the vertices of
$V_{d+1}$ already have dense ranks $r_u$ preserving their DPT-code order.
Put these vertices into buckets by $r_u$ and scan the buckets in increasing
order, appending each vertex to its parent's new child list.  This sorts
every child list in $V_d$ in total
$O(|V_d|+|V_{d+1}|)$ time.  Form the integer-string signature
\[
  \sigma(v)=(a_v,r_{u_1},\ldots,r_{u_t}),
\]
where $u_1,\ldots,u_t$ are the newly ordered children of $v$.  Sort these
signatures lexicographically by
Lemma~\ref{lem:linear-integer-string-sort}, then assign one rank to each
block of equal signatures.  The signatures at this layer have total
length $|V_d|+|V_{d+1}|$ (with $V_{D+1}=\varnothing$), and their alphabet
has size at most $\max(|V_d|,|V_{d+1}|)$.  Thus their sorting and ranking
also take $O(|V_d|+|V_{d+1}|)$ time and words.  Equality of adjacent
signatures can be checked directly: every signature participates in at
most two such comparisons, so these checks are linear in their total
length.

We verify the rank invariant by induction.  Different first coordinates
compare exactly as the first entries $s_v$ of the DPT codes.  If these
coordinates agree, the subtree sizes agree.  The inductive hypothesis
compares each child rank exactly as its DPT code.  At the first unequal
child, the absence of proper-prefix relations between tree codes shows
that the same comparison decides the concatenated child-code strings.
If there is no unequal child, equality of parent sizes prevents one
child sequence from being a proper prefix of the other: every omitted
child would have positive size.  Hence signature equality and order
coincide exactly with DPT-code equality and order on $V_d$.

The sum of $|V_d|+|V_{d+1}|$ over all layers is at most $2n$.
The sum of their alphabet sizes is also at most $2n$.  All ranks,
pointers, layers, child lists and temporary signatures fit in $O(n)$
words; temporary sorting data can be discarded after each layer.
Finally traverse each root in preorder through its newly sorted children
and output the original subtree-size labels.  These root codes have
total length $n$.  Their ranks are the common ranks just constructed on
$V_0$.  A final counting sort on these dense ranks groups equal root
codes and produces the sorted alphabet and multiplicities, if desired,
in $O(n)$ further time and words.
\end{proof}

\begin{corollary}[DPT connected outputs at linear cost]
\label{cor:rl-dpt-connected-output}
A connected functional digraph on $n$ vertices, given as a cyclic sequence
of recursive-order rooted-tree codes, can be converted to its exact DPT
connected-component code in $O(n)$ time and $O(n)$ words. Therefore any
connected enumeration using $O(n)$ words and $O(n)$ worst-case delay
retains those bounds when the required output is the DPT
connected-component code. Its output
\emph{sequence} is still the sequence of our iterator.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:rl-dpt-forest-conversion} to the trees attached to
the cycle, preserving their cyclic order.  Their root ranks are integers
in a common ordered alphabet.  A linear-time least-rotation algorithm on
the rank word selects precisely a lexicographically least rotation of
the sequence of DPT tree codes.  Expand the already constructed root
codes in this rotation.  There are at most $n$ root ranks and exactly $n$
tree-code entries.  This proves the conversion bound.  Applying it once
to each output preserves both the claimed delay and working-space
bounds, and it preserves uniqueness because it is an isomorphism
invariant and the original enumeration has one output per class.
\end{proof}

For disconnected graphs the same procedure converts all component codes
in total $O(n)$ time.  If a canonical global order is required, first
apply the forest conversion to \emph{all} cycle-rooted trees of the graph
together, so their root ranks lie in one common ordered alphabet.
Canonically rotate each component's rank sequence and sort the resulting
integer strings, optionally prefixed by the component's total size.
Their total length, including these optional prefixes, is at most $2n$,
and the alphabet lies in $\{0,\ldots,n\}$.  The same integer-string
sorting lemma therefore provides, in linear time and space, the global
order by DPT component-code lexicographic order, or by component size
followed by that order.  Expansion still produces only $n$ tree-code
entries.

\begin{corollary}[Linear disconnected output normalization]
\label{cor:rl-dpt-disconnected-output}
Any disconnected enumeration using $O(n)$ words and $O(n)$ worst-case
delay retains those bounds if each output uses exact DPT rooted-tree
and connected-component codes, with
components ordered by size and then by their DPT codes.  This statement
does \emph{not} assert that the resulting global code is the particular
disconnected code of Definition~14 in~\cite{DPT2024}: that definition
orders equal-sized components according to the original connected
generator's order. The separate theorem in
Section~\ref{sec:dpt-linear-normalization} handles that generator order.
\end{corollary}

The conversion spends $O(n)$ work and uses $O(n)$ words for each
output. It therefore preserves linear-word worst-case delay bounds,
but does \emph{not} by itself preserve a CAT total, constant auxiliary
space, or an $O(n)$-bit workspace. In particular, it cannot be inserted
after each output of a CAT generator and charged as constant time.

\subsection{Normalizing the original DPT generation-order code}
\label{sec:dpt-generation-normalization}

The disconnected code in Definition~14 of~\cite{DPT2024} orders components
first by size and then by their order of generation.  This order depends on
the chosen child enumeration.  We fix the convention used in its Figure~2:
try $L_i$ for increasing $i$, followed by $R_i$ for increasing $i$, retaining
each child at its first occurrence.  The reverse-search root has depth zero,
and alternating output visits even-depth nodes on entry and odd-depth nodes
on exit.  Equal components are allowed repeatedly, so the component order is
nondecreasing.

There are two different tasks to distinguish. Testing functional-graph
isomorphism, and obtaining canonical encodings from rooted-tree
methods, are classical: the linear unicyclic algorithm and its
functional-graph extension already appear in~\cite[Theorem~6 and
Section~5]{HB1980}. Here we ask for the \emph{exact order of a specified
enumerator}. A general isomorphism code does not say which of two
components that enumerator visits first. We recover that comparison
without enumerating the intervening components.

A further direct comparison is Garc\'ia Zapata and Rico-Gallego's
complete conjugacy signature~\cite{GZRG2021}, published online in 2020.
The publisher's abstract explicitly states linear-time construction;
that abstract, not the full article body, was available for this comparison.
We therefore infer neither its working-space bound nor any theorem
about the later DPT generation order from it. The relevant distinction
is between choosing \emph{some} complete canonical signature and
recovering this prescribed enumerator's relative order.

The strategy is to retain only the ancestor paths of the supplied
components. Those paths have total length at most their total vertex
count. Sorting the retained child edges then recovers relative traversal
order. The first theorem uses elementary dictionaries and costs
$O(n\log(n+1))$; Section~\ref{sec:dpt-linear-normalization} removes
that factor by processing the same records in a batch.

\begin{theorem}
\label{thm:dpt-original-normalization}
Given components represented by canonical DPT rooted-tree codes, of total
vertex count $n$, their cycle starting positions and their component order
can be normalized into the preceding version of Definition~14 in
$O(n\log(n+1))$ deterministic time and $O(n)$ words.  The algorithm computes
only their relative generation order; it does not enumerate other components
or compute absolute generation indices.
The claimed order uses the all-$L$-then-all-$R$ convention above,
not the elementary position order of Section~\ref{sec:elementary-linear}.
\end{theorem}

\begin{proof}
We describe four stages.  A singleton tree has code $(1)$.  Recall that the
DPT parent splits the leftmost nontrivial tree into its root remainder and
its \emph{last} immediate child, then puts these two trees in nondecreasing
code order.  The resulting component is already canonical by
\cite[Lemma~8]{DPT2024}.

\emph{Residual forms.}
For a vertex $v$ with immediate child trees $T_1\le\cdots\le T_d$, let
$R(v,j)$, $0\le j\le d$, be the root with just its first $j$ children.
Its code consists of the size
$1+\sum_{i\le j}|T_i|$ followed by a contiguous prefix of the original code
body at $v$.  Store this form by its size, body-start position, and body-end
position.  For $j\ge1$, its unmerge is
$(R(v,j-1),T_j)$, and both forms belong to the same collection.  Thus every
tree appearing in every ancestor of an input component is represented.
If there are $k$ input cycle-rooted trees, the number of form occurrences is
\[
  \sum_v(\deg(v)+1)=2n-k\le2n.
\]
Subtree sizes delimit child words, so all forms and their split pointers
can be constructed in linear time without copying their bodies.

\emph{Ordering the forms.}
Concatenate the original tree-code words into one integer text of length
$n$ and append a zero sentinel.  No separator between trees is needed,
since every body prefix compared below ends inside its original tree.
A suffix array can be built in $O(n\log(n+1))$ time and linear space by
prefix doubling, using two stable counting sorts on the current integer
ranks at each round.  Construct the adjacent-suffix LCP array in linear
time and a linear-space segment tree for its range minima.  It answers
an LCP query between any two suffixes in $O(\log(n+1))$ time.

Sort the form records by the pair
\[
  (\text{size},\ \text{suffix rank of the body start}).
\]
The first coordinate is the first integer of the DPT code.  For equal
sizes, the compared bodies have the same length, and suffix order agrees
with their order unless their bodies are equal.  Equal bodies occur
consecutively and are detected by an LCP of at least $\text{size}-1$.
Collapsing consecutive equal records therefore assigns integer ranks
that preserve exactly the DPT tree-code order.  The $O(n)$ LCP queries
and the comparison sort take $O(n\log(n+1))$ time.  For each distinct
rank retain its size and, when nontrivial, the two ranks of its unmerge.
These are well-defined because tree-code parsing is unique.

For example, a root with two singleton children has code $(3,1,1)$.
Its residual forms are $(1)$, $(2,1)$ and $(3,1,1)$: only the first
header changes, while the remaining entries are prefixes of the same
stored body. A deep tree therefore need not be copied at every parent
step. This is the reason the ancestor expansion can remain linear in
size even when complete ancestor codes would have quadratic total length.

\emph{Compact ancestor states.}
Represent a component by $(m,r,L)$, where $m$ is its vertex count, $r$
is its number of leading singleton trees, and $L$ is a persistent list
of ranks for the remaining sequence.  A nonempty $L$ begins with a
nontrivial tree but may contain singleton trees later.  Intern a list
cell by its constant-size key $(\text{head rank},\text{tail identifier})$
in a balanced search tree, and store the list length in the cell.
Intern component states by $(m,r,\text{list identifier})$ in a second
balanced search tree.  Identifiers are bounded by the number of stored
records and occupy a single word; no large integer encoding of a tree
or list is used.

Normalize an input cycle by a linear-time least-rotation routine applied
to its full-tree ranks.  If the first tree of $L$ has unmerge $(A,B)$,
replace it by $\min(A,B),\max(A,B)$, creating at most two list cells and
sharing the old tail.  Remove every leading singleton from this list
and add its count to $r$.  This is the DPT parent, and needs no further
rotation.  A state has depth
$m-r-\operatorname{length}(L)$.

The edge from this parent to the original child has candidate key
\[
  (0,r+1)\quad\text{if }A\le B,
  \qquad (1,r+1)\quad\text{if }A>B,
\]
where $r$ is measured in the child.  Indeed the merge position is its
leftmost nontrivial tree, by~\cite[Lemma~12]{DPT2024}, and $A$ is the
root remainder whereas $B$ is the last child.  In the equality case
the two orientations coincide and $L$ is tried first.  Distinct
$A,B$ cannot give equal valid merges in both orientations: unique
unmerge would recover both $(A,B)$ and $(B,A)$ from the same code.

An input component with $m$ vertices and $q$ cycle trees has exactly
$m-q$ parent steps.  Summed over all input occurrences, there are at
most $n$ steps, at most $n$ initial list-cell insertions, and at most
$2n$ further insertions.  Every removed leading list occurrence can
be charged to an insertion on that same ancestor chain.  This remains
true when different chains share interned cells.  Initial states plus
parent steps total at most $n$, so the entire ancestor closure uses
$O(n)$ cells, states, and edges.  All interning and parent construction
therefore take $O(n\log(n+1))$ time and linear space.

\emph{Recovering the relative output order.}
For each component size, the stored states form the ancestor-closed
subtree spanned by the input components in the original reverse-search
tree.  Order each retained child list by the candidate keys just
computed.  Sorting all child lists costs at most $O(n\log(n+1))$ time.
Traverse the sizes increasingly and each retained tree with the
original alternating entry/exit rule, emitting only input states and
preserving their multiplicities.

Removing subtrees that contain no marked state does not change the
relative entry or exit order of any retained nodes.  Every ancestor
and every edge on an ancestor path remains, so depth parity is also
unchanged.  This traversal consequently gives exactly the required
relative generation order.  It takes linear time and stack space;
writing all normalized component codes takes another $O(n)$ time.
The claimed bounds follow.
\end{proof}

\begin{corollary}
\label{cor:dpt-original-graph-canon}
An arbitrary supplied $n$-vertex functional digraph can be converted
into the preceding original DPT disconnected code in
$O(n\log(n+1))$ time and $O(n)$ words.
\end{corollary}
\begin{proof}
Apply the linear rooted-tree and connected-component conversion of
Section~\ref{sec:rl-dpt-conversion}, followed by
Theorem~\ref{thm:dpt-original-normalization}.
\end{proof}

This construction supplies the comparison step implicit in the generation-order
definition.  It does not make an unspecified child-order convention
intrinsic, and it does not provide random access by absolute generation
rank.  A global size-and-lexicographic component order still permits
the simpler linear-time normalization proved earlier. Neither order
comparison is a ranking formula, and neither linear conversion alone
preserves a CAT bound when applied afresh to every output.

\subsection{Removing the logarithmic factor by offline interning}
\label{sec:dpt-linear-normalization}

The preceding implementation uses simple comparison-based dictionaries
and a doubling suffix array. Its logarithmic factor is not inherent.
The following refinement uses standard linear-time integer-string
primitives, and replaces online interning with a batch computation.
\emph{Interning} means assigning the same identifier to records that
denote the same object. The online version repeatedly searches a
dictionary. Here the parent of a raw record can be constructed before
we know whether another equal record exists. We may therefore build
all occurrence paths first and identify duplicates afterwards.
The proof below must bound the number of \emph{occurrences}, not just
the number of distinct states; otherwise postponing deduplication
would not justify linear time.

\begin{lemma}[Batch identification of persistent words]
\label{lem:batch-cons-identification}
Suppose $M$ records have the form $(a_i,t_i)$, where $a_i\in[1,O(M)]$
is an integer letter and $t_i$ is either the empty word or an earlier
record. Record $i$ denotes the letter $a_i$ followed by the word of
$t_i$. All records can be assigned identifiers for equality of their
denoted words in deterministic $O(M)$ time and $O(M)$ words.
The letters and the denoted words need not be inserted in lexicographic
order, and the denoted words are not expanded.
The empty collection is handled directly.
\end{lemma}

\begin{proof}
Compute the length $d_i=1+d_{t_i}$ in insertion order, taking the empty
word to have length zero. Let $N_d$ be the number of records of length
$d$. All lengths are at most $M$.

First sort the records once by $(d_i,a_i)$ using two stable counting
sorts on the $O(M)$ integer ranges. Within each length, compress the
occurring letter values to local ranks $1,\ldots,A_d$, where
$A_d\le N_d$. Equality of these local ranks is exactly equality of
the original letters within that length.

Process lengths increasingly. The tails of records of length $d$ have
length $d-1$ and have already received local equality ranks in a range
of size at most $N_{d-1}$; for $d=1$, the empty tail has its own single
rank. Sort the $N_d$ pairs
\[
 (\text{local letter rank},\text{local tail equality rank})
\]
by two counting passes. Equal pairs receive equal new local ranks.
This is correct by induction: two nonempty words are equal precisely
when their first letters and tails are equal. Distinct lengths cannot
denote equal words. Adding a cumulative offset to the ranks at each
length gives globally unique equality identifiers.

The cost at length $d$ is $O(N_d+N_{d-1}+1)$. Its sum is $O(M)$,
including empty length buckets, since every record occurs in at most
two of these terms and the maximum length is at most $M$. All records,
counting arrays, ranks and offsets occupy $O(M)$ words.
\end{proof}

\begin{theorem}[Linear original-order normalization]
\label{thm:dpt-linear-original-normalization}
The original DPT generation-order normalization in
Theorem~\ref{thm:dpt-original-normalization} can be performed in
deterministic $O(n)$ time and $O(n)$ working words on the word RAM.
The same bound applies to conversion from an arbitrary supplied
functional digraph using the earlier linear tree-code conversion.
This computes relative generation order, not absolute generation ranks.
\end{theorem}

\begin{proof}
Use linear-time integer suffix-array construction, such as
K\"arkk\"ainen, Sanders and Burkhardt's DC3
algorithm~\cite{KSB2006}, on the original length-$n$ size-code text.
Its alphabet lies in $[0,n]$. Construct the LCP array and a static
range-minimum structure in linear time and words, with constant query
time~\cite{BFC2000}. Thus every LCP test in the residual-form stage
takes constant time. Sort the $O(n)$ residual forms by their size
and body-suffix rank using two counting passes on $O(n)$ ranges,
and collapse equal bodies by the same adjacent LCP tests as before.
The exact DPT tree-order ranks are obtained in $O(n)$ time.

Next build the ancestor chain of \emph{each input component occurrence}
without looking up or merging previously encountered states. A component
of size $m$ and cycle length $q$ has exactly $m-q$ parent steps.
Consequently all chains together have at most $n$ steps, regardless of
duplicates. Store a fresh cons record whenever a split needs one, sharing
the unchanged raw tail. The previous analysis gives at most $n$ initial
records and $2n$ split records. All leading-singleton removals still cost
$O(n)$: along each occurrence's chain, charge a removed record to an
insertion or to that chain's initial list. No online equality test is
needed to construct a parent or its candidate-position key.

Apply Lemma~\ref{lem:batch-cons-identification} to these raw cons records.
Their head letters are the residual-tree ranks. If fewer than a linear
number of records occur, first compress their occurring head values
by one counting pass on the original $O(n)$ range; this still costs
$O(n)$ and gives the lemma's $O(M)$ alphabet range. The case of no
nonempty lists is immediate. Each raw component state
is now described by the integer triple
\[
 (\text{component size},\text{leading singleton count},
   \text{list equality identifier}).
\]
All coordinates are $O(n)$. Three counting passes identify equal states
in linear time. Equal states have equal parents and equal inverse-merge
keys because the DPT parent is a deterministic function of the code.
Hence replacing raw state references by their equality identifiers and
removing repeated edges produces precisely the ancestor-closed subtree
used in the preceding proof.

Finally sort all retained edges together by parent identifier and the
two integer coordinates of their candidate key. A constant number of
counting passes orders the child lists and removes duplicate edges in
$O(n)$ time. Root states can similarly be ordered by component size.
The alternating traversal, output marks with multiplicity, and the
writing of the normalized input codes use $O(n)$ further work and words.
All stages are deterministic. The tree and component conversion from an
arbitrary functional digraph already has the same bound, so composing
the stages proves the last assertion.
\end{proof}

The suffix-array and range-minimum primitives are classical. The refinement
is the bounded total ancestor expansion and batch replacement of
generation-order dictionaries for the specified all-$L$-then-all-$R$ order.
Priority for this normalization problem has not been established. No new
general string-indexing or graph-isomorphism algorithm, or first linear-time
canonical signature, is claimed: compare~\cite{HB1980} and
Section~\ref{sec:dpt-generation-normalization}, including the abstract
of~\cite{GZRG2021}.

The construction uses $O(n)$ words. Applying it afresh to each output
preserves linear full delay, but alone preserves neither CAT total time
nor $O(n)$ working bits.

\clearpage

\normalsize
\section{Canonical reductions and exact-size generation}
\label{app:reductions}
\subsection{A sparse extension beyond uniform outdegree one}
\label{sec:bounded-excess}

The original paper suggests using functional decompositions for more
general digraphs. The following construction gives a restricted,
explicit answer. It uses standard canonical-deletion and reverse-search
ideas, and no priority claim is made for those techniques or for this
parameterized class. General unlabelled-graph generation already has a
substantial literature, including Goldberg's work
\cite{Goldberg1992}; a claim that general generation is impossible
merely because graph isomorphism is involved would be unjustified.

\paragraph{What the parameter measures.}
This is a bounded number of extra outgoing arcs in the \emph{whole}
graph, not a bound on each vertex separately.  If $m=|E(G)|$ and
$s$ is the number of sinks, then
\[
                         e_+(G)=m-n+s.
\]
A directed path ending at a sink has $e_+=0$ although $m-n=-1$.
A disjoint union of directed cycles also has $e_+=0$, now with
$m-n=0$.  In contrast, a graph with outdegree exactly two at every
vertex has $e_+=n$.  These examples explain both why sinks belong
naturally to the base class and why fixed $k$ does not cover all
outdegree-two graphs.

\paragraph{Proof roadmap and antecedents.}
First choose one outgoing arc at each nonsink and encode the remaining
at most $k$ arcs by endpoint marks.  This reduces canonization to
coloured partial functions.  Next choose a canonical arc deletion and
recover children by local insertion trials.  Finally traverse the
resulting parent forest without storing previously visited graphs.
Canonical construction paths are classical~\cite{McKay1998}, and the
tree-normalization step is an application of bottom-up rooted-tree
isomorphism~\cite{AHU1974}. The work below is the explicit resource
accounting for this parameter and representation. Fixed-excess core
methods have classical counting precedents, both for undirected graphs
and for strongly connected digraphs~\cite{Wright1977Graphs,WrightDirected1977,DPRRW2024}.
Their usual excess $m-n$ must not be silently substituted for $e_+$.
Directed phylogenetic generators give a further close antecedent:
after reversing all arcs, their reticulation excess becomes branching
excess~\cite{KS2014,GBP2009}. Those results concern different graph
classes and tasks, but already supply small directed cores, path
expansion, and parameter-dependent finite catalogues. The more detailed
comparison in Section~\ref{sec:forward-core-indexing} separates that
established architecture from the exact class and resource bounds here.
In particular, neither the use of a small exceptional core nor linear
rooted-tree canonization is claimed as a new general method.

All graphs in this section are simple directed graphs, with loops
permitted and with sinks permitted. Define the \emph{branching excess}
\[
 e_+(G)=\sum_{v\in V(G)}\max\{d^+(v)-1,0\}.
\]
The notation $O_k(\cdot)$ allows a multiplicative factor depending on
$k$. The graph representation is a sparse list of outgoing neighbours,
containing at most $n+k$ arcs for the capped class considered below.
The word model uses $\Theta(\log(n+2))$ bits per word.  Constants
depending on $k$ include the manipulation of $O(k)$ endpoint-marker
bits: a marker need not fit in one word when $k$ is treated as a
separate parameter.  Representing it by a word tuple adds a polynomial
factor in $k$, already permitted in the stated parameter bound.
Thus no unbounded-precision integer operation is being charged as
one ordinary word operation.

\begin{theorem}[Bounded branching excess]
\label{thm:bounded-excess}
For each fixed $k$, all isomorphism classes of $n$-vertex digraphs with
$e_+(G)\le k$ can be generated with $O_k(n^3)$ worst-case delay and
$O_k(n)$ working words, including initialization and termination.
One may take a safe hidden parameter factor to be a polynomial in $k$
times $2^k k!$.
\end{theorem}

\subsubsection{Coloured functional spines}
Choose one outgoing arc at every nonsink of $G$. These chosen arcs form
a partial functional digraph $F$; the remaining $j=e_+(G)$ arcs are
called extra arcs for this choice. There are at most
\[
 \prod_{v:d^+(v)>0}d^+(v)\le
 \prod_{v:d^+(v)>0}2^{d^+(v)-1}=2^j
\]
choices of $F$. For each ordering of the $j$ extra arcs, mark their
source and target occurrences with $2j$ distinct colours. A vertex may
receive several colours, including both endpoint colours of a loop.
The coloured spine and its ordered endpoint markers recover $G$.

We first make explicit the integer-string sorting primitive used by
the canonizer. Its length-sensitive accounting is essential on long,
narrow trees.

\begin{lemma}[Variable-length integer strings]
\label{lem:linear-integer-string-sort}
Let $m$ strings over $\{0,\ldots,A-1\}$ have total length $L$.
Their stable lexicographic order, and dense ranks for equal-string
blocks, can be computed in $O(m+L+A)$ time and words. A proper prefix
precedes the longer string.
\end{lemma}
\begin{proof}
Let $P$ be the maximum string length. Bucket the string indices by
length. Form all $L$ pairs $(p,a)$ recording character $a$ at position
$p$. Stable counting sorting first by $a$ and then by $p$ orders these
pairs by position and character in $O(L+A+P)$ time. Delete adjacent
duplicate pairs to obtain, for each position $p$, the increasing list
$\operatorname{Present}(p)$ of letters occurring there. The total
length of these lists is at most $L$.

Process positions from $P-1$ down to zero. Before processing $p$, the
active list consists of all strings of length at least $p+2$, ordered
by their suffix starting at $p+1$. Prepend the strings of length $p+1$:
their suffix at $p+1$ is empty and precedes every nonempty suffix.
Stably bucket this combined list by its character at $p$, and collect
the buckets in $\operatorname{Present}(p)$ order. This establishes the
same invariant for suffixes starting at $p$. Finally prepend the empty
strings. The induction also proves stability.

The global array of character buckets is initialized only once.
At position $p$, only buckets in $\operatorname{Present}(p)$ are
cleared and collected. The active visits total
\[
 \sum_{p=0}^{P-1}\#\{w:|w|>p\}=L,
\]
and the total number of present letters is at most $L$. Thus there is
no full-alphabet scan at every position. Since $P\le L$ when $L>0$,
all lists, counting arrays, and passes satisfy the stated bounds;
the all-empty case takes $O(m+A)$. To assign equal-block ranks, compare
adjacent sorted strings. Each comparison costs
$O(1+\min\{|u|,|v|\})$, and each string is involved at most twice,
so these comparisons cost another $O(m+L)$.
\end{proof}

\begin{lemma}[Sparse coloured canonization]
\label{lem:sparse-coloured-canon}
A partial functional digraph with $n$ vertices and $c$ distinct
nonnegative integer vertex colours, each fitting in one machine word,
has a complete canonical code
computable in $O((c+1)n)$ time and $O(n+c)$ words. A graph with branching excess at most
$k$, optionally with one distinguished ordered pair of vertices, has
such a code in $O_k(n)$ time and $O_k(n)$ words.
\end{lemma}
\begin{proof}
First consider a coloured partial functional digraph. Peel vertices of
indegree zero. The unremoved vertices
are precisely the cycle vertices. Build incoming child lists, omitting
the arcs between cycle vertices. The resulting rooted forests have
roots at the sinks and at the cycle vertices. Form breadth-first depth
layers $V_0,V_1,\ldots$, with every root at depth zero. These are depth
layers, not layers of equal subtree height. Their lists and the child
references have total length $O(n)$.

Compress the distinct colours into their increasing numeric order.
Scanning a sorted palette of at most $c$ colours for each vertex,
inserting a newly encountered colour when necessary, takes $O(cn)$
time and $O(n+c)$ words. Keep the original colours for the final code.

Process the depth layers in reverse order. Suppose the vertices in
$V_{d+1}$ have dense rooted-type ranks in $\{0,\ldots,t-1\}$, where
$t\le|V_{d+1}|$. Bucket these vertices by rank and redistribute them
to their parents, placing each parent's child list in rank order.
For every $v\in V_d$, form the integer string
\[
 \bigl(\operatorname{colourrank}(v),
       \operatorname{rank}(u_1),\ldots,
       \operatorname{rank}(u_s)\bigr),
\]
where $u_1,\ldots,u_s$ are its children in that order. Apply
Lemma~\ref{lem:linear-integer-string-sort} and give the equal-string
blocks dense ranks. At the deepest layer there are no children and
one simply uses the colour strings.

The strings at depth $d$ have total length
$|V_d|+|V_{d+1}|$, with the nonexistent next layer interpreted as empty.
Their alphabet size is at most $\max\{c,t,1\}$. Consequently the total
time over all layers is
\[
 O\left(\sum_d(|V_d|+|V_{d+1}|+c+1)\right)
   =O((c+1)n).
\]
In particular, the rank-alphabet costs sum to $O(n)$, because
$t\le|V_{d+1}|$; an alphabet of size $n$ is never cleared at every
depth. Only the current layer's keys and sorting workspace are needed.
Together with all layer and child lists they occupy $O(n+c)$ words.

By induction, two vertices at the same depth receive the same rank
exactly when their coloured rooted trees are isomorphic. Isomorphic
whole inputs give the same sets of keys at every depth. Therefore they
give identical child orders, up to permutations of equal rooted types.
Ranks at different depths need not be comparable. Nor must a rank be
independent of the other trees present in the input: only invariance
under an isomorphism of the entire input is required here.

After the orders are fixed, emit each complete rooted tree once, using
an opening token $1$, the original colour plus $3$, the child words in
rank order, and a closing token $2$. These are logical tokens: if adding
three to a one-word colour overflows that word, store the token in a
constant number of words, or as a colour tag and the original value.
Token comparisons still take constant time. An explicit event stack avoids
recursion. These balanced words are prefix free and reconstruct the
coloured rooted trees. Their total length is $3n$; full codes of all
individual subtrees are not stored.

For a cycle component, concatenate a token $0$ and the full rooted-tree
code at each cycle vertex, following the directed cycle. Zeroes occur
only at the boundaries between these trees. A linear least-rotation
algorithm on the token word therefore selects precisely the least
rotation at an allowed tree boundary: an internal start begins with a
positive token and cannot win. Distinguish cycle components and
sink-rooted components by a type tag. The total length of all component
words is $O(n)$. Compress their colour tokens to the already computed
palette ranks, preserving numeric order and retaining the other tokens,
in $O(cn)$ time. Apply Lemma~\ref{lem:linear-integer-string-sort} to
sort these component words, and return the original-colour words in
this order. This takes $O((c+1)n)$ time and $O(n+c)$ words overall.
The resulting tuple is the required complete invariant.
It reconstructs the unordered rooted trees, their colours, the directed
cycles and sinks, and the multiset of components.

For a general graph, minimize $(j,\operatorname{Code}(F))$ over the
at most $2^j j!$ coloured-spine choices and extra-arc orderings.
An isomorphism transports each choice to a corresponding choice, so
isomorphic graphs have equal minima. Conversely, equal coloured-spine
codes reconstruct isomorphic graphs including all the extra arcs.
Two additional endpoint colours handle a distinguished ordered pair.
The endpoint marks may be represented by bit masks. If a mask occupies
more than one machine word, its comparisons and copies cost a
polynomial factor in $k$; palette compression, rotation comparisons,
and complete-code comparisons all charge that factor. Each mask stays
one logical colour token; its storage words are not interpreted as
independent letters or zero delimiters. The one-word
colour lemma therefore extends to these parameter-sized tuples within
$O_k(n)$ time and words. There are at most
$2k+2$ marked endpoint occurrences, so at most $2k+3$ distinct vertex
colour values, including zero. Thus the coloured-spine computation
costs $O_k(n)$ for each trial; comparisons of complete trial codes also
cost $O_k(n)$, including any multiword endpoint masks.
Stream the choices and retain only the current and best codes. This
gives the claimed parameterized time and space bounds.
\end{proof}

\subsubsection{Canonical deletion without a child catalogue}
When $e_+(G)>0$, call an arc eligible if its source has outdegree at
least two. Choose an eligible arc $a$ minimizing the canonical code
of the arc-marked graph $(G,a)$, and define the parent class by deleting
$a$. A tie causes no ambiguity: equality of the marked codes gives an
automorphism of $G$ carrying one tied arc to the other, hence isomorphic
deletion results. Deletion preserves the set of sinks and decreases
$e_+$ by exactly one. Thus these parents define a forest on isomorphism
classes, of height at most $k$, rooted at the partial functional graphs.

There are at most $2k$ eligible arcs, since
$d\le2(d-1)$ for $d\ge2$. Lemma~\ref{lem:sparse-coloured-canon}
therefore computes the parent in $O_k(n)$ time.

For a representative $H$, scan every absent arc whose source is a
nonsink. There are at most $n^2$ candidates. Accept $G=H+a$ exactly
when $e_+(G)\le k$ and the canonical code of its parent equals the code
of $H$. These accepted candidates cover every abstract child: an
isomorphism from its deleted parent to $H$ transports its missing arc
to one of the scanned candidates.

Order children by their complete canonical codes. To obtain the first
child, retain the smallest accepted code; to obtain the next child
after code $c$, retain the smallest accepted code strictly greater than
$c$. This removes duplicate labelled realizations without storing a
set of children. Each candidate takes $O_k(n)$ time and there are at
most $n^2$ candidates, giving $O_k(n^3)$ time for every successful or
failed child query. Sparse adjacency membership checks and the retained
candidate graphs also fit this conservative bound and linear workspace.

\subsubsection{Traversal and the root catalogue}
Partial functional graphs are multisets of two kinds of component:
sink-rooted trees and connected functional digraphs. The linear forest
iterator supplies rooted trees of a fixed size by going through their
feasible heights, each of which is a nonempty block; the connected
functional iterator supplies the other kind. A tagged concatenation
of these catalogues has linear delay and copyable linear state.
Integer size partitions, component multisets and Cartesian products
then give an $O(n)$-delay, $O(n)$-space root catalogue, by the same
sum-of-component-sizes argument used earlier.

For each root, traverse its canonical-deletion tree, outputting on
entry at even depth and on exit at odd depth. The depth is $e_+(G)$,
so its parity is directly computable. The alternating traversal uses
only a constant number of parent, first-child and next-child queries
between outputs. Keep the previous child's canonical code when
computing its parent; that code resumes the sibling search regardless
of the vertex labels produced by a tied canonical deletion. A constant
number of current graphs and codes suffice, rather than a stack of
labelled ancestors. Every root block outputs its root, so there are no
empty blocks at transitions. This proves
Theorem~\ref{thm:bounded-excess}.

The cap $e_+\le k$ is part of the statement. Filtering this traversal
for exact excess $k$, for connected graphs only, or for all graphs of
maximum outdegree two does not inherit the delay bound by this proof.
The construction is a bounded perturbation of partial functions,
not a solution to every generalization suggested in the original paper.

\subsection{Exact branching excess and connected graphs by vertex reduction}
\label{sec:vertex-reduction}

The preceding arc-deletion traversal outputs every excess from zero to
its cap. Filtering it for one exact excess or for connected graphs does
not preserve its delay analysis. We now give a different parent forest
whose reductions preserve the excess and decrease the number of vertices.
A finite kernel bound supplies its roots, and an explicit extension
property prevents branches that end before the target size.

Graphs remain simple directed graphs with loops and sinks allowed, and
\[
 e_+(G)=\sum_{v\in V(G)}\max\{d^+(v)-1,0\}.
\]
Connectedness in this section always means \emph{weak} connectedness.
The parameter $k$ is fixed, whereas the target vertex count $n$ varies.

\begin{theorem}[Exact excess, with optional connectedness]
\label{thm:exact-excess}
For each fixed $k\ge0$ and $n\ge1$, all isomorphism classes of
$n$-vertex digraphs with $e_+(G)=k$ can be generated with
$O_k(n^3)$ worst-case delay and $O_k(n)$ working words, including
initialization and termination. The same bounds hold when only weakly
connected graphs are required. A safe parameter factor for the time
bound is $2^{O(k\log(k+1))}$.
\end{theorem}

The parameter factor includes an exhaustive finite root search. Its
constants need not be small, and the stated algorithm is not intended
as a practical implementation for growing $k$. In particular, this theorem does not
give the same polynomial bound for the whole class of graphs of maximum
outdegree two: their branching excess can grow with $n$.

\paragraph{Why a kernel alone is insufficient.}
There are three separate obligations.  The reductions must preserve
the requested class; their irreducible roots must have bounded size;
and every smaller search node must extend to the target size.
The last property is what bounds the delay of an exact-size listing.
A finite core theorem without this continuation argument would permit
arbitrarily many unproductive branches.  The canonical-parent framework
is standard~\cite{McKay1998}; the continuation rule and its accounting
are made explicit here.  No first-kernel or first-canonization claim
is intended. The specific combination to compare with prior work is
exact branching excess, loops and sinks, optional weak connectedness,
full delay at a prescribed size, and the stated workspace. A small-core
catalogue for another graph class does not by itself provide this
combination, while a failure to locate the combination is not evidence
of historical priority.

\paragraph{A small example.}
For $k=1$, the four-vertex graph
\[
 a\to a,\quad b\to a,\quad c\to b,\quad c\to d,\quad d\to b
\]
is irreducible under the rules below.  Its only branch vertex is $c$;
the ordinary vertex $d$ cannot be suppressed because $c\to b$
already exists.  This graph is one possible root, not a universal
root for the excess-one class.  Adding a new source leaf pointing
to $a$ gives a child whose prioritized leaf deletion returns to
this root.  This illustrates why the search has many small roots
but still reaches every larger target size.

\subsubsection{Reductions and a finite kernel}

Degrees count a loop once. Use the following reductions, each deleting
one vertex $v$:
\begin{enumerate}
\item Delete an isolated sink.
\item Delete an isolated loop component.
\item Delete an ordinary source leaf: $d^-(v)=0$ and $d^+(v)=1$.
\item Delete a sink $v$ with $d^-(v)=1$, provided its unique predecessor
      $p$ has $d^+(p)=1$.
\item Suppress a vertex with $d^-(v)=d^+(v)=1$ that is not an isolated
      loop. Write its incident arcs as $p\to v\to w$. If $p\to w$
      is absent, delete $v$ and these two arcs, and insert $p\to w$.
\end{enumerate}
In the last operation $p=w$ is allowed: a directed two-cycle becomes
a loop. The isolated-loop exception ensures that $p,w$ survive the
deletion. The absence test ensures that suppression creates no parallel
arc. For connected generation, declare both one-vertex graphs terminal
and apply reductions only above size one.

The collision test in the fifth rule is substantive. For example,
$p\to v\to w$ together with $p\to w$ cannot be shortened while
preserving both simplicity and exact excess: merging the two resulting
copies of $p\to w$ loses one arc. Classical suppression need not make
this choice. Harary--Krarup--Schwenk's degree-two suppression also
removes the vertex when its neighbours are already adjacent~\cite{HKS1972}; that
undirected operation therefore does not directly prove the parameter
preservation required here. Conversely, the multikernel in
Section~\ref{sec:forward-core-indexing} permits parallel arcs and can
suppress such paths. The bound $4k$ below is a bound for these five
specified simple-digraph reductions, not an optimal bound over all
possible kernel representations.

Every reduction preserves $e_+$. The removed vertex always contributes
zero. In the sink reduction, the predecessor's outdegree changes from
one to zero, leaving its contribution zero. Suppression preserves the
predecessor's outdegree; all other reductions preserve every surviving
outdegree. Above size one, each applicable reduction also preserves
weak connectedness: the source-leaf and sink operations remove an
undirected pendant vertex, and suppression contracts its two-edge
path or the directed two-cycle. Isolated sink and loop components
cannot occur in a connected graph above size one.

\begin{lemma}[Kernel bound]
\label{lem:vertex-kernel}
A graph of excess $k$ admitting none of the reductions has at most
$4k$ vertices. For the connected convention, the terminal graphs also
include the singleton sink and singleton loop at $k=0$; for $k>0$
the same $4k$ bound applies. For every $k\ge1$, equality is attained
even by a weakly connected irreducible graph.
\end{lemma}
\begin{proof}
Let $B=\{v:d^+(v)\ge2\}$, $b=|B|$, and let $s$ be the number of
sinks. Then
\[
 b\le k,\qquad \sum_{v\in B}d^+(v)=k+b\le2k,
 \qquad |E|=|V|-s+k.
\]
Let $z$ count the vertices of indegree zero and put
$I=\sum_{d^-(v)\ge2}(d^-(v)-1)$. Summing indegree minus one gives
$I-z=k-s$. In an irreducible graph, every indegree-zero vertex is in
$B$, since otherwise the isolated-sink or source-leaf reduction applies.
Let $H$ be the set of vertices of indegree at least two, and $S$ the
set of sinks. Since $|H|\le I$ and $|S|=s$, we obtain
\[
 |H|+|S|\le I+s=k+z\le2k.
\]
The sets may overlap, which only makes this upper bound conservative.

Every vertex outside $B\cup H\cup S$ has indegree and outdegree one.
Let $D$ denote this set. No vertex $v\in D$ is an isolated loop, and
its suppression is blocked by an existing arc $p\to w$, where
$p\to v\to w$ are its incident arcs. The two distinct outgoing arcs
$p\to v$ and $p\to w$ show that $p\in B$. Moreover, $w$ receives
arcs from the distinct vertices $p$ and $v$, so $w\in H$ and
$w\notin D$. Thus every branch vertex $p$ with a neighbour in $D$
also has an outgoing neighbour outside $D$. Consequently
\[
 |N^+(p)\cap D|\le d^+(p)-1\quad(p\in B).
\]
Each vertex of $D$ has a unique predecessor, which lies in $B$.
Summing the inequality gives $|D|\le k$. Therefore
\[
 |V|\le |B|+|H|+|S|+|D|\le k+2k+k=4k.
\]

When $k=0$, the unrestricted irreducible graph is empty. Under the
connected convention, the argument applies above size one and leaves
exactly the singleton sink and singleton loop as terminal graphs.
A singleton cannot have positive excess, proving the stated terminal
exceptions.

For sharpness, use vertices $a_i,b_i,c_i,d_i$ for $i\in\mathbb Z/k\mathbb Z$
and arcs
\[
 a_i\to a_{i+1},\qquad b_i\to a_i,\qquad
 c_i\to b_i,\qquad c_i\to d_i,\qquad d_i\to b_i.
\]
For $k=1$ the first arc is a loop. The graph is weakly connected and
has excess $k$. Vertices $a_i,b_i$ have indegree two; $c_i$ has
indegree zero and outdegree two; and suppression of $d_i$ is blocked
by $c_i\to b_i$. No listed reduction applies, so all $4k$ vertices
are required in this irreducible graph.
Sharpness here concerns the stated reduction rules, rather than a lower
bound on all possible kernelization methods.
\end{proof}

\subsubsection{Canonical normalization before selecting a reduction}

It is unnecessary to compute a separately marked canonical code for
every possible deleted vertex. Instead, first construct a deterministic
canonical representative and select a vertex in that representative.
We spell out why the sparse code of
Lemma~\ref{lem:sparse-coloured-canon} permits this operation.

\begin{lemma}[Decoding the sparse canonical code]
\label{lem:sparse-canonical-decoding}
A graph of excess at most $k$ has a deterministically labelled
canonical representative $C(G)$ computable in $O_k(|V(G)|)$ time and
$O_k(|V(G)|)$ working words. Isomorphic inputs have identical
representatives.
\end{lemma}
\begin{proof}
The complete invariant from Lemma~\ref{lem:sparse-coloured-canon} is
the minimum coloured partial-functional-spine code, together with the
number $j$ of extra arcs. Each component is typed as either a
sink-rooted tree or a directed cycle of rooted trees. A tree vertex is
encoded by opening token $1$, its original colour mask plus $3$, its
children's words, and closing token $2$. In cyclic components, a zero
delimiter precedes each cycle-root tree. The colour masks identify the
ordered extra-arc endpoints; they are not the temporary AHU layer ranks.

Decode vertices in the order of their opening tokens, assigning labels
$0,1,\ldots$. An explicit stack identifies each nonroot vertex's
parent, which is its outgoing neighbour in the spine. A sink-component
root has no outgoing spine arc. For a cyclic component, connect its
tree roots consecutively in the encoded direction, including the last
root to the first. For $0\le i<j$, mask bits $2i$ and $2i+1$ specify
the unique source and target vertices of extra arc $i$; several endpoint
bits may occur at the same vertex. Add these arcs.

This reconstructs a graph isomorphic to $G$ from the code alone.
Identical codes therefore give identical labelled representatives.
Parsing and stack work are linear, and scanning at most $2k$ mask
bits per vertex takes $O_k(|V(G)|)$ time. Every outgoing row has at
most $k+1$ entries, so sorting each row separately costs
$O_k(|V(G)|)$ in total. The stacks, rows, and endpoint arrays use
linear parameterized space. Computing the input code has the same
bounds by the preceding canonization lemma.
\end{proof}

The \emph{pendant chain} starting at an ordinary source leaf $v$
includes $v$ and then follows outgoing arcs through vertices of
indegree and outdegree one, stopping before the first other vertex.
The chain is finite. If it reached a directed cycle, its first cycle
vertex would have an incoming arc from the entering path as well as
from the cycle, and would be a stopping point. Different source-leaf
chains have disjoint interiors: their first intersection would have
indegree at least two. Consequently, walking all of them to compute
their lengths takes $O(|V(G)|)$ total time.

Perform reduction selection on $C(G)$, breaking remaining ties by its
vertex labels. In unrestricted generation, first prioritize deletion
of an isolated sink. Next prioritize deletion of an ordinary source
leaf, choosing one with maximum pendant-chain length. Then choose the first applicable remaining reduction in the
displayed list. In connected generation, use the same rule with the
size-one terminal convention; the isolated-sink priority never applies
above size one. Define $P(G)$ as the canonical representative of the
resulting reduced graph.

This is a well-defined parent on isomorphism classes: normalization
produces the same labelled graph for isomorphic inputs, so every
subsequent choice agrees. The selected original vertex need not be
equivariant under all automorphisms of the input. Only the parent
isomorphism class is required to be invariant.  In particular, this
section outputs canonical representatives and does \emph{not} promise
a small number of changes to a persistent labelled adjacency array.

A degree/predecessor scan finds every other reduction. The suppression
test scans one outgoing row of length at most $k+1$. Together with
normalization and a linear relabelling after deletion, this gives
$O_k(|V(G)|)$ time and space for a successful or failed parent query.
The parent always preserves exact excess and decreases the vertex
count by one, so its directed edges form a forest on isomorphism
classes with the terminal classes of Lemma~\ref{lem:vertex-kernel}
as roots.

\subsubsection{Every search vertex has a child}

The root bound alone would not control delay for output at one exact
size. The following property supplies the missing guarantee.

\begin{lemma}[Prolongability]
\label{lem:vertex-prolongability}
Every graph in the unrestricted exact-$k$ parent forest has a child.
Every graph in the connected exact-$k$ parent forest has a connected
child. Thus every search vertex has descendants of every larger size.
\end{lemma}
\begin{proof}
For an unrestricted graph $H$, add a fresh isolated sink $x$.
The prioritized reduction of the enlarged graph deletes an isolated
sink. Whether it deletes $x$ or one already in $H$, the result is
isomorphic to $H$. This also handles the empty graph.

Now let $H$ be connected, hence nonempty. If it has an ordinary source
leaf, choose one, $v$, on a longest pendant chain of length $L$, and
add a new vertex $x$ with the arc $x\to v$. The old $v$ now has
indegree one. The new chain beginning at $x$ has length $L+1$.
Every other source-leaf chain is unchanged: the only old vertex whose
indegree changes is $v$, which lies on no other such chain. Therefore
$x$ is the unique source leaf of maximum pendant-chain length.
This is an intrinsic property preserved by canonical normalization,
so the chosen parent reduction deletes $x$ and returns $H$.

If $H$ has no ordinary source leaf, add $x\to w$ for any old vertex
$w$. The new $x$ is the only ordinary source leaf; increasing an old
indegree cannot create another one. Its deletion is therefore
prioritized and again returns $H$. Both constructions preserve weak
connectedness and exact excess. Iteration gives the last statement.
\end{proof}

\subsubsection{Complete inverse extensions and child queries}

For a graph $H$ on $m$ vertices, all inverse reductions occur in the
following list:
\begin{enumerate}
\item Add a fresh isolated sink.
\item Add a fresh isolated loop.
\item Add a fresh source leaf $x\to w$ for each $w\in V(H)$.
\item For each existing sink $p$, add a fresh sink $x$ and the arc
      $p\to x$.
\item For each existing arc $p\to w$, delete that arc and insert
      $p\to x\to w$ through a fresh vertex $x$.
\end{enumerate}
Subdividing a loop creates a directed two-cycle. The fourth operation
uses an \emph{existing sink}; using an already nonsink predecessor
would increase excess. Each listed extension preserves exact excess.
In connected mode omit the first two operations. All remaining
extensions preserve weak connectedness. There are at most
\[
 2+m+m+|E(H)|\le3m+k+2
\]
candidates, generated one at a time.

For each candidate $G$, compute its code and accept it exactly when
the code of $P(G)$ equals that of $H$. The list covers every abstract
child: if a selected reduction of a representative of $G$ gives a
graph isomorphic to $H$, transport its inverse through that isomorphism.
The transported target vertex, sink, or arc is among the listed choices.
This argument does not depend on the labels selected by normalization.

Order children by their complete canonical codes. For the first child
retain the minimum accepted code. For the next child after a code $c$,
retain the minimum accepted code strictly greater than $c$. Multiple
extensions producing isomorphic graphs have the same code and are
therefore suppressed without a stored child catalogue. Candidate
construction, canonization, parent computation, and full-code comparison
each take $O_k(m)$ time. A successful or failed child query consequently
takes $O_k(m^2)$ time and $O_k(m)$ working words.

\subsubsection{Finite roots and stackless generation at the target size}

For $k>0$, enumerate the labelled simple digraphs on at most $4k$
vertices, testing exact excess, irreducibility, and optional weak
connectedness. Retain a graph precisely when it equals its decoded
canonical representative $C(G)$. Every terminal isomorphism class has
exactly one such labelled representative: the canonical representative
is itself one of the labelled candidates and is fixed by normalization.
This is a test on the complete graph, not a claim that arbitrary
labelled prefixes are canonical.  Thus this streams the root
classes without an isomorphism catalogue. Ignore roots larger than
the target $n$. At $k=0$, use the empty graph as the unrestricted
root, or the singleton sink and singleton loop as the two connected
roots.

The root search can exploit sparsity. An $r$-vertex graph with exact
excess $k$ and $s$ sinks has $r-s+k\le5k$ arcs when $r\le4k$.
Consequently, the number of labelled candidates is at most
\[
 \sum_{1\le r\le4k}\ \sum_{0\le j\le\min\{r^2,5k\}}
 \binom{r^2}{j}=2^{O(k\log(k+1))}.
\]
The implementation enumerates outgoing rows recursively, tracking the
remaining excess budget. With $t$ rows left, every excess value from $0$
to $t(r-1)$ is attainable: a row can contribute any value from $0$ to
$r-1$, by choosing its degree. It rejects a prospective prefix exactly
when the remaining budget exceeds this capacity. Thus every entered
prefix has a complete exact-excess extension, and the number of visited
prefixes is at most $r+1$ times the number of complete candidates.
Iterating degrees and row combinations adds only a polynomial factor in
$k$. Canonization, including at most $2^k k!$ spine trials per candidate,
is absorbed in the same $2^{O(k\log(k+1))}$ bound. Row choices are
generated as needed and no root catalogue is stored. With at most $4k$
rows, the prefix and row-combination iterators use $O(k^2)$ words;
recursion is confined to this finite parameter-dependent root scan.
The unbounded-size traversal below uses no ancestor stack. These bounds
do not assert practical efficiency when $k$ grows.

For each retained root, traverse its parent tree in depth-first order,
outputting only vertices of the search tree whose graphs have size $n$.
By Lemma~\ref{lem:vertex-prolongability}, every search vertex below
size $n$ has a child and every retained root supplies an output.
By the strictly decreasing vertex count, every size-$n$ isomorphism
class belongs to exactly one of these rooted trees.

An ancestor stack is unnecessary. On descent request the first child.
After a size-$n$ output, keep its code, recompute its parent, and request
the next child of that parent after the saved code. If no such child
exists, continue ascending. Otherwise descend by first children until
size $n$ is reached again. Complete codes identify the former child
even when parent normalization changes every vertex label. Keep only a
constant number of current, parent, previous-child, and candidate
codes or representatives, together with the root-enumerator state.

Between two outputs there are at most $n$ ascents and $n$ descents.
Each step needs a constant number of parent and child queries, the
most expensive of which costs $O_k(n^2)$. The first descent and final
ascent obey the same bound. Scanning roots between output blocks costs
at most the entire parameter-bounded root search. Thus the full delay
is at most
\[
 2^{O(k\log(k+1))}+O_k(n^3)=O_k(n^3)\qquad(n\ge1),
\]
and the retained state uses $O_k(n)$ words. This proves
Theorem~\ref{thm:exact-excess}. The case $n=0$ is handled directly:
the empty graph is the sole unrestricted output when $k=0$, and there
are no connected outputs.

\begin{corollary}[Allowed excess values]
\label{cor:allowed-excess}
Fix $k\ge0$. For any specified subset $J\subseteq\{0,\ldots,k\}$,
all $n$-vertex isomorphism classes with $e_+(G)\in J$, optionally
restricted to weakly connected graphs, can be generated with
$O_k(n^3)$ full delay and $O_k(n)$ working words. In particular, the
same bounds hold for weakly connected graphs with $e_+(G)\le k$.
\end{corollary}
\begin{proof}
Concatenate the exact-$j$ generators for $j\in J$. Different excess
values give disjoint classes. There are at most $k+1$ blocks, so any
unsuccessful initializations or terminations between nonempty blocks
are absorbed in the parameter-dependent bound. Values
$j>n(n-1)$ can be skipped immediately, but nonemptiness of the remaining
blocks need not be assumed. Reuse the workspace between blocks.
\end{proof}

A supplied root collection can replace the finite exhaustive root scan
only when its completeness and uniqueness have been established.

\subsection{All equality cases in the four-times-excess bound}
\label{sec:four-k-equality}

Degree bounds for reticulation generators, including cyclic generators,
are established tools in phylogenetic kernelization; the relevant
comparisons include the acyclic and cyclic generator bounds
\cite[Definition~2.1 and Proposition~2.3]{GBP2009}
\cite[Lemma~9]{KS2014}\cite[Section~3]{CycleKiller2012}
\cite[Lemma~4.2]{KLM2023}.
After arc reversal and unrestricted multigraph suppression, the extremal
graphs below satisfy the familiar rootless binary degree balance.
The additional assertion is a complete characterization for the
particular collision-sensitive simple-digraph reductions, not a new
general kernelization principle. Historical priority is not claimed.

This section characterizes every equality case of
Lemma~\ref{lem:vertex-kernel}. We use finite simple directed graphs
with loops, and
$e_+(G)=\sum_v\max(d^+(v)-1,0)$. Here irreducibility refers to exactly
the following reductions: deletion of an isolated sink, an isolated
loop component, an indegree-zero source of outdegree one, or an indegree-one sink
whose predecessor has outdegree one; and suppression of a non-loop
$(1,1)$ vertex $p\to v\to w$ only when $p\to w$ is absent.
The case $p=w$ is allowed. This convention differs from suppression
that deletes a vertex even when its shortcut is already present
\cite[p.~201]{HKS1972}.

\begin{theorem}[Equality-class bijection]
\label{thm:four-k-equality}
For $k\ge1$, the irreducible graphs with $e_+(G)=k$ and $|V(G)|=4k$
are in component-preserving bijection, up to isomorphism, with
functional digraphs $F$ on $k$ vertices having maximum indegree two.
For each $a\in V(F)$ attach $2-d^-_F(a)$ disjoint copies of the gadget
\begin{center}
\begin{tikzpicture}[>=Stealth, every node/.style={circle,draw,minimum size=6mm}]
\node (p) at (0,0) {$p$};
\node (v) at (1.4,0) {$v$};
\node (b) at (2.8,0) {$b$};
\node[double] (a) at (4.2,0) {$a$};
\draw[->] (p)--(v);
\draw[->] (v)--(b);
\draw[->] (b)--(a);
\draw[->] (p) to[bend left=35] (b);
\end{tikzpicture}
\end{center}
The three new vertices of each copy are $p,v,b$; $a$ is an existing
vertex of $F$. Expansion and extraction use $O(k)$ time and words
on adjacency-list inputs in the promised classes.
\end{theorem}

\begin{proof}
Let $B,H,S$ be the sets of vertices of outdegree at least two,
indegree at least two, and outdegree zero, respectively. Put
$Q=V(G)\setminus(B\cup H\cup S)$, $b=|B|$, $s=|S|$,
$z=|\{v:d^-(v)=0\}|$ and $I=\sum_{v\in H}(d^-(v)-1)$.
Irreducibility gives $z\le b\le k$ and every vertex of $Q$ has
indegree and outdegree one. The degree identity is $I+s=k+z$.
A vertex of $Q$ has a predecessor in $B$ and a successor in $H$:
otherwise its suppression would be allowed. Its predecessor has
at least one non-$Q$ neighbour, namely the shortcut target. Charging
each $Q$ vertex to its predecessor gives $|Q|\le k$. Thus
\[
 |V(G)|\le b+|H|+s+|Q|\le k+2k+k.
\]
Equality forces $b=z=|Q|=k$, $|H|=I$, and disjointness of $B,H,S$.
Every branch is therefore an indegree-zero vertex of outdegree two,
every $H$ vertex has indegree two, and each branch $p$ has exactly
one $Q$ neighbour $v$ and one other neighbour $b_p$, with $v\to b_p$.
The vertices $b_p$ are distinct: their two incoming arcs are already
$p\to b_p$ and $v\to b_p$. Write $C=\{b_p:p\in B\}$.

A sink would have indegree one. Its predecessor would have to be in
$B$ to block deletion, but all branch arcs enter $Q$ or $C$. There
are consequently no sinks, $|H|=2k$, and $A=H\setminus C$ has size $k$.
Every $H$ vertex has outdegree one. All incoming capacity of $B,Q,C$
has been exhausted, so all these outgoing arcs enter $A$.
Hence $F=G[A]$ is functional with maximum indegree two, and each
$a\in A$ receives exactly $2-d^-_F(a)$ arcs from $C$.
This reconstructs exactly the displayed gadgets.

Conversely, the sum of these deficits is $k$. Expansion introduces
$3k$ vertices and $k$ branches; the only $(1,1)$ vertices are the
vertices $v$, whose suppressions are blocked. No other listed reduction
applies. The sets $A,B,C,Q$ are intrinsic, so isomorphisms restrict to
$F$ and isomorphisms of $F$ extend by matching the identical gadgets.
The bijection and component preservation follow. Degrees and the
forced incidences can be inspected in linear time.
\end{proof}

\paragraph{Symmetry and a small example.}
The anchor graph does not preserve automorphism groups:
\[
 |\operatorname{Aut}(G)|=|\operatorname{Aut}(F)|
       \prod_{a\in V(F)}(2-d^-_F(a))!.
\]
For $F$ consisting of one arc into a loop, $\operatorname{Aut}(F)$
is trivial, but the two gadgets at its source can be interchanged.
At $k=2$ the three anchor classes are two loops, a directed two-cycle,
and an arc into a loop. Their expansions all have automorphism-group
order two. The last two are weakly connected.

\begin{corollary}[Generation of the equality stratum]
\label{cor:four-k-equality-generation}
The equality graphs in Theorem~\ref{thm:four-k-equality}
can be generated with $O(k)$ full delay and $O(k)$ working words,
either with or without weak connectedness.
\end{corollary}
\begin{proof}
The cycle-bearing part of Lemma~\ref{lem:e4-capped-functional-background},
with indegree cap $\Delta=2$, directly lists the required $F$:
cycle-root tree-child cap one, all other tree-child caps two.
The algorithm invokes that subcatalogue directly, without filtering
a stream of partial functions. For a connected anchor of size $i$,
every cycle length $1,\ldots,i$ is feasible: attach a path of the
remaining size to one cycle vertex. Thus the cycle-length scan has
no empty blocks.
Its connected catalogue has linear full delay and copyable linear-word
state; the component multiset composition has the same bounds in $k$.
Expanding each output proves $O(k)$ full delay and $O(k)$ words for
the equality class, with or without weak connectedness.
\end{proof}
This improves the description of the $4k$-vertex stratum only; it does
not by itself improve the full E4 irreducible-root search.

\paragraph{Classical labelled counting consequence.}
Attach ordinary source leaves to $F$ to fill each indegree to two.
This produces a strict binary functional graph on $2k$ vertices;
replacing its leaves by the gadgets preserves its full automorphism
group. The classical strict-binary generating function therefore gives
\[
 \sum_{k\ge0}\frac{g_{4k}}{(4k)!}x^{4k}
    =(1-2x^4)^{-1/2},\qquad
 g_{4k}=(4k)!\,\frac{\binom{2k}{k}}{2^k},\qquad
 g^{\mathrm{conn}}_{4k}=(4k)!\,\frac{2^{k-1}}{k}.
\]
Here the connected formula is for $k\ge1$. These are labelled counts,
not unlabelled class counts. The change from $z^{2k}$ to $x^{4k}$ is
justified by the automorphism-preserving bijection: the coefficients
$b_{2k}/(2k)!$ and $g_{4k}/(4k)!$ are the same sums of reciprocal
automorphism orders. The connected series is the logarithm.
The binary mapping calculation is classical: Cloutier--Holden
\cite[Section~3.2, equations~(2)--(5)]{CloutierHolden2010} explicitly
attributes it to Flajolet--Odlyzko (1990, equation~70) and
Flajolet--Salvy--Zimmermann (1991, Theorem~11). We use this attribution
through the inspected 2010 account, rather than claiming first
priority for that account. At $k=2$, the three classes above each
have $8!/2$ labellings: $60\,480$ in total and $40\,320$ connected.
The claimed content here is the explicit equality classification for
the specified reductions, not a new binary-map counting method or a
universal optimal kernel theorem.

\paragraph{Why classical degree equality alone is insufficient.}
Reverse all arcs of an equality graph, and then suppress its $k$
$(1,1)$ vertices unconditionally in the multigraph category.
The resulting rootless core has $2k$ vertices of degree type $(1,2)$
and $k$ sinks of type $(2,0)$, hence $3k$ vertices and $4k$ arcs.
These counts follow from the usual binary degree balance. The
additional condition is that each sink receives a parallel pair
from a single, distinct predecessor. Subdividing one member of each
pair is what restores simplicity while blocking the fifth reduction.

The degree condition does not force the parallel pairs. Take a directed
four-cycle $a_0a_1a_2a_3a_0$, add sinks $p_0,p_1$, and add
$a_0,a_1\to p_0$ and $a_2,a_3\to p_1$. This rootless graph meets the
$3k$-vertex/$4k$-arc degree equalities at $k=2$, but is not the
suppressed core of an equality graph above. Subdividing one of its
sink arcs produces an immediately suppressible vertex.
Thus the collision condition and its saturation supply information
beyond a tight degree bound.

\paragraph{The local gadget is already classical.}
The two-vertex parallel pair is precisely the level-1 generator $G^1$
of Gambette--Berry--Paul~\cite[Section~2.1 and Proposition~2.3]{GBP2009}.
Their generator attachment framework already composes such pieces.
Moreover, the construction preceding Observation~4.1 of
Kelk--Linz--Meuwese~\cite{KLM2023} explicitly subdivides parallel edges
when passing from a multigraph generator to a simple network, with
leaves attached to the subdivision vertices. Thus neither the pair
nor subdivision to restore simplicity is a new construction here.

There is an especially direct description of our whole suppressed core.
Start from the strict binary functional graph used in the counting
paragraph, reverse its arcs, and replace each outdegree-zero vertex
by a copy of $G^1$, attaching its incoming arc to the copy's root.
This gives exactly the $3k$-vertex core above. Conversely, contract
each terminal parallel pair to one leaf, and reverse the arcs.
These operations are intrinsic and inverse up to isomorphism.
This is a leaf replacement in a classical binary mapping class;
the equality theorem's role is to prove that saturation of the five
specified reductions forces precisely this replacement everywhere.

Cyclic phylogenetic generators are relevant prior art, not excluded
by a blanket acyclicity distinction~\cite[Section~4]{KLM2023}.
They nevertheless retain a root reaching every vertex, whereas the
earlier level-$k$ generators are rooted and acyclic (and biconnected)
\cite[Definition~2.1]{GBP2009}.
At the cyclic generators' degree-count equality,
all positive-outdegree nonroot vertices have indegree one, so a path
from the root cannot first enter a directed cycle: its entry vertex
would have both a cycle predecessor and an external predecessor.
The rootless cores here
instead contain a directed cycle in every weak component.
Likewise, the named one-component (also called simplicial) phylogenetic
networks are rooted acyclic graphs without parallel arcs; the recent
DUP-tree bijection explicitly uses distinct parents for every
reticulation~\cite[Sections~1--3, Theorem~3.1]{Zhang2026DUP}.
It is not the rootless parallel-pair class considered here.

The inspected generator definitions and constructions identify the
local pieces and the classical degree arithmetic, but do not identify
this full rootless class as an equality stratum for our reductions.
That statement describes the scope of the comparison, not a proof
that no equivalent classification exists under another name.
E5 is a short structural consequence supporting the E4 root
catalogue, with historical priority unresolved; no new generator
family or independent binary-mapping counting method is claimed.
Once the nonnegative local slacks in the size bound have been identified,
their saturation gives a routine equality analysis for these five
reductions. Its role is to describe the root catalogue explicitly;
it should not carry an independent novelty claim.

\subsection{Removing the exact-size leaf penalty by isolated-sink padding}
\label{sec:de4-quadratic}

The cubic delay in the vertex-reduction construction has two factors:
a child query costs quadratic time, and a traversal restricted to
vertices of the search tree at one target size can take a linear number
of such queries between outputs.  For the unrestricted graph class the
second factor can be removed.  This does not follow by accelerating only
descent to a preferred leaf: failed sibling queries on ascent would
still be expensive.  Instead, change which search objects are output.

An \emph{isolated sink} is a vertex of indegree and outdegree zero.
All degree caps in this proof dossier are supplied in normalized form as
integers in $\{0,\ldots,n\}$, or as an explicit unbounded flag.  Thus
they fit the stated word model.  If an interface instead accepts
arbitrarily long binary encodings of caps, their input-reading cost
must be added before this normalization.
Let $\mathcal I_k$ be the isomorphism classes of simple directed graphs
with loops allowed, excess $e_+=k$, and no isolated sinks.  The empty
graph belongs to $\mathcal I_0$.  For a fixed target $n$, put
\[
 \Phi_n(H)=H\mathbin{\dot\cup}(n-|V(H)|)K_1^0,
 \qquad H\in\mathcal I_k,\quad |V(H)|\le n,
\]
where $K_1^0$ is an isolated sink.  Removing all isolated sinks is an
intrinsic operation, so $\Phi_n$ is a bijection onto the $n$-vertex
exact-excess-$k$ isomorphism classes.  In particular, every search object
of size at most $n$ is now an output, rather than merely an internal
node on a path to one.

Here and below, the preliminary parent refers to the sparse-graph
reductions of Appendix~\ref{sec:vertex-reduction}, not to DPT's
functional-digraph parent. Let $P$ be that canonical reduction parent: isolated
sink deletion has first priority, and longest ordinary source-leaf
chain deletion has the next priority.  All choices are made after
canonical normalization.  For a nonterminal $H\in\mathcal I_k$, define
\[
 Q(H)=\operatorname{StripIsolatedSinks}(P(H)).
\]
The following observation makes this definition algorithmically useful.

\begin{lemma}[The only two-step projection]
\label{lem:de4-two-step}
For isolate-free $H$, either $P(H)$ is isolate-free, or $P(H)$ has exactly
one isolated sink and $H$ contains a separate two-vertex component
$x\to y$ with $y$ a sink.  In the latter case the selected reduction
deletes $x$, and the next original parent deletes the isolated $y$.
Thus $Q$ is either one or two original parent steps, and is computable
in $O_k(|V(H)|)$ time and working words.
\end{lemma}
\begin{proof}
An isolated-loop deletion changes no other component.  Suppression
preserves each surviving indegree and outdegree, including the case
that a two-cycle becomes a loop.  Deleting an ordinary source leaf
can isolate its target only if the target was a sink with precisely
that incoming arc.  These two vertices then formed an entire component.
Only this target can become isolated.

The remaining sink deletion could isolate its predecessor only if
that predecessor had indegree zero and outdegree one.  It would then
itself be an ordinary source leaf, whose higher-priority deletion
prevents this sink rule from being selected.  The sink deletion cannot
otherwise create an isolate.  These cases exhaust the reduction list.
When an isolate is created, its deletion is the next prioritized
operation; the result is exactly the stripped graph up to isomorphism.
Normalization, one reduction, and stripping all cost $O_k(|V(H)|)$.
\end{proof}

Every $Q$-edge decreases the vertex count by one or two.  The terminal
classes are exactly the old terminal classes: an old nonterminal still
has a $Q$-parent, and an old terminal has none.  In particular the
finite root bound remains $4k$ for $k>0$, with the empty root at $k=0$.

\begin{lemma}[Projected child selection]
\label{lem:de4-child}
A first, last, next, or previous child query for $Q$, restricted to
children of size at most $n$, takes $O_k((m+1)^2)$ time and $O_k(m+1)$
working words on an $m$-vertex parent.
\end{lemma}
\begin{proof}
Try each original one-vertex inverse extension, retaining only
isolate-free candidates within the size bound.  There are $O(m+k+1)$
such trials.  In addition, try the one candidate
$H\mathbin{\dot\cup}(x\to y)$ if $m+2\le n$.  Test every candidate
$G$ by the complete-code equality $Q(G)\cong H$.

If a $Q$-child is connected to its parent by one old reduction, the
old complete inverse list contains a labelled realization.  If it is
connected by two, Lemma~\ref{lem:de4-two-step} says that it is precisely
the additional disjoint-path candidate.  It must still pass the parent
test: an older, longer pendant chain may cause a different source leaf
to be deleted.  There are no other projected inverse cases.

Each construction, canonization, projected-parent computation, and
code comparison costs $O_k(m+1)$.  Retain only the least accepted code
strictly above a supplied bound for a next query; other directions
use the corresponding extremum.  Equal codes cannot cause duplicates.
A constant number of candidates and complete codes suffice, giving
the asserted bounds without a child catalogue.
\end{proof}

The following lemma records Uno's established alternating-output
method~\cite[Section~2, Theorem~1]{Uno2003}, with explicit parent/child
query counts and accounting for the initial and final gaps. It applies
here only after every visited state has been made an output.

\begin{lemma}[Alternating traversal of an all-output forest]
\label{lem:e4-alternating-all-output}
Consider a finite rooted forest in which every visited node is an output.
Suppose that a parent, a first child, and a next child after a supplied
child key can be queried without retaining an ancestor stack. A depth-first
traversal which outputs even-depth nodes on entry and odd-depth nodes on
exit uses at most two parent queries and two child queries between
successive outputs. The same bound applies before the first output and
after the last output within a tree. Acquiring a new root is charged
separately. Depth is the depth in this forest, including when its edges
represent several steps of another forest.
\end{lemma}
\begin{proof}
Immediately after an even-depth entry output, query its first child.
If an odd-depth child exists, either its first child is an even-depth
entry output, or the odd child is a leaf and is output on exit.
If the initial query fails, ascend once to the odd-depth parent and
ask for the next child: either the returned even-depth node is output
on entry, or the odd parent is output on exit. A root with no child
instead finishes its tree. These cases use at most two child queries
and one parent query.

Immediately after an odd-depth exit output, ascend to its even-depth
parent and ask for the next child. If one exists, it is odd, and one
first-child query reaches either an even-depth entry output or that
odd node's exit output. If none exists, ascend once more and ask for
the next child there: either an even-depth child is output on entry,
or the odd-depth parent is output on exit. Reaching the root ends the
tree earlier. These cases use at most two queries of either kind.

A new root has depth zero and is output immediately on entry. Hence
initialization and exhaustion obey the stated bounds, apart from the
separately charged root enumeration and output materialization. Keep
the departing child's canonical key while querying its parent, and
toggle one parity bit on each forest edge. This requires only a
constant number of node states and keys; changes to temporary vertex
labels do not affect the next-child query.
\end{proof}

For the projected E4 forests, all retained roots supply an output at
the target size. A transition may inspect many rejected root candidates,
but the entire finite root scan costs
$2^{O(k\log(k+1))}$ times a polynomial in $k+1$; charge this upper bound
to any such transition, to initialization, and to exhaustion, including
an empty output class. Combining the lemma with the quadratic projected
child query and linear parent and materialization bounds gives the full
delay claim. The lemma would not apply to a traversal outputting only
target-level leaves while withholding its internal nodes.

\begin{theorem}[Quadratic full delay for exact size and excess]
\label{thm:de4-quadratic}
For fixed $k\ge0$, all isomorphism classes of $n$-vertex simple directed
graphs with loops and sinks allowed and $e_+=k$ can be listed with
$O_k(n^2)$ full delay and $O_k(n)$ working words for $n\ge1$.
A safe parameter factor remains $2^{O(k\log(k+1))}$.
The statement concerns unrestricted, possibly disconnected graphs.
\end{theorem}
\begin{proof}
Use the original streaming finite root search, discarding roots larger
than $n$.  On each root, traverse the $Q$-tree truncated at size $n$,
outputting a node on entry at even depth and on exit at odd depth.
Every visited node is output.  Lemma~\ref{lem:e4-alternating-all-output} therefore gives a constant
number of parent/child queries between
successive outputs, including first entry and final exit of a tree.
Each such query has the bounds of Lemmas~\ref{lem:de4-two-step}
and~\ref{lem:de4-child}.

Maintain one depth-parity bit and toggle it on every actual $Q$-edge.
The formula $|V(H)|-|V(\text{root})|\bmod2$ is \emph{not} correct:
the edge from the two-vertex directed path to the empty graph decreases
size by two but changes projected depth by one.  Keeping the parity
bit avoids recomputing the projected depth.  After ascent, the departed
child's complete code resumes sibling search on the canonical parent;
no ancestor stack or permanent label correspondence is needed.

At each core output form $\Phi_n(H)$, or its canonical representative,
in $O_k(n)$ time and words.  The padding bijection proves both completeness
and uniqueness.  Each retained root supplies at least its own padded
output, even if it has no child below the size cap.  Consequently no
prolongability hypothesis is needed in this traversal.  The entire
finite root scan costs $2^{O(k\log(k+1))}$, which also bounds any gap
between root blocks.  Initialization and exhaustion have the same
bound as ordinary gaps.  Constantly many codes, graphs, and temporary
buffers of size at most $n$, plus parameter-only root-search state,
give $O_k(n)$ words.  The empty target is handled separately.
\end{proof}

\begin{corollary}[Uniform degree upper bounds]
\label{cor:de4-degree-caps}
The same quadratic-delay and linear-word bounds hold if, in addition,
every vertex must have indegree at most $\Delta$ and outdegree at most
$D$, for specified nonnegative integer bounds $\Delta,D$.
\end{corollary}
\begin{proof}
All original reductions weakly decrease both degrees at every surviving
vertex, except suppression, which preserves them exactly.  Thus the
restricted class is closed under $P$ and $Q$.  Removing or adding
isolated sinks preserves both bounds, so the same padding bijection
holds.  Filter the finite roots and the $O(m)$ local extension trials
by these two bounds in $O(m)$ time per trial.  Every visited restricted
core itself gives an output, so no extension-existence argument is
needed, including for zero degree bounds.  The query and full-delay
analysis is unchanged.
\end{proof}

\paragraph{What is inherited and what changes.}
Canonical normalization, transport of inverse extensions through an
isomorphism, extremal-code duplicate suppression, and alternating
reverse search are standard ingredients.  The new work in this
derivation is the isolated-sink padding bijection together with the
complete two-step projection lemma; these replace the original
exact-size leaf traversal.  This is a mathematical improvement of the
examined construction, not a claim of historical priority over all
graph generators.  It does not give the same bound for connected
graphs: padding with isolated vertices destroys their connectedness.

\subsection{Loopless graphs and cap-preserving connected prolongation}
\label{sec:de4-loopless}

The original reductions preserve both indegree and outdegree upper
bounds.  They do not preserve looplessness: suppressing a directed
two-cycle creates a loop.  Simply forbidding this suppression is
insufficient for unrestricted generation, because an arbitrary disjoint
union of directed two-cycles would become an unbounded family of
zero-excess roots.  We instead forbid suppressions with equal surviving
endpoints, and add deletion of an isolated directed two-cycle as a
two-vertex reduction.  In connected generation a whole two-cycle is
terminal, rather than being deleted.  The other rules are unchanged.

In the ordinary parent, the new component rule occupies the position
of isolated-loop deletion: after isolated-sink and longest-source-leaf
deletion, and before the remaining sink and suppression rules.  Among
several isolated two-cycles, choose the least unordered vertex pair in
the canonical representative.  The longest-ordinary-chain parent
introduced below explicitly promotes suppression ahead of the remaining
component rules, including this one.  Deleting an isolated two-cycle
creates no isolated sink elsewhere, so the two-step projection argument
is unchanged.

\begin{lemma}[A sharp loopless kernel bound]
\label{lem:de4-loopless-kernel}
An unrestricted loopless graph irreducible under these modified rules
has at most $5k$ vertices, where $k=e_+(G)$.  For connected generation
the additional zero-excess terminal graphs are the singleton sink and
the directed two-cycle.  For $k>0$ the same $5k$ bound applies.
For every $k\ge1$ the unrestricted bound is attained.
\end{lemma}
\begin{proof}
As before, let $B$ be the branch vertices, $b=|B|$, let $S$ be the
sinks, $s=|S|$, let $Z$ be the indegree-zero vertices, $z=|Z|$, and put
\[
 H=\{v:d^-(v)\ge2\},\qquad
 I=\sum_{v\in H}(d^-(v)-1).
\]
Irreducibility gives $Z\subseteq B$, and degree summation gives
$I-z=k-s$.  Also $b\le k$ and $|H|\le I$.

Every remaining vertex lies in
$D=V\setminus(B\cup H\cup S)$ and has indegree and outdegree one.
Write its incident path as $p\to v\to w$.  Its suppression is blocked
either by $p\ne w$ and an existing $p\to w$ (type $D_1$), or by
$p=w$ (type $D_2$).  There is no other reason for this ordinary vertex
to remain.  Type $D_1$ forces $p\in B$ and $w\in H$.

For $w\in H$ let $t_w$ count type-$D_1$ vertices whose target is $w$,
and let $c_w$ count type-$D_2$ vertices mutually adjacent to $w$.
If $t_w>0$, $w$ receives the $t_w+c_w$ distinct ordinary incoming arcs
and at least one further incoming arc from a branch predecessor.
Thus $t_w+c_w\le d^-(w)-1$.  If $t_w=0$ and $c_w<d^-(w)$, the same
inequality holds.  The only remaining case is $t_w=0$ and
$c_w=d^-(w)$.  Here $w$ sends an arc to each of these $c_w\ge2$
mutual neighbours, so $w\in B\cap H$.  Allowing one unit of slack
at such a vertex gives
\[
 \sum_{w\in H}(t_w+c_w)\le I+|B\cap H|.
\]
A type-$D_2$ target outside $H$ has indegree one.  If it also had
outdegree one, it and its neighbour would form an isolated directed
two-cycle, contrary to irreducibility.  It therefore belongs to
$B\setminus(Z\cup H)$.  Its indegree permits only one such mutual
neighbour.  Consequently
\[
 |D|\le I+|B\cap H|+b-z-|B\cap H|
      =I+b-z=k-s+b.
\]
Even allowing overlap among $B,H,S$ in the upper bound, we obtain
\[
 |V|\le b+|H|+s+|D|
       \le 2I+2b+s-z
       =2k+2b+z-s\le5k.
\]
The connected zero-excess exceptions follow directly: a nontrivial
tree reduces to a singleton sink, and a directed cycle reduces to a
two-cycle, while the ordinary argument applies to every other
nonterminal graph.

For sharpness at $k=1$, take vertices $p,u,a,b,v$ and arcs
\[
 p\to u,\quad p\to a,\quad u\to a,\quad
 a\to b,\quad b\to v,\quad v\to b.
\]
The vertex $u$ has a transitive collision, $v$ lies on a forbidden
two-cycle suppression, and $a,b$ have indegree two.  There is no
applicable reduction.  Disjoint unions of $k$ copies give equality.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.48\textwidth}\centering
\begin{tikzpicture}[scale=.8,>=Stealth,every node/.style={circle,draw,inner sep=2pt}]
\node (p) at (0,0) {$p$}; \node (u) at (1,1) {$u$};
\node (a) at (2,0) {$a$}; \node (b) at (3,0) {$b$};
\node (v) at (4,0) {$v$};
\draw[->] (p)--(u); \draw[->] (p)--(a); \draw[->] (u)--(a);
\draw[->] (a)--(b); \draw[->] (b) to[bend left=23] (v);
\draw[->] (v) to[bend left=23] (b);
\end{tikzpicture}\\[1mm]
Transitive collision and a two-cycle
\end{minipage}\hfill
\begin{minipage}[t]{.48\textwidth}\centering
\begin{tikzpicture}[scale=.8,>=Stealth,every node/.style={circle,draw,inner sep=2pt}]
\node (p) at (0,0) {$p$}; \node (a) at (1.3,1) {$a$};
\node (u) at (2.8,1) {$u$}; \node (b) at (1.3,-1) {$b$};
\node (v) at (2.8,-1) {$v$};
\draw[->] (p)--(a); \draw[->] (p)--(b);
\draw[->] (a) to[bend left=23] (u);
\draw[->] (u) to[bend left=23] (a);
\draw[->] (b) to[bend left=23] (v);
\draw[->] (v) to[bend left=23] (b);
\end{tikzpicture}\\[1mm]
Two two-cycles fed by one source
\end{minipage}
\caption{The two five-vertex terminal gadgets at $k=1$. Both have six
arcs. The degree pairs $(d^-,d^+)$ are $(0,2)$ at $p$, $(2,1)$ at
$a,b$, and $(1,1)$ at $u,v$. Suppression at an ordinary vertex is
blocked by a duplicate arc or by the prohibition on creating a loop.}
\label{fig:five-k-gadgets}
\end{figure}

\begin{proposition}[Equality cases for the loopless kernel]
\label{prop:de4-loopless-equality}
For $k\ge1$, a loopless irreducible graph with $5k$ vertices and
excess $k$ is a disjoint union of $k$ five-vertex components of the
following two types:
\begin{enumerate}
\item the transitive triangle feeding a two-cycle displayed in the
      sharpness proof;
\item a branch source pointing to two separate two-cycles:
      $p\to a$, $p\to b$, $a\to u$, $u\to a$, $b\to v$, $v\to b$.
\end{enumerate}
Consequently there are exactly $k+1$ unrestricted equality classes.
A connected equality case exists only for $k=1$, when there are two.
\end{proposition}
\begin{proof}
Equality in the kernel inequalities forces $b=z=k$, $s=0$,
$|H|=I=2k$, and $|D|=2k$.  Thus every branch vertex is a source
of outdegree two, every vertex of $H$ has indegree two and outdegree
one, and all other vertices have degree pair $(1,1)$.
There is no type-$D_2$ target outside $H$, since such a target would
be a branch vertex of positive indegree.

At a vertex $w\in H$, outdegree one implies $c_w\le1$.
The inequality $t_w+c_w\le1$ is an equality at every one of the
$2k$ vertices of $H$, because their sum counts all $2k$ ordinary
vertices.  Hence each $H$-vertex has exactly one of two forms.
Either $t_w=1,c_w=0$, and its two incoming arcs are from one
transitive-collision vertex and its branch predecessor; or
$t_w=0,c_w=1$, and it is paired with an ordinary vertex in a two-cycle,
with exactly one further incoming arc available.

A branch vertex having an outgoing neighbour of type $D_1$ must
use its other outgoing arc for that neighbour's target in $H$.
Those two arcs fill the target's indegree, so different branch
vertices cannot share it.  The target's one outgoing arc must go
to a two-cycle vertex of $H$: branch vertices have indegree zero,
ordinary vertices already have their unique predecessors, and all
transitive-collision targets have both incoming arcs filled.
This gives exactly the first five-vertex component.

A branch vertex with no outgoing neighbour of type $D_1$ must point
to two distinct two-cycle vertices of $H$.  The same filled-indegree
argument excludes every other target type.  These arcs fill the
remaining incoming slot of each two-cycle vertex, giving exactly
the second five-vertex component.  All vertices in either component
have their incident arcs accounted for, so no additional connections
between the components are possible.  There is one branch vertex
per component.  Choosing how many of the $k$ components have the
first type gives the $k+1$ classes; the two component types are
distinguished intrinsically by the transitive triangle.
\end{proof}

The inverse list gains only the operation of adding a separate directed
two-cycle.  It still contains $O(m+k+1)$ trials.  The two-step isolate
projection remains valid: the extra reduction removes a whole component
and cannot create an isolated sink.  Filtering the local trials by
looplessness and degree caps preserves the query bounds.

\begin{corollary}[Loopless exact-size listing]
\label{cor:de4-loopless-quadratic}
Theorem~\ref{thm:de4-quadratic} and
Corollary~\ref{cor:de4-degree-caps} also hold for loopless simple
directed graphs.  The finite root search uses the bound $5k$ and
still has parameter cost $2^{O(k\log(k+1))}$.
\end{corollary}
\begin{proof}
Use the modified reductions, their projected isolate-free parent,
and the additional isolated-two-cycle inverse.  A projected parent
still lowers size by one or two.  Every truncated search node is an
output after isolated-sink padding.  Thus the alternating traversal
and the maintained projected-depth parity apply without any extension
existence assumption.  At most $6k$ arcs occur in a $5k$-vertex root,
so enumerating its possible labelled sparse arc sets has the stated
parameter bound.  All reductions preserve the degree caps.
\end{proof}

\subsubsection{A different priority repairs connected extension under caps}

For connected graphs isolated-sink padding is unavailable.  We retain
the exact-size traversal, but can make its prolongability lemma work
simultaneously with upper bounds on both directed degrees and with
optional looplessness.

An \emph{ordinary chain} is a maximal path of vertices having indegree
and outdegree one, with its nonordinary endpoints omitted.  The two
endpoints may be the same exceptional vertex.  If all vertices of a
component are ordinary, regard the whole directed cycle as one cyclic
chain.  Distinct chains have disjoint ordinary vertices and all chains
can be found in linear time by starting after nonordinary vertices,
then scanning the remaining pure cycles.

Modify the parent priority as follows.  Keep isolated-sink deletion
first, and the longest ordinary source-leaf chain next.  After these,
choose a suppressible ordinary vertex lying on a longest ordinary
chain among chains containing a permitted suppression.  Break ties
by the labels of the canonical representative.  Only then use the
remaining isolated-component and sink rules.  This changes choices,
not applicability, so the preceding kernel bounds remain valid.

\begin{lemma}[Connected cap-preserving prolongation]
\label{lem:de4-capped-prolongation}
Assume $\Delta,D\ge1$.  Every nonempty weakly connected graph in the
modified parent forest, with indegree at most $\Delta$ and outdegree
at most $D$, has a connected child satisfying both caps and the same
loop convention.  Its size increases by exactly one and its excess
is unchanged.
\end{lemma}
\begin{proof}
If an ordinary source leaf exists, prepend a new leaf to a longest
pendant chain, as in the original prolongability proof.  The old
source's indegree changes from zero to one; every other old degree is
unchanged.  The resulting chain is the unique longest source-leaf
chain, and the prioritized parent deletes the new leaf.

Suppose no ordinary source leaf exists.  If there is an arc, subdivide
an arc of a longest ordinary chain, allowing even a chain whose single
vertex currently has a blocked suppression.  If there is no ordinary
chain, subdivide any arc.  Degrees of old vertices are unchanged and
the new vertex has indegree and outdegree one.  No ordinary source
leaf is created.  A former longest chain of length $L$ is now the
unique longest chain of length $L+1$, with all other chain lengths
unchanged.  If no chain existed, the new chain of length one is unique.

Every vertex on a noncyclic chain of length at least two can be
suppressed: an internal ordinary vertex cannot be the target of an
additional shortcut arc, and the surviving endpoints of such a
suppression are distinct.  The analogous statement holds for a pure
cycle of length at least three; a two-cycle is also suppressible when
loops are allowed.  A newly created one-vertex chain obtained by
subdividing an existing arc is suppressible because that original
arc has been removed.  In the loopless case its endpoints were distinct.
Thus the new longest chain contains permitted suppressions.

Contracting any one of its ordinary vertices simply shortens the
same unmarked path or cycle by one and yields a graph isomorphic to
the original.  Therefore the parent's tie-breaking within this chain
does not matter: its chosen suppression returns the original class.
This also handles subdividing a singleton loop when loops are allowed,
or a terminal directed two-cycle when loops are forbidden.

The only connected graph with no arc is the singleton sink.  Adding
an ordinary source leaf gives its child directly.  Every construction
preserves weak connectedness and exact excess and satisfies both
positive degree caps.
\end{proof}

\begin{corollary}[Connected exact excess with degree caps and loop convention]
\label{cor:de4-connected-caps}
For fixed $k$, exact-$n$, exact-$e_+=k$, weakly connected simple directed
graphs can be generated with $O_k(n^3)$ full delay and $O_k(n)$ words
under simultaneous uniform upper bounds on indegree and outdegree,
with loops either allowed or forbidden.  The parameter factor may
again be $2^{O(k\log(k+1))}$.
\end{corollary}
\begin{proof}
The modified parent preserves all requirements.  Its finite roots
obey the $4k$ or $5k$ bound, with the stated zero-excess terminals.
For positive caps, Lemma~\ref{lem:de4-capped-prolongation} guarantees
that every smaller visited node reaches the target size.  The
complete filtered inverse list has $O(n)$ candidates, a child query
costs $O_k(n^2)$, and the original stackless exact-size traversal has
at most $O(n)$ queries per gap.  If either cap is zero, the only
nonempty connected admissible graph is the singleton sink; handle
this directly, including empty target classes.  This covers the
otherwise invalid use of a prolongation lemma at a zero cap.
\end{proof}

\paragraph{Scope of the improvements.}
The quadratic improvement so far is proved for possibly disconnected
graphs, including degree caps and the loopless case.  The intermediate
connected construction with simultaneous degree caps retains cubic
delay.  The next section improves the connected case without an
indegree cap; Theorem~\ref{thm:de4-both-caps-quadratic} subsequently
extends that improvement to both caps.
Exact degree sequences, an exact number of components, and minimum
degree bounds are not covered: the padding bijection and reduction
closure need not preserve them.

\subsection{Quadratic connected delay by contracting preferred extension rays}
\label{sec:de4-connected-rays}

There is no connected analogue of adding isolated sinks.  There is,
however, a canonical extension that is always undone by the original
parent.  Contracting chains of this preferred extension again makes
every search node an output.  The central issue is to find children
of the contracted tree without scanning a quadratic number of raw
extensions.  A classification of children beyond the first two
extension steps supplies the required bound.

Use either the original connected parent when loops are allowed, or
the connected loopless parent above.  Both prioritize a source leaf
on a longest pendant chain and have a linear parameterized-time
canonical parent operation.  Normalize $H$ before defining $E(H)$.
If $H$ has an ordinary source leaf, prepend one new leaf to the
smallest-labelled leaf on a longest pendant chain.  Otherwise add a
new source pointing to vertex $0$ of the canonical representative.
Normalize the resulting graph.  The new source chain is uniquely
longest in the first case and the only source chain in the second.
Therefore
\[
                         P(E(H))=H
\]
on isomorphism classes.  This identity is independent of temporary
vertex labels.  The extension preserves excess, connectedness,
looplessness when required, and every positive outdegree upper bound.
It need not preserve an indegree upper bound.

Call a graph $G$ a \emph{base} if $P(G)$ is undefined or
$G\ne E(P(G))$.  The preferred edges $H\to E(H)$ partition the
parent forest into disjoint infinite rays.  They cannot merge, because
the displayed identity makes $E$ injective on isomorphism classes.
Repeated preferred-parent stripping reaches a unique base, denoted
$\operatorname{Base}(G)$.  For a fixed target $n$,
\[
 B\longmapsto E^{\,n-|V(B)|}(B),\qquad |V(B)|\le n,
\]
is consequently a bijection from the admissible bases to the
connected $n$-vertex classes.  Define the parent of a nonterminal
base by $Q(G)=\operatorname{Base}(P(G))$.  It decreases size and has
exactly the original terminal roots.

\begin{lemma}[Batched preferred-parent stripping]
\label{lem:de4-ray-base}
The maps $\operatorname{Base}(G)$ and $Q(G)$ can be computed in
$O_k(|V(G)|)$ time and words.
\end{lemma}
\begin{proof}
List all pendant source chains in linear total time.  Every $E$-image
has a unique longest source chain.  Thus a graph with no such chain,
or with a tie for the maximum length, is already a base.

Otherwise let $L$ be its unique maximum length and $S$ the second
largest length, with $S=0$ if there is only one source chain.  Whenever
$L\ge S+2$, the parent deletes the tip of this unique chain.  Its
remaining length $L-1>S$ is still uniquely largest, so $E$ restores
the original graph.  All these preferred parent edges can be
contracted at once: delete a prefix of the chain until its length
is $\max(S+1,1)$, then canonize once.

For the remaining graph $G'$, perform one test of
$G'=E(P(G'))$.  If it fails, $G'$ is a base.  If it succeeds, $P(G')$
is already a base.  Indeed, if $S\ge1$ the deletion shortens a chain
of length $S+1\ge2$ to $S$, producing a tie for longest.  If $S=0$,
the graph has just one source chain, of length one.  Its deletion
creates no ordinary source leaf: its successor was not a $(1,1)$
vertex, and if that successor has outdegree one then its old indegree
was at least two, so its new indegree is still positive.  All other
vertices keep their indegrees.  The parent is therefore source-free.

The batched deletion, degree scans, and constant number of canonical
tests all have linear parameterized cost.  Composing this map with
one ordinary parent computes $Q$ with the same bounds.
\end{proof}

\begin{lemma}[The only late nonpreferred child]
\label{lem:de4-late-ray-child}
Let $H$ have a unique longest pendant source chain
\[
 v_0\to v_1\to\cdots\to v_{L-1}\to w,
\]
where $L\ge S+2$ and every other source chain has length at most $S$.
Every original-parent child of $H$ is isomorphic either to $E(H)$ or
to the single fork candidate $H+(x\to v_1)$.  The latter candidate
still has to pass the canonical parent test.
\end{lemma}
\begin{proof}
Here $L\ge2$.  The complete connected inverse list has three types.

First add a new ordinary source $x\to u$.  If $u=v_0$, this is the
preferred extension.  If $u=v_j$ with $1\le j<L$, the old source
chain now stops after $j$ vertices and the new source chain has
length one.  For $j>1$, any selected longest source chain has length
at least two.  Its tip deletion cannot change its far endpoint;
all source chains in the parent have length less than $L$.  That
parent is not isomorphic to $H$.  For $j=1$ we have precisely the
listed fork.  This is the important exception: deleting a length-one
fork arm can join the surviving arm onto the long suffix.

If $u$ is outside the displayed chain, its length $L$ is unchanged.
The new source chain has length at most $S+1$ if it extends another
source chain, and otherwise has length one.  An extra incoming arc
to a non-source ordinary vertex cuts its old chain rather than
extending it.  Thus the old length-$L$ chain remains uniquely longest.
Its mandatory tip deletion shortens it to $L-1$ without changing its
endpoint.  Every other source chain has length at most
$S+1\le L-1$, so the parent again cannot be $H$.  This includes
attaching the new source to $w$.

Second, extend an existing sink $u$ by $u\to x$, where $x$ is a new
sink.  If $u$ ends the displayed chain and has indegree one, that
chain together with $u$ is the whole connected graph, a directed
path.  Extending either end gives the class $E(H)$.  Extending any
other indegree-one sink increases another source-chain length by at
most one, or affects no source chain.  An indegree-at-least-two sink
remains nonordinary.  In all other cases the old chain is still
uniquely longest and its deletion leaves maximum source-chain length
less than $L$.

Third, subdivide an existing arc.  All old indegrees and outdegrees
are unchanged.  If the arc lies on the displayed source chain,
including its final arc into $w$, this inserts one indistinguishable
ordinary vertex and gives the class $E(H)$.  Otherwise it increases
another source-chain length by at most one, or affects none.  The
unique maximum is again selected and shortened, excluding $H$ as
parent.  These arguments use the maximum source-chain length as an
isomorphism invariant, so they do not assume that normalization keeps
any labels fixed.  The three cases exhaust the inverse list.
\end{proof}

For example, a loop with a long incoming chain has no second source
chain.  At every late extension level the fork at the second chain
vertex is a possible nonpreferred child.  Thus one cannot simply
skip all late levels; the lemma reduces each such level to one
candidate, not to zero candidates.

\begin{lemma}[Acceptance of the late fork]
\label{lem:de4-late-fork-acceptance}
Under the hypotheses of Lemma~\ref{lem:de4-late-ray-child}, let $S$
now denote the \emph{actual} maximum length of the other source chains,
with $S=0$ if there are none, and put $G=H+(x\to v_1)$.
If $S\ge2$, no longest-source-leaf choice returns $H$.
If $S=0$, every such choice returns $H$.
If $S=1$, deleting $x$ or $v_0$ returns $H$, while deleting another
tied source may or may not do so.  Thus some longest-source choice
returns $H$ exactly when $S\le1$; for a fixed canonical parent the
$S=1$ case still requires its parent test.

With positive degree caps, this classification applies only to
admissible candidates.  Provided $H$ satisfies the caps, the fork is
degree-admissible exactly when the indegree cap satisfies $\Delta\ge2$.
It preserves every positive outdegree cap and either loop convention.
\end{lemma}
\begin{proof}
The new arc raises the indegree of $v_1$ from one to two.  Hence the
chains starting at $v_0$ and $x$ both have length one.  All other source
chains are unchanged: they cannot pass through $v_1$, whose original
unique predecessor lies on the displayed chain.

When $S\ge2$, deleting a selected length-$S$ chain's tip shortens it
to $S-1$ without changing its far endpoint.  Every surviving source
chain therefore has length at most $S<L$, excluding isomorphism to
$H$.  When $S=0$, the only ordinary source leaves are $x$ and $v_0$,
and either deletion returns $H$, literally or after renaming the surviving arm.
Those same choices are tied for longest when $S=1$.  Deleting another
length-one source can turn its successor into an ordinary vertex and
join previously separate path segments, so its outcome cannot be
excluded using source-chain lengths alone.  Finally, only $v_1$ changes
its old degree, and the new vertex has degrees $(0,1)$, proving the
cap statement.
\end{proof}

\paragraph{A tie need not change the parent class.}
Write $H(L,S)$ for a looped root with incoming paths of lengths
$L\ge S\ge0$, where a zero-length path is absent.  The accepting
choices among longest source leaves number $2/2$ for $H(3,0)$,
$2/3$ for $H(3,1)$, and $0/1$ for
each of $H(4,2)$ and $H(5,2)$.  These examples do not imply that $S=1$
always makes the outcome depend on the tie choice.  For a counterexample
to that inference, let a looped root $r$ receive
\[
 a_0\to a_1\to a_2\to r,
 \qquad b_0\to z,\quad c_0\to z,\quad z\to t\to r.
\]
Its source-chain lengths are $3,1,1$, satisfying the late-child
hypotheses.  Adding $x\to a_1$ creates two identical Y-shaped branches
at $r$.  Deleting any of their four source leaves gives the original
graph up to isomorphism.  The existing parent canonizer and its tie rule
remain fixed throughout; changing them can change the E4 search forest
and generation order, not its output set or bounds.  This does not
alter the separately prescribed E6 numerical index.  The classification
permits immediate rejection for $S\ge2$, but by itself gives no
linear-delay improvement.

\begin{lemma}[Quadratic child queries in the base forest]
\label{lem:de4-ray-child-query}
First, next, last and previous child queries for $Q$, truncated at
target size $n$, take $O_k(n^2)$ time and $O_k(n)$ words.
\end{lemma}
\begin{proof}
For a base $B$ write $H_t=E^t(B)$.  A $Q$-child $G$ satisfies
$P(G)=H_t$ for one $t$ and is not $E(H_t)$.  Conversely every such
nonpreferred original child is a base and a $Q$-child of $B$.
Only levels with $|V(H_t)|+1\le n$ need to be considered.

At $t=0,1$ scan the complete $O(n+k)$ inverse list.  From $t=2$
onward, the selected source chain is uniquely longest by at least
two: two insertions suffice whether $B$ originally had source leaves
or none.  Lemma~\ref{lem:de4-late-ray-child} therefore leaves only
one fork candidate at each of these at most $n$ later levels.
Test $P(G)=H_t$ and reject $G=E(H_t)$.

Order macrochildren by their size followed by their complete canonical
code.  Retain only the accepted extremum beyond the supplied bound;
duplicate raw realizations need no stored catalogue.  The first two
levels cost $O_k(n^2)$.  Each subsequent level has a constant number
of $O_k(n)$ operations, including constructing and canonizing
$H_{t+1}$, so all subsequent levels also cost $O_k(n^2)$.
Only constantly many graphs and codes are retained.
\end{proof}

\begin{theorem}[Quadratic full delay for connected exact excess]
\label{thm:de4-connected-quadratic}
For fixed $k\ge0$, connected $n$-vertex simple directed graphs with
exact branching excess $k$ can be listed with $O_k(n^2)$ full delay
and $O_k(n)$ working words.  Loops may be allowed or forbidden, and
an optional uniform outdegree upper bound may be imposed.  The word
model is $\Theta(\log(n+2))$ bits per word, with parameter-sized
colour masks charged as multiword values.  A safe parameter factor
is $2^{O(k\log(k+1))}$, including the finite root search.
\end{theorem}
\begin{proof}
Traverse the base forest truncated at size $n$, outputting on entry
at even depth and on exit at odd depth.  Maintain its depth-parity
bit: neither graph size nor the old parent depth gives this parity
when preferred edges have been contracted.  Each advance makes at
most two child queries and two parent queries.  All visited base
nodes are outputs, so Lemmas~\ref{lem:de4-ray-base} and
\ref{lem:de4-ray-child-query} give quadratic full delay without
an ancestor stack.

To produce the corresponding $n$-vertex output, choose the same first
attachment site as $E$ on the canonical base and prepend all required
vertices in one path, then canonize once.  After the first insertion
the unique longest chain forces every subsequent preferred extension,
so this $O_k(n)$ construction is isomorphic to the literal repeated
extension.  The preferred-ray bijection proves completeness and
uniqueness.  The base and the temporary full output, together with
constant query buffers, use $O_k(n)$ words.

Use the original finite root scan when loops are allowed, or the
$5k$ loopless root scan and its zero-excess terminals.  Every retained
root itself gives a padded output.  Root transitions, initialization,
and exhaustion cost at most the full parameter-only scan plus a
quadratic query bound, hence satisfy the stated full delay.

The loopless parent preserves the same source-leaf priority and has
the same three connected inverse types, so all ray lemmas apply
unchanged.  The extension also preserves any outdegree cap $D\ge1$;
filter roots and trial extensions by that cap.  If $D=0$, the only
nonempty connected graph is the singleton sink, which is handled
directly.  No indegree-cap statement follows from this construction:
the source-free attachment site may already have its maximum permitted
indegree.  The separately modified preferred extension in
Section~\ref{sec:de4-capped-rays} addresses this obstruction.
\end{proof}

\subsection{Two kinds of preferred rays for simultaneous degree caps}
\label{sec:de4-capped-rays}

The source-ray construction can be completed for indegree caps, but
the preferred extension must change when no vertex has spare incoming
capacity.  Fix caps $\Delta,D\ge1$, and use the longest-ordinary-chain
parent of Section~\ref{sec:de4-loopless}.  All graphs considered below
are connected and satisfy both caps.  Canonical normalization precedes
every selection.

There are two cases for the preferred extension $E$.
\begin{enumerate}
\item If $\Delta=1$ and every vertex has indegree one, choose a longest
      ordinary chain and subdivide an arc on it.  If no ordinary chain
      exists, subdivide the first arc.  Ties between chains and arcs are
      resolved by the canonical representative.
\item In all other cases, extend a longest pendant source chain if
      one exists.  If none exists but some vertex has indegree below
      $\Delta$, add a new source pointing to the first such vertex.
      If every indegree equals $\Delta$, subdivide the first arc instead.
\end{enumerate}
Call the first case the \emph{ordinary-chain case} and the second the
\emph{source-chain case}.  These names specify which length statistic
controls the preferred ray; they do not change the graph class.

\begin{lemma}[The capped preferred extension]
\label{lem:de4-capped-preferred}
The extension $E$ preserves exact excess, connectedness, both positive
degree caps, and the chosen loop convention.  It satisfies $P(E(H))=H$.
For $\Delta=1$, the ordinary-chain and source-chain cases are each
closed under the parent operation.
\end{lemma}
\begin{proof}
Subdivision preserves every old degree and gives the new vertex
indegree and outdegree one.  Prepending to an ordinary source changes
its indegree from zero to one.  The remaining source attachment uses
a vertex whose incoming capacity is explicitly checked.  These
operations preserve connectedness and excess and create no loop.

The source-chain choices are undone by the prioritized longest-source
deletion, exactly as before.  In the ordinary-chain case the selected
chain becomes uniquely longest.  A new one-vertex chain obtained by
subdividing an arc is suppressible, and a longer chain is suppressible
by the argument of Lemma~\ref{lem:de4-capped-prolongation}.  Its chosen
contraction returns $H$ up to isomorphism.

In the final source-chain subcase, every old indegree equals
$\Delta\ge2$.  In particular there is no old ordinary vertex.
Subdivision creates the only ordinary chain, of length one, and the
parent contracts it.  It also creates a vertex of indegree one with
spare incoming capacity.  Thus this preliminary subdivision cannot
be repeated at the next extension: the next step attaches a source.
For reference, saturation implies
\[
 k=|E|-|V|+s=(\Delta-1)|V|+s\ge |V|,
\]
so the completely saturated subcase is also parameter-bounded, though
no catalogue of such exceptions is needed by the algorithm.

When $\Delta=1$, write $z$ for the number of indegree-zero vertices.
Then $|E|=|V|-z$, while weak connectedness gives $|E|\ge|V|-1$.
Hence $z\in\{0,1\}$.  If $z=0$ every indegree is one; no source-leaf
reduction is possible, and all remaining connected reductions preserve
the indegrees of surviving vertices.  The ordinary-chain case is
therefore parent-closed.  If $z=1$, equality $|E|=|V|-1$ implies an
underlying tree with arcs directed away from its unique indegree-zero
root.  The reductions preserve this property.  Its source-free
attachment uses that unique root and stays in the source-chain case.
\end{proof}

Define bases and the contracted parent $Q=\operatorname{Base}\circ P$
using this new $E$.  The identity $P\circ E=\mathrm{id}$ gives the
same disjoint-ray decomposition and target-size padding bijection.
We record the two additional algorithmic details rather than assuming
that the preceding source-only proof applies unchanged.

\begin{lemma}[Linear base selection with caps]
\label{lem:de4-capped-base}
The capped base map is computable in $O_k(n)$ time and words.
\end{lemma}
\begin{proof}
In the source-chain case, perform the same batched removal of a
unique longest source chain until its length is at most one larger
than the second maximum.  A graph with a tie is a base, since a
source-bearing $E$-image has a unique maximum.  After the batch, at
most two additional preferred-parent edges remain.  The first may
remove the sole length-one source and reach a source-free graph.
The second may undo the preliminary subdivision of a fully saturated
graph.  No third such edge is possible: a source-free $E$-image can
arise only from that subdivision, its parent is fully saturated,
and a fully saturated graph is itself not an $E$-image.  Source
attachment creates an indegree-zero vertex and subdivision creates
a vertex of indegree one, both incompatible with full saturation at
$\Delta\ge2$.  A constant number of full equality tests therefore
finishes the base selection.

In the ordinary-chain case, list the maximal ordinary chains.
A graph with none, or with a tie for longest, is a base, since every
$E$-image has a unique longest ordinary chain.  If the whole graph
is a directed cycle, return the singleton loop when loops are allowed,
or the directed two-cycle when they are forbidden.  These are the
minimum admissible cycles on that ray.

Otherwise let $L$ be the unique longest ordinary-chain length and
$S$ the second maximum, or zero.  When $L\ge S+2$, this chain is
suppressible and the parent contracts it; the remaining unique
maximum is restored by $E$.  Contract a prefix of the chain in one
batch until its length is $\max(S+1,1)$.  This is a path contraction,
not deletion without reconnection: reconnect the predecessor of its
first vertex to the first retained vertex.  No parallel arc is
created, because that retained ordinary vertex previously had only
one incoming arc.  The batch takes linear time.

One equality test now suffices.  If $S\ge1$, a successful final
preferred contraction creates a tie for maximum.  If $S=0$ and the
sole remaining ordinary vertex is suppressible, its removal leaves
no ordinary chain, hence a base.  If it is the forbidden ordinary
vertex of a two-cycle through a branch vertex, it is not suppressible;
no other chain can be contracted.  No sink rule can apply in that
case either, because an eligible sink predecessor would itself be
an ordinary vertex on an unblocked chain ending at that sink.
The graph is then terminal.  The pure-cycle exception was already
handled separately.  All scans, contractions, normalizations and
equality tests have total $O_k(n)$ cost.
\end{proof}

\paragraph{Two additional steps can be necessary.}
Let $G_0$ be the complete two-vertex digraph with loops:
\[
 0\to0,\quad0\to1,\quad1\to0,\quad1\to1,
 \qquad e_+(G_0)=2,\quad\Delta=D=2.
\]
Every indegree is saturated.  Its first canonical arc is $0\to0$,
which the first extension subdivides into $0\to z\to0$.  Now $z$
is the unique vertex with spare incoming capacity.  The next two
extensions add $x\to z$ and then $y\to x$.  Write $G_i=E^i(G_0)$.
The unique source chain of $G_3$ has length two, so the batch first
deletes $y$ and gives $G_2$.  One additional preferred-parent step
deletes $x$ and gives the source-free $G_1$; a second suppresses $z$
and gives $G_0$.  Thus exactly two extra steps are needed after the
batch.  Every graph in this trace satisfies both caps and has excess
two.  Full saturation makes $G_0$ a base: an $E$-image has a new vertex
of indegree zero or one, whereas all indegrees of $G_0$ are two.

\begin{lemma}[Late children in the cap-one ordinary-chain case]
\label{lem:de4-cap-one-late}
Suppose every indegree is one and there is a unique longest ordinary
chain of length $L\ge S+2$, where $S$ is the maximum other ordinary-chain
length.  Assume that this chain admits suppression, as it does after
two preferred extensions.  Every admissible original-parent child
is isomorphic to $E(H)$.
\end{lemma}
\begin{proof}
An added source would violate the indegree cap.  The remaining
connected inverse types are arc subdivision and extension of a sink.
Subdivision on the unique longest chain, including either boundary
arc, merely lengthens this unmarked path and gives $E(H)$.
Subdivision elsewhere lengthens another chain by at most one or
creates a chain of length one.  The old chain remains uniquely
longest; its mandatory contraction leaves maximum ordinary-chain
length below $L$, so the parent cannot be isomorphic to $H$.

Every sink has indegree one.  Extending it turns that old sink into
an ordinary vertex at the end of its incoming chain and creates a
new sink.  If this lengthens the unique longest chain, the result is
again isomorphic to subdivision on that chain.  Otherwise the same
maximum-length argument excludes it.  Contraction preserves the
degrees of all surviving endpoints, so it cannot join other chains
or change the exceptional vertices.  These are all admissible inverse
operations.
\end{proof}

\begin{lemma}[Quadratic capped macrochild queries]
\label{lem:de4-capped-child}
The capped contracted parent has first, next, last and previous child
queries in $O_k(n^2)$ time and $O_k(n)$ words at target size $n$.
\end{lemma}
\begin{proof}
First justify using the earlier late-child lemma with this different
parent.  The parents use the same canonizer and longest-source-chain
rule and differ only after the source-leaf priority.  Every candidate
in the connected inverse list of Lemma~\ref{lem:de4-late-ray-child}
still has an ordinary source leaf: source attachment supplies the new
leaf $x$; sink extension preserves the displayed leaf $v_0$; and arc
subdivision also preserves its indegree zero and outdegree one,
including when the subdivided arc leaves $v_0$.  Thus the later
ordinary-chain, component and sink priorities are never reached.
Both parents make the same choice on every candidate, and the complete
inverse list is unchanged apart from degree-cap filtering.  This
argument allows ties: a trial that attaches a source inside the long
chain can have several shorter chains tied for longest.

In the source-chain case with $\Delta\ge2$, at most one preliminary
subdivision can precede source attachment.  After three preferred
extensions the unique longest source chain therefore leads every
other source chain by at least two.  Scan the complete inverse list
at levels $t=0,1,2$ and only the fork candidate at later levels,
using Lemma~\ref{lem:de4-late-ray-child}.  Filter every trial by both
caps.  The three initial levels cost $O_k(n^2)$, and at most $n$
later levels each cost $O_k(n)$.

For $\Delta=1$ in the source-chain case, two extensions suffice,
but the late fork itself violates the indegree cap: its target
already has indegree one.  Thus there are no nonpreferred children
after those first two levels.  In the ordinary-chain case, two
extensions also create the required unique lead, and
Lemma~\ref{lem:de4-cap-one-late} excludes every late nonpreferred
child.  Again only the first two full inverse lists need scanning.
For pure cycles the minimum-length exception is passed before this
late regime.  Complete-code bounds remove duplicate trials without
a stored catalogue.  A constant number of current ray states and
best-candidate buffers gives the space bound.
\end{proof}

\begin{theorem}[Quadratic exact-size generation with both degree caps]
\label{thm:de4-both-caps-quadratic}
For fixed $k$, all $n$-vertex simple directed isomorphism classes of
exact branching excess $k$, subject to uniform indegree and outdegree
upper bounds, can be generated with $O_k(n^2)$ full delay and
$O_k(n)$ working words.  Weak connectedness may be required, and
loops may be allowed or forbidden.  The safe parameter factor is
$2^{O(k\log(k+1))}$ in the word model stated above.  The constants
do not require either degree cap to be fixed; the caps are supplied in
the normalized word-sized form specified at the start of this proof dossier.
\end{theorem}
\begin{proof}
The disconnected case is the isolated-sink construction.  For the
connected case with positive caps use the capped preferred-ray
forest.  Every base of size at most $n$ is an output.  Maintained
contracted-depth parity and the alternating traversal give at most
two parent and two child queries per advance; the preceding lemmas
therefore give quadratic full delay and linear parameterized space.

The padding to the target size also takes linear parameterized time.
In the source-chain case make at most two explicit preferred steps
until a source exists, if the target has not yet been reached; then
prepend the remaining vertices in one path.  In the ordinary-chain
case choose the same first arc as $E$ and insert all remaining
ordinary vertices on that arc at once.  After its first subdivision
the selected chain is uniquely longest, so this yields the class
of the literal preferred iteration.  Canonize once after the bulk
operation.  This is also valid for pure cycles with their correct
minimum lengths.

Use the $4k$ or $5k$ finite root scan, filtered by the degree bounds,
and its appropriate zero-excess terminals.  Each retained root gives
an output, and the full parameter-only scan is included in every
possible root-transition, initialization and exhaustion bound.
If either cap is zero, the connected class consists only of the
singleton sink, handled directly.  The disconnected zero-cap cases
are already covered by isolated padding.  The empty target is
handled separately.  Normalized degree caps fit the stated word model;
an arbitrarily long unnormalized binary input incurs its separate
input-reading cost.
\end{proof}

\subsection{A linear-delay specialization at indegree cap one}
\label{sec:de4-cap-one-linear}

At indegree cap one the capped-ray child query only visits its first
two levels.  Its remaining quadratic cost comes from trying a
subdivision separately at every arc, even though subdivisions on
the same ordinary path give isomorphic children.  Compressing this
trial list yields the following constructive specialization.  No
historical-priority claim is made: reversing all arcs identifies the
class with connected partial-functional graphs having a prescribed
number of zero-indegree vertices, so fixed-leaf tree and functional
graph generators are necessary prior-art comparisons.

\begin{lemma}[A complete linear-parameter inverse list]
\label{lem:de4-cap-one-inverses}
For a connected graph $H$ of excess $k$ and indegree at most one,
all admissible connected inverse-extension classes are represented
by at most $2k+2$ trials.  The trial list can be streamed after a
linear scan of $H$.
\end{lemma}
\begin{proof}
Let $B$ be its branch vertices, $S$ its sinks, and $Z$ its
indegree-zero vertices.  We have $|B|\le k$,
$\sum_{v\in B}d^+(v)=k+|B|\le2k$, and $|Z|\le1$.
Every vertex outside $B\cup S\cup Z$ has degree pair $(1,1)$.
If this exceptional set is nonempty, every arc belongs to a unique
maximal directed path that starts with an outgoing arc of an
exceptional vertex, has only ordinary internal vertices, and ends
at an exceptional vertex.  The endpoints may coincide.  These
paths are well defined because ordinary vertices have one incoming
and one outgoing arc.  There are at most $2k+1$ path starts: branch
vertices contribute at most $2k$, and a nonbranch source at most one.
If there is no exceptional vertex, the connected graph is one pure
directed cycle and requires one separate subdivision trial.

Subdividing any arc of one of these paths produces the same
isomorphism class, by shifting the unmarked ordinary vertices along
the path while fixing its exceptional endpoints.  Thus one trial
at each path's initial arc covers all subdivision extensions.
No walk along the whole path is needed to select these arcs; scan
the exceptional vertices and their outgoing rows.

Any new source must point to the unique existing indegree-zero
vertex, if it exists.  This gives at most one additional trial.
An existing sink in a graph of size greater than one has one
incoming arc.  Extending the sink by a new outgoing arc to a new
sink is isomorphic to subdividing that incoming arc: exchange the
roles of the old and new sink on the extended path.  Thus sink
extensions add no new class.  For the singleton sink the same
two-vertex path is already supplied by the source-attachment trial.
These cases exhaust the connected inverse list and give the
uniform bound $2k+2$, including $k=0$.
\end{proof}

\begin{corollary}[Linear delay for the cap-one specialization]
\label{cor:de4-cap-one-linear}
For fixed $k$, connected $n$-vertex simple digraphs with exact
excess $k$ and indegree at most one can be listed with $O_k(n)$
full delay and $O_k(n)$ working words.  Loops may be allowed or
forbidden, and an arbitrary normalized outdegree upper bound may
also be imposed.
\end{corollary}
\begin{proof}
In either cap-one ray case, there are no nonpreferred children
after the first two extension levels, as proved above.  Use the
list of Lemma~\ref{lem:de4-cap-one-inverses} at those two levels.
Each of its $O(k+1)$ trials costs $O_k(n)$ for construction,
canonization and the parent test.  Hence a macrochild query is
linear parameterized time; base selection, macroparents and direct
padding already have that bound.  The alternating traversal and
the finite root scan therefore give the claimed full delay and
workspace.  A zero outdegree cap is handled directly.  The
subdivision trials preserve all old outdegrees, and the added
source has outdegree one, so filtering by a positive outdegree cap
does not change inverse coverage or the delay bound.
\end{proof}

The source-rooted case has $n-1$ arcs and $k+1$ sinks; the
all-indegree-one case has $n$ arcs and $k$ sinks. Reversing arcs gives,
respectively, a sink-rooted partial-functional component and a functional
component, with those numbers of zero-indegree vertices. The uncapped
arborescence case already follows from Ishikawa, Yamanaka, Otachi and
Nakano's constant-gap fixed-leaf rooted-tree generator after
initialization~\cite[Section~5, Corollary~1]{iy}; copying a full tree
costs linear time separately. That theorem alone does not cover an
additional outdegree cap or the cyclic branch. This corollary is a
parent/ray specialization, not a new fixed-leaf tree generator.

\subsection{A monotone outdegree class and the role of storage}
\label{sec:monotone-outdegree}

The following applies Ramon and Nijssen's dense augmentation
framework~\cite{RN2009} to a monotone outdegree bound. It is a
deduction, not an outdegree-specific theorem stated in that paper.

\begin{corollary}
\label{cor:outdegree-two-large-space}
For a specified $n$, the isomorphism classes of simple directed graphs
on $n$ vertices, with loops allowed and $d^+(v)\le2$ for every vertex,
admit a polynomial-delay listing. This application allows potentially
exponential working storage and includes disconnected graphs.
\end{corollary}
\begin{proof}
Fix the vertex set size throughout the augmentation schema. Its unique
minimal isomorphism class is the graph $I_n$ with $n$ vertices and no
arcs. Augmentations add one absent ordered pair $(u,v)$; reductions
delete one present arc. The translator for two distinct deletions is
the identity, and the deletions commute. Hence the graph of parents
is a clique. The exceptional case with only one deletion has the sole
minimal graph as parent, as required by the density condition.
Each operation is invariant under vertex renaming, has support on at
most two vertices, and belongs to a polynomial-size candidate set.

The predicate $d^+(v)\le2$ is preserved by arc deletion and can be
tested in polynomial time. The source uses undirected simple graphs
for its presentation, but its constant-support isomorphism-extension
steps apply to ordered arcs as well: the endpoints must preserve their
order, and a loop has one-vertex support. The initialization is also
explicit. Although the root has variable size, its automorphism group
is $S_n$, for which a base and strong generating set can be constructed
in polynomial time. Thus the root case of the framework's group
maintenance hides no graph-isomorphism computation.
Theorem~1 of Ramon and Nijssen consequently applies, with augmentation
rank $|E|$. The root is known and the candidate sets are polynomial,
so the initial and terminal work obey the same polynomial bound.
The method retains information about previously generated graphs;
the theorem supplies no polynomial-space bound.
\end{proof}

\paragraph{Uniform outdegree two is a different restriction.}
Requiring $d^+(v)=2$ for \emph{every} vertex is not preserved by deleting
an arc. Merely filtering the preceding generator does not repair this:
its level order processes the $n$-arc functional digraphs before the
$2n$-arc outputs. For $n\ge2$, there are at least
\[
 \frac{n^n}{n!}\ \ge\ 2^{\lfloor n/2\rfloor}
\]
functional-digraph isomorphism classes, since there are $n^n$ labelled
functions and at most $n!$ labellings per class. All these outputs would
be rejected before the first exact-two output. This proves exponential
initial delay for that filtering schedule, not an impossibility result
for a different exact-two generator.

Weak connectivity is not monotone under fixed-$n$ arc deletion.
The source's connected schema permits several vertex sizes, so filtering
sizes needs a separate delay proof. These enumeration statements neither
supply a canonizer for arbitrary inputs nor decide polynomial-space bounds.
\subsubsection{An earlier polynomial-delay baseline for the exact excess class}
\label{sec:e4-rn-seed-baseline}

Exact branching excess is not monotone under arbitrary arc deletion.
That observation alone does not prevent an application of the older
dense-augmentation framework: one can change the augmentation schema.
The following short specialization makes the comparison with
Ramon--Nijssen explicit.

\begin{proposition}[An exact-excess consequence of dense augmentation]
\label{prop:e4-rn-exact-seeds}
For each fixed $k\ge0$ and prescribed $n\ge0$, all isomorphism classes of simple directed
$n$-vertex graphs with $e_+=k$ admit deterministic polynomial-full-delay
generation, with loops either allowed or forbidden and with both uniform
degree upper bounds. More specifically, the construction below gives
$2^{O(k\log(k+1))}(n+1)^5$ elementary-operation full delay in the
random-access pointer model used by the dense-augmentation algorithm.
It may use exponentially many stored graph records. No connectedness
condition and no polynomial-space bound are asserted.
\end{proposition}

\begin{proof}
For a graph $G$, let $B(G)=\{v:d_G^+(v)\ge2\}$. Define its
\emph{branch-arc seed} $S_n(G)$ to retain all $n$ vertices and exactly
the arcs whose tails belong to $B(G)$. This is an intrinsic operation:
every isomorphism of graphs induces an isomorphism of seeds. If
$b=|B(G)|$, then
\[
 b\le k,\qquad |E(S_n(G))|=\sum_{v\in B(G)}d_G^+(v)=k+b\le2k.
\]
After deleting isolated vertices from the seed, its support has at most
$b+|E(S_n(G))|\le3k$ vertices. Every supported seed vertex has outdegree
zero or at least two. Conversely, any such seed of excess $k$, padded
by isolated vertices to size $n$, is already an output graph.

Enumerate one representative of each seed support on at most $3k$
vertices with at most $2k$ arcs, allowing only the chosen loop convention.
For example, enumerating all sets of at most $2k$ ordered pairs on at
most $3k$ labels, then testing all permutations, takes
$2^{O(k\log(k+1))}$ time up to a polynomial factor in $k+1$, which is
absorbed in the same expression. Discard supports larger than $n$ and
seeds violating a degree cap. Padding with isolates changes neither
cap. This scan is finite even when the output class is empty.

Fix a retained padded seed $S$. Starting at $S$, permit an augmentation
that adds one absent arc $u\to v$ only when $u$ currently has outdegree
zero. Its inverse deletes the unique outgoing arc of a vertex of
outdegree one. These operations preserve $e_+$, preserve the branch-arc
seed, and are invariant under isomorphism. Every graph whose seed is
isomorphic to $S$ is reachable: remove all arcs with outdegree-one tails,
or add those arcs back in any order. Thus distinct seed strata are
disjoint on isomorphism classes and together exhaust the target class.

Distinct permitted reductions have distinct tails. Deleting either arc
does not change the outdegree of the other tail, so the reductions remain
available and commute. Use the identity reduction translator. The graph
of parents in the definition of a dense augmentation schema is therefore
a clique whenever it has at least two vertices; a singleton is connected.
Each operation has support at most two vertices. Both degree caps are
monotone along this schema; loop exclusion may be built into its allowed
arcs. All these tests take polynomial time. This verifies the hypotheses
of Ramon--Nijssen's Theorem~1 directly, for this schema rather than for
arbitrary arc deletion.

Their presentation uses undirected edges. The proof of their group and
parent-link algorithms uses relabellings, constant-support augmentations,
commuting reductions and extension of permutations. It applies here to
ordered pairs, with their two endpoint positions preserved; a loop has
one vertex of support. One must also initialize the automorphism group
of the nontrivial minimal seed. If its support is $K$ with $s$ vertices,
then
\[
 \operatorname{Aut}(S)=\operatorname{Aut}(K)\times S_{n-s}.
\]
The first factor is found by the parameter-only permutation scan. Its
full list, together with adjacent transpositions on the isolated vertices,
gives a strong generating set in a compatible base order; it can be
reduced by the elementary permutation-group operations used in the
source. No general graph-isomorphism oracle is hidden in initialization.

For the per-output bound in their Theorem~5, substitute the support bound
$S_V=2$, $|\rho^+(G)|\le n^2$, and $|\rho^-(G)|\le n$. Its displayed
expression is then $O((n+1)^5)$; cap tests, graph copying and the directed
endpoint tests fit this bound. Root initialization and the complete seed
scan fit the stated parameter-dependent bound.

Every queued graph in their Algorithm~2 is a permitted output, and
processing one graph has the displayed bound. Consequently that bound
also covers the work before the first output of a stratum. After its last
output, the empty-queue test terminates the stratum. A retained seed is
itself an output, so there is no nonempty-but-unproductive stratum to
search. Rejected seeds, including all seeds when the class is empty,
cost at most the complete parameter-only scan. The same accounting
therefore covers initial, intermediate, inter-stratum and final gaps.
The algorithm writes whole graphs, whose $n$ vertex records and at most
$n+k$ arcs fit the bound. No output order is prescribed here.

The source algorithm retains graph, augmentation, reduction and group
records; their number need not be polynomial. Only one seed stratum
needs to be live at a time. Its storage can be held in a reusable arena
whose allocation cursor and root references are reset between strata;
no exponential object-by-object destruction is part of a transition.
This is not a reduction of its peak space to polynomial space.
For $k=0$, the seed is the edgeless $n$-vertex graph and its group is
$S_n$. Zero caps and $n=0$ are also handled directly by the
same seed test, with the empty graph occurring exactly at $n=k=0$.
\end{proof}

\paragraph{Computational model and scope.}
The exponent five above is the elementary-operation bound in
Ramon--Nijssen, Appendix~A.2, Theorem~5, pp.~927--928; it is not a claim
of the same small-word and small-workspace model as our E4 theorems.
An exponential table can need pointers longer than $O(\log n)$ bits.
For example, at most $(n^2+1)^{n+k}$ labelled graphs with at most $n+k$
arcs suffice to bound their lengths by $O((n+k)\log(n+2))$, with
polynomial per-record overhead. Charging such pointer and index
arithmetic retains a polynomial factor in an explicitly bit-cost
random-access model; no simulation by a polynomial-space machine or
by a sequential tape is inferred. This distinction strengthens the
need to compare delay and space together.

The proposition proves that polynomial-delay existence for the
possibly disconnected exact-excess class is already a short consequence
of earlier machinery. The E4 comparison is quantitative: its quadratic
or near-linear full delay is achieved with the stated linear or
near-linear working storage, and the quadratic construction also handles
weak connectedness. The order in the proposition differs from the
chosen E4 traversal order. Since neither generation theorem requires a
particular output order, that difference is not itself a novelty argument.
Connectedness is not downward closed under the fixed-$n$ seed schema,
so the proposition does not justify a connected version by filtering.
\subsubsection{A small-space cubic baseline without vertex reduction}
\label{sec:e4-cubic-seed-baseline}

The same intrinsic seed partition also gives a simple small-space
baseline. This uses canonical construction, stackless reverse search
and alternating output in their established roles
\cite{McKay1998,avis96,Uno2003}. The sparse coloured-spine canonizer
of Lemma~\ref{lem:sparse-coloured-canon} is an explicit specialization
of standard rooted-tree normalization and cycle canonization. The
following deduction does not use the five vertex reductions, their
$4k$ bound, or a preferred-ray extension theorem.

\begin{proposition}[Cubic small-space consequence of the seed partition]
\label{prop:e4-cubic-seed-baseline}
For prescribed $n,k\ge0$, simple directed graphs with $n$ vertices and
exact branching excess $k$ can be generated with deterministic
$O_k(n^3)$ full delay and $O_k(n)$ working words for $n\ge1$. Loops may
be forbidden, and uniform indegree and outdegree upper bounds may be
imposed. The class is possibly disconnected and no output order is
prescribed. A safe parameter factor is $2^{O(k\log(k+1))}$.
\end{proposition}

\begin{proof}
Enumerate and pad the branch-arc seeds of
Proposition~\ref{prop:e4-rn-exact-seeds}. In each seed stratum, every
graph whose outdegree-one set is nonempty has a canonical parent:
compute its complete canonical labelled representative, choose the
first outdegree-one vertex in that representative, and remove its sole
outgoing arc. This is a deterministic function on isomorphism classes,
preserves the seed and $e_+$, and decreases the number of outdegree-one
vertices by one. Its unique terminal class is the padded seed. Computing
the canonical representative and the parent costs $O_k(n)$ time and
words by the sparse canonizer; one does not minimize separately over
all eligible arcs.

On a parent $H$, try every arc from an outdegree-zero vertex to any
vertex, subject to the loop convention, and retain exactly those
candidates $G$ for which the canonical parent is isomorphic to $H$.
An isomorphism from the deleted parent of any abstract child to $H$
transports its missing arc to a tried ordered pair, so the list is
complete. Filter the two degree caps, which are closed under the
parent operation. There are at most $n^2$ trials and each construction,
canonization, parent test and complete-code comparison costs $O_k(n)$.
First, last, next and previous child queries are obtained by retaining
the appropriate accepted code extremum, with strict comparison to a
supplied child key. This removes repeated labelled realizations while
storing only constantly many sparse graphs and codes.

Every state already has exactly $n$ vertices and exact excess $k$.
Apply Uno's alternating-output traversal with the stackless
parent/child cursor. Its depth is exactly the number of outdegree-one
vertices, so the parity is available without retaining ancestors.
Every complete gap involves a constant number of child and parent
queries and one $O_k(n)$ output materialization. The finite seed scan
and root transitions are charged as in the previous proposition;
every retained root is itself an output. Zero caps, $k=0$, and the
empty target are handled by the same direct seed cases.
\end{proof}

This is a short derivation from established methods plus the explicit
seed and sparse-canonization interfaces, not a claim that an earlier
paper stated this exact proposition. It shows that the small-space
polynomial-delay existence result should not be presented as the main
novelty. The stronger quadratic baseline below gives the next comparison;
this cubic route remains useful because it uses no vertex suppression
or background composition. Weak connectedness remains outside this baseline because its
arc deletions can disconnect the graph.

\subsubsection{Which part of preferred-ray projection is generic?}
\label{sec:e4-generic-ray-comparison}

There is a short general reduction behind the connected exact-size
construction. Suppose a graded forest has a parent $P$ decreasing size,
and a chosen extension $E$ increasing size by one and satisfying
$P(E(x))=x$. Assume $E$ preserves the requested class and is always
available. Its selected edges form disjoint infinite rays. Contract
each ray to its base and truncate bases at size $n$. Mapping a base $b$
to $E^{n-|b|}(b)$ is a bijection onto the objects of size $n$: each such
object has one ray base, and each base of size at most $n$ has precisely
one member of size $n$. The contracted parent decreases base size, so
Uno's alternating traversal applies once its queries are implemented.

This bijection and its composition with alternating output are generic.
They do not by themselves improve a delay exponent. A child of a base
may leave its ray at any of $O(n)$ levels. If one simply scans the
$O_k(n)$ original inverse trials at every level and charges $O_k(n)$
per parent test, a contracted child query still costs $O_k(n^3)$.
The quadratic connected E4 proof needs the additional graph-specific
fact that after only constantly many initial levels, only a constant
number of nonpreferred inverse possibilities per level survive. It
also needs the batched base map and direct target-size padding under
both degree caps. The late-fork and cap-saturation proofs discharge
these obligations; they are not consequences of contraction alone.

Likewise, isolated-sink padding is a simple intrinsic bijection for the
disconnected class. Its useful algorithmic fact is the complete
one-or-two-step projected inverse list. Nonempty background-fibre
composition is another elementary output transformation: if every core
has a nonempty, copyable background iterator with full delay, finish
that fibre before advancing the core cursor. The composition adds the
core-query and iterator boundary costs; it creates no new traversal
principle. The work lies in proving the graph-specific interfaces with
the quantitative bounds used in the theorem.

\subsubsection{A quadratic baseline using only two reductions}
\label{sec:e4-quadratic-classical-baseline}

The cubic seed bound is a useful independent comparison, but it is not
the strongest short consequence of classical generation methods. The
following construction gives a direct positive-component/background
specialization. It uses neither the five-reduction
$4k/5k$ kernel theorem nor the projected-ray or dynamic-batch lemmas.
The parameter bound below is deliberately loose.

\begin{proposition}[Quadratic positive-core/background baseline]
\label{prop:e4-quadratic-classical-baseline}
For prescribed $n\ge1$ and $k\ge0$, possibly disconnected simple
digraphs with exactly $n$ vertices and branching excess $k$ admit
deterministic $O_k(n^2)$ full delay and $O_k(n)$ working words.
Loops may be forbidden and arbitrary normalized uniform indegree
and outdegree upper bounds may be imposed. A safe parameter factor
is $2^{O(k\log(k+1))}$. No output order or connectedness is prescribed.
\end{proposition}

\begin{proof}
Write $G=H\mathbin{\dot\cup}B$, where $H$ consists of all components
of positive excess and $B$ of the zero-excess components. This split
is intrinsic. The latter components have outdegree at most one.
Use the copyable capped background iterator of
Lemma~\ref{lem:e4-capped-functional-background}, with the uncapped
case as its specialization. Its catalogue at each residual size
$N\ge0$ is nonempty, witnessed by $N$ isolated sinks.

For $k>0$, put a parent on positive-component cores using only two
rules. First delete an ordinary source, if one exists. Otherwise
suppress an ordinary vertex $v$ of degree pair $(1,1)$ with predecessor
$p$ and successor $q$, provided the shortcut $p\to q$ is absent and
its insertion obeys the loop convention. In either phase select the
first eligible vertex in the complete canonical labelled
representative. A degree-$(1,1)$ vertex belonging to a positive
component cannot have a self-loop: that would make it a separate
zero-excess component. Thus $p,q\ne v$; they may coincide if loops
are allowed. Both reductions preserve the excess and weak
connectedness of the affected component, and preserve the degree
caps. A positive component cannot disappear. The parent decreases
size by one and takes $O_k(n)$ time and words by
Lemma~\ref{lem:sparse-coloured-canon}.

Here is a finite-root bound independent of the sharper E4 kernel.
In a source-free positive core let $z$ count vertices of indegree
zero, $s$ sinks, and $I=\sum_v(d^-(v)-1)_+$. Since
$|E(H)|=|V(H)|-s+k$,
$I+s=k+z$. Every indegree-zero vertex is a branch vertex, so $z\le k$.
The number $b$ of vertices whose degree pair differs from $(1,1)$ is
at most $k+I+s\le3k$. There is no bare directed-cycle component.
Consequently the ordinary vertices lie on internally disjoint directed
sides between exceptional vertices, possibly with coincident endpoints.
Direct arcs are sides with no internal vertex. There are exactly
$b-s+k\le4k$ sides, counted by outgoing arcs of exceptional vertices.
A side with at least two ordinary internal vertices admits a
suppression: choose its first ordinary vertex; the next vertex
has only that incoming arc, hence there is no shortcut, and the
new arc is not a loop. A terminal core therefore has at most one
ordinary vertex on each side and at most $7k$ vertices in total.

Enumerate all terminal positive cores of size at most
$\min(n,7k)$, retaining one canonical representative and applying
the degree caps. Each has at most $8k$ arcs. Exhaustive labelled
enumeration with canonical-minimum tests costs
$2^{O(k\log(k+1))}$ time and parameter-bounded space, without a
stored catalogue. The finite root scan is included in every root
transition and initial or final gap.

The complete inverse list at a host $H$ consists of attaching a
new ordinary source to each host vertex, and subdividing each
host arc. There are at most $|V(H)|+|E(H)|\le2n+k$ trials.
Transporting the deleted vertex through a parent isomorphism
proves completeness. No sink extension is needed because the
parent has no sink-deletion rule. Subdivision of a permitted loop
creates a two-cycle; in the loopless class every host arc has
different endpoints. Every trial stays within its affected positive
component and is filtered by the caps and by equality of its
actual canonical parent with $H$. The parent may delete an old
source instead of the inserted one; the present implementation
therefore computes its full parent code. An orbit-aware alternative
is distinguished below in Section~\ref{sec:old-leaf-orbits}.

The list can be shortened by phase priority: a source-free child
reduced by suppression has a source-free parent, because suppression
preserves all old degree pairs. A source-bearing host therefore
needs only source-attachment trials. This observation is optional:
the complete unshortened list is already linear in $n$.
For each trial, construction, canonization and the parent comparison
cost $O_k(n)$. Strict extrema of the accepted complete codes give
first, last, next and previous distinct-child queries in $O_k(n^2)$
time while keeping only a constant number of sparse graphs and
codes. This removes duplicate labelled trials without a table.

Truncate the parent forest at size $n$ and use the alternating
all-output traversal, with its stackless parent/child cursor.
Depth parity is $(|V(H)|-|V(R)|)\bmod2$ for the current root $R$.
At the designated output event of $H$, emit its entire nonempty
background fibre of size $n-|V(H)|$. Each core event yields an
output, even when no positive-core extension to size $n$ exists.
Every inter-fibre gap has constantly many parent/child queries,
plus linear time for background exhaustion, reinitialization and
explicit output. Initialization and exhaustion obey the same
bound. The current fibre is exhausted before traversing onward,
so no ancestor background states are retained. Uniqueness follows
from the intrinsic split, the canonical-parent forest and the
background catalogue. This proves both resource bounds.

For $k=0$, the sole positive core is empty and the algorithm is the
background iterator. A zero degree cap leaves only the edgeless
graph; an outdegree cap of one makes positive $k$ impossible. These
cases and the empty target are handled directly. As elsewhere,
arbitrarily long raw parameter encodings incur their input-reading cost.
\end{proof}

This is a short explicit synthesis of canonical construction,
alternating traversal, sparse canonization and the background
catalogue, not a theorem quoted verbatim from an earlier paper.
The complete inverse list and finite-root argument are necessary
proof obligations, but elementary ones here. The background lemma
is a separate stated dependency; its capped full-gap guarantee must
not be inferred merely from a CAT statement in earlier tree work.
Thus the disconnected quadratic theorem should be classified as a
derived baseline. The connected quadratic and disconnected nearly
linear bounds remain separate comparisons.

\clearpage

\normalsize
\section{The nearly linear generation construction}
\label{app:nearlinear}
\subsection{A restricted near-linear-delay refinement: bounded directed paths}
\label{sec:e4-path-bounded-batch}

The quadratic child query repeats a linear canonization for each of
linearly many inverse extensions.  A bounded path length permits these
canonizations to share most of their rooted-tree data.  The resulting
bound improves the exponent of $n$ on a restricted class, with an explicit dependence on the path bound and a different
canonical ordering.  It is not a linear
delay theorem for unrestricted E4.

Write $p(G)$ for the largest number of edges in a directed path with
distinct vertices.  In particular a loop alone has $p(G)=0$.  The empty
graph also has value zero.  The bound $h$ below is an input bound, not a
hidden parameter: its dependence is displayed explicitly.

\begin{theorem}[Path-bounded refinement]
\label{thm:e4-path-bounded}
Fix $k\geq0$.  The unlabelled simple directed graphs on exactly $n\geq1$
vertices satisfying
\[
 e_+(G)=k,\qquad p(G)\leq h
\]
can be generated with full delay
\[
 O_k\bigl(n(h+1)\log(n+2)\bigr)
\]
and $O_k(n(h+1))$ working words.  Uniform indegree and
outdegree upper bounds may also be supplied.  Loops and sinks are
allowed; the loopless variant has the same bounds.  The statement is
for possibly disconnected graphs.  One may normalize $0\leq h<n$.
For a fixed $h$ this is near-linear delay; the polynomial dependence
on $h$ also permits $h=O(\log^c(n+2))$.
\end{theorem}

As with the degree caps elsewhere in the note, bounds are supplied in
normalized word form; clamp $h$ to $n-1$. Reading an arbitrarily long
binary encoding of a bound has its additional input-reading cost.

The proof has three distinct parts.  First, the path restriction is
compatible with the existing reductions and padding.  Second, an
offline batch of local changes has a compact exact representation.
Third, that representation supplies the actual canonical-parent test,
including its tie-breaking rule.  The third part cannot be replaced
by a claim that ordinary tree isomorphism is fast.

The class has unbounded size even when both $k$ and $h$ are fixed:
take $c\to a,c\to b$ with $a,b$ sinks, and attach arbitrarily many
ordinary sources to $a$.  This has $k=1$ and $h=1$.  For bounded
indegree, attaching binary in-trees to a fixed exceptional core gives
examples with unbounded size and logarithmic $h$.  The displayed
dependence on $h$, rather than an unspecified factor depending on it,
is what makes the latter regime part of the assertion.

\subsubsection{Path bounds and source-free exceptional parts}

\begin{lemma}[Reading directed path length from all spines]
\label{lem:e4-path-spines}
For each functional spine $F$ of $G$, let $d$ denote maximum depth in
a sink-rooted tree, and let $d_C$ denote maximum depth of a tree attached
to a directed cycle $C$ of length $\ell_C$.  Then
\[
 p(G)=\max_F\max\bigl(\{d\}\cup
                 \{d_C+\ell_C-1:C\text{ a cycle of }F\}\bigr),
\]
with maximum zero for an empty collection.  Thus $p(G)$ is computable
in $O_k(|V(G)|)$ time.  If $p(G)\leq h$, every spine tree has depth at
most $h$ and every spine cycle has length at most $h+1$.
\end{lemma}
\begin{proof}
The displayed quantities are exactly the longest simple directed path
lengths in a partial function: a path follows its tree toward a sink,
or reaches a cycle and traverses at most all but one of its cycle edges.
Every simple directed path of $G$ extends to a spine choice, by choosing
its next edge at each vertex of the path and choosing arbitrary outgoing
edges elsewhere.  Conversely each spine is a subgraph of $G$.  There
are at most $2^k$ spines, and their tree depths and cycle lengths are
computed by peeling and a linear traversal.
\end{proof}

All original reductions preserve the inequality $p(G)\leq h$.
Deletions are immediate.  For a suppression with surviving endpoints
$a\neq b$, any simple path using the new arc $a\to b$ lifts to the
old path through the removed vertex.  That vertex is absent from the
new path, so the lift is still simple.  If $a=b$, the new arc is a loop
and is not used by any simple path.  Deleting an isolated two-cycle
in the loopless variant is also harmless.  Removing or adding isolated
sinks changes no path length.  Consequently the projected $Q$ forest
and the padding bijection $\Phi_n$ restrict to this class without a
new prolongability assumption.

\begin{lemma}[Source-free exceptional part]
\label{lem:e4-source-free-path-core}
Let $H$ be isolate-free, with $e_+(H)=k$, $p(H)\leq h$, and no ordinary
source leaf.  Then all but at most $2k(h+1)$ vertices lie in components
that are bare directed cycles.  Up to isomorphisms that rotate such
cycles and exchange equal cycle components, only $O_k(h+1)$ inverse
extensions of $H$ produce a graph with no ordinary source leaf.
\end{lemma}
\begin{proof}
Fix a functional spine and mark the endpoints of its $k$ extra arcs.
There are at most $2k$ marked vertices.  A spine component with no mark
must be a bare directed cycle: a nontrivial rooted tree would have an
unmarked ordinary source, while an unmarked singleton sink would be
isolated in $H$.

Every off-cycle leaf in a marked spine component is marked, since an
unmarked one would again be an ordinary source of $H$. Start at each
such leaf and follow the spine until a sink or the first repeated
vertex; in a cyclic component this path includes the entire cycle.
A singleton sink counts as a marked starting leaf. A marked cyclic
component with no off-cycle leaf is a bare cycle; cover it by one
simple path starting at any of its marked vertices. These starts are
distinct marked vertices, hence at most $2k$ in total. Each covering
path has at most $h+1$ vertices, and their union covers every marked
component. This proves the sharper bound $2k(h+1)$. Extra arcs meet
only marked components, so the unmarked bare cycles are also components
of $H$ itself.

The exceptional part has $O_k(h+1)$ vertices and arcs.  It suffices to
try all relevant sink extensions and arc subdivisions there, and one
subdivision on one representative of each bare-cycle length present.
There are at most $h+1$ such lengths.  Include the one isolated-loop
extension, or the isolated-two-cycle extension in the loopless class.
These exhaust source-free inverse extensions.  Source attachment and
disjoint-path addition create a source and are excluded from this
count.  Choosing fewer trials only uses explicit automorphisms of the
host, so it does not discard a child isomorphism class.
\end{proof}

\subsubsection{An exact offline batch primitive}

We specify a new fixed structural order; the old canonical code is
not silently assumed to support updates.  A coloured rooted-tree type
is ordered by
\[
 (\text{number of vertices},\ \text{root colour mask},\
                  \text{nondecreasing word of child types}),
\]
lexicographically, with a proper prefix first.  This is a well-founded
intrinsic order, since children have smaller size.  A sink component
is its tagged root type.  A cycle component is tagged separately and
ordered by its length and then the least cyclic rotation of its word
of root types.  A coloured spine is the sorted word of its component
types.  Minimize this complete coloured-spine object over every spine
choice and every ordering of the extra arcs.  Decode components in
that order, trees in preorder, and extra arcs from their endpoint
colours.  Denote the resulting canonical representative by $C_*$.  No
numeric rank assigned during a batch forms part of its definition.

\begin{lemma}[Batch of a bounded number of local edits]
\label{lem:e4-offline-batch}
Let $H$ have $m$ vertices, excess $k$, and $p(H)\leq h$, where
$0\leq h\leq m+2$. Consider
$O(m+1)$ graphs, each obtained from $H$ by at most a fixed constant
number of the following edits: adding or removing an ordinary source
leaf, extending a sink, subdividing an arc, and adding or removing
an isolated component of at most two vertices.  Suppose their extra
arcs correspond to those of $H$ under these edits.  Their $C_*$ keys
and their relative order can be computed together in
\[
 O_k((m+1)(h+1)\log(m+2))
\]
time and $O_k((m+1)(h+1))$ words.  The batch can also include
unrelated comparator graphs, each of excess $k$, size $O(m+1)$ and
path length $O(h+1)$, of total size $O_k((m+1)(h+1))$,
with the same asymptotic bounds.  It can return, for each graph,
the ordinary source leaf chosen by maximum pendant-chain length and
then by its $C_*$ vertex label.
\end{lemma}

\paragraph{Local descriptors.}
Enumerate the at most $2^k k!$ marked spines of the host.  The spine
choices and extra-arc orderings correspond bijectively across each
one-vertex inverse extension.  If a subdivided arc is a spine arc,
insert its new vertex in that arc.  If it is an extra arc $a\to b$,
replace it by the extra arc $a\to x$ and the spine arc $x\to b$;
move precisely its target marker from $b$ to $x$.  A source attachment
adds a spine leaf, and a sink extension adds a new spine root.  These
are a constant number of local child-list and colour changes.

A constant number of edits affects only $O(h+1)$ ancestors in each
spine forest.  Modified cycles have length $O(h+1)$.  A changed rooted
term can therefore be described by a host vertex, its new colour,
and a constant number of deleted and inserted child occurrences;
new vertices use an empty base child list.  Two paths of influence
may merge, but at the merge only a constant number of children change.
The total number of base terms and changed descriptors over the batch
is $q=O_k((m+1)(h+1))$.  Unrelated comparator graphs contribute their
ordinary terms within the same total budget.  Inverse candidates are
stored as constant-size edit records; no full graph or tree is copied
per local trial.

\paragraph{Only constantly many base words per host vertex.}
Let $C$ be a constant bounding the total number of inserted and deleted
vertices in a trial.  The corresponding rooted subtree at a surviving
host vertex $v$ changes size by at most $C$.  Hence a descriptor based
at $v$ is processed at one of only $2C+1$ possible sizes
$w\in[|T_v|-C,|T_v|+C]$.  This observation is stronger than the bound
on the number of changed ancestors: it controls how often a large
unchanged child list is read.

Process descriptors in increasing subtree size $w$.  For every requested
pair $(v,w)$, form the sorted word $B_{v,w}$ of the ranks of the
\emph{original} children of $v$ whose subtree size is less than $w$.
Retain the identity of each actual child occurrence with its position.
All these child ranks are already known.  An original child of size
at least $w$ cannot remain in a size-$w$ descriptor, so omitting it is
correct; if it is among the deleted children, no deletion from the
word is necessary.  The sum of lengths of these base words is at most
$(2C+1)$ times the total original child count.  Their number is also
linear in the number of original vertices.  New vertices have an
empty base and only constantly many children for the listed edits.
Standalone comparator graphs contribute each of their ordinary child
lists once.  Including separators, the total base-word length over
\emph{all size stages} is therefore $O(q)$, where
$q=O_k((m+1)(h+1))$ as above.
Sorting these base words costs $O(q\log(q+2))$ time in total.

Each descriptor changes only constantly many child occurrences.  Locate
deleted occurrences in $B_{v,w}$ by their stored positions and insert
the replacement ranks using binary search.  The resulting nondecreasing
child word is a list of constantly many substrings of $B_{v,w}$ and
singleton inserted ranks.  Keep actual child-descriptor references
with singleton pieces.  This construction costs $O(\log(m+2))$ per
descriptor and never scans a large base word per trial.  Equal ranks
may be ordered arbitrarily among their actual occurrences; all
comparisons below depend only on the rank word.

\paragraph{Constant-time comparison of these piece lists.}
At each size stage concatenate its base words with delimiters.  Build
a suffix array, its longest-common-prefix array, and a linear-space
constant-query range-minimum structure.  These standard static
ingredients support the longest common extension (LCE) of two suffixes
in constant time.  A safe deterministic construction costs
$O(L_w\log(L_w+2))$ time and $O(L_w)$ words at a stage of total length
$L_w$: compress only the symbols present there, then use rank doubling
with counting-sorted rank pairs, followed by linear LCP construction
and static RMQ.  No array of all $q$ possible type ranks is cleared at
every stage.  Suffix arrays and the linear-space RMQ reduction are
classical~\cite{ManberMyers1993,BFC2000}.

Compare two piece lists from left to right.  For two substring pieces,
ask one LCE query and truncate its answer at the shorter remaining
piece length.  If a mismatch occurs there, compare its rank symbols;
otherwise advance past an exhausted piece.  A singleton comparison
is direct.  Every successful equality step exhausts a piece from at
least one list, so constantly many pieces give a constant-time
lexicographic comparison.  Ending one whole list first implements
the proper-prefix convention.  Delimiters cause no difficulty because
every LCE answer is truncated at the actual substring boundaries.

Sort the descriptors at size $w$ by root colour and this child-word
comparison.  Equal keys receive the same rank; the new ranks follow
all smaller-size ranks.  These are ranks in the intrinsic structural
order defined above, not a history-dependent order of dictionary
insertion.  Summing over stages gives
\[
 \sum_w O(L_w\log(L_w+2))+O(q\log(q+2))=O(q\log(q+2))
\]
time and $O(q)$ words.  Once a stage is ranked, its temporary suffix
and RMQ structures can be discarded.  Retain each descriptor's type
rank and the constant-size annotations described below.

\paragraph{Component words and graph keys.}
The cycle words of root-type ranks have total length $O(q)$, including
all affected cycles and standalone comparators.  Canonize each by
least rotation and order the resulting component types.  A
length-sensitive mergesort costs $O(q\log(q+2))$ time: at each merge
level charge a comparison to the word removed from the merge, whose
length bounds the examined prefix.  Sink-component types are ranked
by their root types and a separate tag.  This is the fixed component
order specified above.

For each marked host spine, sort its original component-rank word
once.  A local trial changes only constantly many components, so its
new sorted component word is again a constant-size list of base
substrings and singletons.  Standalone comparator graphs supply
ordinary component words with total length $O(q)$.  One more suffix
array/LCE stage therefore compares all graph keys in constant time
per comparison and chooses each graph's least marked-spine key.
The total remains $O(q\log(q+2))$ time and $O(q)$ words.

For a query host the global class bound can be replaced by
$\min\{h,m\}+O(1)$ in this resource analysis.  Thus
$\log(q+2)=O_k(\log(m+2))$.  A selected canonical representative is
reconstructed from its actual winning marked spine: sort its actual
child lists by the assigned type ranks and decode the ordered
components.  This costs $O_k((m+1)\log(m+2))$ time.  Full graphs and
complete subtree words are not materialized for every local trial.

\paragraph{Computing the actual canonical source-leaf choice.}
A rooted term is an \emph{open chain} exactly when it is an unmarked
unary path, including its bottom leaf. Its open length is its size.
Give a child type $T$ value $|T|$ if it is an open chain, and otherwise
give it the maximum length of a source chain closed inside $T$, or
zero if there is none.  At a non-open term, the largest child value
is its maximum closed-chain length.

A source endpoint of an extra arc has outdegree at least two and stops
a source chain. A target endpoint with a spine child has indegree at
least two and also stops it. A target endpoint with no spine child
may have actual degree $(1,1)$, but no source chain reaches it along
the spine; arrival along its extra arc comes from a branching vertex,
where the chain has already stopped. Thus every coloured vertex closes
an open chain for this recurrence, without asserting that each has
nonordinary actual degree. An unmarked vertex with two children stops
the chain because of its indegree. At a sink or cycle root, use the
largest value among its children, without extending through that root.
These recurrences are precisely the actual pendant source chains.

At each size stage also build static range-maximum structures on the
child values along its base words, breaking ties by the first
position.  Each descriptor has constantly many pieces, so a constant
number of range queries and singleton checks finds its first maximum
child in its actual piece order.  Store the chosen physical leaf
identifier \emph{per descriptor}, obtained from that child descriptor;
do not store one physical leaf per abstract type.  A singleton open
chain stores its own physical vertex.  Store separately the maximum
among the root's children for its possible role as a sink or cycle
root.  Tree height is maintained by the same constant-piece maxima.
All annotations use $O(q)$ additional time after the relevant RMQ
preprocessing and $O(q)$ words.

At a cycle component scan its root word once to select the first
maximum.  At graph level apply the same range-maximum construction
to the component pieces, retaining actual component provenance. The
same constant-piece range maxima retain each graph's maximum
spine-path value; taking the maximum over all spine choices tests
$p(G)\leq h$ without a fresh scan of its whole component list.
Select the leaf in the marked spine attaining the minimum graph key.
There is no fresh scan of the graph per candidate.  Equal unmarked
child copies can be exchanged by an automorphism, while two equal
copies containing the same unique endpoint colour cannot coexist.
Therefore arbitrary ordering of equal occurrences gives the same
parent isomorphism class. Tied minimum spines and periodic rotations
decode to the same canonical labelled graph and cause no ambiguity.
This completes the batch lemma, including its required parent selector.

\subsubsection{A complete child query and the full-delay consequence}

Use the old reduction priorities with $C_*$ in place of the previous
canonical representative, and define $Q_*$ by stripping isolated sinks
after that selected reduction.  The finite-root and two-step projection
proofs depend on the priorities, not on which fixed complete canonical
ordering breaks ties, so they continue to hold.

There is a useful simplification of the inverse list. If a $Q_*$-child
$G$ has an ordinary source, the selected reduction deletes such a leaf.
Transporting the remaining graph through $Q_*(G)\cong H$ shows that
the child class is realized either by attaching one ordinary source
to a vertex of $H$, or by adjoining the separate two-vertex directed
path. These $m+1$ trials are complete for source-bearing children.
Other raw inverse operations may also produce such graphs, but are
unnecessary to discover their isomorphism classes.

Moreover a source-free graph cannot acquire an ordinary source under
the remaining parent rules. Suppression preserves surviving degrees;
component deletion changes no other component; and sink deletion turns
its predecessor's outdegree from one to zero. That predecessor cannot
have had indegree zero, since it would already have been an ordinary
source. Isolate stripping cannot create a source either. Thus if $H$
has an ordinary source, all its children do, and only the leaf/path
trials are needed. A first batch computes every candidate key and its selected
maximum-chain leaf.  Delete that leaf in every marked spine of the
candidate.  It is unmarked in every spine, since its actual indegree
is zero and outdegree is one; this is one further local leaf edit.
Strip the possible isolated sink in the two-vertex component case.
A second batch compares all resulting parent keys with $H$.  Retain
exactly those candidates whose projected parent is isomorphic to $H$.
The first batch includes the departing child when one is supplied and
retains the candidates' relative graph ranks. The second batch supplies
only acceptance booleans; its temporary ranks are never compared to
first-batch ranks. Alternatively all compared keys can be recomputed
in one final common batch.
Each second-batch member differs from the host by a bounded number of
the listed edits, so the same bound applies.  Filter candidates by
degree bounds and by Lemma~\ref{lem:e4-path-spines}; tree heights and
cycle lengths are additional constant-size descriptor annotations.

If $H$ has no ordinary source, each source attachment, and the separate
two-vertex directed path, creates exactly one ordinary source.  Its
prioritized deletion and isolate stripping recover $H$, so these
candidates pass the parent test automatically.  Batch their keys and
class tests.  For source-free candidates use
Lemma~\ref{lem:e4-source-free-path-core}: only $O_k(h+1)$ representatives
are needed.  Canonize each one and its selected parent independently.
The same intrinsic type order can be constructed on a single graph
in $O_k((m+1)\log(m+2))$ time and $O_k(m+1)$ words by the size-order procedure
on its ordinary $O_k(m+1)$ terms.  Thus this part has the same total
time bound.  Include these accepted keys in the common comparison
batch, or compute their relative order there, to select the required
extremal child without comparing unrelated temporary rank integers.

For a next-child query, include the supplied departing child as one
additional standalone comparator graph in the common batch.  This
costs only $O_k(m+1)$ extra base terms.  Return the least accepted key
strictly above it; equality removes duplicates.  First, previous, and
last queries use the corresponding extrema.  Accepted source-free
representatives may be inserted as standalone comparator graphs:
there are $O_k(h+1)$ of them, hence $O_k((m+1)(h+1))$ base terms in
total, still within the batch bound.  This also explains why the
algorithm never compares temporary type identifiers from two batches.

Finally traverse the $Q_*$ forest at size at most $n$, outputting
$\Phi_n(H)$ at every node and using the alternating entry/exit
schedule.  The class is reduction-closed, and padding preserves all
its restrictions.  The existing all-output traversal uses only a
constant number of parent and child queries in each complete gap,
including initialization and exhaustion.  Root acquisition has its
usual parameter-only bound.  Standalone parent computation and
output materialization fit the displayed bounds.  Each batch is
discarded after its query; retain only the current graph, a departing
child key or graph, and one projected-depth parity bit.  There is no
ancestor stack or permanent output catalogue.  This proves
Theorem~\ref{thm:e4-path-bounded}.

The empty target is handled separately: it has one output exactly
when $k=0$. If either degree cap is zero, only the edgeless graph is
possible, again with $k=0$. An outdegree cap of one excludes $k>0$.
For $h=0$ only isolated loops and isolated sinks occur, so again
$k=0$; in the loopless class only the edgeless graph remains. These
cases may be returned directly. In the general $k=0$ case the empty
core is the unique terminal root, and isolated-sink padding remains
valid. The algorithm never requires a positive degree cap merely to
extend a core to the target size.

\begin{corollary}[Choosing between the two child-query algorithms]
The same restricted class can be generated with full delay
\[
 O_k\!\left(n\min\{n,(h+1)\log(n+2)\}\right).
\]
Use $O_k(n)$ words when the quadratic method is selected and
$O_k(n(h+1))$ words when the batch method is selected.
\end{corollary}
\begin{proof}
The original quadratic projected child query can filter each candidate
by Lemma~\ref{lem:e4-path-spines} in $O_k(n)$ time. Reduction closure
and padding have already been proved for this class, so its full delay
stays $O_k(n^2)$. Choose one of the two algorithms once from $n,h$;
there is no prescribed common output order to preserve.
\end{proof}

\paragraph{Why attachment-site orbits alone do not suffice.}
Let $G$ have cycle $0\to1\to2\to0$ and two additional arcs
$a\to0,b\to1$. Its branching excess is zero and $p(G)=3$.
The cyclic attachment word is $(1,1,0)$, so $G$ has no nonidentity
automorphism. Nevertheless $G-a$ and $G-b$ are isomorphic: each is a
directed three-cycle with one incoming leaf. Thus testing whether the
new leaf and the canonical deleted leaf lie in one automorphism orbit
does not express the same predicate as full parent equality. Equally, in the host consisting
of the cycle and $a\to0$, attaching a new leaf at $1$ or at $2$ gives
isomorphic children although the host has trivial automorphism group.
The batch keeps the full parent equality and full child-code comparison.
This example does not invalidate a properly designed canonical
augmentation using both host orbits and a canonical reduction orbit:
another embedding of the same child can pass that different acceptance
rule. It is a warning against treating the two predicates as identical,
not a lower bound for orbit-based generation.
This is a small directed instance of the classical distinction between
similar and removal-similar vertices; the phenomenon itself is not
new, and pseudosimilar endvertices have an established literature
\cite{Lauri1993}.

\paragraph{Limits and relation to prior techniques.}
This is an offline sharing argument for a complete inverse-candidate
batch.  It does not maintain a canonical labelling under arbitrary
updates. Rooted-tree normalization, static string comparison and
range-query structures, and canonical construction paths are
established ingredients.  The proposed contribution is their
specified combination with the source-free exceptional-part lemma,
the exact canonical-parent tie selector, and the all-output projection.
Height- and degree-restricted tree generation is classical: Li's
thesis gives constant-amortized algorithms with such restrictions
\cite{Li1996}, while Zhuang--Nagamochi give worst-case constant-delay
generation for their degree- and diameter-restricted free-tree class
\cite{ZhuangNagamochi2010}. These statements use their own output
representations and do not by themselves supply this directed
exact-excess canonical-parent test.

Nor is fast maintenance of structural equality a new general idea.
Mehlhorn--Sundar--Uhrig give persistent sequence equality with
polylogarithmic split/concatenate costs \cite{MSU1997}.
Gawrychowski et al. explicitly derive dynamic tree isomorphism with
polylogarithmic updates, building on Cheng--Ng \cite{GKKLS2016}; their
stated update guarantee is randomized, with high probability, and
their answers are always correct. First-order update results address
a further distinct complexity model \cite{Etessami1998,DattaEtAl2024}.
These are substantive antecedents, not black-box proofs of the
particular intrinsic ordering, source-chain selector, deterministic
full delay, and workspace asserted here. Historical novelty of this
complete combination remains unestablished. The directed-path restriction
is substantive: a long directed chain has $h$ linear in $n$, for which
the original quadratic algorithm remains preferable.  This bounded-path argument alone does not prove a height-independent
bound. The separate construction in
Theorem~\ref{thm:e4-general-heavy-fibres} supplies one for possibly
disconnected graphs with both degree caps, at larger workspace.  For fixed $h$, however,
the displayed workspace is linear in $n$.

\subsection{A rooted-tree batch independent of height}
\label{sec:e4-heavy-rooted-batch}

The bounded-height calculation can be replaced, for rooted trees, by
an explicit decomposition into unchanged string intervals. The idea is
to visit only ancestors where a changed child might change its sorted
position. This paragraph concerns a specified intrinsic tree order and
an actual physical leaf selector. It does not claim a new general
dynamic-tree isomorphism principle: dynamic string methods and their
tree-isomorphism applications have substantial prior history
\cite{MSU1997}. In particular, Gawrychowski et al. explicitly derive
dynamic tree isomorphism from dynamic string equality, following
Cheng--Ng \cite[Section~1.1, p.~5 of the extended 2016 preprint]{GKKLS2016}.
The present primitive specifies an intrinsic order, unchanged-substring
descriptors and a physical leaf selector; those interfaces still need
their own argument. Nor does the rooted result by itself solve
canonical rotation for unmarked cycle components.

There are two kinds of information to retain. The canonical code
identifies a rooted tree up to isomorphism; a \emph{physical handle}
identifies a particular vertex in the current representation. The parent
test needs both: it compares canonical codes, then performs a reduction
at the selected vertex. Equal subtrees have equal codes but may still
have different physical handles.

For a coloured rooted tree, define
\[
 \mathsf c(v)=\textnormal{(}\,\operatorname{col}(v)\,
       \mathsf c(c_1)\cdots\mathsf c(c_d)\,\textnormal{)},
 \tag{HT1}
\]
where children are sorted by
$(|T_{c_i}|,\mathsf c(c_i))$, using lexicographic order in the second
coordinate. Colours and parentheses are symbols in a fixed ordered
alphabet. The string is a complete rooted coloured isomorphism invariant
of length $3|T_v|$. Subtree sizes are used to sort children but are
\emph{not written into the string}. Equal child occurrences may be
ordered arbitrarily; their physical identities are retained separately.

\begin{lemma}[Rooted local batches without a height bound]
\label{lem:e4-heavy-rooted-batch}
Fix $C$. Let $T$ be an $s$-vertex coloured rooted tree, and let $r$
variants be specified by at most $C$ local edits each: leaf insertion or
deletion, unary subdivision or suppression, and vertex recolouring.
Constant-size root changes and constant-size replacements with constantly
many attachment ports are allowed only when they also change the subtree
size of every surviving host vertex by at most $C$. Large-subtree
rerouting is excluded. Surviving vertices retain
their host identities; new vertices receive new physical handles.

Put $L=\log(s+2)$. The code descriptors and annotations of the variants
can be constructed in deterministic total time
\[
 O_C\bigl(sL^4\log^*(s+2)+rL^3\bigr)
 \tag{HT2}
\]
and $O_C((s+r)L^4)$ working words. Each subsequent comparison of two code
descriptors takes $O_C(L)$ time; in particular, any specified $O(rL^2)$
additional comparisons fit in (HT2). Sorting arbitrarily many descriptors
incurs its own comparison count. Each code uses $O_C(L)$ substrings
of the single host code and $O_C(1)$ new literal symbols. The algorithm
also computes the longest pendant-source-chain value and its first
physical leaf under the recurrence below, within the same bounds.
Variants may be supplied adaptively; the host preprocessing is reused.
The empty host has a constant-size direct treatment.
\end{lemma}

The edit model is essential. Deleting a high-degree vertex and promoting
all its children is not a constant-port edit. Nor is a move of an
arbitrarily large subtree counted as one inserted or deleted vertex.
The statement is in the same word-RAM model as the graph-generation
bounds; positions, sizes and colour identifiers fit in a word.

\begin{proof}
We construct the code descriptors first and then their physical-leaf
annotations, charging both parts explicitly.

\paragraph{The critical ancestors.}
In the host, choose the last child of maximum size as the heavy child.
It is the last child in the whole sorted list. All other children are
light. Record subtree sizes, the runner-up child size, heavy paths, and
the preorder string interval $[a_v,b_v)$ of every physical subtree.

Follow the constantly many attachment paths of one edit script towards
the root. Mark its local interfaces, the root, every parent reached from
a light child, and every parent reached from its heavy child for which
\[
        H-R\le C,
 \tag{HT3}
\]
where $H$ and $R$ are the host sizes of its largest and second-largest
children. Parents with only one child need no mark from (HT3).
A vertex where two affected paths branch has an affected light child,
so it is already marked. Local root changes are handled explicitly.

A light child has size at most half its parent's size. At a vertex
satisfying (HT3), the parent has size at least $2H-C+1$. For $H\ge2C$
this is at least $3H/2$; the smaller values account for only $O_C(1)$
vertices on an ancestor path. Thus each attachment path encounters
$O_C(L)$ marked vertices, and their union has the same bound.
If two independently perturbed children can each change size by $C$,
replace $C$ in (HT3) by $2C$ without changing the conclusion.

At every unmarked intermediate vertex there is one changed child, that
child is the host heavy child, and its host size exceeds every other
child's size by more than the edit budget. Its sorted position therefore
stays last. The vertex's own colour and other children are unchanged.
The sizes $H,R$ and the edit budget in (HT3) refer to the fixed host.
Consequently its (HT3) sites form a static subset of each heavy path,
independent of the variant. Precompute predecessor links to this subset
once for the combined edit budget; the same links serve the adaptive
second batch as well. They let us skip long unmarked segments.
Crossing a heavy-path head reaches
one light-parent site. Standard static ancestor queries merge the
constant number of attachment paths. This finds all sites in
$O_C(L^2)$ time without walking through the tree height.

\paragraph{Unchanged segments become substrings.}
Write $W=\mathsf c(T)$. If $u$ is above $v$ in one unchanged-order
segment, then its variant code is exactly
\[
 W[a_u:a_v]\;\mathsf c(T'_v)\;W[b_v:b_u].
 \tag{HT4}
\]
The subtree of $v$ was a contiguous host interval, and no intermediate
child permutation changes that interval's position. At a marked vertex,
remove the constantly many changed child occurrences from its host list,
locate their new sorted positions by binary search, and insert their new
descriptors. All intervening unchanged ranges are host substrings.
The local root or colour change takes constantly many additional pieces.

Each marked site introduces only constantly many new pieces. Each
modified descendant is used once, so flattening the resulting descriptor
produces $O_C(L)$ host intervals in total, not an exponentially expanding
expression. Only actual inserted or recoloured symbols are new literals.
Existing delimiter and colour tokens are reused at their own physical
host occurrences. In particular, sharing equal strings does not identify
different physical vertices.

\paragraph{Exact host preprocessing and comparisons.}
First construct all host subtree codes bottom-up with the deterministic
persistent sequence structure of Mehlhorn--Sundar--Uhrig
\cite[Tables~1--2, p.~184; Section~4.2, Lemmas~12--13, pp.~196--197]{MSU1997}.
It supports exact equality,
concatenation and splitting while retaining the input strings. Binary
search on equal split prefixes gives an LCP query; an auxiliary balanced
rope reads the first unequal symbol. Hence code comparisons are exact.

There are $O(sL)$ child-sort comparisons and $O(s)$ essential
concatenations. To account also for the temporary persistent strings,
let $M$ be the number of sequence operations performed during this
one host preprocessing. Each binary search uses $O(L)$ prefix splits
and equality tests, so $M=O(sL^2)$, including all temporary splits.
Every individual string involved has length $O(s)$. The cited
deterministic split bound is
$O(\log(s+2)(\log(M+2)\log^*(M+2)+\log(s+2)))$, which is
$O(L^2\log^*(s+2))$ here; its incremental space is $O(L^2)$ words.
Equality tests take constant time. Thus one LCP/lexicographic comparison
takes $O(L^3\log^*(s+2))$ time and introduces at most $O(L^3)$ words.
The whole construction costs $O(sL^4\log^*(s+2))$ time and
$O(sL^4)$ words even if every temporary split result is retained until
this preprocessing ends. No unproved constant-time garbage collection
or immediate destruction of persistent versions is needed.
Materialize only $W$, record the physical subtree intervals, and then
discard this entire dynamic-string workspace in time linear in its
allocated size. The later $r$ variant queries use the static index below,
so they do not enlarge $M$ or the persistent-string history.

Build a static suffix array, LCP array and range-minimum structure for
$W$. Even a doubling suffix-array construction and a sparse-table RMQ
fit the preceding preprocessing bounds. Host-substring LCE queries now
take constant time. To compare two variant descriptors, use host LCE on
their current pieces, stopping at a piece boundary or the first mismatch;
literal symbols are compared directly. Each step consumes a piece or
finds the mismatch. Thus one variant-code comparison takes $O_C(L)$ time.
The binary searches at $O_C(L)$ marked vertices take $O_C(L^3)$ time
per variant. Flattening intermediate piece lists costs at most
$O_C(L^2)$ and is smaller. This proves the code part of (HT2), including
the case where $r$ exceeds the size of this particular host tree.

\paragraph{Source-chain metadata with physical provenance.}
We use the pendant-chain recurrence already justified for marked spine
trees. A term is \emph{open} precisely when it is an unmarked unary path,
including its bottom leaf; its value is its size. Every other term is
closed and has the maximum source-chain length closed inside it, or zero.
An unmarked unary vertex extends an open child by one and leaves a closed
child's value unchanged. A coloured or branching vertex takes the maximum
child value without extending it. At a sink or cycle root we force this
last rule, using the maximum over its children and excluding the root
itself from an ordinary source chain.

Store the first physical leaf attaining every positive value, with ties
resolved by the actual canonical preorder. A singleton open chain stores
its own vertex. These identifiers belong to physical occurrences and
variant descriptors, not to abstract equal-code types.

Consider a heavy-path context in (HT4). A context vertex is closing if it
is coloured or has at least two children. At each host vertex precompute
the maximum value among its side children, excluding its heavy child,
and the first physical leaf attaining it. Heavy-path range structures
return the deepest closing vertex, and the maximum $S$ of these side
values, breaking ties first by the uppermost context vertex and then by
its first side child. Let $a_{\rm all}$ be the context length. If there is
a closing vertex, let $a$ count the unmarked unary vertices strictly
below the deepest such vertex, between it and the hole.

The context acts on the hole metadata as follows:
\[
\begin{array}{c|cc}
 &\text{open input of value }x&\text{closed input of value }x\\\hline
\text{no closing vertex}
 &\text{open, value }x+a_{\rm all}&\text{closed, value }x\\
\text{a closing vertex exists}
 &\text{closed, value }\max(S,x+a)&\text{closed, value }\max(S,x).
\end{array}
 \tag{HT5}
\]
Below the deepest closing vertex, only unary unmarked vertices extend an
open input. That vertex stops the extension; all higher vertices merely
compare a closed input with their side values. This proves (HT5).
Whenever the maximum is tied, the side leaf wins: every side subtree
precedes the hole at every vertex, since the heavy child is last.
The upper side subtrees precede lower ones as well. The range-query tie
rule is therefore exactly the first-preorder rule.

At a marked site, combine the constantly many changed children and
unchanged child-list ranges in their \emph{new} order, using host
range-maximum queries for the latter. Store the selected physical leaf
in the resulting descriptor. The root is processed explicitly with its
forced closing rule. Recovering the target vertex needs no descent
through the tree height: its physical handle is already in the selected
hole or side record. These annotations fit the claimed bounds.

Finally, the preprocessing depends only on the host and the fixed edit
budget. A candidate's selected physical leaf can therefore specify a
further local deletion without rebasing or materializing that candidate:
use the combined constant-size edit script relative to the original host.
Preprocessing for the combined budget covers these adaptive parent tests.
\end{proof}

\paragraph{Scope of the primitive.}
The proof relies on size being the first child-sort key. A minimum
endpoint colour may separately anchor a cycle component, but making it
the first child-sort key would invalidate (HT3): one new marker on a
long comb can reorder its large child at every ancestor. Likewise,
writing subtree sizes into (HT1) would change every ancestor token after
one bottom-leaf insertion. The lemma leaves both quantities as metadata.
It supplies the rooted-code and physical-source interfaces needed by a
graph application; that application must still establish its cycle,
component, reduction and traversal interfaces separately.
The MSU implementation above supplies a conservative deterministic
baseline. Proposition~\ref{prop:e4-abr-rooted-batch} below improves it
using another older backend. The faster dynamic
string and tree-isomorphism bounds quoted from Gawrychowski et al. are
high-probability update guarantees with always-correct answers, and do
not replace this deterministic preprocessing contract without further
analysis.

\paragraph{Scope relative to older dynamic structures.}
Persistent lexicographic string comparison also predates this work:
Alstrup--Brodal--Rauhe provide it explicitly~\cite[Theorem~2.2]{ABR2000}.
Their displayed update bound assumes constant-time signature-dictionary
lookup. The specialization below charges deterministic dictionaries
explicitly and uses only the slower comparison interface.
It also accounts for host-local initialization and retained versions.
Nor is the adaptive second edit a new general data-structure operation:
given a structure that supplies the actual canonical leaf and the
required comparable codes, insertion followed by its selected deletion
is a constant-length update sequence. Our proof establishes these
graph-specific interfaces, including physical-leaf tracking, common
comparison across spines, and the space occupied by all temporary
versions. The longest-chain annotation implements the parent chosen
here; it is not a claim that every near-linear generator must use
that particular selector.

The preferred-ray argument for connected graphs uses the longest-chain
selector. The positive-component/background construction, considered
separately, needs an intrinsic ordinary-source deletion but does not
require longest-chain priority. For example, selecting the first
ordinary source in a complete canonical labelled representative still
preserves a positive component: deleting a pendant source does not
change its excess and cannot remove a component with positive excess.
This observation is not a replacement fast implementation; it limits
what may be claimed as an intrinsic obstacle to an alternative use of
older dynamic-tree machinery.

\subsubsection{A deterministic specialization of the older persistent-string backend}
\label{sec:e4-abr-specialization}

The preceding MSU implementation is sufficient but conservative.
The weaker persistent-string interface of Alstrup--Brodal--Rauhe
already lowers its cost: constant-time lexicographic comparison from
their Theorem~2.2 is not needed. We use their Lemma~4.1 and explicitly
replace its signature-dictionary assumption.
The detailed precursor is their 1998 DIKU report, whose Lemma~5 and
Appendices~B--C supply the corresponding algorithms.
This is a specialization of an earlier data structure, not a new
persistent-string or dynamic-tree principle.

\begin{proposition}[A lower-cost deterministic rooted batch]
\label{prop:e4-abr-rooted-batch}
Under the hypotheses and edit model of
Lemma~\ref{lem:e4-heavy-rooted-batch}, put $L=\log(s+2)$.
The same code descriptors, physical-leaf annotations and adaptive
interface admit total deterministic time
\[
             O_C((s+r)L^3)
\]
and $O_C((s+r)L^2)$ working words.
Descriptor comparisons still take $O_C(L)$ time.
\end{proposition}
\begin{proof}
Only host preprocessing changes. Alstrup--Brodal--Rauhe's
Lemma~4.1 supports persistent concatenation and splitting in
$O(\log\ell\,\log^*U)$ oracle time and actual lexicographic
comparison in $O(\log\ell)$ oracle time, where $\ell$ is the
length of the strings involved and $U$ bounds the signature
universe. Their Section~2.1 states the constant-time signature
lookup assumption; Section~4 represents each persistent string
by its root signature. We use the lemma as a published primitive,
not its proof as a new contribution.
\cite[Sections~2.1 and~4, Lemma~4.1]{ABR2000}
The same interface is proved in the earlier technical report:
Lemma~5, Lemmas~10--11 in Appendix~B, and Lemma~12 in
Appendix~C~\cite{ABR1998}. In particular, the comparison algorithm
descends to the first unequal actual alphabet symbols; it is not an
ordering of arbitrarily assigned signature identifiers.

For one $s$-vertex host, all strings have length at most $3s$.
Construct one code per subtree in postorder. The child lists require
$O(sL)$ comparisons in total; their concatenations and delimiter/colour
insertions require $O(s)$ persistent-string constructions.
With the signature maps treated as unit-cost oracles, the total work is
\[
 T_0=O(sL^2+sL\log^*U)=O(sL^2)
\]
when $U$ is a sufficiently large fixed polynomial in $s+2$.
The oracle model and $\log^*U$ factor are inherited from the source;
the polynomial choice of $U$ is our finite-batch instantiation,
justified by the signature-count bound below, not a general assumption
of the persistent-string lemma. This includes comparison work and temporary strings.
The block-decomposition table in Appendix~A, Lemma~7 of
\cite{ABR1998} has $o(\log U)$ construction cost and space;
it fits in this budget. The dictionaries start empty, so initialization
does not allocate or clear a universe-sized array. The choice of $U$
is consistent: at most $O(T_0)$ signatures can be created, and this is
smaller than that polynomial for all sufficiently large $s$; the finitely
many smaller hosts have a direct constant-size treatment.

Implement both the signature map and its inverse by deterministic
balanced dictionaries. The host's ordered alphabet of delimiters and
colours is distinct from the alphabet of numeric signature identifiers.
Use typed keys to distinguish an actual alphabet symbol, a tuple of
one to four signatures, and a signature--run-length pair.
Every such key occupies a constant number of ordinary words.
Assign signatures consecutively;
their values and all lengths fit in $O(\log(s+2))$ bits. Neither a
preallocated $U$-cell inverse array nor a constant-time hash table is
used. Every dictionary access costs $O(\log(T_0+2))=O(L)$ and each
stored key/value occupies $O(1)$ words. Simulating all the oracle work
therefore costs $O(sL^3)$ deterministic time. The dictionaries, string
records and all allocated temporary work occupy $O(T_0)=O(sL^2)$
words; retaining every temporary version is already covered.
The lookup dictionaries themselves are ordinary mutable search trees:
rebalancing their nodes in place changes no signature's immutable
key/value record. Persistent strings are the retained root identifiers,
not path-copied dictionary versions. Thus an insertion uses only
$O(1)$ additional dictionary and record cells.
The $O(sL)$ comparisons are charged through this simulation, not as
constant-time comparisons after determinization.

Materialize the final host code and its physical occurrence intervals,
then discard the entire host-local persistent workspace in time linear
in its allocated size. Build the static suffix-array/LCP/RMQ structure
as before. Its preprocessing fits $O(sL^2)$ time and space even with
comparison sorting in the doubling construction.

The critical-ancestor argument, substring descriptors, binary searches
and physical source-chain annotations are unchanged. They cost
$O_C(rL^3)$ time. Final descriptors have $O_C(L)$ pieces each; allowing
even all intermediate lists generated for one variant gives the safe
$O_C(rL^2)$ space bound. The static host data fit $O_C(sL^2)$ words.
The combined-budget preprocessing is reused by the adaptive second
batch. No string dictionary survives into a later host query, so no
factor depends on the total length of the enumeration.
\end{proof}

This is a cheaper implementation of the same rooted interface.
The graph application below still has to justify stable anchors, complete
candidate queries and full-delay traversal. Neither historical priority
nor optimality of the logarithmic factors follows from this specialization.

\subsubsection{An alternative old compressed-text backend}
\label{sec:e4-nishimoto-catalogue}

There is a second route to the host-preprocessing budget which does not
use a new dynamic-tree operation or require a persistent family of strings.
Nishimoto, I, Inenaga, Bannai, and Takeda give deterministic LCE queries
and copying insertions on one compressed text
\cite[Theorems~1--2, pp.~72:2--72:3; Section~5, pp.~72:7--72:8]{Nishimoto2016}.
The following application is a deduction from those published interfaces.

\begin{proposition}[Host preprocessing by an append-only catalogue]
\label{prop:e4-compressed-catalogue}
Let $T$ be an $s$-vertex coloured rooted tree, with the ordered
word-sized colours used in (HT1). Put $L=\log(s+2)$ and
$L_*=\max(1,\log^*(s+2))$.
Its (HT1) host code, sorted physical child lists and physical subtree
intervals can be computed deterministically in $O(sL^2L_*)$ time and
$O(sLL_*)$ working words. In combination with the unchanged
critical-ancestor and static-LCE arguments, this supplies the same
$O_C((s+r)L^3)$ time and $O_C((s+r)L^2)$ space bound as
Proposition~\ref{prop:e4-abr-rooted-batch}.
\end{proposition}
\begin{proof}
Process host vertices in postorder. Maintain one text $X$ containing,
as consecutive blocks, the completed codes of the processed physical
vertices. A block is identified by its start and length in $X$; identical
codes at different vertices still have separate occurrences. All updates
append to $X$, so these positions never change.
If needed, first rank the host's at most $s+2$ distinct colour and
delimiter symbols in their original order. This takes $O(sL)$ time;
the local ranks are used only inside this catalogue. The final host
text uses the original ordered symbols, so independently prepared
hosts remain semantically comparable.

When processing $v$, first sort its children by size and then by the
actual lexicographic order of their already completed blocks. A suffix
LCE in $X$, truncated at the smaller block length, determines equality
or the first mismatch. In the latter case, read the two differing symbols
from the logarithmic-height signature representation. This costs
$O(\log(|X|+2)\log^*M)$ per comparison, including access to the differing
symbols. The source LCE routine is deterministic and does not consult
a randomized fingerprint. Append an opening delimiter and the colour,
copy each child block in its sorted order using the source's
$\mathrm{INSERT}'$ operation, and append a closing delimiter.
The new block is exactly (HT1).

There are $3s$ single-symbol appends and $s-1$ copies of previously
completed blocks. In particular, a copy's source ends before its
destination starts; self-reference is never used. The current prefix
of $X$, even during construction of a block, has a non-self-referential
literal/copy parse with at most $4s-1$ phrases. Its greedy LZ77 parse
has no more phrases: if a greedy boundary has reached or passed a
boundary of any such parse, then at the next step it can at least
finish the phrase of that parse containing it. The remaining suffix
of a copied phrase has an earlier, disjoint source, so it is a legal
greedy choice. Induction proves the boundary dominance.
Consequently $z=O(s)$ at every intermediate state.

The catalogue's \emph{uncompressed} length may be quadratic:
$|X|\le 3\sum_{v\in V(T)}|T_v|\le 3s^2$.
Choose a fixed $M\ge12(s+1)^2$ throughout the construction.
Positions and signature identifiers still fit $O(\log(s+2))$-bit words.
By the source's signature-size bound
\cite[Lemma~6]{Nishimoto2016}, its current representation occupies
$O(z\log(|X|+2)\log^*M)=O(sLL_*)$ words.
Its deterministic dictionary and free-signature structures are included
in this bound, and Section~5 explicitly removes unused signatures.
Only the single current catalogue is kept; no history of its updates
is retained. Initialization is from an empty or constant-size catalogue,
as in the source's incremental construction.

There are $O(sL)$ child-sort comparisons, each costing $O(LL_*)$.
The $O(s)$ appends cost $O(f_{\mathcal A}LL_*)$ each by Theorem~2.
The published deterministic predecessor bound has
$f_{\mathcal A}=O(L)$ here, which suffices; its sharper sublogarithmic
expression is not needed. Thus total time is $O(sL^2L_*)$.

Finally, materialize only the root code $W$ of length $3s$, using the
now-sorted original child-occurrence lists. An explicit traversal writes
each physical vertex once and records its $[a_v,b_v)$ interval in $W$.
This takes $O(s)$ time and words. The quadratic catalogue is never
decompressed. Discard its entire compressed workspace, then construct
the static suffix/LCE and ancestor structures used in the preceding
rooted-batch proof. Their conservative $O(sL^2)$ preprocessing time and $O(sL)$ words
fit the bound. The existing per-variant work remains $O_C(L^3)$ and the
physical-leaf annotations are unchanged. Since $L_*=O(L)$, the stated
rooted-batch time and space bounds follow.
\end{proof}

This alternative narrows the novelty claim: the host-preprocessing cost
already follows from another published deterministic text interface.
It does not remove the proof of the critical-ancestor descriptors,
cross-spine code comparison, complete inverse trials or full-gap fibre
traversal. Neither the compressed-text paper nor its literal copying
operation states that full graph-generation theorem.

\paragraph{Amortization is not by itself an exclusion criterion.}
An alternative old dynamic-tree implementation need not have a worst-case
bound for every internal update. Suppose a fresh core query has charged
initialization $P(n)$, performs at most $c_kn$ internal operations, and
every such finite sequence has deterministic total cost at most
$P(n)+c_kn\,u(n)$. Then this is a worst-case bound for the complete
core query, even if $u(n)$ was proved by amortized analysis. The same
observation applies to initial potentials and destruction costs, which
must be included in $P(n)$. The full-delay traversal uses only a constant
number of these whole queries per gap. Thus deterministic amortization
may be sufficient. Expected running time or Monte Carlo correctness,
uncontrolled retained history, and absence of an intrinsic selector or
comparable complete codes are different issues; none is repaired merely
by grouping operations into a batch.

\paragraph{The closest dynamic-tree comparison and its limit.}
The reduction of dynamic tree isomorphism to dynamic sequences predates
this work. Gawrychowski et al.\ explicitly state that the Cheng--Ng
construction is improved by substituting the Alstrup--Brodal--Rauhe
structure, and obtain $O(\log^2 n)$ updates with high probability and
constant-time isomorphism decisions with their own strings
\cite[Section~1.1, Dynamic Tree Isomorphism]{GKKLS2016}.
The later account of Lipt\'ak--Masillo--Navarro separates exact answers
with randomized running time from Monte Carlo comparisons and
deterministic guarantees \cite[Section~1, pp.~86:2--86:3]{LiptakMasilloNavarro2024}.
This is strong prior art for the architecture, not a complete comparison
of the graph-generation contract. The full Cheng--Ng proceedings text
was not available for this comparison; the author bibliography
and the cited later primary paper were checked. We therefore do not
assert that Cheng--Ng lacks an intrinsic selector, a suitable code
order or a compatible space bound. Those interfaces remain unverified
in that route, rather than disproved.

The present search did not certify an earlier complete theorem with
the simultaneous exact-size/exact-excess, degree-cap, loop, full-delay
and ordinary-word-space guarantees used here. That is not a proof of
historical priority. The defensible claim is the graph theorem with
its explicit proof and credited ingredients. In particular, a different
choice of internal canonical order or a missing identical theorem
statement is not evidence of a distinct algorithmic contribution.

\subsubsection{Old leaves, candidate trials, and canonical orbits}
\label{sec:old-leaf-orbits}
An accepted attachment trial need not delete its newly inserted leaf.
For example, let $H$ have vertices $0,\ldots,4$ and arcs
\[
0\to4,\quad 1\to2,\quad 1\to3,\quad 1\to4,
\quad 2\to3,\quad 3\to4,\quad 4\to2.
\]
For $G_2=H+(5\to2)$, the explicit $C_\dagger$ convention selects
the old leaf $0$, and $G_2-0\cong H$ although leaves $0$ and $5$
are not automorphic. Their targets $4$ and $2$ both have indegree
three, but the unique two-step targets of $0$ and $5$ have indegrees
$d^-(2)=3$ and $d^-(3)=2$, respectively, so no automorphism can
exchange the leaves. This is a statement about this candidate trial,
not about the necessity of accepting it to find its child class:
$G_3=H+(5\to3)$ is isomorphic to $G_2$ and selects the new leaf $5$.
The isomorphism $G_2\to G_3$, listed on vertices $0,\ldots,5$, is
$(5,1,4,2,3,0)$.

More generally, let $D(G)$ denote the canonical deletion orbit.
If $y\in D(G)$ and $\phi:G-y\to H$ is an isomorphism, then
transporting the arc $y\to t$ gives the attachment
$H+(x\to\phi(t))$ with $x$ in its canonical deletion orbit.
Consequently every child class occurs in some trial whose inserted
leaf is in that orbit. Orbit membership must not be confused with
equality to one returned physical handle: identical leaves may be
exchanged by an automorphism, while a concrete implementation returns
only one of them.
The present algorithm uses full parent-code equality and the adaptive
second batch to implement it. We do not claim that the second batch
is necessary for every algorithm. The following alternative supplies
an orbit-membership interface with the same resource bounds; it is
a proof construction, not a benchmarked software implementation.

\paragraph{A marked-orbit alternative with stable anchors.}
Consider a source-attachment trial in the positive-excess core of
Section~\ref{sec:e4-positive-component-batch}.
Let $y$ be the selected ordinary-source leaf of the candidate $G$ and
$x$ its inserted source. Equality of complete marked-graph codes for
$(G,x)$ and $(G,y)$ tests whether $x$ and $y$ lie in the same
automorphism orbit. The marker needs a specific interface here:
use a secondary distinguished-vertex bit in each rooted colour,
while cycle anchors and component order continue to depend only on
the primary extra-arc endpoint colours. Treating the new marker as
an anchoring endpoint would not be justified by the unchanged-anchor
argument.

For each original spine and endpoint ordering, the secondary bit is
included in the rooted code but ignored when choosing those anchors.
The resulting word reconstructs the marked graph. Minimization over
the original spine choices and endpoint orderings is therefore a
complete invariant of $(G,x)$; equality is equivalent to the existence
of an automorphism taking $x$ to $y$. The size-first child order is
unchanged in form, and adding the bit is one recolouring, or a literal
on the newly inserted leaf. Both marked candidates thus have a
constant-size edit script relative to the original host.

After the first, unmarked batch has found the actual $y$, a second
batch can form the two marked codes for each trial. Their anchors
remain fixed and the same critical-ancestor and common-LCE arguments
apply. This adds only a constant factor to the number of variants.
Keeping a trial precisely when the two codes agree gives every child
class by the deletion-orbit transport argument above; strict extrema
of the original unmarked candidate codes still remove duplicates.
It is an alternative implementation of source-child acceptance with
the same asymptotic bounds, not an asymptotic improvement: it still
uses an adaptive marked batch and more than one marked variant per
trial. A single returned physical handle is not substituted for
this orbit test. The full graph class inherits the option through
the separate background fibres; no primary anchor is asserted for
an arbitrary unmarked zero-excess component.

\subsection{A general-height refinement with positive-excess components}
\label{sec:e4-positive-component-batch}

The unmarked cyclic components are the remaining obstruction to directly
using the heavy-path tree primitive for the whole E4 class.  A useful
restricted class removes that obstruction while retaining arbitrarily
long directed paths.  Allow each weak component to be either an isolated
sink or a component of positive branching excess.  The permitted isolated
sinks are essential: they preserve the exact-size padding argument.

Let $\mathcal P_k$ be the isolate-free simple digraphs of branching
excess $k$ in which every weak component has positive branching excess.
The empty graph is the sole member of $\mathcal P_0$.  The class at target
size $n$ consists precisely of
\[
 H\mathbin{\dot\cup}(n-|V(H)|)K_1^0,
 \qquad H\in\mathcal P_k,\quad |V(H)|\leq n.
\]
There is no bound on directed path length, indegree, or component order.
Uniform indegree and outdegree upper bounds may additionally be supplied.

\begin{theorem}[Near-linear full delay on the positive-component subclass]
\label{thm:e4-positive-components}
For fixed $k$ and $n\geq1$, this class can be generated isomorph-free with
deterministic full delay
\[
 O_k\bigl(n\log^3(n+2)\bigr)
\]
and $O_k(n\log^2(n+2))$ working words.  Loops and sinks are allowed;
the loopless variant and uniform degree upper bounds have the same
bounds.  This is a possibly disconnected class.  It is not the whole
E4 class, because nontrivial zero-excess components are excluded.
\end{theorem}

The proof uses Proposition~\ref{prop:e4-abr-rooted-batch}, including its exact
intrinsic tree code and its physical source-leaf selector.  The tree
primitive has a classical dynamic-sequence implementation; no priority
claim is made for fast dynamic tree isomorphism.  The work here is the
graph-level composition, the complete source-free inverse list, and the
full-delay argument.

\subsubsection{Source-free graphs have only constantly many directed sides}

The following observation does not need the positive-component
restriction and is useful independently of the heavy-path primitive.

\begin{lemma}[Source-free side representatives]
\label{lem:e4-sourcefree-sides}
Let $H$ be isolate-free, with excess $k$, and with no ordinary source.
Call a vertex \emph{exceptional} if its indegree or outdegree differs
from one.  There are at most $3k$ exceptional vertices.  Apart from
bare directed cycle components, the ordinary vertices form internally
disjoint directed paths between exceptional vertices, allowing equal
endpoints.  Count a direct arc between exceptional vertices as one
such \emph{side}.  If $s$ is the number of sinks, there are at most
$4k-s$ sides.

If $t$ distinct bare-cycle lengths occur, all source-free inverse-child
classes are represented by at most $4k+t+1$ trials: one subdivision
per side, one sink extension per sink, one subdivision per occurring
bare-cycle length, and one isolated-loop extension (an isolated
two-cycle in the loopless version).  In particular $t=0$ for
$H\in\mathcal P_k$; the isolated component extension is then disallowed,
so at most $4k$ trials remain.
\end{lemma}
\begin{proof}
Let $z$ count indegree-zero vertices, $s$ count sinks, and
$I=\sum_v\max\{d^-(v)-1,0\}$.  Since $m=|V(H)|-s+k$,
\[
 I+s=k+z.
\]
An indegree-zero vertex must have outdegree at least two, since isolated
sinks and ordinary sources are absent.  Hence $z\leq k$.  There are
at most $k$ vertices of outdegree at least two and at most $I$ vertices
of indegree at least two.  Every exceptional vertex is in one of these
sets or is a sink, because the indegree-zero vertices are already in
the branching set.  Thus their number $b$ satisfies
$b\leq k+I+s\leq3k$.

Starting with any outgoing arc of an exceptional vertex, follow the
ordinary vertices until the next exceptional vertex.  Such a walk
cannot enter an all-ordinary directed cycle: its entry would have a
second incoming arc and therefore be exceptional.  The resulting
sides have disjoint interiors, and every ordinary vertex outside a
bare-cycle component lies on one of them.  Their number is the total
outdegree of the exceptional vertices, namely
\[
 b-s+k\leq4k-s.
\]
No actual suppression is performed in this argument.  In particular,
parallel sides between the same endpoints do not violate simplicity
or invoke a forbidden shortcut reduction.

Subdividing any one arc on a fixed side gives isomorphic graphs: it
increases that side's number of anonymous ordinary vertices by one.
The chosen arcs need not be equivalent under an automorphism of the
host.  One trial per side therefore suffices.  Bare directed cycles
of a common length are interchangeable, and each is vertex-transitive,
so one trial per occurring length suffices there.  Sink extensions
give at most $s$ further trials, and the component extension gives one.
The complete inverse list has no other source-free case.  This proves
the bound $4k+t+1$.  A bare cycle has excess zero, so it and the new
isolated loop/two-cycle are excluded in $\mathcal P_k$.
\end{proof}

For unrestricted source-free hosts, $t=O(\sqrt{|V(H)|})$, since $t$
distinct positive cycle lengths occupy at least $t(t+1)/2$ vertices.
This does not by itself prove near-linear generation for the full
class: its source-bearing functional components and their canonical
cycle rotations still need an additional argument.

\subsubsection{All spine components now have intrinsic marked anchors}

Fix a functional spine of $H\in\mathcal P_k$ and order its $k$ extra
arcs. Give their source and target occurrences the usual $2k$ distinct
endpoint colours. A colour subset may be encoded by an $O_k(1)$-word
block of endpoint identifiers; colour operations and fixed-alphabet
comparisons are absorbed in the parameter factor. There is no assumption
that an arbitrary $2k$-bit mask fits in one $O(\log n)$-bit word.
Every weak component of this spine contains an
endpoint colour.  Otherwise no extra arc would meet that spine
component, which would consequently be an entire weak component of
$H$ of excess zero.  This contradicts the definition of $\mathcal P_k$.
There are therefore at most $2k$ spine components.

Use exactly the rooted code of the heavy-tree lemma: parentheses and
the root colour surround child codes sorted by
\[
             (\text{subtree size},\ \text{lexicographic tree code}).
\]
Subtree sizes are sorting metadata; they are \emph{not} printed inside
the code.  This code differs from the size-recursive type order used
in the bounded-path theorem.  The two algorithms use different fixed
canonical orders, which is permitted because no output order is
prescribed.

For a cyclic spine component, locate its least endpoint colour and
take as anchor the unique cycle root whose attached tree contains
that colour.  Start its root-tree word at this anchor, following the
directed cycle.  A sink component uses its sink-rooted tree.  Add
component-type and boundary tokens, and order components by their
least endpoint colour.  These minima are distinct because every
endpoint colour occurs once.  Thus the resulting marked-spine string
is intrinsic, has linear length, and reconstructs the marked partial
function.  Adding the encoded extra arcs reconstructs $H$.

Minimize the string over every spine choice and every ordering of the
extra arcs, at most $2^k k!$ possibilities.  Decode opening tokens in
order to obtain a canonical labelled graph $C_\dagger(H)$.  Isomorphic
graphs have corresponding choices and identical minima; an equal
minimum reconstructs isomorphic original graphs.  Equal unmarked
tree copies may be interchanged without changing the decoded labelled
graph.  This supplies a complete canonical normalization.
If several spine choices attain the same minimum, their labelled
decodes agree.  The physical leaves occupying a fixed canonical label
are therefore related by an automorphism of the original graph;
choosing either gives the same parent isomorphism class.

An ordinary source is unmarked in every spine.  Inserting or deleting
one only modifies its attached rooted tree; it changes neither the
spine component's set of endpoint colours nor the cycle root owning
its least colour.  Consequently every component anchor and the whole
component order stay fixed throughout the source-leaf batches.  This
is precisely where the positive-component restriction removes the
unmarked-cycle problem.

\subsubsection{A complete graph-level batch}

Preprocess the rooted forests of each marked host spine using
Proposition~\ref{prop:e4-abr-rooted-batch}. If its rooted trees have sizes
$n_i$ and receive $r_i$ supplied local variants, then
\[
 \sum_i n_i=|V(H)|,\qquad \sum_i r_i=O(|V(H)|+1).
\]
An insertion and a subsequent selected deletion affect at most two
rooted trees, so this second sum also holds in the adaptive parent
batch.  The primitive must be used in its arbitrary-$r_i$ form: a
small rooted tree may be queried many times, although the aggregate
number of supplied variants is linear.  Its preprocessing and
variant costs sum to $O_k(n\log^3(n+2))$ time and
$O_k(n\log^2(n+2))$ words. In particular, all persistent preprocessing
is local to these host queries; no dictionary grows with the number
of previously generated graphs.

Each changed rooted-tree code is a list of $O(\log(n+2))$ substrings
of its host code and a constant number of new literal tokens.  Embed
these pieces in the host's anchored component code.  Only constantly
many root-tree words change, while the component anchors and order
remain fixed.  Hence the whole candidate marked-spine code also has
$O(\log(n+2))$ pieces of a host marked-spine string.  This remains true
after the selected source deletion, including when the insertion and
deletion occur in different rooted trees or different spine components.

Concatenate all host marked-spine strings and, when required, the
explicit canonical code of a supplied departing child.  Their total
length is $O_k(n)$.  A static suffix-array/LCP/RMQ structure compares
any two host substrings by LCE in constant time.  Comparing two
whole candidate piece lists therefore takes $O_k(\log(n+2))$ time:
each equality step exhausts a piece, and a mismatch stops the
comparison.  Literal tokens are handled directly.  Minimize over
the parameter-only number of spine choices, and sort or select the
candidate graph codes.  The resulting $O_k(n\log^2(n+2))$ comparison
cost is dominated by the rooted primitive's bound.  Unlike temporary
type ranks, these strings have a fixed alphabet and can be compared
across batches after placing their host texts in one LCE structure.

The first batch must also choose the actual canonical source leaf.
The tree primitive supplies each root-tree's maximum pendant-chain
length and its first physical leaf, with the sink/cycle-root stopping
convention.  Preprocess static range maxima on the anchored cycle
root lists, resolving ties by their first position.  A candidate
changes constantly many entries, so a constant number of unchanged
range queries and changed-entry checks returns the new component
maximum and its first leaf. There are only $O(k)$ components: first
compute the global maximum of their values, then choose the first
component attaining that maximum in their fixed order and its stored
first leaf. This is not the first component with a positive value.
If the global maximum is zero, report that no ordinary source leaf
exists. Finally use the
marked spine that attains the graph's minimum code.  No long cycle
or full graph is rescanned for every candidate.  Physical leaf
identifiers belong to their actual descriptor occurrences, rather
than being stored once per abstract tree type.

Standalone canonization is also within the bound: preprocess each
rooted tree once, materialize the selected marked-spine string, and
decode it in linear additional time.  A canonical graph needed for
output or for a source-free parent can therefore be constructed in
$O_k(n\log^3(n+2))$ time and the stated workspace.

\subsubsection{Canonical parents, exact size, and complete gaps}

Use the original unrestricted reduction priorities with
$C_\dagger$ as the canonical normalization: ordinary source leaves
have priority, with maximum chain length and then canonical vertex
label deciding among them; the remaining rules retain their old
order.  Define $Q_\dagger$ by stripping isolated sinks after the
selected reduction.

Every reduction preserves the excess of the affected component and
its weak connectedness when that component survives.  A positive-excess
simple component cannot be a singleton.  Thus reducing a member of
$\mathcal P_k$ keeps every component positive; neither the isolated-loop
rule nor isolated-two-cycle rule applies.  In particular a selected
source deletion cannot create an isolated sink: that would require a
separate two-vertex path component, which has excess zero.  The sink
rule cannot create an isolate either: if its predecessor had indegree
zero, that predecessor would already have been an ordinary source of
higher priority; otherwise it retains an incoming arc.  Suppression
preserves surviving degrees.  Consequently $Q_\dagger=P_\dagger$ on
these cores, though defining it through stripping is harmless.

If a child has an ordinary source, its selected deletion shows that
its class is obtained by attaching a new ordinary source to a host
vertex.  The separate-path inverse is excluded by $\mathcal P_k$.
Transport through the parent isomorphism proves completeness of these
$|V(H)|$ trials.  A source-free graph cannot reduce to a source-bearing
graph under any remaining rule, so a source-bearing host has no other
child case.

For a source-bearing host, perform the first batch on these source
attachments, select their canonical deleted leaves, then perform
the second batch after those deletions.  Keep exactly the candidates
whose canonical parent code equals that of $H$.  The selected leaf
may be an old leaf rather than the inserted one; the full parent
equality is retained.  For a source-free host, each source attachment
has exactly one ordinary source, so its deletion necessarily returns
to $H$.  Their graph-code comparison is still needed to eliminate
duplicates and order the child query.

The source-free host's remaining children are covered by at most
$4k$ trials from Lemma~\ref{lem:e4-sourcefree-sides}.  For each,
construct its full canonical representative, select its actual
remaining reduction by an ordinary scan, and canonize its parent.
There is no need for a dynamic implementation of suppression priority.
There are only parameter-many such trials, so this adds only
$O_k(n\log^3(n+2))$ time.  Their explicit candidate codes
can be included with the host texts in the common LCE comparison
structure, at total length $O_k(n)$.  First/last/next/previous child
queries use the corresponding extremum of the accepted complete
codes; equal codes are retained only once.  A supplied departing
child can likewise be canonized once and included explicitly.

All local extensions are checked against the supplied degree bounds.
Source attachment increments one indegree; sink extension changes
one old outdegree from zero to one; subdivision preserves the old
endpoint degrees and introduces degree $(1,1)$.  Reductions and
isolated-sink padding preserve these upper bounds.  Whole-component
positivity is intrinsic and is preserved by allowed in-component
extensions; the forbidden separate zero-excess components are never
added.

The finite-root proof is unchanged: roots have at most $4k$ vertices,
or $5k$ in the loopless version.  Filter the parameter-only root
catalogue by membership in $\mathcal P_k$ and the degree bounds.
Removing all isolated sinks gives the stated bijection at target
size $n$, so every visited core already provides an exact-$n$ output.
The alternating all-output traversal needs only constantly many
parent and child queries in each complete gap, including
initialization and exhaustion.  No continuation by a long connected
padding chain is used.  Canonical normalization of a parent and
explicit output materialization fit the same bound.  Discard each
batch when its query finishes, retaining only a constant number of
graphs/codes and the depth-parity bit; there is no ancestor stack or
permanent output catalogue.  This proves the theorem.

For $k=0$ the only permitted exact-$n$ graph is the edgeless graph;
the empty target has an output exactly when $k=0$.  A zero indegree
or outdegree cap also permits only the edgeless graph.  Bounds use
the normalized word-input convention of the rest of the note.

\paragraph{What this does and does not settle.}
This theorem permits unbounded directed height and improves the
quadratic E4 construction on a structurally specified subclass.
Its storage is near-linear, not linear.  The use of heavy paths,
persistent sequence equality, and canonical construction is classical;
historical novelty of the full graph theorem has not been established.
The following fibre theorem restores the omitted components by a
different output construction. For the present marked-spine batch alone,
those components are substantial: with them present,
the stable marked cycle anchors used above are unavailable.  This
proof alone therefore does not assert near-linear full delay for the
whole class.  Section~\ref{sec:e4-functional-fibres} supplies a different
argument for those components by emitting nonempty background fibres.
Neither argument gives connected exact-size generation with the same
delay.
An optimized implementation of this combined generator is not provided.

\subsection{Degree-capped background iterators with full delay}
\label{sec:e4-capped-background}

The background lift can retain both degree caps. We prove the required
worst-case iterator contract explicitly; filtering a general tree stream
or invoking an amortized bound would not suffice.

\begin{lemma}[A copyable degree-capped rooted-forest iterator]
\label{lem:e4-capped-rooted-forest}
Fix word-sized integers $\Delta\ge1$ and $1\le r\le\Delta$.
Let $\mathcal T_{\Delta,r}$ be the unlabelled rooted trees whose root
has at most $r$ children and whose other vertices have at most
$\Delta$ children. Forests of exactly $q$ such trees and total size
$N$ have an explicit iterator with $O(N+1)$ full delay and
$O(N+1)$ working words. Its state can be copied in $O(N+1)$ time.
Initialization and exhaustion obey the same bound, uniformly in the
two caps. The empty forest occurs exactly at $N=q=0$; for $q>0$ the
class is nonempty exactly when $q\le N$.
\end{lemma}
\begin{proof}
This is a degree-capped, height-free specialization of the tied-forest
construction in Section~\ref{rl:tied-search}; we give the feasibility
and class-selection details because a CAT bound alone would not give
the asserted full delay.

Order rooted trees recursively by
\[
 (\,|T|,\ \deg_{\rm child}(\operatorname{root}T),\
       \text{the sorted word of child trees}\,).
\]
A tree is encoded by one size--arity token per vertex, in preorder.
Subtree sizes delimit its child tokens, so this is a canonical
$O(|T|)$-word encoding. The same order applies to every root-cap
subalphabet; children always belong to $\mathcal T_{\Delta,\Delta}$.

Every positive size is represented in $\mathcal T_{\Delta,r}$ by a
path. Therefore, for a lower tree $y$ of size $s$, a nondecreasing
word of $p\ge1$ trees at least $y$, with total size $R$, exists
exactly when
\begin{equation}
 \label{eq:e4-capped-forest-feasible}
 ps\le R.
\end{equation}
For sufficiency take $p-1$ copies of $y$ and one further copy when
$R-(p-1)s=s$, or a path of size $R-(p-1)s>s$ otherwise. The latter
tree exceeds $y$ by its size, independently of its shape. For $p=0$
feasibility is exactly $R=0$.

A tree of size $a$ and root arity $j$ exists precisely for
$(a,j)=(1,0)$, or for $a\ge2$ and
$1\le j\le\min(r,a-1)$. In the latter case its children form a
$j$-tree forest over $\mathcal T_{\Delta,\Delta}$ of total size
$a-1$. A witness consists of $j-1$ singleton children and a path
child on the remaining vertices.

Use exactly the mutually recursive tied tree/sequence tasks of
Lemma~\ref{rl:no-dead-ends}, with fixed root count in each sequence
task. At a sequence position the lower tree is the next reference
tree while tied, and the previous chosen tree after the tie is
released. A class $(a,j)$ is accepted only when the remaining
$p-1$ trees of total size $R-a$, all at least the selected tree,
pass~\eqref{eq:e4-capped-forest-feasible}. This depends on $a$, not
on the selected shape. If a selected tree equals its reference,
the reference suffix supplies a completion; if it is larger, the
shape-independent test supplies one. A tree task tied to a reference
of the same size and arity uses its reference child word. Induction
on size therefore proves completeness, uniqueness, lexicographic
order, and absence of dead branches. It also proves that a referenced
task returns its reference first and only larger objects afterwards.

The next nonempty class takes constant time. If $p=1$, its size is
forced to $a=R$; if $p\ge2$, the allowed sizes form the interval
$[1,\lfloor R/p\rfloor]$, intersected with the size lower bound.
At a fixed size the arity interval is $\{0\}$ at $a=1$ and
$[1,\min(r,a-1)]$ otherwise. Intersect this interval with the
non-strict lower class and the optional strict previous-class bound.
If the current size has no permitted arity, advance directly to the
next permitted size and its first arity. All sizes in the displayed
interval have at least one arity because $r\ge1$. Thus there is no
scan over empty size--arity classes, including at exhaustion.

Flattening the tasks into preorder decisions gives $O(N)$ tokens
and constant-size control records. Each visited decision has an
output completion, and each next-choice query costs constant time.
Depth-first traversal between consecutive leaves, including its
initial and final paths, consequently crosses $O(N)$ edges. As in
Theorem~\ref{rl:forest-linear}, store references as indices into
earlier completed sibling subtrees and record equality to a
reference by the one-bit first-output flag. No completed-tree
comparison or copied growing prefix is needed. Explicit token
arrays, continuation records, free list and resume stack total
$O(N)$ words and can be copied in $O(N)$ time. Writing an output
also costs $O(N)$. Infeasible and empty cases use the displayed
arithmetic tests.
\end{proof}

\begin{lemma}[Linear full delay with an indegree cap]
\label{lem:e4-capped-functional-background}
For any specified uniform indegree cap $\Delta\ge0$, all unlabelled
simple $N$-vertex digraphs of outdegree at most one and indegree at
most $\Delta$ have $O(N+1)$ full delay and $O(N+1)$ working words.
The same is true when loops are forbidden. States are explicit and
copyable within these bounds. The empty background has one output.
\end{lemma}
\begin{proof}
For $\Delta=0$ the only graph is the edgeless graph. Suppose
$\Delta\ge1$ and split a graph intrinsically into its sink-bearing
components $A$ and its cycle-bearing components $B$.

On $a>0$ vertices, the first part is a forest over
$\mathcal T_{\Delta,\Delta}$. Run
Lemma~\ref{lem:e4-capped-rooted-forest} for root counts
$q=1,\ldots,a$. Every block is nonempty by the path witness, so
transitions between blocks preserve linear full delay. At $a=0$
there is just the empty forest.

For a connected cyclic component, each cycle root already receives
one incoming cycle arc (also when that arc is a loop). Its attached
tree must therefore lie in $\mathcal T_{\Delta,\Delta-1}$.
When $\Delta\ge2$, fix cycle length $k$ and generate an unordered
forest of $k$ such trees of total size $b$. Construct its distinct
ordered tree alphabet and multiplicities in linear time, as in
Lemma~\ref{rl:alphabet}, and then generate all fixed-content
necklaces using Theorem~\ref{thm:necklace-linear}. Every forest has
at least one necklace. The forest and necklace iterators, alphabet
construction, output copying, and block transitions therefore have
$O(b)$ full delay and $O(b)$ explicit state. Run the nonempty cycle
length blocks $1\le k\le b$, or $2\le k\le b$ in the loopless
class. A path attached to one cycle position is a witness for every
one of these blocks. For $\Delta=1$, the attached trees must all be
singletons; generate the unique pure cycle directly, avoiding empty
cycle-length blocks.

Thus at each size $b\ge1$ (or $b\ge2$ without loops) there is a
nonempty, copyable linear-delay connected catalogue. Generate all
component-size partitions with minimum part one (or two), and
apply Lemma~\ref{rl:catalogue-composition}. Such partitions have
the direct linear successor described in
Corollary~\ref{rl:fixed-disconnected}; no arbitrary-size-set
preprocessing is needed. This gives a linear full-delay catalogue
for $B$. Its size-zero catalogue is the singleton empty graph;
in the loopless case size one is the sole forbidden size.

Finally run the Cartesian products of the $A$ and $B$ catalogues
over $a+b=N$, skipping the known impossible loopless value $b=1$.
Every other product is nonempty. A complete carry, reset, split
transition, initialization or exhaustion costs $O(N+1)$, and the
two iterator states have that same total size. The intrinsic
sink/cycle split proves uniqueness. Each output is a partial
functional digraph satisfying the indegree cap; conversely all
such digraphs have exactly this decomposition.
\end{proof}

\paragraph{Attribution and scope.}
Degree-restricted rooted-tree generation is classical
\cite{Li1996,LR1999}. Li's parenthood-restricted construction is
analysed as CAT and explicitly contains dead partial prefixes;
that analysis alone is not used as a worst-gap theorem here.
The two lemmas instead spell out a restricted instance of the
note's existing tied-forest and fixed-content necklace interfaces.
No new general principle for rooted-tree generation is claimed.
The positive-core fibre argument may now use
Lemma~\ref{lem:e4-capped-functional-background}, so its existing
indegree cap and outdegree cap can both be retained in the full
possibly disconnected theorem. Connectedness does not follow from
this fibre construction.

\subsection{Restoring every zero-excess component by nonempty output fibres}
\label{sec:e4-functional-fibres}

The positive-component theorem need not solve canonical rotation inside
an unmarked functional component. Those components can instead be
generated by the existing functional-graph algorithms, in a separate
nonempty output fibre. This changes the output assigned to a core,
while retaining its fast parent and child queries.

Concretely, a search state records only the components with positive
branching excess. Its fibre consists of all permitted partial-functional
backgrounds that fill the remaining vertices. The search can therefore
reuse the positive-component parent, while a separate iterator supplies
the outputs attached to that state. The lemmas below account for both
parts of this construction, including transitions between fibres.

\begin{lemma}[Linear-delay partial-functional backgrounds]
\label{lem:e4-partial-functional-background}
All unlabelled simple $N$-vertex digraphs of outdegree at most one can
be listed with $O(N+1)$ full delay and $O(N+1)$ words. The loopless
class has the same bounds. Each state is explicit; initialization
and exhaustion satisfy the same time bound. The empty background has
one output.
\end{lemma}
\begin{proof}
Every component either is a tree directed toward its unique sink or
contains a directed cycle, in which case every vertex has outdegree
one. Split the background intrinsically as $A\mathbin{\dot\cup}B$,
where $A$ is the sink-rooted forest on $a$ vertices and $B$ is an
ordinary functional digraph on $b=N-a$ vertices.

To generate $A$, generate an unlabelled rooted tree on $a+1$ vertices
and remove its distinguished root and incident arcs. Its child trees
are exactly the unordered multiset of sink-rooted components.
Conversely, add one distinguished root and direct each component
sink toward it. This is a bijection, including $a=0$.
Theorem~\ref{rl:forest-linear} supplies linear full delay for a rooted
tree of prescribed size and height, with one root. For size $a+1>1$,
every height $1,\ldots,a$ is feasible: a path of that height with the
remaining vertices attached as leaves to its root is a witness.
Visit these nonempty height blocks in order; at a boundary, one
exhaustion and one initialization each cost $O(a+1)$. For $a=0$,
height zero gives the singleton auxiliary-root tree. Thus all the
needed forests have a linear-delay generator and linear state,
without assuming that a CAT bound alone supplies worst-case delay.

For $B$, use Theorem~\ref{thm:elem-dpt-linear}. In the loopless case,
restrict the connected DPT reverse-search tree to cycle length at
least two. A parent increases cycle length by one, so the restriction
is ancestor-closed. A node of cycle length two has no retained child;
at greater cycle length the original child queries apply. Siblings
have the same cycle length, so their queries need no scan through
rejected siblings. The linear query and alternating-output proof is
unchanged. A connected object exists at every size $b\geq2$, namely
the pure cycle. Proposition~\ref{prop:arbitrary-cursor}, using size
partitions with minimum part two, then gives linear full delay for
all loopless $B$. The only forbidden total size is $b=1$; $b=0$
has the unique empty graph. No quadratic preprocessing or scan of
empty parameter classes is involved.

For each split $a+b=N$, run the Cartesian product of the forest and
functional iterators, resetting the inner iterator when the outer
one advances. Every factor catalogue is nonempty, except for the
single known loopless case $b=1$, which is skipped directly. Each
carry, reset, initialization, and exhaustion costs $O(N+1)$. Moving
to the next retained split has the same bound. Materializing the
disjoint union takes $O(N+1)$ additional time. The decomposition by
sink-bearing versus cycle-bearing components proves uniqueness and
completeness, and the two live iterator states occupy $O(N+1)$ words.
\end{proof}

\begin{theorem}[Near-linear full delay for all exact branching excess]
\label{thm:e4-general-heavy-fibres}
For fixed $k$ and $n\geq1$, all unlabelled $n$-vertex simple directed
graphs of exact branching excess $e_+=k$, with loops and sinks allowed,
can be generated with deterministic full delay
\[
 O_k\bigl(n\log^3(n+2)\bigr)
\]
and $O_k(n\log^2(n+2))$ working words. The loopless version and
specified uniform indegree and outdegree upper bounds have the same
bounds. No connectedness requirement is asserted in this theorem.
For $k=0$ the direct background generator is linear, also with caps.
\end{theorem}
\begin{proof}
Every graph has the unique intrinsic decomposition
\[
 G=H\mathbin{\dot\cup}B,
\]
where $H$ contains all weak components of positive branching excess
and $B$ contains all components of zero branching excess. Since
$e_+$ is a sum of nonnegative vertex contributions, a zero-excess
component has outdegree at most one at every vertex. Thus $H$ is
a core in $\mathcal P_k$ and $B$ belongs to
Lemma~\ref{lem:e4-partial-functional-background}, of size
$N=n-|V(H)|$. With an indegree cap, use the copyable capped iterator
of Lemma~\ref{lem:e4-capped-functional-background} instead, retaining
that same cap in the positive-core traversal. Distinct pairs give
nonisomorphic graphs, because an
isomorphism preserves the component excesses and hence the split.

Traverse the positive-core forest of
Theorem~\ref{thm:e4-positive-components}, truncated at size $n$.
At each designated alternating-output event for a core $H$, emit
\emph{the entire fibre} of backgrounds of size $N$, instead of
emitting only the isolated-sink padding. Every such fibre is nonempty:
the edgeless $N$-vertex background is always present, including in
the loopless class. The core traversal therefore has no unproductive
visited nodes.

Inside one fibre, background generation and writing the full
$n$-vertex disjoint union cost $O(n)$ per output. Between fibres,
first exhaust the old background iterator in $O(n)$ time, then make
the constant number of core parent/child queries supplied by the
alternating all-output lemma, and initialize the next background
iterator in $O(n)$ time. Thus inter-fibre delay is bounded by the
same near-linear core-query cost. The first fibre, the last fibre,
and transitions between finite roots satisfy the same accounting;
the parameter-only root search is already included. Emit a whole
fibre before resuming the core traversal, so no background state is
retained at ancestor cores.

For uniqueness of the representative, place the canonical positive
core first and then the forest and cyclic-background blocks in
their respective generation representations. No global sorting of
components from different catalogues is necessary: the positive,
sink-bearing zero-excess, and cyclic zero-excess parts are intrinsic.
Decoding these blocks to an adjacency list costs $O_k(n)$ time.

The background state adds only $O(n)$ words to the positive-core
query workspace. Retain the current core, the departing child needed
for stateless sibling search, one parity bit, and the active background
state. No ancestor stack or output catalogue is needed. This proves
the delay and space claims.

If the outdegree cap is at least one, every background already satisfies
it, while the positive-core traversal enforces the cap on $H$.
A cap of zero permits only the edgeless graph, with $k=0$; a cap of
one excludes $k>0$. For $k=0$, the only core is empty and the algorithm
is precisely the linear background generator. An indegree cap of
zero likewise leaves only the edgeless graph. For positive indegree
caps, Lemma~\ref{lem:e4-capped-functional-background} supplies the
same linear full-delay and explicit-state interface, uniformly in
the cap. The edgeless background remains a witness at every residual
size, so none of the full-gap argument changes. The empty target is
handled separately. Connected exact-size generation does not follow
from nonempty background fibres.
\end{proof}

\paragraph{Status and comparison.}
The rooted-tree, functional-graph, and Cartesian-product generators
are established ingredients or earlier proved refinements in this
note. The fibre decomposition is elementary. Its role is to connect
the marked positive-core algorithm to the full possibly disconnected
exact-excess class without requiring fast dynamic canonical rotation
of unmarked cycles. The theorem is an improvement of the examined
E4 construction; historical priority for this complete combination
still requires an independent prior-art review. The proof does not
constitute a benchmarked optimized implementation, and it does not
improve the already linear $k=0$ functional-background case.

\clearpage

\normalsize
\section{Weighted alphabets and recursive indexing}
\label{app:weighted}
\subsection{Polynomial indexing of cycles over an implicit weighted alphabet}
\label{sec:weighted-cycle-oracle}

This is an explicit oracle-closure theorem and proof. No historical
priority is claimed for its standard ingredients.
The ingredients are the standard prefix-avoidance automaton, transfer-matrix
counting, Burnside's lemma, and binary-search unranking. Relevant predecessors
include Kociumaka--Radoszewski--Rytter~\cite{KRR2016},
Kopparty--Kumar--Saks~\cite{KKS2016}, Adamson~\cite{Adamson2021},
Sawada--Williams~\cite{SW2017}, and Hartman--Sawada~\cite{HS2019}.
Related later decoding results for bounded-weight universal cycles
concern a more specific task. \cite{GIJS2026}
The modest point isolated here is that the alphabet need not be
enumerated: its positive-weight classes can be exponentially large.

\paragraph{A small example before the general construction.}
Take letters $a<b<c$ with weights $1,2,2$. The weight-three cycles are
$ab$, $ac$, and $aaa$. In length-first order they occur in exactly that
order. The first two form a block of length two; the last forms a block
of length three. For the length-two block, the number of representatives
strictly below threshold $ac$ is one, and strictly below the noncanonical
threshold $ba$ is two. A ranking oracle must therefore accept thresholds
which are not themselves valid representatives. The general construction
does the same job when the two letters of weight two are replaced by an
exponentially large, implicitly indexed family.

\paragraph{Oracle assumptions and order.}
Let $\mathcal A=\bigsqcup_{m\ge1}\mathcal A_m$ be a graded class of objects
of positive integral weight, with finite $a_m=|\mathcal A_m|$.
For each $m$, fix a bijection
$r_m:\mathcal A_m\to\{0,\ldots,a_m-1\}$.
Assume uniform count, rank, and unrank algorithms for these bijections, with
polynomial bit cost in $m$ and the input/output encoding lengths. For inputs
of weight at most $n$, assume these lengths and
\[
 B(n)=\left\lceil\log_2\left(2+\sum_{m=1}^n a_m\right)\right\rceil
\]
are polynomial in $n$. The weight of an input object must also be recoverable
in polynomial time. Equivalently one may take these procedures as oracles,
charging their actual bit costs separately.

Order letters by $(m,r_m(a))$, with size first. On the finite alphabet
$\Sigma_n=\bigsqcup_{m=1}^n\mathcal A_m$, this gives ordinals
$0,\ldots,q-1$, where $q=\sum_{m\le n}a_m$.
The interval of ordinals for weight $m$ is $[s_m,s_m+a_m)$, where
$s_m=\sum_{i<m}a_i$. An ordinal can be converted to the pair $(m,r)$ by
searching these $n$ intervals, without unranking an actual object.

\begin{theorem}[Cycle closure under explicit oracle assumptions]
\label{thm:weighted-cycle-closure}
Under these assumptions, the objects of $\Cyc(\mathcal A)$ of total weight $n$
can be counted, ranked, and unranked in polynomial bit time and polynomial
space in $n$. For each weight $n$, the order used is first the number of
letters and then lexicographic order of the least cyclic rotation, using the
letter order above. The procedures do not enumerate $\Sigma_n$.

More precisely, for fixed letter count $1\le k\le n$ and any threshold
$w\in\Sigma_n^k$, not necessarily canonical and not necessarily of total
weight $n$, the number of canonical cycles of weight $n$, length $k$, and
representative strictly smaller than $w$ is polynomial-time computable.
The scalar trace recurrence below uses $O(k^2n^2+k^3)$ arithmetic operations on
$O(kB(n)+\log k)$-bit integers and $O(kn)$ such integer cells. These are conservative bounds for the refined implementation, not optimality claims.
\end{theorem}

\paragraph{Proof roadmap.}
First we recognise periodic words whose every rotation is at least a
given threshold. Second we aggregate letters of equal weight into
polynomial edge weights and count closed walks. Third Burnside's lemma
corrects for periodic words with nontrivial stabilisers. Finally, counts
below arbitrary thresholds allow binary search for successive letters.
The unique-closed-path lemma is crucial: without it a trace could count
one labelled word several times.

\paragraph{A threshold automaton.}
Fix a nonempty word $w=w_1\cdots w_k$. Let
\[
 \mathcal F_w=\{w_1\cdots w_b a:0\le b<k,\ a<w_{b+1}\}.
\]
This forbidden set is represented implicitly. An infinite periodic word has
every length-$k$ window at least $w$ if and only if it contains no factor in
$\mathcal F_w$: the first differing letter in a smaller window gives such
a factor, and such a factor makes the window at its starting point smaller.

Use states $0,\ldots,k-1$. State $s$ represents the proper prefix
$w_1\cdots w_s$. Let $\mathcal B_s$ consist of $0$ and all positive $b\le s$
for which $w_1\cdots w_b$ is a suffix of $w_1\cdots w_s$; in particular
$s\in\mathcal B_s$. Set
\[
 H_s=\max_{b\in\mathcal B_s}w_{b+1}.
\]
Upon reading letter $a$, reject if $a<H_s$. Otherwise move to the length of
the longest proper prefix of $w$ which is a suffix of
$w_1\cdots w_s a$. In particular, $a>H_s$ moves to state $0$; when $a=H_s$
there is one fixed destination $e_s$. A complete match with $w$ is allowed,
and falls back to the longest proper border. This is important: the
inequality being enforced is $\ge w$, not $>w$.

\begin{lemma}[Finite-memory and unique closed-path property]
For any nonempty word $u$ of length $d$, the nonrejecting automaton has
exactly one closed path labelled $u$ if the infinite periodic word
$u^\infty$ avoids $\mathcal F_w$, and no such path otherwise.
\end{lemma}
\begin{proof}
Ignoring rejection, the state update is the ordinary longest-prefix/suffix
update. Its possible active shorter prefixes are exactly the borders of
the longest active prefix. Thus rejection detects every newly completed
member of $\mathcal F_w$.

After reading at least $k-1$ letters, the ending state, whenever the path
has not rejected, is determined by the final $k-1$ letters alone: no proper
prefix of $w$ is longer. This is true even when the initial state was not
reachable from the empty state. For $k=1$ the automaton has only state $0$.

If a closed path labelled $u$ exists, repeat it sufficiently often. Every
factor of length at most $k$ in $u^\infty$ then occurs entirely in the read
labels, so no forbidden factor can occur. Conversely, for an avoiding
periodic word, at each position assign the state given by the longest
proper prefix of $w$ matching the preceding infinite history. These states
obey the nonrejecting transition rule and repeat after $d$ positions,
giving a closed path.

Finally, if there were two closed starting states for the same label word
$u$, repeat $u$ until at least $k-1$ letters have been read. Finite memory
forces their ending states to coincide. Closedness says the ending states
are the respective starting states, proving uniqueness.
\end{proof}

\paragraph{Weighted aggregation.}
Let $M_w(z)$ be the $k\times k$ transition matrix, with an edge labelled by
letter $a$ weighted $z^{\wt(a)}$. At state $s$, the letters greater than
$H_s$ all go to $0$, and the single letter $H_s$ goes to $e_s$. Hence
\[
 (M_w(z))_{s,0}\mathrel{+}=\sum_{m=1}^n g_m(H_s)z^m,
 \qquad
 (M_w(z))_{s,e_s}\mathrel{+}=z^{\wt(H_s)},
\]
where $g_m(b)=|\{a\in\mathcal A_m:a>b\}|$.
If $b$ has weight $h$ and within-class rank $r$, these coefficients are
\[
 g_m(b)=\begin{cases}0&m<h,\\a_h-r-1&m=h,\\a_m&m>h.\end{cases}
\]
The two contributions are added when their destinations coincide. There
are at most two distinct destination states in each row. No sum over the
individual letters of a weight class is performed.

For the example above with $w=ac$, the states are $0,1$ and the matrix is
\[
 M_{ac}(z)=\begin{pmatrix}2z^2&z\\z^2&0\end{pmatrix}.
\]
At state $0$, the letters $b,c$ reset and $a$ matches the first prefix
letter. At state $1$, only $c$ can complete a nonrejecting transition.
Thus $[z^3]\tr(M_{ac}^2)=2$: the labelled words are $ac$ and $ca$.
After quotienting by their two rotations there is one cycle at least
$ac$, and hence one of the two weight-three, length-two cycles lies
strictly below it. The calculation illustrates both weight aggregation
and the distinction between labelled words and rotation classes.

The preceding lemma gives the exact identity
\[
 [z^t]\tr(M_w(z)^d)
 =|\{u\in\Sigma_n^d:\wt(u)=t,\ u^\infty\text{ avoids }\mathcal F_w\}|.
 \tag{WC1}
\]
Uniqueness is necessary here: traces of arbitrary deterministic automata
can count the same cyclic label word multiple times.

\paragraph{Burnside, including all periodicities.}
Let $C_{n,k}^{\ge w}$ count length-$k$, weight-$n$ cycles whose least
rotation is at least $w$. This condition is invariant under rotation.
A word fixed by a rotation with $r$ equal repetitions has the unique form
$u^r$, with $|u|=k/r$ and $\wt(u)=n/r$. There are $\varphi(r)$ such
rotations of $k$ positions. Equation (WC1) and Burnside's lemma therefore give
\[
 C_{n,k}^{\ge w}=
 \frac1k\sum_{r\mid\gcd(n,k)}\varphi(r)
 [z^{n/r}]\tr(M_w(z)^{k/r}).
 \tag{WC2}
\]
No primitivity assumption is made. The automaton keeps the full threshold
$w$ even for the smaller exponents $k/r$; this avoids replacing a periodic
comparison by an unjustified comparison with a truncated threshold.

Writing $A_n(z)=\sum_{m=1}^n a_mz^m$, the total number is the standard
weighted cycle-index formula
\[
 C_{n,k}=\frac1k\sum_{r\mid\gcd(n,k)}\varphi(r)
 [z^{n/r}]A_n(z)^{k/r}.
 \tag{WC3}
\]
Consequently the desired strictly-below rank is
$R_{n,k}(w)=C_{n,k}-C_{n,k}^{\ge w}$.

For completeness, primitive cycles can also be handled without changing
the threshold automaton. Let $P_{n,k}^{\ge w}$ denote the number of
primitive labelled words of length $k$, weight $n$, and least rotation
at least $w$. Unique primitive-root decomposition and ordinary divisor
inversion give
\[
 P_{n,k}^{\ge w}=\sum_{r\mid\gcd(n,k)}\mu(r)
 [z^{n/r}]\tr(M_w(z)^{k/r}).
 \tag{WC4}
\]
Dividing (WC4) by $k$ counts the corresponding primitive cycles. Each smaller
power is still tested against the original full threshold $w$. Merely
comparing a shorter word with a truncated threshold is unsafe without
additional boundary conditions. For example, $u=01$ and $w=0102$ satisfy
$u=w_{(2)}$ but $u^2<w$; and for $w=0100$ the same $u$ satisfies
$u=w_{(2)}$ but $u^2>w$.

\paragraph{Dynamic program and bit bound.}
For each initial state $s$, count paths of lengths $0,\ldots,k$, recording
their ending state and weight $0,\ldots,n$. At a given length, this uses
$O(kn)$ cells. Each row has at most $n+1$ weighted transition coefficients,
so one length update takes $O(kn^2)$ arithmetic operations. Repeating for
$k$ lengths and $k$ initial states costs $O(k^3n^2)$ operations. Accumulate
the diagonal counts in a length/weight table, also of $O(kn)$ cells.
Only the previous and current length tables for one initial state are
needed. Naive border and equal-target preprocessing costs $O(k^3)$
symbol operations. Coefficients and ordinals are available from the
$n$ class counts and the threshold's $k$ within-class ranks.

There are at most $q^k$ words, and summing diagonal counts or Burnside
summands adds only a factor polynomial in $k$. All integers have
$O(k\log(2+q)+\log k)=O(kB(n)+\log k)$ bits. Thus even elementary
integer arithmetic makes the above bit cost polynomial. Divisions by $k$
in (WC2) and (WC3) are exact. Here polynomial means polynomial in the total
weight $n$, not in $\log n$ when numeric weights are binary encoded.

\paragraph{A scalar recurrence for all required traces.}
In the notation above, set $\ell=k$, retain the thresholds $H_s$, and let $f(s)$ be
the destination of the equality transition. The sparse transition matrix has the more specific form
\[
 M(z)=E(z)+u(z)e_0^{\mathsf T},\qquad
 E_{s,f(s)}(z)=z^{\operatorname{wt}(H_s)},\qquad
 u_s(z)=F_s(z):=\sum_{a>H_s}z^{\operatorname{wt}(a)}.
\]
Here $f(s)=e_s$ is the equality destination; each row of $E$ has
exactly one monomial entry. The reset and equality contributions are
added if $f(s)=0$, but their letter sets remain disjoint.
Introduce $x$ to mark the number of letters, keeping $z$ for their
total weight. Define $s_j=f^j(0)$ and
$W_j=\sum_{i=0}^{j-1}\operatorname{wt}(H_{s_i})$, with $W_0=0$.
For $1\le j\le\ell$ put
\[
 R_j(z)=z^{W_{j-1}}F_{s_{j-1}}(z),\qquad
 R(x,z)=\sum_{j=1}^{\ell}x^jR_j(z)
       \pmod{x^{\ell+1},z^{n+1}}.
\]
Thus $R_j$ counts a path starting at state zero, taking $j-1$ equality
steps and then one strict reset to zero.

For $P_0(z)=1$, calculate successively
\begin{equation}
 P_d(z)=\sum_{j=1}^dR_j(z)P_{d-j}(z),\qquad 1\le d\le\ell.
 \label{eq:cycle-renewal-P}
\end{equation}
All polynomials are truncated after degree $n$. If $T_{E,d}(z)=\tr E(z)^d$,
the required traces are
\begin{equation}
 \tr M(z)^d=T_{E,d}(z)+\sum_{j=1}^d jR_j(z)P_{d-j}(z).
 \label{eq:cycle-renewal-trace}
\end{equation}
These identities retain the original length-$\ell$ threshold in every
divisor term; the shorter power $d$ does not replace that threshold.

To prove them, work first in formal series in $x$, so that $I-xE$
is invertible. The rank-one determinant identity gives
\[
 \det(I-xM)=\det(I-xE)
 \bigl(1-xe_0^{\mathsf T}(I-xE)^{-1}u\bigr)
 =\det(I-xE)(1-R).
\]
The last equality is modulo $x^{\ell+1}$: the unique equality path
from zero computes the displayed coefficients of $R$.
The classical trace--determinant identity
\cite[Proposition~V.6(ii), pp.~337--338]{FS2009} now yields
\[
 \sum_{d\ge1}\tr M^d x^d
 =\sum_{d\ge1}\tr E^d x^d+
       \frac{x\,\partial R/\partial x}{1-R}.
\]
Since $P=(1-R)^{-1}$, coefficient extraction proves
\eqref{eq:cycle-renewal-P}--\eqref{eq:cycle-renewal-trace}.
The argument uses rational formal identities only to prove the formulas;
their evaluation uses nonnegative integer additions and multiplications.

The functional graph of $f$ supplies $T_{E,d}$ directly. Every directed
cycle $C$ of length $h_C$ and total equality-edge weight $v_C$ contributes
\[
 h_C z^{dv_C/h_C}\quad\hbox{if }h_C\mid d,
\]
and contributes zero otherwise. All cycles are included, not only the
cycle reached from zero. For example, for threshold $ba$ over $a<b$,
one has $H=(b,b)$ and $f=(1,1)$. There is no strict reset, so $R=0$,
but the equality cycle at state one contributes $z^{d\operatorname{wt}(b)}$.
Ignoring this cycle would give an incorrect zero trace.

The recurrence also controls intermediate bit lengths. A term of $P$
is a concatenation of equality paths ending in strict resets. Given
the starting state zero and the actual letters, determinism identifies
every reset position uniquely: $a=H_s$ is equality and $a>H_s$ is reset.
This remains true when both transitions have destination zero.
Consequently $P_d$ counts a subset of length-$d$ words, rather than
multiple decompositions of one word. Its coefficients have
$O(\ell B)$ bits for $B=\lceil\log_2(2+q)\rceil$.
If, additionally, $a_j\le C^j$ for a fixed $C$, the number of all words
of total weight $w$ is at most $2^{w-1}C^w$ for $w\ge1$; thus every
coefficient truncated at weight $n$, including these intermediates,
has $O(n)$ bits. Polynomial factors from traces or summands add only
$O(\log(n+2))$ bits.

There are $O(\ell^2)$ polynomial products, each with a shifted tail
polynomial $R_j$ whose coefficients have at most $B$ bits. With
$\beta$-bit intermediate coefficients, their elementary bit cost is
$O(\ell^2n^2\beta B)$. Multiply a completed convolution by $j$ when
forming~\eqref{eq:cycle-renewal-trace}; the extra
$O(\ell^2n\beta\log(\ell+1))$ cost is absorbed by the same bound.
Storing the $P_d$ and required traces costs $O(\ell(n+1)\beta)$ bits,
in addition to the threshold and tail data. Hence one threshold query
costs $O(n^5B^2)$ bits in the generic interface, and $O(n^6)$ bits
when $a_j\le C^j$ with fixed $C$. This improves the earlier direct
trace evaluation in this note; the determinant, renewal and transfer-
matrix principles themselves are classical.

\begin{lemma}[Weight-aware flat-word unranking]
\label{lem:weight-aware-unrank}
Suppose a family of words of fixed length $\ell$ and total positive
weight $n$ is listed lexicographically over a size-first alphabet with
grade counts $a_w$. Its arbitrary-threshold strictly-below oracle
suffices to unrank an output with letter weights $w_1,\ldots,w_\ell$
using
\[
 O\!\left(\ell+\sum_i\log(w_i+1)+\sum_i\log(a_{w_i}+1)\right)
\]
threshold calls. In particular the number is $O(n)$ if $a_w\le C^w$
for a fixed $C>1$. This applies to canonical necklaces and bracelets,
without requiring all words to belong to the family.
\end{lemma}
\begin{proof}
Write $R_{n,\ell}(v)$ for the number of family members strictly below
an arbitrary word $v$ of length $\ell$. Retain the target's global
zero-based rank $r$. Suppose its already chosen prefix is $p$.
Its valid completions form one lexicographic rank interval; retain
the exclusive upper endpoint $u_p$ of that interval. Initially this
is the full length-block count. For ordinals $0\le x<q$, put
\[
 F_p(x)=R_{n,\ell}(p\,x\,0^{\ell-|p|-1}),\qquad F_p(q)=u_p.
\]
The last equality is a known interval endpoint, not a threshold
containing the nonexistent ordinal $q$. Let
$A_t=\sum_{w\le t}a_w$, with $A_0=0$. The desired next letter has
weight $w$ precisely when $w$ is the first integer satisfying
\[
 F_p(A_w)>r.
\]
Indeed $F_p(A_t)$ is the rank boundary after all next-letter grades
at most $t$. Empty grades merely produce equal consecutive
boundaries and cannot be selected.

Query this predicate at $t=1,2,4,\ldots$, capped at
$M=n-\operatorname{wt}(p)-(\ell-|p|-1)$, and then binary search
between its last false and first true positions. The final capped
position is true because the remaining letters have positive weight.
This locates the actual weight $w$ using $O(\log(w+1))$ queries.
Next binary search only within the ordinal interval
$[A_{w-1},A_w)$, using $F_p(x)\le r$, to select the letter $a$.
This takes $O(\log(a_w+1))$ further queries. Set
$u_{pa}=F_p(a+1)$, using the known endpoint when $a+1=q$.
This costs at most one additional query and maintains the invariant.
No arbitrary-word sentinel is submitted to the threshold oracle.

Summing these costs gives the displayed output-sensitive query bound.
When $a_w\le C^w$, positivity and $\sum_iw_i=n$ make this $O(n)$.
The grade endpoints are prepared once from the existing count table;
this adds $O(nB)$ bit operations and bits when their ordinals have
at most $B$ bits. Only ordinal symbols are used in internal queries;
actual output letters are decoded afterwards.
\end{proof}

The same query bound holds for words of variable length at fixed total
positive weight, provided the interface supplies cumulative next-letter
prefix boundaries at the stated query cost. No two such words are
proper prefixes of one another. Use the remaining weight itself as
the grade-search cap $M$ and stop when it is zero. The prefix interval,
empty-grade and within-grade arguments are unchanged. In particular
this version applies to sorted component words when their multiset-tail
oracle supplies those boundaries; it does not require reordering them
by their number of components.

The lemma concerns one flat word whose letter weights sum to $n$.
It must not be applied across all recursive child-word choices in a
tree: their weights can sum to $\Theta(n^2)$ along a path. Nor does it
remove the separate output-letter decoding charge. The generic
unranking bounds in unrestricted $B$ remain valid; the lemma sharpens
their exponential-grade specializations.

\paragraph{Ranking and unranking.}
For ranking a cycle, encode its letters by $(m,r_m)$, take the least
rotation, and evaluate $R_{n,k}$ at it. Taking a least rotation may be
done by any polynomial algorithm; linear-time rotation selection is not
needed for this theorem.

For unranking, use zero-based rank $r<C_{n,k}$. Suppose prefix $p$ of the
target is known and the next position is $i$. For an ordinal $a$, define
the threshold
\[
 b(p,a)=p\,a\,0^{k-i}.
\]
This is the least word with prefix $pa$, regardless of its weight and
whether it is canonical. The target's next letter is exactly the largest
$a\in\{0,\ldots,q-1\}$ for which $R_{n,k}(b(p,a))\le r$.
For letters no larger than the target's letter the threshold does not
exceed the target; for larger letters the threshold exceeds it and hence
its rank is at least $r+1$. Binary search finds $a$ using $O(\log(2+q))$
rank evaluations. Repeating at most $k$ times uses
$O(k\log(2+q))$ evaluations. All searches operate on ordinals; the class
unrank oracles are called only for the final $k$ letters.

Finally, compute (WC3) for $k=1,\ldots,n$. The rank in the stated
length-first order is
\[
 \sum_{j<k}C_{n,j}+R_{n,k}(w).
\]
For unranking, select the unique nonempty length block containing the
rank, subtract its starting offset, and use fixed-length unranking.
This proves the theorem without comparing words of different lengths.
The weight-zero class, if the empty cycle is allowed, consists of that
single object. For positive weight an empty alphabet gives no objects.

\paragraph{Scope and limits.}
Positivity of letter weights is essential for the bound $k\le n$ and
finiteness of the variable-length class. Count/rank/unrank must use the
same prescribed within-class order. A different global letter order
requires an efficient threshold-count oracle $g_m(b)$; arbitrary ordering
does not follow from the stated class oracles. The theorem is a closure
statement for one cycle construction (and fixed finite compositions),
not a proof for arbitrary recursively specified classes. In particular
it does not by itself prove the required tree or multiset oracles.

\begin{corollary}[Other compatible letter orders]
The polynomial-time conclusion remains valid for any total order on
$\mathcal A$ admitting polynomial-time comparison, provided each
within-class rank/unrank bijection uses the restriction of that order.
No global rank or select oracle for the union alphabet is required.
\end{corollary}
\begin{proof}
For every threshold letter $b$ and every size $m\le n$, binary search
through the ranks of $\mathcal A_m$, using unranking and comparison,
computes $g_m(b)$ in $O(\log(2+a_m))$ oracle calls. The automaton and
weighted matrix therefore remain polynomial-time constructible. Find the
least letter of $\Sigma_n$ by comparing the least letters of its nonempty
size classes. In the unranking step, replace binary search over global
ordinals by at most $n$ binary searches, one in each nonempty size class,
for the largest letter satisfying the threshold-rank inequality. Take
the greatest of those class candidates. Monotonicity in the total order
makes this exactly the same choice as before. Every selected object's
encoding length and oracle cost is polynomial by assumption.
\end{proof}

The compatible-order conclusion is specific to this threshold oracle.
The obstruction in Appendix~\ref{sec:limits} instead imposes an allowed
weak-order-type restriction on several free letters; its explanation
there distinguishes the two tasks.

\begin{corollary}[One lexicographic order across all lengths]
The cycles of total weight $n$ can also be ranked and unranked in ordinary
finite-word lexicographic order, without a preceding length key, in
polynomial bit time. Proper prefixes precede their extensions.
\end{corollary}
\begin{proof}
Let the threshold $w$ have length $\ell\ge1$, possibly different from the
candidate length $k$ and with arbitrary weight. Construct its $\ell$-state
automaton as above and define
\[
 P_{n,k}(w)=\frac1k\sum_{r\mid\gcd(n,k)}\varphi(r)
 [z^{n/r}]\operatorname{tr}(M_w(z)^{k/r}).
\]
The same unique-closed-path lemma and Burnside argument show that this
counts length-$k$ canonical words $c$ of weight $n$ for which the first
$\ell$ letters of $c^\infty$ are at least $w$. Indeed, among rotations of
a fixed-length word, finite lexicographic order and order of infinite
periodic extensions coincide. Thus testing all rotations is equivalent
to testing the canonical one.

If $k\ge\ell$, this periodic-prefix comparison agrees with $c\ge w$ in
finite lexicographic order. If $k<\ell$, it also agrees unless $c$ is a
proper prefix of $w$. There is only one possible exceptional word,
$c=w[0..k-1]$, and its finite comparison is always $c<w$. Consequently
the desired number of length-$k$ cycles at least $w$ is
\[
 G_{n,k}(w)=P_{n,k}(w)-I_{n,k}(w),
\]
where $I_{n,k}(w)=1$ exactly when $k<\ell$, $c=w[0..k-1]$ has weight $n$,
$c$ is canonical, and $(c^\infty)[0..\ell-1]\ge w$. Otherwise it is zero.
All these exceptional conditions are polynomial-time decidable.
Computing traces through power $n$ and summing over $k=1,\ldots,n$ gives
\[
 R_n^{\mathrm{lex}}(w)=
 \sum_{k=1}^n\bigl(C_{n,k}-G_{n,k}(w)\bigr).
\]
Set $R_n^{\mathrm{lex}}(\varepsilon)=0$. For actual candidate thresholds of
weight $n$, the proper-prefix exception cannot arise at all: positivity
would give a proper prefix strictly smaller weight.

For unranking, maintain the known target prefix $p$. The next letter is
the largest ordinal $a$ satisfying
$R_n^{\mathrm{lex}}(pa)\le r$. No padding is needed. For letters no larger
than the target's next letter, $pa$ precedes or equals the target; for
larger letters it exceeds the target, so the rank inequality fails.
Binary search therefore finds the correct letter. Stop when the prefix
weight reaches $n$. Positivity ensures at most $n$ steps and prevents a
valid full object from being a proper prefix of another valid object.
This uses $O(n\log(2+q))$ polynomial-time rank evaluations and decodes only
the selected letters, establishing the claim. The compatible-order
corollary can be applied by searching separately within each size class.
\end{proof}

\paragraph{Relationship to prior work.}
KRR's automaton approach already uses compressed alphabet transitions and
walk-counting matrices; KKS already removes polynomial dependence on the
explicit alphabet size. Adamson treats weighted necklaces via a finite
explicit alphabet, with a factor $q$ in his bounds. Replacing transition
counts by weight-generating polynomials is a standard lifting, and the
size-class aggregation above is elementary once the ordering and oracles
are fixed. The present theorem should therefore be described as a precise
oracle/closure corollary assembled from known techniques unless a fuller
literature review establishes a distinct prior-art gap. Its application
to implicit combinatorial alphabets may be useful even when the abstract
technique is routine.

There is also a direct polynomial-existence reduction to the construction
of Kopparty--Kumar--Saks \cite[Section~2.2.5]{KKS2016}, which we spell out as an
inference rather than a result explicitly stated in that paper. Encode
each ordinal using $b=\max(1,\lceil\log_2q\rceil)$ bits. Its weight is
read only at boundaries of these $b$-bit blocks, and binary blocks
encoding ordinals at least $q$ are rejected. Rotations remain rotations
by whole letters, not arbitrary bit rotations: KKS's large-alphabet
construction explicitly remembers the bit position modulo $b$ for
this purpose. The weight is
constant on at most $n$ intervals of this binary order. A trie of interval
boundaries gives a polynomial-size branching program identifying the
weight of a block: at each depth only $O(n)$ prefix intervals contain a
boundary; all other prefixes have already determined their weight.
Add an accumulated-weight counter from $0$ to $n$ and reject overflow.
Intersect this program with their rotation-threshold program. For a root
word of length $p\mid k$, require weight $np/k$, or return zero if this
is not integral; retain all of their periodic boundary corrections,
checking the weight of any exceptional orbit as well. The product has
polynomial size in $n,k,b$. Their period inversion and binary search
therefore apply with the weight restriction. This explains why mere
polynomial-time oracle closure is unlikely to be a substantial new
algorithmic claim, even if the exact formulation is useful.

The alignment requirement is substantive. With binary encodings
$a=00$, $b=01$, $c=10$, the distinct letter necklaces $ab$ and $ac$
encode as $0001$ and $0010$. They are equivalent under arbitrary
bit rotation, but not under rotation by two-bit blocks. The reduction
uses only the latter action; it is not an application of an unrestricted
binary-necklace quotient to the encoded words.

\subsection{Polynomial indexing of trees and functional digraphs}
\label{sec:indexing-composition}

This section applies the weighted-cycle oracle result to functional
digraphs. The multiset and recursive-tree ingredients are standard
combinatorial constructions; the purpose of the detailed argument is to
specify an actual indexing order and to account for the implicit alphabet.
No implication from efficient listing to efficient ranking is assumed.
The complexity model here is \emph{bit complexity}, rather than the
word-operation model of the linear-delay sections.
Polynomial indexing of restricted rooted trees already has direct
predecessors such as~\cite{MSN2019}. The present section supplies the
particular recursive order and verifies its compatibility with the
cycle closure of Section~\ref{sec:weighted-cycle-oracle}; it makes no
first-indexing claim.

Goldberg--Jerrum's historical account explicitly credits
Nijenhuis--Wilf for uniform sampling of unlabelled rooted trees
\cite{NW1978,GJ2000}. This is an older recursive-sampling
antecedent, not an identification with the particular ranking order
specified below.

The proof has three stages. We first count multisets with a lower bound
on their minimum letter. This gives a ranking operation for a root's
multiset of subtrees. The weighted-cycle theorem then ranks connected
components, and the same multiset operation ranks arbitrary graphs.

\subsubsection{Multiset tail counts}
Let $\mathcal A=\bigsqcup_{j\ge1}\mathcal A_j$ satisfy the positive-weight
oracle assumptions of the preceding section. Write $a_j=|\mathcal A_j|$,
and order its letters first by weight and then by their specified
within-weight rank. For maximum weight $N$, let $q=\sum_{j\le N}a_j$.
Letters are represented by ordinals in $[0,q)$; these ordinals have
polynomial bit length, even when $q$ is exponential. Let
$b_j(L)=|\{a\in\mathcal A_j:a\ge L\}|$. The intervals of ordinals
belonging to each weight class determine $b_j(L)$ directly.

The number of nondecreasing words of total weight $R$ using letters at
least $L$ is
\begin{equation}
 C(R,L)=[z^R]\prod_{j=1}^{R}(1-z^j)^{-b_j(L)}.
 \label{eq:mset-tail}
\end{equation}
The empty word contributes $C(0,L)=1$. For a nonnegative integer $b$, use
\[
 (1-z^j)^{-b}=\sum_{s\ge0}\binom{b+s-1}{s}z^{js},
\]
where the coefficient is $1$ at $s=0$ and $0$ at $s>0$ when $b=0$.
Only $s\le R/j$ is needed. Thus the upper binomial argument may be
exponentially large, but its bit length and the lower argument are
polynomially bounded. Elementary truncated multiplication computes
\eqref{eq:mset-tail} with $O(R^3)$ arithmetic operations and $O(R)$
big-integer cells. This intentionally conservative bound is sufficient.
Every coefficient counts at most $(q+1)^{O(R)}$ words, so its bit length
is $O(R\log(q+1))$.

For instance, with $a<b<c$ of weights $1,2,2$, the multisets of weight
three are $aaa,ab,ac$ in lexicographic order. Here $C(3,a)=3$ and
$C(3,b)=0$. After consuming the first $a$ of $ab$, the remaining
weight is two: $C(2,a)=3$ and $C(2,b)=2$. Their difference is one,
which accounts for the smaller continuation $aa$. This is exactly the
telescoping contribution used in the proof below.

\begin{lemma}[Multiset indexing closure]
\label{lem:mset-index}
Under the oracle assumptions above, fixed-weight objects of
$\operatorname{MSET}(\mathcal A)$ have polynomial-bit-time count, rank
and unrank algorithms, in lexicographic order of their nondecreasing
letter words. The algorithms do not enumerate the alphabet.
\end{lemma}
\begin{proof}
Suppose that a prefix has remaining weight $R>0$ and lower admissible
letter $L$. For the next actual letter $x\ge L$, the number of
continuations starting with a smaller letter is exactly
\begin{equation}
 C(R,L)-C(R,x).
 \label{eq:mset-rank-step}
\end{equation}
Indeed the second term removes precisely those multisets whose minimum
letter is at least $x$. Add \eqref{eq:mset-rank-step} to the rank, consume
the weight of $x$, and update $L$ to $x$. Positive weights imply that two
different words of the same total weight cannot be proper prefixes, so
there is no additional prefix term.

For unranking a valid residual rank $r<C(R,L)$, choose the largest
ordinal $x\ge L$ for which $C(R,L)-C(R,x)\le r$. Monotonicity permits
binary search with $O(\log(q+1))$ tail-count queries. Such a largest
ordinal exists: the inequality holds at $L$, while the formal endpoint
$q$ has tail count zero and fails when $R>0$. Furthermore,
\[
 C(R,x)-C(R,x+1)=C(R-\wt(x),x),
\]
with a negative residual weight interpreted as zero. Removing one copy
of the minimum letter proves this identity. Consequently the selected
letter is feasible and the residual rank after subtracting
\eqref{eq:mset-rank-step} belongs to its continuation block. Each step
consumes positive weight, so at most the original $R$ steps occur.
All arithmetic and oracle costs are polynomial.
\end{proof}

\subsubsection{Rooted trees}
Let $t_s$ be the number of unlabelled rooted trees on $s$ vertices.
The recursive multiset decomposition gives
\begin{equation}
 t_s=[z^{s-1}]\prod_{j=1}^{s-1}(1-z^j)^{-t_j}.
 \label{eq:tree-recursive-count}
\end{equation}
Only earlier counts occur, so the table up to size $N$ is polynomial-time
computable. Forgetting the ordering of a rooted plane tree is surjective
onto rooted unordered trees, and the Catalan bound therefore gives
$t_s\le4^s$. The counts have $O(s)$ bits.

For size three, the children of a root are either two singleton trees
or the unique two-vertex tree. The resulting codes are $(3,1,1)$ and
$(3,2,1)$, in that order. Thus the recursive multiset order has a concrete
meaning even before any large counts are introduced.

For a tree of size $s$, rank its multiset of immediate subtrees by
Lemma~\ref{lem:mset-index}, recursively ranking each subtree. Order tree
letters by size and then by the rank just defined. This is exactly the
order of DPT's rooted-tree code: the code begins with its size and is
followed by the sorted codes of its immediate subtrees. Induction on
size establishes this identification; an unrelated pre-existing tree
ranking would not automatically have the same order.

During unranking, first produce the numerical $(\text{size},\text{rank})$
tokens for the children. Only after their selection, recursively decode
the actual subtrees. This distinction matters: recursively constructing
objects at every binary-search trial would not be justified by the
present complexity proof. The actual recursive calls are on the disjoint
subtrees of the output tree, so there are only $O(s)$ of them. Polynomial
work per call remains polynomial overall. A recursion stack of depth at
most $s$ suffices for the polynomial-space claim; the linear-space claims
elsewhere do not rely on this indexing implementation.

\subsubsection{Cycles and multisets of components}
A connected functional digraph is a directed cycle of rooted trees.
Apply the preceding weighted-cycle theorem with $a_j=t_j$. At total
size $s$, order components first by cycle length and then by the least
rotation of the corresponding tree-ordinal word. The count of a block
of length $\ell$ is
\begin{equation}
 c_{s,\ell}=\frac1\ell
 \sum_{d\mid\gcd(s,\ell)}\varphi(d)
 [z^{s/d}]\left(\sum_{j\ge1}t_jz^j\right)^{\ell/d}.
 \label{eq:component-count}
\end{equation}
Thus $c_s=\sum_{\ell=1}^{s}c_{s,\ell}$ is polynomial-time computable.
For ranking, add the sizes of shorter-length blocks and the threshold
rank within the actual length. For unranking, locate the length block,
unrank its tree-ordinal necklace, and decode the selected trees.

Finally a functional digraph is an unordered multiset of these
components. Use $c_s$ as the weight-$s$ alphabet count and the component
rank above as its within-weight order. Lemma~\ref{lem:mset-index}
applies once more.

\begin{theorem}[Polynomial indexing of functional digraphs]
\label{thm:functional-index}
Unlabelled rooted trees, connected functional digraphs and arbitrary
functional digraphs of a prescribed size admit exact counting, ranking
and unranking in polynomial bit time and polynomial space. For rooted
trees the order is DPT's rooted-code order. For components it is cycle
length followed by least-rotation lexicographic order of tree ordinals;
for arbitrary graphs it is multiset lexicographic order of the
size-first component ordinals. No alphabet of trees or components is
listed in advance.
\end{theorem}
\begin{proof}
The constructions above provide the procedures. To check the oracle
assumptions at each composition step, rooted-tree counts have $O(s)$
bits, and both connected and arbitrary unlabelled functional-digraph
counts are at most the number $s^s$ of labelled endofunctions. Their bit
lengths are therefore $O(s\log(s+1))$. The output encodings have
polynomial length. Actual recursively decoded subobjects have total
size $s$, and numeric search candidates require no recursive decoding.
The positivity and bit-length hypotheses are consequently preserved.
\end{proof}

The theorem does not rank the DPT reverse-search output order. Likewise,
consecutive-rank generation is a polynomial-delay algorithm but carries
none of the specialized linear-delay guarantees. Exact uniform sampling
of isomorphism classes follows by drawing a uniform integer in the
counted range and unranking it. This is uniformity over isomorphism
classes, which differs from sampling a uniformly random labelled
endofunction and discarding its labels.

\subsection{Indexing with simultaneous component and global restrictions}
\label{sec:restricted-indexing}

The preceding oracle construction also handles restrictions whose simultaneous
imposition is not covered by the linear-delay enumeration theorem.  The result
below is a generating-function composition consequence, for which no priority
claim is made.  Its order is specified explicitly and differs from both the
unrestricted indexing order above and the DPT reverse-search order.

The additional idea is an inclusion--exclusion with only two terms.
To enforce a maximum height \emph{exactly} $H$, count objects of height
at most $H$ and subtract those of height less than $H$. During unranking,
one bit records whether a height-$H$ component is still required. For
example, after selecting a component of height $H$, the remaining
components need only satisfy the upper bound; retaining the exact-height
requirement would incorrectly insist on a second such component.
All counts in a subtraction must use the same alphabet order and the
same threshold. The proof spells this out for periodic cycles as well
as for multisets.

\begin{theorem}
Let $P\subseteq\{1,\ldots,n\}\times\{0,\ldots,n-1\}$ be given by its
membership table.  The isomorphism classes of nonempty functional digraphs
with $n$ vertices, exactly $K$ cyclic vertices, exactly $m$ components,
maximum depth exactly $H$, and $(k,h)\in P$ for every component of cycle
length $k$ and depth $h$, admit counting, ranking, and unranking in polynomial
bit time and polynomial space.  The ranking order is the parameter-first
recursive order defined below.  In particular, this gives polynomial-delay
enumeration of the class, and exact uniform sampling in expected polynomial
bit time using fair random bits.
\end{theorem}

\begin{proof}
We construct three tables in dependency order: height-refined rooted
trees, cycle/depth-refined components, and multisets of components with
global resource totals. Only the last stage has three additive resources,
namely vertices, cyclic vertices, and components. Their number is fixed,
so truncated multivariate coefficient arrays are polynomial in $n$.

First order rooted trees by $(i,h,r)$, where $i$ is their size, $h$ their
exact height, and $r$ their recursively defined rank within that parameter
class.  Write $t_{i,h}$ for the class size.  The initial value is $t_{1,0}=1$,
and other height-zero counts vanish.  For $h\geq1$,
\[
 t_{i,h}=[z^{i-1}]\left(
 \prod_{\substack{j<i\\0\leq g<h}}(1-z^j)^{-t_{j,g}}
 -\prod_{\substack{j<i\\0\leq g<h-1}}(1-z^j)^{-t_{j,g}}
 \right).
\]
This counts the child multisets whose maximum height is exactly $h-1$.
The table is computed in increasing size and has $O(n^2)$ entries.

We use a general tail-count observation.  Let an ordered alphabet have a
fixed-dimensional nonnegative resource vector $c(x)$ per letter, with its
first coordinate positive.  Restrict to eligible letters and distinguish
a predicate $B(x)$.  Let $F(R,L,b)$ count nondecreasing words of resource
sum $R$, with letters at least $L$, requiring a $B$-letter when $b=1$.
It is the difference $F_{\rm all}-bF_{\rm low}$, where the latter term
forbids $B$-letters.  For positive first remaining resource, the next-letter
rank contribution is
\[
 F(R,L,b)-F(R,x,b).
\]
For an eligible letter $x$, removal of one copy of the minimum gives
\[
 F(R,x,b)-F(R,x+1,b)
   =F(R-c(x),x,b\land\neg B(x)).
\]
For an ineligible ordinal the left side is zero.  Thus binary search for
the largest $x$ whose contribution does not exceed the residual rank
selects a feasible letter, even when the eligible alphabet has gaps.
The sentinel at the end of the alphabet has tail count zero.  Positivity
of the first resource excludes ambiguities from proper prefixes.  At
resource sum zero the empty continuation counts one precisely if $b=0$.

For a tree of height $h$, take resources to be child sizes, allow heights
below $h$, and use $B(x)=[\operatorname{height}(x)=h-1]$.  Tail counts are
the same differences of Euler products with each parameter block replaced
by its intersection with the ordinal tail.  This proves tree ranking and
unranking in the stated order.  During unranking, select numeric child
tokens first and recursively decode actual trees only after all these
tokens have been chosen.

Next, fix a component size $i$, cycle length $k$, and depth $h$.  Apply the
weighted-cycle threshold automaton to the globally ordered tree alphabet.
In one calculation allow heights at most $h$; in the other allow heights
below $h$.  Both use \emph{the same global ordinals and the same threshold
word}, including thresholds containing excluded letters.  Restriction
changes only transition multiplicities: greater-than-barrier counts are
interval intersections and the equality edge is retained exactly when
its letter is allowed.  The finite-memory property and uniqueness of a
closed state path for each periodic word are preserved by this restriction.
Subtracting the two weighted Burnside sums therefore counts precisely the
cycles containing a height-$h$ tree.  This subtraction applies to both
total counts and threshold counts; their difference supplies ranking.
The original full threshold is retained in every divisor term.  The usual
prefix binary search supplies unranking, using arbitrary global ordinals
as candidate thresholds.  For $h=0$ this recovers the unique pure $k$-cycle
when $i=k$.

Order component letters by $(i,k,h,r)$ using these within-class ranks.
There are $O(n^3)$ parameter blocks.  Allow exactly the blocks with
$h\leq H$ and $(k,h)\in P$, assign resource vector $(i,k,1)$, and set
$B(x)=[h=H]$.  For an ordinal lower bound $L$, let $b_{i,k,h}(L)$ be the
number of letters in that block at least $L$.  The all-letter tail count is
\[
 F_{\rm all}(R,Q,M,L)=
 [z^R u^Q v^M]\prod_{\substack{h\leq H\\(k,h)\in P}}
       (1-z^i u^k v)^{-b_{i,k,h}(L)}.
\]
Define $F_{\rm low}$ by excluding the blocks $h=H$.  The required tail
count is $F_{\rm all}-bF_{\rm low}$.  The tail-count observation proves
the multivariate telescoping rule, including repeated components and the
update $b\leftarrow b\land[h<H]$.  Initialize $(R,Q,M)=(n,K,m)$ and $b=1$.

Finally, each truncated product has at most $(n+1)^3$ coefficient cells,
and each binomial factor requires at most $n+1$ terms.  Its coefficients
are $\binom{b+j-1}{j}$ with $j\leq n$ and polynomial-bit $b$, computed
without listing any of the $b$ letters.  Tree counts are at most $4^n$;
the elementary labelled-function bound gives polynomial bit lengths for
component and graph counts as well.  All intermediate positive coefficient
counts also have polynomial bit length.  Thus the number and cost of
coefficient and binary-search operations are polynomial.

No recursive object decoding is performed for a binary-search candidate.
After a numeric component word is selected, its decoded components have
total size $n$; after a child word is selected, its decoded subtrees have
the prescribed total size.  Hence the actual recursive tree decoding has
only $O(n)$ calls, each with polynomial local work.  Ranking similarly
processes each actual subtree before its parent.  This establishes the
claimed bit-time and space bounds.  Consecutive ranks give polynomial
delay, and a uniformly sampled rank gives the stated sampling consequence.
\end{proof}

The result does not assert linear delay for the joint restricted class.
It excludes the empty graph, whose maximum depth requires a separate
convention.  Removing an exact parameter restriction by summing its
polynomially many feasible values preserves polynomial counting and
indexing, after specifying the resulting order of parameter blocks.

\clearpage

\normalsize
\section{Finite-slot actions and directed graph indexing}
\label{app:directed-index}
\paragraph{Scope and antecedents.}
This appendix separates the finite-slot argument from its graph application,
strengthens the block-first index order of Appendix~\ref{sec:forward-core-indexing},
and makes the oracle and bit costs explicit. Finite-group homomorphism/split
methods, orbit representatives, increasing-letter fibres, and
completion-count indexing are established techniques. In particular,
Gr\"uner--Laue--Meringer's \emph{Algorithms for Group Actions Applied to
Graph Generation}, Section~2, is a close methodological antecedent.
The claim to check here is the stated implicit-alphabet interface and
its complete bounds, rather than a new principle of orbit reduction.
No historical priority is asserted.
Gr\"uner's 1999 MATCH treatment, Satz~4.0.1 and Section~4.1,
pp.~65--67, also gives a transporter in the homomorphism method:
canonicalizing an input orbit, by itself, is not a new ingredient
of the present rank algorithm. The weighted numerical fibre and
its threshold counts are the part made explicit here.

\subsection{Model: fixed slots, changing implicit letters}

In the graph application, a slot records one place at which a kernel
receives a decoration, such as an attached rooted tree or a subdivided
edge. A slot type says
which alphabet may supply that decoration. The abstract construction
below first works with numerical letter positions; the actual decorated
graphs are decoded only after those positions have been selected.

There are $q$ slots with a type map $t:[q]\to[c]$, where unused types
are removed and $c\le q$. A permutation group $\Gamma\le S_q$
preserves every type. Its action is
\[
 (\gamma x)_i=x_{\gamma^{-1}(i)}.
\]
For each type $t$, the alphabet is a disjoint graded union
\[
 \mathcal A_t=\bigsqcup_{w\ge0}\mathcal A_{t,w},\qquad
 a_{t,w}=|\mathcal A_{t,w}|<\infty.
\]
The target total weight is $N\ge0$. We truncate each alphabet to
$0\le w\le N$; nonnegative weights justify this truncation. The weight
zero class may have more than one letter. The number of slots is fixed,
so zero weights cause neither infinite objects nor infinite recursion.

Every grade has a prescribed bijection with
$[0,a_{t,w})\cap\mathbb Z$. The alphabet order is \emph{size first}:
$(w,\rank_{t,w}(a))$. Write
\[
 Q_t=\sum_{w=0}^N a_{t,w},\qquad
 J=1+L+\lceil\log_2(N+1)\rceil+\lceil\log_2(q+1)\rceil,
\]
where $L\ge1$ bounds the bit length of every $a_{t,w}$.
A letter can therefore be represented numerically by a type and an
ordinal in $[0,Q_t)$. Grade boundaries convert ordinals to
$(w,\rank_{t,w})$ without constructing a letter.

The base oracles count a grade, recover a letter's weight and grade
rank, and unrank a grade rank. Let $C_{\rm c},C_{\rm r},C_{\rm u}$ be
uniform upper bounds on their respective bit times for weights at
most $N$. Let $S_A$ bound their workspace and $E$ bound the bit length
of an actual letter encoding. These are charged parameters, not
unit-cost operations. If the oracles require reusable preprocessing,
its time and space are added once. All numerical search candidates
remain ordinal tokens: unranking actual letters at every trial is
neither required nor charged as free.

On a tuple of slots use ordinary lexicographic order in the fixed slot
order $1,\ldots,q$. At a first differing slot both letters have the
same type, so this comparison is unambiguous. Each orbit has one
lexicographically least tuple. We seek its count, rank and unrank at
total weight $N$, in this \emph{global slot-lex order}, not in an order
that first lists equality types or vectors of weight budgets.

\paragraph{Permitted restrictions.}
The base class may retain an explicitly decidable set of joint weak
order types. For each retained canonical type, it may additionally
specify one ordinal interval for every ordered equality block.
The intervals may depend on $N$ and the grade-count tables, provided
their calculation is charged. The restrictions are interpreted on the
unique canonical type and its increasing block values, hence define
whole orbits. Let $D$ bound the bit cost of producing this information
for one type. This does \emph{not} permit an arbitrary polynomial-time
predicate on actual letters; Section~\ref{sec:limits} explains why.
Let $S_D$ bound the workspace of this restriction procedure.
The unrestricted problem sets every block interval to $[0,Q_t)$.

\subsection{Symmetry becomes a finite disjoint partition}

A tuple induces, separately for each type, an ordered partition of its
slots into equality blocks, with blocks ordered by their letter values.
The collection of these partitions is its joint weak order type $\tau$.
Encode the blocks of each type by consecutive integers $1,2,\ldots,p_t$.
The resulting typed packed word still has $q$ positions.

\begin{lemma}[Canonical types and their fibres]
\label{lem:types}
There are at most $P=q^q$ joint weak order types when $q\ge1$.
For every tuple $x$, comparison of $x$ and $\gamma x$ has the same sign
as comparison of their packed words, for every $\gamma\in\Gamma$.
Consequently the canonical tuples form a disjoint union over the
canonical joint types. The fibre of a type consists of strictly
increasing distinct letters assigned to the ordered blocks of each
type. Its stabilizer produces no additional quotient of this fibre.
\end{lemma}
\begin{proof}
If type $t$ occurs in $q_t$ slots, its packed words are a subset of
$[q_t]^{q_t}$. Thus their total number is at most
$\prod_tq_t^{q_t}\le q^q$. A type-preserving permutation sends an entry
only to a slot of the same type. At the first unequal slot, comparing
the original letters is exactly comparing their ordered block numbers.
This proves the sign assertion, including ties.

For a fixed canonical packed word, choose increasing actual letters
for its ordered blocks. Replacing block numbers by these letters is
injective and preserves all comparisons with group images. Hence
every such choice gives one canonical tuple. Conversely, a canonical
tuple uniquely determines both its packed word and its block values.
A group element fixing the packed word only permutes occurrences of
equal values; it fixes the actual tuple. We therefore divide by no
stabilizer size, and in particular not by $|\Gamma|$.
\end{proof}

It is essential to minimize the \emph{joint} packed word under one group
element. Sorting the types separately can introduce independent
permutations that do not belong to $\Gamma$.

\subsection{A prefix-counting lemma with interval constraints}

Fix one type and let its ordered blocks have positive multiplicities
$m_1,\ldots,m_p$. For each block $i$, require its letter to lie in a
half-open ordinal interval $I_i=[\ell_i,u_i)$. Empty intervals reject
the type. Singletons express a fixed letter, and an upper interval
expresses a strict lexicographic threshold.

Split every weight grade at all endpoints of the intervals $I_i$.
After removing empty pieces, obtain consecutive segments
$B_1,\ldots,B_s$, with cardinalities $b_j$ and weights $w_j$.
There are at most
\[
                       s\le N+1+2p
\]
segments: each endpoint introduces at most one extra cut. For every
block and every segment, either the whole segment belongs to its
interval or the intersection is empty. This constancy is the reason
for cutting at endpoints.

\begin{lemma}[Increasing-block interval DP]
\label{lem:interval-dp}
The number of choices $x_1<\cdots<x_p$, with $x_i\in I_i$ and
$\sum_i m_i\wt(x_i)=R$, for all $0\le R\le N$, is computable without
listing alphabet letters. It uses
$O(p^2(N+p+1)(N+1))$ arithmetic operations and
$O(p(N+p+1)(N+1))$ integer cells.
\end{lemma}
\begin{proof}
Let $F(j,i,R)$ count assignments to blocks $i,\ldots,p$ using segments
$j,\ldots,s$. Its boundary is $F(s+1,p+1,0)=1$, with other impossible
states equal to zero. Choosing $a$ letters from segment $B_j$ must fill
the next $a$ consecutive blocks. If all these blocks allow that
segment, there are exactly $\binom{b_j}{a}$ increasing choices.
Therefore
\begin{equation}
 F(j,i,R)=\sum_{\substack{0\le a\le p-i+1\\
              B_j\subseteq I_i\cap\cdots\cap I_{i+a-1}}}
 \binom{b_j}{a}
 F\left(j+1,i+a,R-w_j\sum_{h=i}^{i+a-1}m_h\right).
 \label{eq:interval-dp}
\end{equation}
For $a=0$ the inclusion condition is vacuous and the sum of
multiplicities is zero. Prefix sums of the $m_h$ give constant-time
weight-cost queries. A scan of the allowed-block flags at each segment
gives all admissible consecutive-block lengths, or they can be checked
within the stated conservative bound.

Every assignment has exactly one first-segment choice and one residual
assignment, so the recurrence is a disjoint decomposition. Even when
$w_j=0$, the segment index strictly increases. The stated state and
transition bounds follow from $s=O(N+p+1)$.
\end{proof}

Run this DP for each type to obtain count arrays $C_t[R]$. Their
sequential truncated convolution gives the total-weight counts of the
joint fibre. This costs $O(c(N+1)^2)$ arithmetic operations. In
particular, no vector of $c$ individual weight budgets is enumerated.
The same conclusion holds if $c$ grows with $q$.

\begin{lemma}[Canonical tuple prefix oracle]
\label{lem:prefix}
For prescribed slot intervals $J_1,\ldots,J_q$, the number of canonical
admissible tuples of total weight $N$ satisfying $x_i\in J_i$ is
computable by the preceding finite-type procedure.
\end{lemma}
\begin{proof}
Enumerate canonical joint types. Intersect the base interval of each
ordered block with all the intervals of the slots belonging to it.
These intersections are again intervals. For a fixed type, apply
Lemma~\ref{lem:interval-dp} and convolve the typed arrays. Sum the
result over the disjoint canonical fibres of Lemma~\ref{lem:types}.
The slot constraints need not be invariant under $\Gamma$: they are
queries on the canonical representatives after the quotient has
already been resolved. This avoids the invalid application of
Burnside's lemma to a noninvariant lexicographic prefix set.
\end{proof}

\subsection{Global lexicographic ranking and an explicit bit bound}

Let $g=|\Gamma|$ and suppose the group is specified by $r$ generators.
A simple exhaustive closure stores its $g$ elements. Comparing a new
element against the stored list gives the safe elementary bound
\[
                  T_G=O((r+1)g^2q\log(q+1)).
\]
This is deliberately not an optimal permutation-group algorithm.
Since $g\le q!$, it has the desired parameter dependence. If the group
is supplied explicitly, the closure cost can be omitted after its
representation contract is established.

Set
\[
 B=4+qJ,\qquad
 A_0=c(N+1)C_{\rm c}+T_G.
\]
All relevant counts have $O(B)$ bits: the total number of labelled
slot tuples is at most $\prod_iQ_{t(i)}\le((N+1)2^L)^q$.
Partial DP counts and individual nonnegative summands obey the same
bound. Binomial coefficients have lower argument at most $q$;
successive multiplication and exact division computes them in
polynomial bit time, even for exponentially large $b_j$.
Using schoolbook arithmetic, one complete canonical prefix query has
the conservative upper bound
\begin{equation}
 H=O\!\left(P\left[D+gqJ+
             q^2(N+q+1)(N+1)B^2\right]\right),\qquad P=q^q.
 \label{eq:H}
\end{equation}
The term $gqJ$ pays for canonicality comparisons and their ordinal
bookkeeping; using packed words can only improve it.

\begin{theorem}[Finite-slot implicit-alphabet indexing]
\label{thm:slot-index}
Under the stated assumptions, canonical orbits of total weight $N$
admit exact counting and global slot-lex ranking and unranking.
One may use the following bit-time bounds:
\begin{align*}
 T_{\rm count}&=O(A_0+H),\\
 T_{\rm rank}&=O(A_0+qC_{\rm r}+gqJ+qH),\\
 T_{\rm unrank}&=O(A_0+q(J+1)H+qC_{\rm u}).
\end{align*}
Their workspace, in bits including a decoded output but excluding
read-only input, is bounded by
\[
 O\!\left(gq\log(q+1)+q(N+q+1)(N+1)B+qE+S_A+S_D\right),
\]
plus separately charged oracle preprocessing space. In particular, if
$L,E,D$ and the base-oracle costs have uniform polynomial bounds in
$N+1$ and the ordinary input length, with exponents independent of $q$,
then the algorithms have
$2^{O(q\log(q+1))}\poly(N+1)$ bit complexity, with the additional
explicit dependence on the input and oracle costs displayed above.
No polynomial dependence on the \emph{cardinality} $Q_t$ is present.
\end{theorem}
\begin{proof}
Counting is Lemma~\ref{lem:prefix} with unconstrained slots.
For ranking, encode the actual input letters by numerical tokens,
minimize the tuple over $\Gamma$, and verify the class restrictions.
For each position $i$, count canonical tuples agreeing with the target
at positions $1,\ldots,i-1$ and having a smaller letter at position $i$.
These first-difference classes are disjoint and exhaust the smaller
tuples. Their counts are supplied by singleton prefix intervals and
one strict upper interval in Lemma~\ref{lem:prefix}. There are $q$
queries.

For unranking, maintain a valid residual rank among canonical tuples
extending the prefix already chosen. For the next slot let $G(a)$ be
the number of extensions whose next ordinal is less than $a$, where
$0\le a\le Q_t$. Then $G(0)=0$, $G(Q_t)$ is the number of extensions,
and $G$ is nondecreasing. Choose the smallest ordinal $a$ for which
$G(a+1)$ exceeds the residual rank, and subtract $G(a)$. This leaves
exactly a valid rank in the block with next letter $a$. Binary search
requires $O(J+1)$ prefix queries. After all $q$ slots have been selected,
the residual block is a singleton. Decode precisely these $q$ letters.
No trial ordinal invokes the base unrank algorithm.

For each query, enumerate packed words and group comparisons rather
than storing all canonical types. The group list, one joint type,
one collection of DP tables, and numerical grade boundaries suffice.
Summing the typed table sizes gives the asserted space bound, because
$\sum_tp_t\le q$ and $\sum_tp_t^2\le q^2$. Sequential convolutions use
less additional space. The bit and time estimates follow from
\eqref{eq:H}. The case $q=0$ is handled separately: there is one empty
tuple if $N=0$ and the restrictions accept it, and none otherwise.
\end{proof}

\paragraph{The difference between the two indexing orders.}
The preliminary index in Appendix~\ref{sec:forward-core-indexing} orders kernels,
joint types, weight allocations and decorations.
The new prefix oracle removes the need for the joint-type-first and
weight-budget-first order within a fixed kernel. It still uses those
types internally to count, but the returned index is in ordinary
lexicographic order of the entire canonical decoration vector. This
does not assert adjacency-table lexicographic order for the expanded
graph, nor the historical DPT generation order.

\subsection{Graph specialization and one additional restriction}

The decomposition in Appendix~\ref{sec:forward-core-indexing} provides, for positive branching excess
$k$, an intrinsic forward multikernel with at most $3k$ vertex slots
and $4k$ arc slots. Its group includes both vertex automorphisms and
permutations of individual parallel arc slots. Vertex letters are
rooted trees; arc letters are sequences of rooted trees. Their counts
and numerical indices have polynomial-bit oracles as proved in Appendices~\ref{sec:weighted-cycle-oracle}--\ref{sec:restricted-indexing}.

Treat the whole partial-functional background as \emph{one additional
slot}, fixed by the group. Its alphabet includes the empty graph as a
weight-zero letter. This gives $q\le7k+1$. It avoids making background
weight a preliminary index key. For a parallel arc bundle, simplicity
forbids assigning the unique empty sequence to two arcs in that bundle.
For a fixed canonical weak type, if its first arc block contains such
a pair, restrict that block to the ordinal interval excluding the
empty letter. Positive equal sequences remain allowed. For loopless
graphs, the same interval exclusion is imposed if the first block
contains a kernel loop; the background alphabet excludes cycles of
length one.

The degree-capped alphabets in Appendix~\ref{sec:forward-core-refinements} have different vertex types indexed
by core indegree. The group preserves them. The number of such types
may grow with $k$, but the sequential convolutions above do not create
an $N^{\#\mathrm{types}}$ factor. Exact sink and weak-component counts
are imposed on the background alphabet using its constant number of
marked-resource axes, as in Appendix~\ref{sec:forward-core-refinements}. If a required residual resource is
negative, the relevant alphabet is empty.

\begin{corollary}[Canonical decoration-vector lex order]
For the class of simple digraphs with loops and sinks allowed and
exact branching excess $k$, counting, ranking and unranking take
$2^{O(k\log(k+1))}\poly(n+1)$ bit time and space in the following order:
first the canonical multikernel, then the global lexicographic order
of its canonical typed decoration vector, including the background
as a fixed final slot. The optional weak-connectivity, loop,
maximum-indegree, arc-count and weak-component-count restrictions
retain this bound, with the appropriately restricted base alphabets.
\end{corollary}
\begin{proof}
All graph isomorphism classes are exactly the kernel-group orbits of
these admissible decorations, by the decomposition/expansion proof in Appendix~\ref{sec:forward-core-indexing}.
Its finite kernel and group catalogues cost
$2^{O(k\log(k+1))}$. Apply Theorem~\ref{thm:slot-index} to each kernel,
and add the preceding kernel counts. The alphabet oracle costs and
bit lengths are polynomial in $n$; the degree-cap and background
resource constructions introduce only a fixed number of resource
axes. When $k=0$, the background alone is the class, or the connected
component alphabet in the connected variant. Thus its existing oracle
handles that case directly.
\end{proof}

\begin{corollary}[A prescribed outdegree multiset]
\label{cor:outdegree-profile}
The same bit bound holds when the entire outdegree multiset is
prescribed, provided its branching excess is $k$. This restriction
can be combined with the preceding ones. A maximum-outdegree bound
of at least one is handled by the same kernel-filter argument. For a
zero maximum-outdegree bound, the only graph is the edgeless graph on
the requested vertices; test its excess and the remaining restrictions
directly instead of invoking the unrestricted background oracle.
\end{corollary}
\begin{proof}
Let $b_d$ be the required number of vertices of outdegree $d$.
Validate $\sum_db_d=n$ and
$\sum_{d\ge2}(d-1)b_d=k$. All branch vertices belong to the forward
core, and suppression preserves their outdegrees. Therefore retain
exactly the kernels with $b_d$ vertices of outdegree $d$ for every
$d\ge2$. Every other vertex introduced by a tree or a nonempty path
has outdegree one, except sink components of the background. If the
kernel has $s_K$ sinks, require exactly $b_0-s_K$ sink-tree components
in the background. The number of outdegree-one vertices is then
automatically $n-b_0-\sum_{d\ge2}b_d=b_1$.

Thus a potentially long degree profile is checked by a kernel filter
and the same single sink-resource counter; it does not add one DP
coordinate per degree. Excesses or degree values inconsistent with a
simple $n$-vertex graph are rejected. Reading the profile is charged
as ordinary input cost. The construction otherwise satisfies the
previous corollary's hypotheses.
\end{proof}

\subsection{Necessary hypotheses and explicit obstructions}
\label{sec:limits}

\begin{proposition}[A polynomial-time membership test is insufficient]
Even for one slot and a trivial group, count/rank/unrank of the
unrestricted graded alphabet plus a polynomial-time admissibility
test does not imply polynomial-time counting of admissible objects,
unless $\#\mathrm P=\mathrm{FP}$.
\end{proposition}
\begin{proof}
Given a CNF formula $\varphi$ on $m$ variables, let its alphabet be all
$m$-bit assignments, each of weight $m$. Count and binary rank/unrank
are elementary. Declare a letter admissible exactly when it satisfies
$\varphi$. Counting admissible one-slot tuples is $\#\mathrm{SAT}$.
The formula length is part of the input. This is the familiar
counting-hardness reduction, not a new hardness result.
\end{proof}

\begin{proposition}[Compatible grade orders do not suffice for type restrictions]
Replacing size-first order by an arbitrary polynomial-time-comparable
total order, even while retaining compatible count/rank/unrank in
every grade, invalidates the finite-slot counting conclusion with its
permitted restrictions on weak order types
unless $\#\mathrm P=\mathrm{FP}$.
\end{proposition}
\begin{proof}
For a CNF formula $\varphi$ on $m$ variables, take letters $A_x$ of
weight one and $B_x$ of weight two, one of each for every $m$-bit
assignment $x$. Order letters first by $x$ in binary order. Within
the two-letter block for $x$, put $A_x<B_x$ exactly when
$\varphi(x)$ holds. Comparison is polynomial time, and within each
weight grade the induced order is simply binary order of $x$.
Both grade counts are $M=2^m$ and all grade oracles are elementary.

Use three slots, the trivial group, target weight five, and retain
only weak type $122$: tuples $(u,v,v)$ with $u<v$. Weight forces
$u=A_x$ and $v=B_y$. There are $\binom M2$ choices with $x<y$ and
exactly $\#\mathrm{SAT}(\varphi)$ choices with $x=y$. Thus the answer
minus $\binom M2$ is $\#\mathrm{SAT}(\varphi)$. The alphabet size is
implicit, but its logarithm is only $m$. This counterexample concerns
the finite-slot theorem, not the separate cycle theorem in Appendix~\ref{sec:weighted-cycle-oracle}, whose
threshold automaton admits a different compatible-order extension.
\end{proof}

\paragraph{Why the cycle extension does not contradict this obstruction.}
The reduction above uses the permitted restriction to one weak order
type. It does not assert hardness of unrestricted orbit counting under
arbitrary compatible grade orders: an unrestricted orbit count does not
depend on the choice of total order. The cycle oracle compares an unknown
letter only with fixed threshold letters, whose within-grade cut ranks
are available by binary search. In the restricted finite-slot example,
one must count pairs of unknown letters in a cross-grade order. It is
this latter comparison that encodes the satisfying assignments. Thus the
two statements have different counting tasks as well as different
algorithms.

\paragraph{Other boundaries.}
Infinite zero-weight grades violate finiteness even with one slot.
Negative weights defeat truncation at $N$ and require a different
finite domain hypothesis. A type-changing group action requires
explicit compatible bijections between alphabets, not merely similar
count sequences. Polynomially long integer outputs are necessary:
otherwise even writing a grade count defeats a polynomial-bit claim.
If the number of independent resource axes grows with $q$, a direct
multidimensional table may become $N^{\Theta(q)}$; the single total
weight and the fixed-axis background refinements avoid this issue.

\paragraph{Signed continuation.}
Appendix~\ref{app:undirected-index}
proves a signed slot version that can also apply a weight-preserving
letter involution. It constructs the needed word-reversal orbit
oracles and applies them to positive-excess undirected multikernels.
This extra result is not included in Theorem~\ref{thm:slot-index}
merely by calling a reversal test cheap.

\subsection{Indexing bounded branching excess through a forward core}
\label{sec:forward-core-indexing}

The vertex-reduction method gives a generator, but its parent forest does
not by itself count descendants efficiently.  A different decomposition
gives counting, ranking, and unranking in parameter-dependent polynomial
bit complexity.  In this section graphs are simple directed graphs with
loops and sinks allowed; connectedness means weak connectedness.  Write
$e_+(G)=\sum_v\max\{d^+(v)-1,0\}$, and let $\mathcal T$ be the alphabet of
unlabelled rooted trees, directed towards the root, with weight equal to
their number of vertices.  Its size-first index is the one constructed
in Section~\ref{sec:indexing-composition}.

\begin{theorem}[Indexing exact branching excess]
\label{thm:forward-core-indexing}
For $n,k\ge0$, the isomorphism classes of $n$-vertex digraphs with
$e_+(G)=k$ admit counting, ranking, and unranking in
\[
  2^{O(k\log(k+1))}\operatorname{poly}(n+1)
\]
bit time and bit space.  The polynomial exponent is independent of $k$.
The same assertion holds for weakly connected graphs, or when the
allowed excesses are any supplied subset $J\subseteq\{0,\ldots,k\}$.
The index order is the explicit kernel, order-type, and decoration order
defined below; no existing graph-generation order is imposed.
\end{theorem}

Here an empty class has count zero and no valid ranks.  For connected
graphs we exclude the empty graph.  The parameter factor is an existence
bound for finite exhaustive kernel and symmetry calculations, not a claim
of practicality for large $k$.

\paragraph{Proof roadmap.}
The argument has three interfaces.  First, an intrinsic forward closure
and path suppression split the graph into a small multikernel and
rooted decorations.  Second, the full kernel automorphism group,
including permutations of parallel arcs, acts on finitely many
decoration slots.  Third, joint equality-and-order types reduce each
orbit-counting problem to the selection of increasing weighted letters.
Only the last selection uses the implicit tree alphabet.  It must be
done by counts and thresholds, rather than by listing all trees.

This is an application of classical kernel, finite-group, and
orbit-indexing ideas, not a general new orbit-indexing method.
In particular, joint vertex--edge symmetry counting is already part
of the Walsh-index literature~\cite{Walsh1982,GLL2007}. The more
specific task here is to turn the decomposition into an explicit
index over implicit weighted alphabets, with a polynomial exponent
independent of the number of kernel slots.
The finite number of slots is essential: it is bounded by $7k$.
The comparison with earlier directed kernels and orderly group actions
is given at the end of the section.

\paragraph{Reading the two index orders.}
The decomposition in the next two subsections is used by the final
index. The block-first index developed later in this appendix is a
separate, valid order: it puts weak types and weight allocations before
their letters. A reader following the final decoration-vector
lexicographic index may skip that preliminary indexing construction and
continue with Theorem~\ref{thm:slot-index}. Its interval oracle counts
prefixes across the preliminary blocks; the two rank numbers must not be
identified. The complete example in Section~\ref{sec:e6-complete-example}
uses the final order.

\subsubsection{A unique multikernel with at most $3k$ vertices}

Let $B=\{v:d^+(v)\ge2\}$ and let $R$ be the forward reachability closure
of $B$, including $B$ itself.  Every arc leaving $R$ ends in $R$.
Every vertex outside $R$ has at most one outgoing arc.  Its forward
trajectory either first reaches $R$, or belongs to a partial-functional
component disjoint from $R$.  Thus vertices outside $R$ form unordered
in-trees attached to vertices of $R$, together with a separate
partial-functional background.

In the induced graph $G[R]$, suppress each maximal directed path whose
internal vertices have indegree and outdegree both one.  The degrees
used here are the degrees in $G[R]$, not the degrees in $G$.
Retain loops and parallel arcs in the resulting multigraph $K$.
There is no weak component of $G[R]$ consisting entirely of vertices of
type $(1,1)$.  Such a component would be a directed cycle, and could not
be reached from $B$ without an additional incoming arc at the first
entry vertex.  Hence every suppressed path has endpoints among the
remaining vertices.  The maximal paths partition the core arcs
uniquely, including paths returning to their starting vertex.
Consequently $K$ is determined up to isomorphism by $G$.

\begin{lemma}[Forward-core bound]
\label{lem:forward-core-bound}
If $e_+(G)=k>0$, then the forward multikernel $K$ satisfies
\[
 |V(K)|\le3k,\qquad |E(K)|\le4k,\qquad e_+(K)=k.
\]
Both size bounds are simultaneously attained by weakly connected graphs
for every $k\ge1$.
\end{lemma}
\begin{proof}
Deleting the outside in-trees and background does not remove any branch
vertex or any outgoing arc of a core vertex.  Suppression preserves the
outdegrees of the remaining vertices and removes only vertices of
outdegree one.  It therefore preserves $e_+$.

All degrees in $K$ count multiarcs with multiplicity.  Let $b$ be the
number of branch vertices, $z$ the number of vertices of indegree zero,
$s$ the number of sinks, and
\[
 H=\{v:d^-(v)\ge2\},\qquad I=\sum_{v\in H}(d^-(v)-1).
\]
Every vertex of $K$ is reachable from a branch vertex.  Thus $z\le b\le k$.
Writing $v=|V(K)|$ and $a=|E(K)|$, the outdegree and indegree sums give
$a-v=k-s=I-z$.  No vertex has type $(1,1)$, so every vertex belongs to
the union of the branch vertices, $H$, and the sinks.  Therefore
\[
 v\le b+|H|+s\le b+I+s=b+z+k\le3k,
 \qquad a=v-s+k\le4k.
\]
For sharpness, use vertices $a_i,b_i,p_i$, $1\le i\le k$, with the
$a_i$ forming a directed cycle, a loop at every $b_i$, and arcs
$p_i\to a_i$, $p_i\to b_i$.  The graph is weakly connected, all its
vertices survive suppression, and it has $3k$ vertices and $4k$ arcs.
\end{proof}

This bound concerns a multikernel that permits parallel arcs.  It is
different from the sharp $4k$ bound for simple graphs irreducible under
the vertex-reduction rules of Section~\ref{sec:vertex-reduction}.
The two bounds concern different reductions and different output classes.

For a fixed $k$, enumerate all multikernels having at most $3k$ vertices
and $4k$ arcs, exact branching excess $k$, no vertex of type $(1,1)$,
and every vertex reachable from a branch vertex.  Retain one canonical
representative of each isomorphism class.  The number of labelled
candidates is at most
\[
 \sum_{v=1}^{3k}\sum_{a=0}^{4k}\binom{v^2+a-1}{a}
   =2^{O(k\log(k+1))}.
\]
Exhaustive vertex permutations, and subsequently permutations of arc
slots, have the same parameter dependence.  Hence the catalogue can
be constructed within the parameter factor in the theorem.

\subsubsection{Decorations and their exact isomorphism relation}

Give each vertex of $K$ a decoration from $\mathcal T$, whose root is
identified with that kernel vertex.  Give each arc a decoration from
\[
 \mathcal S=\operatorname{Seq}(\mathcal T),
\]
where the sequence is read from the tail to the head of the arc.
Its tree roots are the suppressed internal path vertices; their tree
children are the off-core attachments.  The empty sequence represents
an unsubdivided arc.  The total number of graph vertices is precisely
the sum of the weights of all decorations and the background.

The expanded graph is simple if and only if each bundle of parallel
arcs with the same ordered endpoints has at most one empty decoration.
Indeed, only two unsubdivided arcs in one such bundle can create a
duplicate ordered pair: distinct nonempty paths have disjoint internal
vertices.  The rule applies also to parallel loops.  Identical positive
sequences on several parallel arcs are permitted.

\paragraph{A parallel-arc example.}
Take the kernel with one vertex $p$ and two loop slots.  It has
$e_+=1$.  Decorate the vertex by a singleton, one loop by the empty
sequence, and the other by a singleton sequence.  The expansion has
two vertices $p,x$ and arcs $p\to p$, $p\to x$, $x\to p$.
The two assignments obtained by exchanging loop slots are isomorphic:
the kernel group includes their transposition.  Assigning the empty
sequence to both loops is forbidden by simplicity.  Assigning the
same positive singleton sequence to both is allowed: it creates
distinct new vertices $x,y$ and two internally disjoint paths.
Its stabilizer is nontrivial, so counting labelled assignments and
blindly dividing by the group order would be wrong.

The background belongs to
\begin{equation}
 \mathcal P=\operatorname{MSET}\bigl(\mathcal T+
                      \operatorname{Cyc}(\mathcal T)\bigr).
 \label{eq:forward-background}
\end{equation}
The disjoint sum uses a type tag: a tree component has a sink, whereas
a cycle of rooted trees has one directed cycle.  In particular,
$\operatorname{MSET}(\operatorname{Cyc}(\mathcal T))$ alone would omit
the permitted sink components.

In this formula, $\operatorname{Cyc}(\mathcal T)$ contains only nonempty
cycles. The optional empty-cycle convention mentioned in
Appendix~\ref{sec:weighted-cycle-oracle} is not used as a component
alphabet here: multiset closure requires positive component weights.
The empty background is represented once by the empty multiset.

The decomposition and this expansion are inverse up to isomorphism.
To see the converse direction, in an expansion every kernel vertex
is reachable from a branch vertex, every added path vertex has core
type $(1,1)$, and every off-core tree vertex lies outside the branch
closure.  Extracting the forward core therefore returns the original
kernel and decorations.  An isomorphism of expanded graphs restricts
to a kernel isomorphism, preserves the ordered path decorations, and
preserves the attached rooted trees and background.  Conversely,
these data extend to a graph isomorphism.

Fix a canonical kernel with distinguished vertex slots and arc slots.
Its automorphism group $\Gamma_K$ acts on both types of slots.  It
includes arbitrary permutations of parallel arcs with fixed endpoints;
using only vertex automorphisms would overcount.  Its order is at most
$(3k)!(4k)!$.  For a fixed kernel, graph isomorphism classes are exactly
the $\Gamma_K$-orbits of admissible typed decoration vectors, independently
paired with a background from $\mathcal P$.

Order $\mathcal T$ and $\mathcal S$ separately by weight and then their
within-weight ranks.  Concatenate the vertex and arc decoration vectors.
Each vector determines two ordered partitions of the slots into equality
blocks, one for each type.  Call their pair its \emph{joint order type}.
Comparison of a vector with a group image depends only on this joint
order type, because the group never changes a slot's type.
Retain those joint order types that are lexicographically minimal under
the action of $\Gamma_K$.  It is essential to use the same group element
on the vertex and arc partitions; minimizing the two partitions
independently would lose correlations in this action.

There are $2^{O(k\log(k+1))}$ joint order types.  For each retained type,
assign strictly increasing alphabet objects to its ordered blocks.
Every such assignment is a lexicographically minimal decoration vector,
and every minimal vector has exactly one retained type and assignment.
Group elements stabilizing the type merely permute equal entries and
produce no further multiplicity.  More explicitly, fix increasing
values $x_1<\cdots<x_p$ for one type.  Replacing each ordered block
number by its value is injective, and comparison with any permuted
vector has the same first unequal block as comparison of the block
numbers.  Hence the retained type produces exactly one canonical
vector for this choice of values, regardless of its stabilizer.
There is no division by $|\Gamma_K|$ in this method.

The word \emph{joint} matters.  A kernel automorphism can exchange two
vertex slots while simultaneously exchanging two arc slots.
One cannot use that exchange to sort the vertex decorations and then
forget its effect on the arc decorations.  Minimizing the two vectors
separately would introduce an action larger than the actual kernel
group and could identify nonisomorphic decorated graphs.

The unique zero-weight object of $\mathcal S$ can be assigned only to
the first arc block.  If that block contains two arcs in one parallel
bundle, forbid its assignment to the empty sequence.  This removes
only the zero-weight letter for this type; positive assignments to the
same block remain valid.  All simplicity constraints have now been
incorporated into the type's alphabet counts.

\subsubsection{Distinct increasing letters with prescribed multiplicities}

We give the counting and indexing subroutine explicitly, since iterating
over all concrete decorations or over all $k$-dimensional weight
allocations would not establish the stated parameter bound.

Let a size-first alphabet have $a_w$ letters of weight $w$,
$0\le w\le n$.  Let the ordered blocks have positive multiplicities
$m_1,\ldots,m_p$, where $p=O(k)$.  We seek increasing distinct letters
$x_1<\cdots<x_p$ satisfying
\[
 \sum_{i=1}^p m_i\operatorname{wt}(x_i)=r.
\]
The blocks at any fixed weight occupy a consecutive interval.
For $1\le i\le p+1$, let $D(w,i,r)$ count assignments to the remaining
blocks using weights at least $w$.  With impossible budgets interpreted
as zero, the recurrence is
\begin{equation}
 D(w,i,r)=\sum_{q=0}^{p-i+1}\binom{a_w}{q}
 D\left(w+1,i+q,r-w\sum_{j=i}^{i+q-1}m_j\right).
 \label{eq:forward-block-dp}
\end{equation}
The terminal state is $D(n+1,p+1,0)=1$, with the other states at weight
$n+1$ equal to zero.  Choosing $q$ increasing letters of weight $w$
requires precisely $\binom{a_w}{q}$ choices, and then all remaining
letters have greater weight.  This proves the recurrence by a disjoint
decomposition.  Prefix sums of the $m_i$ give $O(1)$ weight-cost queries.
The table uses $O(pn^2)$ integers and $O(p^2n^2)$ arithmetic operations.
For sequences, $a_0=1$, or $a_0=0$ if the first block cannot be empty.
Thus zero-weight decorations cause no unbounded recursion.

Threshold counts support ranking and unranking without iterating over
the alphabet.  Suppose blocks $1,\ldots,i-1$ have already been assigned,
the remaining weight is $r$, and the next letter has weight $w$ and
within-weight rank $t$.  Let $A=a_w$.  If a further $q$ blocks have
this same weight, the number of choices for their distinct letters is
$\binom{A-t-1}{q}$.  Hence the number of completions whose next letter
has weight $w$ and rank in $[\ell,h)$ is
\begin{equation}
 \sum_{q=0}^{p-i}
 \left(\binom{A-\ell}{q+1}-\binom{A-h}{q+1}\right)
 D\left(w+1,i+q+1,r-w\sum_{j=i}^{i+q}m_j\right).
 \label{eq:forward-hockey-stick}
\end{equation}
This is the hockey-stick identity applied to
$\sum_{t=\ell}^{h-1}\binom{A-t-1}{q}$.
Set $\ell$ strictly above the preceding selected rank when its weight
is $w$, and set $\ell=0$ for larger weights.  Summing
\eqref{eq:forward-hockey-stick} over smaller feasible weights and then
over smaller ranks gives the rank contribution of the next letter.
For unranking, scan the $n+1$ possible weights and binary-search the
within-weight rank using the same interval counts.  After selecting
the letter, subtract $m_iw$ from $r$ and continue with a strict lower
bound at that letter.  A concrete alphabet object is unranked only
after its weight and rank have been selected.  The number of oracle
calls is polynomial in $n$, $p$, and the bit lengths of the $a_w$.

\subsubsection{The base alphabets and the complete index}

The rooted-tree oracle supplies $t_w=|\mathcal T_w|$ and its rank and
unrank operations.  For the sequence alphabet,
\[
 s_0=1,\qquad s_r=\sum_{w=1}^r t_ws_{r-w}\quad(r>0).
\]
Within a fixed total weight, use lexicographic sequence order on the
tree alphabet.  A proper-prefix ambiguity cannot occur between two
sequences of the same positive total weight.  If the next tree has
weight $w$ and rank $t$, the smaller trees of that weight contribute
$t\,s_{r-w}$ completions; smaller weights contribute
$\sum_{v<w}t_vs_{r-v}$.  Division and remainder select the next tree
and residual sequence rank.  These formulas give polynomial-bit
ranking and unranking for $\mathcal S$, including its unique empty
object.  The cycle and multiset closures already proved give the same
oracles for $\mathcal P$ in \eqref{eq:forward-background}.

For each kernel and retained joint type, use
\eqref{eq:forward-block-dp} separately for its vertex and arc blocks.
Convolve their counts with those of the background.  For indexing,
first order the kernels, then the joint types, then the three total
weight budgets $(r_V,r_E,r_P)$ with sum $n$.  Within each block use the
two increasing-tuple indices and the background index, combined in
the usual mixed-radix product order.  The budget scan has $O(n^2)$
possibilities, irrespective of $k$; the block DPs have already summed
all individual decoration-weight allocations.

To rank a graph, extract its decomposition and find its canonical
kernel together with one isomorphism to that representative.
This is a calculation on $O(k)$ kernel vertices and arc slots,
so exhaustive maps fit the parameter factor.  Transport all
decorations by this one map, then minimize the entire decoration
vector over the finite kernel group.  Choosing a different initial
map changes the transported vector by a kernel automorphism and
therefore gives the same minimum.  This also removes dependence on
the arbitrary ordering of extracted parallel paths.
Rank the resulting alphabets and tuples and add the counts of preceding
outer blocks.  To unrank, locate the outer block from its count, split
the residual rank into its product coordinates, select the decoration
letters using \eqref{eq:forward-hockey-stick}, and expand the decoded
trees and sequences.  These procedures are inverse by the uniqueness
of the decomposition and of the retained order-type representation.
They never materialize the family of $n$-vertex output graphs.

For $k=0$ the kernel is empty and the class is $\mathcal P$ directly.
For connected graphs with $k>0$, retain only weakly connected kernels
and require the background to be empty.  Attached in-trees and path
subdivision preserve and reflect weak connectedness.  For connected
graphs with $k=0$, use $\mathcal T+\operatorname{Cyc}(\mathcal T)$.
Finally, excess is an isomorphism invariant, so classes for different
$j\in J$ form disjoint outer index blocks.

\begin{proof}[Bit-complexity conclusion]
Kernel, group, and order-type scans contribute
$2^{O(k\log(k+1))}$ operations on parameter-sized objects.  The DP
dimensions and the remaining scans have polynomial dependence on $n$
and $k$ with an exponent independent of $k$; polynomial factors in
$k$ can be absorbed into the parameter factor.

Tree, sequence, and background counts of weight at most $n$ have
polynomial bit length in $n$.  For instance, labelled rooted trees
and labelled partial functions give upper bounds of the form
$2^{O(n\log(n+2))}$, whose bit lengths are polynomial; sequences
introduce at most exponentially many compositions of $n$.  A decoration table counts assignments to at most $7k$ slots,
so its intermediate integers have polynomial bit length in $n$ and
$k$.  Every binomial coefficient in the DP has lower argument at most
$7k$, and can be computed exactly in polynomial bit time.
Within-weight binary searches take a number of iterations polynomial
in these same bit lengths.  All decoded positive decoration weights
sum, with multiplicity, to at most $n$, so decoding selected objects
introduces no exponential family of recursive oracle calls.
The established tree, cycle, and multiset oracles therefore prove the
time and space bounds in Theorem~\ref{thm:forward-core-indexing}.
\end{proof}

An independent counting check is available from Burnside's lemma.
For each element of $\Gamma_K$, equal decorations are forced on each
cycle of its vertex-slot and arc-slot permutations.  Assign one tree
or sequence per such cycle, multiplying its weight by the cycle length,
and enforce the same empty-path restriction in every parallel bundle.
Averaging the resulting coefficients gives the same kernel counts.
This is useful for validation; the ordered-block construction supplies
the threshold information needed for ranking and unranking.

\subsubsection{Relation to earlier kernel methods}

\paragraph{Directed cores and their expansion.}
Suppressing directed $(1,1)$ vertices and expanding finite multikernels
by edge sequences are established techniques. Dovgal et al.
\cite[Section 3.4, Lemma 3.12 of the arXiv version]{DPRRW2024}
apply them to labelled strongly connected digraphs of fixed
$|E|-|V|$, including the condition that at most one path in a parallel
bundle is unsubdivided. Their treatment credits earlier fixed-excess
enumeration; Wright's directed counting paper is a historical
antecedent~\cite{WrightDirected1977}. The detailed comparison here
relies on Dovgal et al.'s proof, rather than attributing an unlabelled
indexing theorem to Wright. In the present strongly connected positive-excess
specialization, $e_+=|E|-|V|$. Sinks and separate weak components are
the reason that the general case needs the different parameter and
the forward-closure decomposition.

Directed phylogenetic generators provide a particularly close second
comparison. In this literature a \emph{generator} is a small core
network, not automatically a low-delay listing algorithm.
Kelk--Scornavacca's Definition~3 and Lemma~9 in their author version
give at most $3r$ vertices and $4r-1$ arcs for a generator of
reticulation number $r$~\cite{KS2014}. Their side expansions replace
arcs by paths and attach tree structure; parallel sides cannot both
remain unsubdivided in a simple expansion. Reversing all arcs changes
the reticulation sum $\sum_v\max\{d^-(v)-1,0\}$ into $e_+$.
Thus this is a structural antecedent, not merely similar terminology.
The original setting is rooted, binary and acyclic, with labelled
taxa, whereas the present class permits directed cycles, loops,
sinks, general local degrees and multiple components. Their
reconstruction result does not give the index in
Theorem~\ref{thm:forward-core-indexing}, but the small-directed-core
architecture should not be presented as new.

Gambette--Berry--Paul give a catalogue construction with a bound
$g_r<(r!)^2 50^r$ on their generators~\cite{GBP2009}. Thus even the
scale $2^{O(r\log(r+1))}$ has a close prior counterpart. It is not
the present exact-size delay or indexing theorem: the earlier
algorithm constructs generator catalogues for its own network class.
\paragraph{Joint symmetries and counting.}
The need to act simultaneously on vertex and arc decorations is also
old. Gagarin--Labelle--Leroux develop Walsh index series recording
vertex cycles and edge cycles under the same automorphism, including
different edge types and endpoint reversal~\cite{GLL2007}. Their
Theorems~3--4 give unlabelled network-substitution formulas, following
Walsh's earlier decomposition counting~\cite{Walsh1982}. The present
comparison follows Gagarin--Labelle--Leroux's treatment of that framework.
Consequently the Burnside calculation above, or the inclusion of
parallel-arc permutations by itself, is not an independent new
counting principle. Once the decomposition and decoration counts are
available, counting is a direct application of this established
framework.

\paragraph{What the indexing interface adds.}
Counting all orbits does not directly rank their canonical
representatives: an initial lexicographic segment need not be
invariant under the group. The construction here first enumerates
joint weak order types on a parameter-bounded set of slots, then
indexes their increasing weighted letters by
\eqref{eq:forward-block-dp}--\eqref{eq:forward-hockey-stick}.
Finite order types, binomial coefficient identities and indexing by
completion counts are standard ingredients. Related orderly
generation of integer vectors under permutation groups is studied
by Borie~\cite{Borie2013}; that result is not being cited as an
implicit weighted rank/unrank oracle.

The specific synthesis to assess is the full chain: the intrinsic
decomposition for exact $e_+$, its joint symmetry action, admissible
empty paths, implicit tree and sequence alphabets, an explicitly
declared index order, and the stated bit bound. Exhausting the
individual decoration-weight vectors would only give $n^{O(k)}$
time; the block DP instead keeps the exponent of $n$ independent of
$k$. This is a useful resource distinction, not a claim to a new
general orbit-indexing method or to proved historical priority.
The theorem makes no assertion about arbitrary group actions of
unbounded degree, nor about preserving an earlier graph listing
order.

\subsection{Further restrictions preserved by the indexing construction}
\label{sec:forward-core-refinements}

The forward-core construction also permits several simultaneous
restrictions without changing the parameter-dependent polynomial bit
bound. These are consequences of the decomposition and its oracles.
Numeric requests are normalized to their feasible ranges:
$0\le D\le n$, $0\le m\le n^2$, and at most $n$ components.
Reading an excessively long binary encoding is an additional input
cost; the displayed bound uses the normalized $O(\log(n+2))$-bit
parameters.  No number of resource axes growing with $k$ is introduced.

These refinements use established coefficient marking and typed
substitution, rather than a separate new counting principle. In
particular, the joint action on the different decoration types is
consistent with the earlier vertex--edge index framework
\cite{Walsh1982,GLL2007}. What must be checked here is that every
restriction changes the admissible alphabets or the finitely many
resource counters in the stated way, and that the threshold counts
needed for ranking remain available. A counting formula alone would
not supply that indexing interface.

\begin{corollary}[Loop, degree, and resource restrictions]
\label{cor:forward-core-restrictions}
In Theorem~\ref{thm:forward-core-indexing}, one may additionally require
the absence of loops, a specified number of arcs, a specified number
of weak components, and a maximum indegree $D$, in any combination.
Counting, ranking, and unranking still take
$2^{O(k\log(k+1))}\operatorname{poly}(n+1)$ bit time and bit space,
with polynomial exponent independent of $k$ and $D$.
\end{corollary}
\begin{proof}
First consider loops.  An expanded core loop is a graph loop precisely
when its path decoration is empty.  Thus the first arc block may be
assigned the empty sequence only if it contains no kernel loop and
does not contain two arcs of any parallel bundle.  A nonempty path
decoration on a kernel loop has at least two graph arcs and creates
no loop.  Off-core tree arcs cannot be loops.  In the background,
exclude the cycle components of cycle length one.  The cycle oracle
already supports selection by cycle length, so this changes its counts
and index without enumeration of rejected components.

Let $s(G)$ be the number of sinks.  In every graph under consideration,
\[
 e_+(G)=|E(G)|-|V(G)|+s(G).
\]
Consequently exact excess $j$ and exact arc count $m$ require
\[
 s(G)=n+j-m.
\]
Each kernel sink contributes one sink in the expansion.  Off-core trees
and subdivided paths add no sinks, and every background tree component
adds exactly one.  Thus a prescribed arc count specifies the number
of background tree components after subtracting the fixed kernel-sink
count.  Likewise, the total number of weak components is the kernel's
weak-component count plus the background component count.  Negative
or impossible residual resources give count zero.

It remains to incorporate the indegree bound.  Values $D>n$ can be
replaced by $n$.  If $D=0$, the only graph of size $n$ is the edgeless
graph; check all other restrictions directly.  Suppose $D\ge1$ and let
\[
 \mathcal U_D=\mathcal Z\,
       \operatorname{MSET}_{\le D}(\mathcal U_D),
 \qquad
 \mathcal V_{D,d}=\mathcal Z\,
       \operatorname{MSET}_{\le D-d}(\mathcal U_D)
       \quad(0\le d\le D).
\]
Here $\mathcal Z$ is a single vertex.  In $\mathcal U_D$ every vertex
has at most $D$ children.  In $\mathcal V_{D,d}$ the root has at most
$D-d$ children and all other vertices have at most $D$ children.
Reject kernels with any indegree greater than $D$, counting multiarcs.
Subdivision does not lower the number of incoming arcs at a kernel
vertex: each incoming kernel arc contributes exactly one last path
arc there, whether its path is empty or not.  Thus this rejection is
necessary even when parallel kernel arcs are allowed.
A kernel vertex of core indegree $d$ receives a decoration in
$\mathcal V_{D,d}$; each internal path vertex has core indegree one,
so arc decorations belong to
$\operatorname{Seq}(\mathcal V_{D,1})$.
The background must also be changed: its alphabet is the disjoint sum
\[
 \mathcal U_D+\operatorname{Cyc}(\mathcal V_{D,1}),
\]
with cycle length one omitted when loops are forbidden.
These capacities are necessary and sufficient because a core incoming
arc and an off-core child each contribute one to the same graph indegree.

For completeness, the capped tree oracles have polynomial bit
complexity.  Mark the number of children by a second resource in the
root multiset construction and sum the coefficients with child count
at most the required cap.  The child alphabet is always $\mathcal U_D$,
with its count, rank, and unrank operations already available at smaller
weights.  Size-first multiset threshold counts give the recursive
oracles, exactly as for unrestricted trees but with one additional
resource bounded by $n$.  There is no enumeration of all child tuples.
Sequence and cycle closure then provide the edge and background
component alphabets.

Kernel automorphisms preserve core indegree.  Partition the vertex
slots by that indegree, treating the resulting alphabets as distinct
types, and use one joint order type for all vertex types and the arc
type under the same kernel group.  Each type uses the ordered-block
DP~\eqref{eq:forward-block-dp}.  There can now be $O(k)$ types, so do
not enumerate their entire vector of weight budgets.  Instead multiply
their count series by sequential convolutions and store suffix
products.  During ranking or unranking, select one type's weight and
rank using the suffix completion counts, then continue to the next
type.  This uses polynomially many states and tests with a polynomial
exponent independent of the number of types.

Finally the background multiset uses the three bounded resources
(vertices, sinks, components).  A tree component has cost $(w,1,1)$,
and a cycle component has cost $(w,0,1)$.  The multiset generating
product, and its alphabet-threshold versions, give these coefficients
by the same finite-resource DP.  Positive vertex weight bounds every
multiplicity.  The number of resource axes is constant, so coefficient
computation and threshold ranking remain polynomial in $n$.
These background counts combine with the core decoration counts by
ordinary convolutions.  All added counts have polynomial bit length,
and the kernel and joint-type scans retain the original parameter
factor.  This proves the simultaneous assertion.
\end{proof}

\begin{corollary}[Strong connectivity]
For positive exact branching excess $k$, the same parameter-dependent
polynomial-bit indexing bound holds for strongly connected graphs.
Their forward multikernels have at most $2k$ vertices and $3k$ arcs.
\end{corollary}
\begin{proof}
A strongly connected graph with positive excess has a branch vertex,
whose forward closure is the whole graph.  There are no off-core trees
or background.  Thus each vertex decoration is a singleton, and each
arc decoration is a sequence of singletons.  Retain precisely the
strongly connected kernels.  Expansion preserves and reflects strong
connectivity, and the original simplicity rule still applies.
In such a kernel there are no sinks or vertices of indegree zero;
the proof of Lemma~\ref{lem:forward-core-bound} therefore gives
$|V(K)|\le b+I\le2k$ and $|E(K)|=|V(K)|+k\le3k$.
The same ordered-block indexing applies to these smaller alphabets.
\end{proof}

The last structural specialization is the familiar strongly connected
fixed-excess kernel setting discussed in~\cite{DPRRW2024}, with
classical directed counting antecedents~\cite{WrightDirected1977}; it
is not claimed as a new kernel theorem. Its ordered path-length
index is a specialization of the preceding finite-slot construction,
not a new strongly connected decomposition. At excess zero, strongly connected
graphs are directed cycles, together with the isolated singleton
if length-zero paths are admitted in the definition of strong
connectivity.  All the corollaries in this subsection concern bit
complexity of indexing; they make no additional claim about linear
delay or constant amortized generation.

\subsection{Explicit bit costs for directed graph indexing}
\label{sec:graph-cost-ledger}

This section instantiates the oracle costs in Theorem~\ref{thm:slot-index}.
The bounds concern explicit elementary algorithms and schoolbook binary
arithmetic, including exact division. They improve the earlier coarse
ledger in this note; no optimality or publication-priority claim follows.
The savings come from positive weights, sparse multiset factors, a scalar
trace recurrence, and charging selected components by their actual sizes.

\paragraph{Scope and conventions.}
Put $x=n+2$ and $F(k)=2^{O(k\log(k+1))}$, allowing different absolute
constants in different occurrences. Let $\lambda$ be the bit length of
the supplied input before normalization. Reading it is charged separately.
Degree bounds, component and arc counts are normalized to feasible ranges;
an outdegree profile is explicitly read and checked. Impossible values of
$k$ for a simple $n$-vertex graph are rejected.

The class is the directed canonical-decoration-vector corollary of
Theorem~\ref{thm:slot-index}, with any combination of weak connectedness,
loop exclusion, maximum indegree, exact arc count, exact weak-component
count, and prescribed outdegree multiset or maximum outdegree. A zero
indegree or outdegree cap is handled directly: only an edgeless graph can
qualify. For positive outdegree caps the kernel filter suffices. These
numerical bounds do not include a height parameter. Undirected graphs
receive their own ledger in Appendix~\ref{sec:ref-undirected-cost}.
At $n=0$, the unrestricted class contains the empty graph precisely when
$k=0$ and the other restrictions accept it; the connected class is empty.
Empty classes have count zero and no valid rank.

\begin{theorem}[Refined uniform bit costs for directed E6]
\label{thm:graph-explicit-cost}
For this class, fresh count, rank and unrank computations have respective
bit times
\[
 O(\lambda+F(k)x^6\log x),\qquad
 O(\lambda+F(k)x^7\log x),\qquad
 O(\lambda+F(k)x^7\log x),
\]
and use $O(F(k)x^4)$ working bits, including a decoded output and excluding
read-only input. In particular, pure polynomial degrees $7,8,8$ suffice; a common degree eight suffices.
The order is canonical-kernel-first and then canonical-decoration-vector
lexicographic order, as declared earlier, rather than adjacency-array order.

For fixed $n,k$ and fixed restrictions, reusable preprocessing costs
$O(\lambda+F(k)x^6\log x)$ time and $O(F(k)x^4)$ stored bits. Afterwards,
a count computed from these tables costs $O(F(k)x^4)$; rank and unrank
have the respective bounds above, with only the queried graph or rank
charged to $\lambda$. Kernel-block counts can themselves be cached during
preprocessing, making repeated count requests just integer retrieval and
output. All base-oracle work is included in these statements.
\end{theorem}

\Needspace{10\baselineskip}
\subsubsection{Weight-sensitive integer lengths and products}

\begin{lemma}[Exponential weighted classes and intermediate integers]
\label{lem:weighted-bit-bound}
Capped rooted trees, words of rooted trees, their cycles or bracelets,
and multisets of tree and unicyclic components have at most $C^w$ objects
of total weight $w$, for an absolute constant $C$. Every coefficient in
the nonnegative truncated counting algorithms used below, including
their partial products and threshold-path tables, has $O(n)$ bits.
\end{lemma}
\begin{proof}
There are at most $4^w$ rooted trees of size $w$: plane rooted trees
already give an upper bound. A word of total positive weight $w$ has
at most $2^{w-1}$ size compositions, and at most $4^w$ choices along any
one composition. Thus $8^w$ bounds all such words together. Cycles and
bracelets are quotients of words; free trees are bounded by rooted trees.
The union of the tree and cyclic component alphabets has at most $16^w$
objects. Sending a multiset to its sorted word embeds it into a sequence
class, bounded in turn by $32^w$. Caps, parity and resource coordinates
only restrict these classes. A tree forest also embeds into a rooted
tree after adding one root.

Partial multiset products and factors count subclasses of these forests
or backgrounds. Each deterministic threshold path is specified by its
start state and word. Every entry of $Q_u=D_u\otimes D_{\operatorname{rev}u}^{\mathsf T}$ is zero or one;
the tensor automaton need not be deterministic from its starting state. State counts and the number of
trace/Burnside summands are polynomial in $n$, adding $O(\log x)$ bits.
The scalar recurrence in~\eqref{eq:cycle-renewal-P} counts reset-separated
paths with uniquely determined reset positions, so obeys the same bound.
In each convolution, nonnegative partial sums are bounded by the completed
coefficient. To generate $\binom{a+h-1}{h}$, interleave multiplication by
$a+h-1$ and exact division by $h$ at each step; the temporary numerator
adds at most $O(\log x)$ bits to the next coefficient. Do not construct
an unreduced factorial numerator. These observations cover intermediate
integers, not just final answers.
\end{proof}

The lemma bounds counts and ordinals. It does not imply that every object
encoding is short: we retain the safe encoding bound $E=O(x^2)$.

\begin{lemma}[Sparse positive-weight multiset factors]
\label{lem:harmonic-mset-cost}
Suppose a truncated multiset product has a fixed number $s$ of resource
coordinates, including total weight, each ranging from zero to $n$,
and $O(1)$ factors for each positive weight $j\le n$. With $O(n)$-bit
coefficients, it can be evaluated in $O(x^{s+3}\log x)$ bit time and
$O(x^{s+1})$ bits of space. The same bound holds after intersecting
each grade with a size-first ordinal tail.
\end{lemma}
\begin{proof}
A weight-$j$ binomial factor has at most $\lfloor n/j\rfloor$ nonconstant
terms. Across all factors this is $O(n\log x)$ terms. Multiplying them
into a dense $O(x^s)$-cell table uses $O(x^{s+1}\log x)$ arithmetic
operations. Schoolbook operations on $O(n)$-bit integers cost $O(x^2)$.
Factor generation is smaller than this bound. Only the current product,
next product and one factor are needed. An ordinal tail merely reduces
some grade exponents; it introduces neither additional factors nor
additional resource coordinates.
\end{proof}

\subsubsection{Reusable count tables}

For a positive indegree bound $D$ (use $D=n$ if uncapped), write
$u_j=|\mathcal U_{D,j}|$. Maintain
\[
 T(z,y)=\prod_{j=1}^{n-1}(1-z^j y)^{-u_j}
       \pmod{z^n,y^{n+1}}.
\]
The coordinates count child vertices and children. Before inserting the
factor of weight $j$, its exponent $u_j$ is already the sum of
$[z^{j-1}y^h]T$ for $h\le D$ using earlier factors; later factors cannot
affect that coefficient. Start with $u_1=1$. After the final product,
prefix sums in $h$ give every root-capacity count
\[
 |\mathcal V_{D,d,w}|=\sum_{h=0}^{D-d}[z^{w-1}y^h]T
 \quad(0\le d\le D,\ 1\le w\le n).
\]
The two-coordinate product and all these counts cost $O(x^5\log x)$
time and $O(x^3)$ bits. No separate product is built for each root capacity.

All word and cycle grade counts follow from the scalar powers through
$n$ of $A(z)=\sum_{w\le n}|\mathcal V_{D,1,w}|z^w$, truncated at degree
$n$, and the usual divisor sums. Repeated multiplication by $A$ takes
$O(x^3)$ arithmetic operations; extracting every size/length coefficient
and its divisor sum fits in the same bound, hence $O(x^5)$ bit time.
Loop exclusion removes the length-one block. Length counts are cached
so that selecting a length never requires a threshold query.

Background components have at most two resource blocks per weight:
$(w,1,1)$ for a tree and $(w,0,1)$ for a cyclic component, with coordinates
vertices, sinks and components. Lemma~\ref{lem:harmonic-mset-cost} with
$s=3$ gives $O(x^6\log x)$ time and $O(x^4)$ bits. Unconstrained resources
are summed out; prefix sums make those sums reusable. The same table
supplies the residual resources for every kernel. Finite kernel and
automorphism catalogues add $F(k)$, establishing the preprocessing bound.

\subsubsection{Queries and selected-component costs}

For a trial multiset-tail ordinal, intersect each grade with the ordinal
tail and recompute the truncated product with the resulting exponents.
Grade boundaries suffice; no candidate tree or component is decoded.
The cost ledger is
\begin{center}
\begin{tabular}{@{}P{.61\textwidth}P{.28\textwidth}@{}}
\toprule
Operation & Bit time \\
\midrule
Capped-tree multiset tail & $O(x^5\log x)$ \\
Cycle threshold via~\eqref{eq:cycle-renewal-trace} & $O(x^6)$ \\
Three-resource background tail & $O(x^6\log x)$ \\
\bottomrule
\end{tabular}
\end{center}
The cycle row uses the exponential-grade specialization of the scalar
trace recurrence, including its preprocessing and all required divisors.

For a family of selected trees of total size at most $n$, all recursive
child lists together contain at most $n$ entries. Tree-family ranking
therefore makes $O(n)$ tail queries; unranking makes $O(n^2)$, since each
chosen child takes $O(n)$ binary-search comparisons. It follows that tree
and tree-word rank cost $O(x^6\log x)$ and unrank costs $O(x^7\log x)$.
Only chosen children are recursively decoded. The weight-aware flat-word
bound below must not be summed indiscriminately over recursive child lists:
on a path the selected child-subtree sizes sum to $\Theta(n^2)$.
We therefore retain this $O(x^7\log x)$ tree-family unranking bound.

A cycle rank uses one threshold query after encoding its selected trees,
hence $O(x^6\log x)$. For cycle unranking, apply
Lemma~\ref{lem:weight-aware-unrank} to the size-first attached-tree
alphabet. If the selected letters have weights $w_i$, then
$\sum_iw_i\le n$ and their grade counts are at most $4^{w_i}$.
The selected length block is already known from cached scalar counts.
Only $O(n)$ threshold queries are needed, for $O(x^7)$ numerical time.
Decoding the selected tree family costs $O(x^7\log x)$, which gives
$O(x^7\log x)$ for the complete cycle unrank operation.

A background is a flat nondecreasing word of positive-size components.
Its component grade counts are bounded exponentially in their size by
Lemma~\ref{lem:weighted-bit-bound}. Its outer rank needs $O(n)$ tail
queries, and Lemma~\ref{lem:weight-aware-unrank} gives the same
$O(n)$ bound for its outer unrank. This remains true with sink and
component counters: they constrain the completions counted by a tail
query, not the size-first order of the component alphabet. Empty grades
are represented by cumulative ordinal boundaries; no trial component
is decoded during numerical selection.

Decoding or ranking the selected components introduces no extra factor
$n$ on their worst-case bound: invoke each component routine at its own
size $w_i$, where $\sum_iw_i\le n$. For $a\ge1$,
\[
 \sum_iw_i^a\log(w_i+2)\le n^a\log(n+2).
\]
Cached grade tables may be read only up to that local size. Thus background
rank and unrank each cost $O(x^7\log x)$. The unique empty
background is handled directly. Impossible resource combinations return
zero without decoding.

After preprocessing the uniform base-oracle bounds are consequently
\[
 C_{\rm c}=O(x),\quad C_{\rm r}=O(x^7\log x),\quad
 C_{\rm u}=O(x^7\log x),\quad L=O(x),\quad E=O(x^2).
\]
Here $L$ bounds grade-count bit length, while $E$ bounds object encoding
length. Reuse one temporary tail table and discard it before recursive
decoding. Store numerical chosen-child tokens on the stack, rather than
full DP tables. Likewise, do not retain every binary-search threshold's
workspace in an unbounded memoization cache.

\subsubsection{Substitution into the finite-slot theorem}

There are $q\le7k+1$ slots, including the fixed background slot. The
quantities $q^q$, the group size at most $q!$, and the number of kernels
are absorbed by $F(k)$. Kernel filters and empty-word exclusions cost
at most $F(k)x^2$ to prepare. Now $J=O(x+\log(q+1))$ and $B=4+qJ$ in
the notation of~\eqref{eq:H}, so
\[
 H=O(F(k)x^4),\qquad A_0=O(F(k)x^2).
\]
Finite-slot numeric unranking costs $O(F(k)x^5)$, including its $J+1$
binary-search factor, and its workspace costs $O(F(k)x^3)$ bits. These
are below the base-oracle bounds. Summing preceding kernel blocks,
normalizing the input graph, and expanding the selected decorations fit
within the stated times. At $k=0$ the background or connected-component
oracle applies directly. The $O(x^4)$-bit background tables dominate
the nonparameter part of the workspace. This proves
Theorem~\ref{thm:graph-explicit-cost}.

\paragraph{Interpretation.}
The previous $9,10,12$ degree ledger remains a valid but looser upper
bound for its simpler accounting. The present $6,7,7$ powers with one
logarithm, or pure degrees $7,8,8$, are quantitative refinements of the
specified construction. Weight-aware flat-word selection improves unranking
without changing the recursive tree-family bound. They use classical generating functions and
trace identities, and do not assert fastest known indexing, a new
general principle, or that the complete general-$k$ implementation has
been benchmarked. The accompanying tests isolate the newly used oracle
identities; the full graph bound is a proof composition.

\subsection{Deriving the indexing architecture from earlier methods}
\label{sec:e6-prior-derivation}

The useful prior-art question is stronger than whether an earlier paper
contains the same theorem statement: how much of the theorem follows by
instantiating its methods? We carry out that comparison below. ``Derived
here'' identifies where an argument is supplied in this note; it is not
a claim that the argument was historically unavailable.

\paragraph{Step 1: orbit splitting is a direct specialization.}
Gr\"uner--Laue--Meringer define homomorphisms of group actions and their
split operation in Section~2 of the inspected eight-page author manuscript,
pp.~2--3. The split reduces an orbit problem to stabilizer actions on
fibres of an equivariant map. Gr\"uner's later Satz~4.0.1 and
Section~4.1, printed pp.~65--67, also supply a transporter to a chosen
representative. These are the relevant antecedents, including input
normalization, rather than just a general analogy with group actions.
\cite{glm97,gruner99}

For the present application let $X_N$ be the finite set of typed tuples
of total weight $N$, and map a tuple to its joint weak order type:
\[
       \tau:X_N\longrightarrow\mathcal W_N,\qquad
       \tau(\gamma x)=\gamma\tau(x).
\]
Here $\mathcal W_N$ is the image of the map, so surjectivity causes no
extra hypothesis. If $\rho$ is a representative of a type orbit and
$\Gamma_\rho$ its stabilizer, the homomorphism principle gives
\[
 X_N/\Gamma\ \simeq\
 \bigsqcup_{\rho\in\mathcal W_N/\Gamma}
                  \tau^{-1}(\rho)/\Gamma_\rho.
\]
In this specialization $\Gamma_\rho$ permutes only occurrences of equal
letters and fixes every tuple in the fibre. Thus there is no residual
quotient: choose one increasing list of actual letters for each type.
Moreover, replacing ordered block numbers by increasing letters preserves
the sign of every lexicographic comparison with a group image. Choosing
the least packed word therefore chooses exactly the least actual tuples.
This is the short argument in Lemma~\ref{lem:types}. The group-theoretic
reduction and its transporter should be credited as classical; this
elementary instantiation does not justify a new orbit-reduction claim.

\paragraph{Step 2: the numerical fibre must answer prefix queries.}
The preceding bijection does not yet count a fibre at a prescribed
weight or below a prescribed letter threshold. For a fixed packed word,
these are precisely the increasing-letter constraints
\[
 x_1<\cdots<x_p,\qquad x_i\in I_i,
       \qquad\sum_{i=1}^{p}m_i\wt(x_i)=R,
\]
with a separate increasing list for each alphabet type. A fixed tuple
prefix makes some $I_i$ singletons; a cumulative next-letter query
intersects one interval with a strict upper interval. Constraints from
repeated occurrences of a block are intersected, not counted independently.

The size-first alphabet order makes every weight grade an ordinal
interval. Cutting at the $2p$ interval endpoints leaves at most
$N+1+2p$ constant-weight segments. A segment with $b$ letters contributes
$\binom{b}{a}$ ways to fill the next $a$ blocks. This yields
\eqref{eq:interval-dp}; sequential convolution combines types using
only one total-weight counter. In particular, the method neither lists
the exponentially many letters nor enumerates an $N^p$ array of individual
block budgets. The arithmetic is a standard budget dynamic programme
after the appropriate fibre and segment representation have been supplied.
The substantive verification is the representation, the handling of
intervals and zero-weight letters, and the uniform bit-cost bound
\eqref{eq:H}. We describe this as an explicit quantitative specialization
of established methods, not as an independent new counting principle.

\paragraph{Step 3: indexing follows classically from those counts.}
Cover's Propositions~1--2 and inverse algorithm give lexicographic
enumerative coding from completion counts; Proposition~2 already allows
a finite alphabet. Kagey's Theorems~9--10 provide a modern formulation
using word-prefix counts.~\cite{cover73,Kagey2024}
For a canonical tuple $x$, sum the counts of first-difference classes
$y_{<i}=x_{<i}$, $y_i<x_i$ to obtain its rank. For unranking, binary-search
the cumulative next-letter count. The thresholds are ordinal tokens,
so only $O(\log Q_t)$ queries, rather than $Q_t$ individual letter trials,
are needed at a slot of type $t$. The last conversion is a direct
application of enumerative coding. Its hypotheses are discharged by
Step~2 and by normalizing an input tuple before ranking it.

\paragraph{What total counting already gives.}
For an unrestricted typed product and
$A_t(z)=\sum_{w=0}^{N}a_{t,w}z^w$, Burnside's lemma immediately gives
\begin{equation}
 |X_N/\Gamma|=\frac{1}{|\Gamma|}
 \sum_{\gamma\in\Gamma}[z^N]
          \prod_{C\in\operatorname{Cycles}(\gamma)}
                    A_{t(C)}(z^{|C|}).
 \label{eq:e6-classical-total}
\end{equation}
Every slot cycle has a common type. Choosing one letter on that cycle
forces it at all its positions, which proves the formula. Given the grade
tables, naive truncated products need $O(|\Gamma|q(N+1)^2)$ arithmetic
operations; bit lengths and table construction must still be charged.
With $|\Gamma|\le q!$, this already has the desired parameter dependence
for this count-only product model. Additional admissibility constraints
require their own fixed-point counts. Thus neither the presence of a
finite slot group nor efficient total counting is the distinguishing
indexing issue.

\label{sec:old-method-graph-contract}
\paragraph{The molecule method can be adapted to canonical prefixes.}
Goldberg--Jerrum's report treats connected unlabelled multigraphs
with a unary degree profile and fixed maximum degree. Sections~2,
4 and~5 give the core-decoration correspondence, coefficient counts,
and automorphism-weighted rejection sampler \cite{GJ2000}.
Its method admits the following deterministic prefix-count adaptation.

For a finite $\Gamma$-set $X$ and a condition $P$ on canonical tuples,
put $X_P=\{x:P(\operatorname{can}(x))\}$. This set is invariant.
Let $\rho$ range over canonical joint weak types, let
$\Gamma_\rho$ be its stabilizer, and let $Z_\rho(P)$ count the
increasing letter assignments in its fibre satisfying the prefix
intervals. The split of Steps~1--2 gives
\begin{align}
 \frac1{|\Gamma|}\sum_{\gamma\in\Gamma}
   |\operatorname{Fix}(\gamma)\cap X_P|
 &=\frac1{|\Gamma|}\sum_\rho
   \frac{|\Gamma|}{|\Gamma_\rho|}
   |\Gamma_\rho|\,Z_\rho(P)\notag\\
 &=\sum_\rho Z_\rho(P).
 \label{eq:e6-prefix-lift}
\end{align}
Indeed, the orbit of $\rho$ has
$|\Gamma|/|\Gamma_\rho|$ weak types. Transport to $\rho$ preserves
their numerical assignments and the lifted prefix. A group element
fixes an assignment exactly when it stabilizes that assignment's
weak type: the stabilizer only moves equal-letter occurrences.
Each type therefore contributes $|\Gamma_\rho|$ copies of every
assignment to the automorphism-weighted sum. These factors cancel.
The interval DP of Step~2 computes every $Z_\rho(P)$.
This converts the model, rather than counting by sampling.

The lift is essential: for a swap over $a<b$, the raw condition
$x_1=b$ selects $ba,bb$ and has fixed-point average $(2+1)/2$.
The canonical condition selects only $bb$. The split resolves this
incorrect shortcut; it is not an obstruction to adapting the framework.

\paragraph{A coarse uniform cost for the adaptation.}
Write $q$ for the number of slots, $N$ for total weight,
$L=\max\{\lceil\log_2(N+2)\rceil,
 \max_t\lceil\log_2(2+\sum_{w\le N}a_{t,w})\rceil\}$, and
$F(q)=2^{O(q\log(q+1))}$ with a constant convention at $q=0$.
Let $A$ be the cost of preparing the grade tables, and $D$ the
total charged cost of preparing all static, query-independent finite-type
admissibility and base-interval data.
Charge their storage too. Admissibility means retained types and
block intervals, not an arbitrary membership test.

There are at most $q^q$ weak types. For one alphabet with $p\le q$
blocks, the grade/endpoint partition has $O(N+p+1)$ segments.
The recurrence in Step~2 has
$O(p^2(N+p+1)(N+1))$ transitions. Its binomial coefficients have
lower argument at most $q$, and all numerical counts/intermediates
have $O(q(L+\log(q+1)))$ bits. Sequential type convolutions use
one total-weight array. Schoolbook arithmetic therefore gives the
coarse prefix-query bound
\[
 H=A+D+F(q)(N+1)^2(L+1)^2.
 \tag{OC2}
\]
After the prepared data are cached, omit $A+D$ from subsequent
queries. Query-specific prefix endpoints and segment construction remain
charged in every query; $L$ includes budget and index arithmetic.
Numeric workspace beyond those data is
$F(q)(N+1)(L+1)$ bits; templates and the group can be streamed or
stored within $F(q)$. There is no $N^q$ table.
First-difference sums and ordinal binary search give rank and unrank,
the latter using $O(q(L+1))$ queries. Its numerical part is at most
\[
 A+D+F(q)(N+1)^2(L+1)^3.
 \tag{OC3}
\]
Actual input-letter ranking and final decoding remain additional
charged operations. These are bounds for a direct specialization,
not claimed optimal bounds for the older literature.

Signed weak types add fixed/pair kinds and orientation bits.
Their number is at most $4^q q^q$, and their stabilizers again fix
their numerical fibres (Lemma~\ref{lem:signed-fibre}). The interval
oracle of Lemma~\ref{lem:signed-prefix} adds only the kind boundary
within each grade. Thus the same estimates apply to the prescribed
signed-token order, once its reversal-orbit oracles are supplied.
Computing an arbitrary involution efficiently would not suffice.

\paragraph{From the adaptation to the same graph contract.}
Enumerate the bounded kernel catalogue and its groups in $F(k)$
time instead of sampling the core, and use
\eqref{eq:e6-prefix-lift} instead of rejection. The directed
forward-core bijection and $3k,4k$ bounds are the graph-specific
adaptation proved in Appendix~\ref{sec:forward-core-indexing};
the undirected pruning/suppression correspondence is classical
(Lemma~\ref{lem:undirected-kernel}). The other obligations are:
\begin{itemize}
\item Simplicity/loop exclusion restrict empty paths and loop lengths.
 Use the full parallel-slot and incidence-compatible reversal group.
\item Degree caps change root capacities in the tree alphabets.
 Masui--Shurbevski--Nagamochi already retain root-capacity and
 branch-size cutoffs in their counting DP and give polynomial tree
 indices \cite[Lemma~14, pp.~28--29; Theorem~6, p.~30;
 Sections~5--6]{MSN2019}. In the inspected 54-page July 2019 report,
 the counting bound is $O(nm\Delta^2)$ arithmetic time and
 $O(nm\Delta)$ storage; Theorem~10 (p.~42) and Section~6 (ending
 on p.~49) supply ranking and unranking.
 These are the source's arithmetic bounds and tree order, not
 the bit costs or exact order of this note.
 Truncating caps at the input size gives a common exponent; polynomial
 count lengths give a bit bound. The chosen tree order follows from
 the multiset DP in Appendix~\ref{sec:forward-core-refinements}.
\item Bipartiteness uses at most $2^{3k}$ edge-parity patterns and
 their stabilizers, plus even background cycles. Directed exact
 arcs satisfy $m=n+k-s$; the high outdegrees are kernel data.
 Thus exact outdegree profiles and components require only the
 background resources (vertices, sinks, components). Their fixed
 number of axes is charged in the base costs, not hidden in (OC2).
\item Weak connectedness selects a connected kernel and empty
 background for $k>0$, or one component at $k=0$. The whole
 background is one fixed multiset slot: apply
 Theorem~\ref{thm:undirected-background-index} or its directed
 analogue. This step is routine once component indices are supplied.
\end{itemize}

For the cyclic oracle, the independent classical-synthesis baseline
of Proposition~\ref{prop:bracelet-elementary-baseline} supplies arbitrary
threshold counts by a finite-memory automaton, a coupled product
for the two orientations, and Burnside averaging. Its closed-path
indicator and same-letter reflection formulas must be proved;
they are not inferred from a sampler. That baseline is a derivation
using standard constructions, not a claim that an earlier paper
published this complete interface. The sharper renewal construction
improves this explicit dense baseline, not a proved optimum for all
adaptations of earlier algorithms.

For clarity, the resulting comparison is:
\begin{center}\small
\begin{tabular}{@{}P{.19\linewidth}P{.24\linewidth}P{.25\linewidth}P{.22\linewidth}@{}}
\hline
Route & Objects and order & Time contract & Space contract\\\hline
Published GJ \cite{GJ2000} & Connected multigraphs; no index order &
 Exact uniform sampling; expected polynomial time for fixed degree &
 Polynomial for fixed degree (reuse trials)\\
Steps 1--3 and (OC2)--(OC3) & Typed/signed tuples; global canonical lex &
 (OC2)--(OC3), plus base oracles &
 Prepared data plus $F(q)(N+1)(L+1)$ bits\\
Graph composition here & Both graph classes and restrictions stated here;
 prescribed kernel/decorations order &
 $F(k)\operatorname{poly}(n+2)$ with a common exponent &
 $F(k)\operatorname{poly}(n+2)$ bits\\
Optimized note & Same graph contract &
 Explicit directed/undirected ledgers &
 $O(F(k)(n+2)^4)$ bits\\\hline
\end{tabular}
\end{center}

More explicitly, let $R(n),U(n),S(n)$ bound actual-letter ranking,
decoding and base workspace, and let $A(n),D(n),L(n)$ be as above,
maximized over the required slot alphabets. With input-reading cost
$\lambda$, coarse full graph rank and unrank costs are respectively
\[
 \lambda+F(k)\bigl(A(n)+D(n)+R(n)+(n+1)^2(L(n)+1)^2\bigr),
\]
\[
 \lambda+F(k)\bigl(A(n)+D(n)+U(n)+(n+1)^2(L(n)+1)^3\bigr).
 \tag{OC6}
\]
Kernel extraction, transport and full-tuple minimization fit these
bounds. Decode only selected objects when reconstructing the graph.
Use the base data/workspace plus the numeric workspace above; their
$O(k)$ types are absorbed in $F(k)$. Uniform polynomial alphabet
bounds therefore give the qualitative graph theorem, with all
preprocessing included. The explicit ledgers are additional sharper
analyses; their exponents are not needed to establish this deduction.

\paragraph{Undirected kernels and polymer topologies.}
Connected multigraphs of minimum degree at least three, with a loop
contributing two to the degree, also occur as polymer topologies.
Haruna--Horiyama--Shimokawa studied their enumeration; the later
Azam--Shurbevski--Nagamochi paper discusses that antecedent.
\cite{HHS2017,ASN2020}
For a connected kernel the cycle rank is $r=m-n+1=k+1$.
For a possibly disconnected graph, however, our parameter is
$\kappa(G)=\sum_C\max(r(C)-1,0)$, whereas total cycle rank is
$\sum_C r(C)$. Tree and unicyclic components contribute zero to
$\kappa$, so a connected catalogue does not describe the whole indexed
class.

Azam--Shurbevski--Nagamochi's Theorem~3 gives a stated $O(n)$ time per
graph and $O(n)$ space bound for unrooted graphs with $n$ vertices, a
prescribed number of self-loops, and a tree as their underlying simple
graph, without parallel non-loop edges. Their polymer subclass is
obtained by filtering on degrees; the bound for the larger class does
not by itself bound delay between retained polymers. Their Table~2
gives $2,4,11$ for this subclass at $r=2,3,4$.
\cite{ASN2020}
These results are relevant catalogue and generation antecedents; they
do not state the full signed canonical-prefix index used here.
Haruna--Horiyama--Shimokawa's Table~1 (p.~4) reports $3$, $15$,
and $111$ connected polymer topologies of cycle ranks $r=2,3,4$,
respectively: these are precisely the unrestricted connected multikernel
counts for $k=1,2,3$.\cite{HHS2017}
Their counts, including the breakdown by the number of vertices, agree
with our independent small-kernel census.
This is a catalogue check; it does not establish the count/rank/unrank
contract for decorated graphs and arbitrary tree and unicyclic components.

\paragraph{Two boundaries of this comparison.}
First, for integer-vector letters with $\wt(z)=z$, a fixed packed word
has increasing values $0\le z_1<\cdots<z_p$ and a linear equation
$\sum_i m_i z_i=N$. Prefix bounds are linear too. Each fibre is therefore
the integer points of a bounded rational polytope of dimension at most
$q$. Fixed-dimensional lattice-point algorithms give an alternative
classical route, beginning with Barvinok's counting theorem.
\cite{Barvinok1994} See also Barvinok--Woods, Theorem~3.1 and the
counting specialization discussed after Theorem~1.7.
\cite{BarvinokWoods2003}
Summing over packed words and using prefix binary search gives indexing
for each fixed $q$. The cited fixed-dimension statement does not by
itself supply a polynomial degree independent of $q$; nor does this
linear-polytope description cover arbitrary implicit graded alphabets.
The integer-vector case should consequently remain an illustration,
not a separate novelty claim.

Second, the signed construction uses the same split, now retaining
fixed/pair kinds and orientation bits in the finite template. It requires
effective indices for the involution's fixed letters and two-element
orbits. Joint edge actions and reversals already have classical counting
antecedents, as discussed above. Supplying the required reversal-word
oracles and their costs is an additional algorithmic obligation;
merely computing the involution does not supply them, as
Proposition~\ref{prop:involution-obstruction} proves.

\paragraph{Where the directed graph application enters.}
Let $\mathcal G_{n,k}$ be the set of isomorphism classes of the directed
graphs under consideration. The required input to the abstract index
is an actual bijection
\[
 \mathcal G_{n,k}\ \simeq\
 \bigsqcup_{K\in\mathcal K_k}
 \{x:\wt(x)=n,\ x\text{ is admissible for }K\}/\Aut(K).
\]
The catalogue $\mathcal K_k$ consists of canonical forward multikernels,
including just the empty kernel when $k=0$;
its automorphisms act on vertices and individual arc slots. The directed
forward-closure argument in Appendix~\ref{sec:forward-core-indexing}
proves this bijection and $q\le7k+1$, including the fixed background
slot. One must then prove that simplicity and the permitted graph
restrictions become precisely the allowed fibre restrictions or base
alphabets. Finally all those alphabets must satisfy uniform bit bounds.
These are graph-specific obligations, not consequences of an abstract
split theorem or of a structurally similar undirected decomposition.
They explain why the full application merits a separate theorem even
when the underlying orbit architecture is classical.

Tree-based decomposition and unranking also appear together in
Ekim--Shalom--Yirik's framework for weighted coloured trees, whose
stated graph application is connected block graphs.
\cite{ESY2024} This supplies further context for the tree oracles;
the present comparison does not infer the signed kernel-prefix contract
or its parameter dependence from that framework's abstract.

\paragraph{The zero-excess background does not change the attribution.}
The unicyclic component is a bracelet of rooted trees, a representation
already used for graph generation by Karim--Sawada--Alamgir--Husnine
\cite[Introduction]{KSAH2013}. Explicit-alphabet bracelet indexing is
also prior art \cite{AGPD2021}; Adamson's thesis treats necklace
indexing under linear constraints on symbol multiplicities
\cite[Section~7.2]{Adamson2021}, which include a scalar weight condition.
Appendix~\ref{sec:bracelet-prior-compression} distinguishes the source's
numerical-budget bounds from binary-input bounds and explains how a
retained free letter can be aggregated without enumerating its interval.
The elementary parts of the present closure proof---finite automata,
the Hadamard product, Burnside's lemma and budget marking---are thus
classical or direct adaptations. They are supporting tools, not separate
priority claims. The remaining graph-level work is to verify the chosen
order and every interface, including degree caps, allowed cycle lengths,
the component multiset, and uniform bit costs when the background is
stored as one slot.

\enlargethispage{\baselineskip}
\paragraph{The contribution to assess.}
The same-contract derivation succeeds at the level of qualitative
parameterized graph indexing. Canonical prefixes and a common
polynomial exponent can be supplied by specializing the classical
split/count/code architecture; they are not inaccessible merely
because an older source stated sampling or generation instead.
A simpler type-first index would already solve the underlying
existence question, and reproducing a bespoke order does not by
itself establish novelty. The contribution to assess is the explicit
graph specialization and its checked interfaces, together with the
actual quantitative improvements over the stated dense baseline.
This is not a new general principle or evidence that the complete
theorem was previously published. The sharper bounds are not claimed
superior to every optimized older-method adaptation.

\clearpage

\normalsize
\section{Reversal and the full undirected application}
\label{app:undirected-index}
\paragraph{Signed extension: scope and attribution.}
The signed extension below is proved under explicit alphabet-oracle hypotheses,
followed by a construction of the required reversal oracles and a
graph application. The general symmetry reduction is an instance of
the established homomorphism/split method of
Gr\"uner--Laue--Meringer (Section~2) and Gr\"uner (1999,
Satz~4.0.1 and Section~4.1, pp.~65--67). Joint vertex--edge actions
and edge reversals in graph substitution are also classical:
Walsh's edge cycle index and Gagarin--Labelle--Leroux's
pole-preserving/pole-reversing substitution distinguish these actions
already at the counting level. Goldberg and Jerrum's algorithmic
core-and-decoration sampler is another antecedent~\cite{GJ2000};
see Section~\mainref{sec:response-indexing} and the following subsection.
The issue addressed here is an
explicit finite-slot rank/unrank interface for implicit weighted
alphabets, including lexicographic prefix counts. No priority claim
for the group-action architecture or the graph kernel is made.

\subsection{An alphabet with an involution}

For each slot type $t$ let $\mathcal A_t$ be a graded alphabet with
finite nonnegative-weight grades and a weight-preserving involution
$\iota_t$. Its letters split into fixed letters and unordered
two-element orbits. Let $\mathcal B_{t,w}^{\mathrm F}$ and
$\mathcal B_{t,w}^{\mathrm P}$ denote these two collections at weight
$w$. The latter contains an orbit once, not twice.

We require the following numerical oracles, with their time, space,
and output bit length explicitly charged.
\begin{enumerate}
\item Count, rank and unrank in each of
 $\mathcal B_{t,w}^{\mathrm F}$ and
 $\mathcal B_{t,w}^{\mathrm P}$.
\item For an actual letter $a$, return its orbit token and a bit
 $\epsilon$ selecting a chosen representative $a^0$ or its mate
 $a^1=\iota_t(a^0)$. Fixed letters always have $\epsilon=0$.
\item Decode an orbit token with its legal orientation bit into the
 corresponding actual letter.
\end{enumerate}
These assumptions are stronger than having a fast test for
$a=\iota_t(a)$ or a fast procedure for applying $\iota_t$.
The oracles for orbit counts and thresholds must be supplied or
proved separately.

\begin{proposition}[A fast involution alone is insufficient]
\label{prop:involution-obstruction}
Even with one slot, polynomial-bit count/rank/unrank for the original
alphabet and a polynomial-time weight-preserving involution do not
imply polynomial-bit counting of its involution orbits, unless
$\#\mathrm P=\mathrm{FP}$.
\end{proposition}
\begin{proof}
For an input CNF formula $\varphi$ on $m$ variables, use the letters
$(x,b)$ with $x\in\{0,1\}^m$ and $b\in\{0,1\}$, all of weight
$m+1$, in ordinary binary order. Their original count and indices
are elementary. Define the involution to fix $(x,b)$ if
$\varphi(x)$ holds, and to send it to $(x,1-b)$ otherwise.
The involution is polynomial-time computable and weight preserving.
Its number of orbits is
\[
          2\,\#\mathrm{SAT}(\varphi)
          +(2^m-\#\mathrm{SAT}(\varphi))
          =2^m+\#\mathrm{SAT}(\varphi).
\]
Thus an orbit-count algorithm of the proposed generality would
compute $\#\mathrm{SAT}$. This is a direct standard counting-hardness
reduction, not an independent priority claim.
\end{proof}

Order orbit letters first by weight, then by kind
$\mathrm F<\mathrm P$, then by their grade rank. Order actual letters
by the pair (orbit ordinal, orientation bit).
This is a prescribed index order. It need not coincide with a
pre-existing lexicographic order on actual letter encodings.
Within the truncated range $0\le w\le N$, write $Q_t$ for the number
of orbit letters. They may be exponentially numerous; only
$O(\log Q_t)$-bit ordinal tokens are used.

There are $q$ typed slots and a type-preserving signed permutation
group $\Gamma\le C_2\wr S_q$. For
$\gamma=(\pi,\delta)$, its action is
\[
       (\gamma x)_i=
       \iota_{t(i)}^{\delta_i}\bigl(x_{\pi^{-1}(i)}\bigr).
\]
Repeated signed actions are interpreted with the usual composition
law of this action. The group need not act faithfully on the actual
letters: flipping a fixed letter has no effect. Its order is at most
$2^q q!$, which suffices for exhaustive parameter-bounded closure.

\subsection{Signed weak types and exact prefix counts}

A signed weak type records, separately for every type:
\begin{enumerate}
\item the weak order of the underlying orbit letters;
\item the kind $\mathrm F$ or $\mathrm P$ of each ordered block;
\item the orientation bit of each slot, with bit zero required on
 fixed blocks.
\end{enumerate}
If there are $p_t$ ordered blocks of type $t$, their labels are
$1,\ldots,p_t$. A slot is represented by its block number and
orientation. The actual orbit values are chosen later in strictly
increasing order. The number of templates is at most
\[
                         4^q q^q.
\]
Some counted templates are impossible; retaining and then assigning
zero count to them is harmless.

\begin{lemma}[Signed fibres have no residual quotient]
\label{lem:signed-fibre}
For every admissible assignment of increasing orbit values to a
signed weak type, comparison with a signed group image depends only
on the signed weak type. A canonical signed weak type together with
its increasing orbit values specifies exactly one canonical tuple.
Its stabilizer fixes that tuple.
\end{lemma}
\begin{proof}
At the first differing slot, compare orbit ordinals first. Within
one type their relative order is exactly the order of the packed
block numbers. If the orbit is the same, compare the orientation
bits. The group permutes orbit occurrences and toggles orientation
bits on pair blocks; on fixed blocks it leaves the legal bit zero.
Thus the comparison agrees with the comparison of finite templates,
independently of the actual increasing orbit values.

Replacing each block number by its chosen orbit value is injective.
It commutes with the signed group action, provided a fixed block's
bit is always normalized to zero. A stabilizer element preserves
each block occurrence together with its resulting legal bit, and
therefore fixes the actual letter at every position. Hence there is
no additional quotient by the stabilizer and no division by its
order. Conversely, every tuple determines exactly its signed type
and its increasing orbit values.
\end{proof}

The types must again be canonicalized \emph{jointly}. In particular,
independently sorting the vertex decorations and the edge
decorations would discard the coupling imposed by a kernel
automorphism.

Retained canonical signed types may carry an ordinal interval
$I_b=[\ell_b,u_b)$ for each ordered orbit block $b$. Its required
kind is already part of the type. This includes omitting specified
initial exceptional orbit letters, such as the empty word.
More general interval unions are possible with a separately charged
bound on their number; they are not needed below.

\begin{lemma}[Signed interval prefix oracle]
\label{lem:signed-prefix}
The canonical tuples of total weight $N$ satisfying a fixed
lexicographic prefix and one strict next-letter threshold can be
counted in $2^{O(q\log(q+1))}\poly(N+1)$ bit time, assuming
polynomial-bit orbit oracles and restriction data, with bit lengths and
cost exponents independent of $q$ and parameter dependence bounded by
$2^{O(q\log(q+1))}$. More generally their actual costs and bit lengths
are charged explicitly, as in the following theorem.
\end{lemma}
\begin{proof}
Enumerate the canonical signed types. A fixed slot letter specifies
an orbit singleton and an orientation. Reject a type if that
orientation is incompatible; otherwise intersect the corresponding
block's interval with the singleton.

For a strict next-letter threshold $(a,e_0)$, where $a$ is an orbit
ordinal, a slot of the current type has a known orientation $e$.
Its allowed orbit values are precisely
\[
   [0,a+1)\quad\hbox{if }e<e_0,\qquad
   [0,a)\quad\hbox{if }e\ge e_0.
\]
Intersect this interval with the block's other constraints.
This formula also treats artificial thresholds $(a,1)$ for a fixed
orbit; they are useful cut positions even though they are not
legal actual letters.

For each alphabet, cut its orbit list at weight boundaries, at the
fixed/pair boundary inside each grade, and at all block-interval
endpoints. There are at most $2(N+1)+2p_t$ nonempty segments.
Each segment has a constant weight, kind and membership status in
every block interval. If a segment contains $A$ orbit letters,
assigning its next $r$ compatible consecutive blocks has
$\binom Ar$ possibilities. Its weight contribution is its weight
times the sum of those block multiplicities. This is exactly the
increasing-block recurrence of the unsigned addendum, with an
additional kind-compatibility flag.

Sequentially convolve the type count arrays and sum over the
disjoint canonical signed fibres. The number of types does not
create a separate vector of weight budgets. No alphabet letter is
listed, and no noninvariant prefix set is subjected to Burnside
averaging.
\end{proof}

\begin{theorem}[Signed finite-slot indexing]
\label{thm:signed-index}
Under the preceding hypotheses, orbits of weight $N$ under a
type-preserving signed slot action admit count, rank and unrank in
the global lexicographic order of their canonical actual-letter
tuples. Their bit time and space are
$2^{O(q\log(q+1))}\poly(N+1)$ when all charged oracle, restriction
and encoding costs have uniform polynomial bounds in $N+1$ and the
ordinary input length, with exponents independent of $q$. The explicit
input and preprocessing costs remain charged as in the unsigned theorem.
No polynomial dependence on an
alphabet cardinality is required.
\end{theorem}
\begin{proof}
For ranking an arbitrary input tuple, first encode its orbit tokens and
orientation bits, with every fixed-orbit bit normalized to zero.
Minimize the entire signed tuple over $\Gamma$, and verify its total
weight and the retained-type restrictions. Different members of the
same orbit now give the same canonical input. This costs the charged
base rank calls and $O(gqJ)$ bit operations for group comparisons,
already covered by the explicit bound below. Apply the prefix oracle
at each first differing slot of this canonical tuple for ranking.
For unranking binary-search the next token among the integers
$0,\ldots,2Q_t-1$, interpreted as
$(\lfloor z/2\rfloor,z\bmod2)$. Illegal fixed-orbit odd tokens have
zero completions and are automatically skipped. A cumulative count
over strict thresholds is nondecreasing, so the usual first
positive cumulative block argument applies. Decode actual letters
only after their final tokens are known.

For an explicit bound, use the unsigned theorem's parameters
$J,B,A_0,H$, with the orbit-grade count bit bound in place of $L$,
$P$ replaced by $4^q q^q$, $g$ bounded by $2^q q!$,
and $N+q+1$ in the DP term replaced by $2N+q+2$.
There are two orbit kinds per grade and one extra orientation bit
per slot. These changes multiply the displayed bounds by at most
$2^{O(q)}$ and constant polynomial factors. The numerical search
uses $O(J+1)$ queries per slot. Group storage is
$O(gq\log(q+1))$ bits; the remaining DP workspace has the same
polynomial bound as before.
\end{proof}

\subsection{Constructing the oracles for reversed words}

Let $\mathcal A$ be a positive-weight graded alphabet with finite
grades and size-first order. Suppose its grade counts and numerical
rank/unrank have polynomial bit cost up to target weight $N$.
Words are finite ordered sequences of letters; their involution
is reversal. The fixed words are palindromes. Every nonpalindrome
orbit has a unique representative $w<\operatorname{rev}(w)$.
Within a fixed total weight, order representatives by their
number of letters and then lexicographically.

For clarity, the following construction works with independently
specified ordinal intervals for \emph{every position}. A prefix is
the special case of singletons at earlier positions and an upper
interval at the next one.

\subsubsection{A constant-size comparison state}

Fix a word length $\ell$. Process the outer pairs of positions
$(1,\ell),(2,\ell-1),\ldots$ towards the centre. State $E$ means
that all earlier outer pairs were equal. State $L$ means that the
first unequal pair had its left letter smaller than its right
letter. In state $E$, a pair $(x,y)$ with $x=y$ stays in $E$,
one with $x<y$ moves to $L$, and one with $x>y$ is rejected.
In state $L$, every pair is accepted. The central letter of an
odd word has no comparison effect.

At each position, intersect its interval with each weight grade.
For a pair with weights $a,b$, the resulting grade-rank intervals
are $[u,v)$ and $[r,s)$. The total number of pairs is
$(v-u)(s-r)$. If $a<b$, all pairs are increasing, and if $a>b$,
none is increasing. For $a=b$, equality contributes
\[
             \max(0,\min(v,s)-\max(u,r)).
\]
The number of increasing pairs $x<y$ is
\begin{align*}
 &\max(0,\min(v,r)-u)(s-r)\\
 &\quad + h(s-1)-\frac{(\alpha+\beta-1)h}{2},\\
 &\alpha=\max(u,r),\quad \beta=\min(v,s),\quad
 h=\max(0,\beta-\alpha).
\end{align*}
The first term counts $x<r$; the second sums $s-1-x$ over the
remaining feasible $x$. If $h=0$, the latter term is zero.
All operations involve grade counts and interval endpoints, not
letters.

Form the pair generating polynomials
$Q_{\rm eq}(z),Q_{\rm lt}(z),Q_{\rm all}(z)$, whose coefficient at
$z^{a+b}$ is the corresponding number of pairs. The two state
polynomials update by
\[
       E'=E Q_{\rm eq},\qquad
       L'=L Q_{\rm all}+E Q_{\rm lt},
\]
truncated at weight $N$. Initially $E=1,L=0$.
For an odd centre, multiply both by its allowed-letter generating
polynomial. The coefficient of $E$ counts palindromes; that of $L$
counts representatives of two-element reversal orbits.

\begin{lemma}[Word-reversal orbit oracle]
\label{lem:reversal-oracle}
The fixed words and two-element reversal orbits, with any prescribed
minimum and maximum letter length, have polynomial-bit grade
count/rank/unrank oracles. This remains true for an implicit alphabet
of exponentially many positive-weight letters.
\end{lemma}
\begin{proof}
The two-state comparison is exactly the first-difference test of
$w$ against its reversal, so the recurrence counts each eligible
word once. Fixed and free representatives are disjoint and exhaust
the canonical words. Positive letter weights imply $\ell\le N$,
except for the empty word at weight zero, which is handled directly.

For fixed length $\ell$, there are $O(\ell)$ pair steps.
Forming a pair polynomial and updating the states costs
$O((N+1)^2)$ arithmetic operations, including naive convolution.
Thus a constrained-word query costs
$O(\ell(N+1)^2)$ arithmetic operations and $O(N+\ell)$ count or
interval cells. If $L$ bounds grade-count bit lengths, put
$J_0=O(L+\log(N+1))$. Every count has
$\beta=O(1+NJ_0)$ bits. With schoolbook arithmetic the query cost is
$O(\ell(N+1)^2\beta^2)$ bit operations after grade tables.

Sum over the allowed lengths to count a whole weight grade.
To rank, first sum shorter-length counts, then use singleton
prefixes and strict next-letter thresholds. To unrank, choose the
length by cumulative counts and binary-search each next ordinal.
There are $O(NJ_0)$ such prefix queries. A conservative total bound
for one grade unrank is
$O((N+1)^4(J_0+1)\beta^2+N C_{\rm u})$ bit time,
plus the separately charged grade tables, where $C_{\rm u}$ is
the base-letter unrank cost. Ranking has no larger numerical
bound, plus its base rank costs. Only final word letters are
decoded. An actual word's orbit orientation is determined by
comparison with its reversal; at most $N$ base rank tokens suffice.
\end{proof}

\paragraph{Empty words and length restrictions.}
The empty word is one fixed letter of weight zero.
For the alphabet of words with at least two letters, omit lengths
zero and one in these formulas. This is a restriction on
\emph{letter length}, not total weight: a one-letter word containing
a large rooted tree is still excluded. The word alphabet therefore
supplies both ordinary edge sequences and the separate loop-edge
sequence type used next.

\subsection{A natural undirected application}

Consider finite simple undirected graphs. A connected component has
excess $e=m-n$. We restrict to graphs in which every connected
component has strictly positive excess and the sum of these
excesses is $k>0$. The connected case is included. There are no
tree or unicyclic background components in this statement.

\begin{lemma}[Classical positive-excess multikernel]
\label{lem:undirected-kernel}
Every graph in this class has an intrinsic multikernel with minimum
degree at least three, at most $2k$ vertices and at most $3k$ edges.
Loops count twice towards degree. Its isomorphism class, with
rooted-tree vertex decorations and ordered rooted-tree sequences
along its edges, determines the original graph up to the joint
vertex--edge action, including edge reversals.
\end{lemma}
\begin{proof}
Repeatedly remove degree-one vertices, retaining each removed
rooted tree as a decoration at its eventual attachment. In a
connected positive-excess component the resulting 2-core is
nonempty and cannot be an all-degree-two cycle: leaf deletion
preserves $m-n$, whereas such a cycle has excess zero.
Suppress maximal paths whose internal vertices have degree two.
Each such vertex carries its own attached rooted tree. The
remaining vertices have degree at least three; paths returning to
their starting vertex become loops, and distinct paths may become
parallel edges.

The 2-core and its maximal degree-two paths are intrinsic.
No all-degree-two component is lost under this operation.
If the final multikernel has $v$ vertices and $a$ edges, then
$a-v=k$ and $2a\ge3v$, whence $v\le2k$ and $a\le3k$.
This holds after summing over positive-excess components as well.
Reversing a path reverses its sequence of rooted-tree decorations;
an isomorphism may simultaneously permute vertices, parallel edges
and path directions. Conversely, every such decoration
isomorphism expands to an isomorphism of the original graph.
\end{proof}

The following two conditions are precisely what make an expansion
of a multikernel simple.
\begin{enumerate}
\item A nonloop parallel-edge bundle contains at most one empty
 edge sequence. Empty means the direct edge between its endpoints.
\item A loop edge has at least two sequence letters.
 Zero letters would create a loop in the original graph; one
 letter would traverse the same undirected edge twice, giving a
 parallel pair rather than a simple cycle. Two or more letters
 give a simple cycle of length at least three.
\end{enumerate}
All path-internal and off-core vertices are fresh and disjoint, so
there are no additional collisions between expansions.
Loop and nonloop edges are separate invariant slot types.

\paragraph{The group includes only incidence-compatible flips.}
Choose a reference orientation of every kernel edge. A kernel
automorphism consists of a vertex permutation and a permutation
of its individual edge slots, preserving unordered incidences.
For a nonloop edge, the induced orientation bit is forced by
whether the vertex permutation sends its chosen first endpoint
to the chosen first or second endpoint of the image edge.
It is \emph{not} an independent flip. A loop has two coincident
endpoints and allows either bit independently. These data give
the signed permutation group used in the theorem.
Quotienting every nonloop word separately by reversal would
identify expansions that need not be isomorphic; the orientation
bits in the signed tuple retain exactly this missing information.

\begin{lemma}[A useful minimum-size filter]
If a multikernel has $v$ vertices, $l$ loop edges and nonloop
parallel bundles of multiplicities $b_1,\ldots,b_s$, its smallest
simple expansion has
\[
                 n_{\min}=v+2l+\sum_{j=1}^s(b_j-1)
\]
vertices. At that size it has exactly one expansion up to
isomorphism.
\end{lemma}
\begin{proof}
Every vertex decoration contains its root. Each loop requires two
internal vertices. In a bundle of $b_j$ nonloop edges, at most one
can have no internal vertex, so at least $b_j-1$ are needed.
All these lower bounds are attained simultaneously by singleton
vertex trees, two-singleton loop words, and one empty word plus
$b_j-1$ singleton words in every nonloop bundle. Choosing which
individual parallel edge receives the empty word is immaterial
under the kernel's edge-slot permutations. There are no other
choices at the lower bound.
\end{proof}

\begin{theorem}[Indexing positive-excess undirected graphs]
\label{thm:undirected-index}
Graphs on $n$ vertices in which every component has positive excess,
with total excess $k>0$, admit count/rank/unrank in
$2^{O(k\log(k+1))}\poly(n+1)$ bit time and space.
The order first fixes a canonical multikernel and then uses the
global lexicographic order of its canonical signed decoration
vector. The same statement holds for connected graphs of excess
$k$. The polynomial exponent is independent of $k$.
\end{theorem}
\begin{proof}
Enumerate the multikernels with at most $2k$ vertices and $3k$
edges and minimum degree at least three, retaining only kernels with
$|E(K)|-|V(K)|=k$, one representative per isomorphism class and, in
the connected case, only connected ones. The exact-excess test is
necessary: the two-vertex, three-edge kernel satisfies the size bounds
for $k=2$, but expands to excess-one graphs. The bounds alone do not
select the required catalogue. There are $2^{O(k\log(k+1))}$ labelled candidates: distribute
at most $3k$ edges among $O(k^2)$ unordered endpoint pairs with
repetition, and sum over the possible vertex numbers.
Brute-force vertex and edge permutations and edge orientations
have the same parameter bound and provide the signed group.
No sophisticated canonization result is needed for this finite
catalogue claim.

A vertex slot uses the rooted-tree alphabet. A nonloop edge slot
uses all rooted-tree words. A loop slot uses rooted-tree words of
letter length at least two. Rooted trees have the polynomial-bit
oracles established in Appendices~\ref{sec:indexing-composition} and~\ref{sec:restricted-indexing}; their
orientation is trivial. Lemma~\ref{lem:reversal-oracle} supplies
the fixed and paired reversal-orbit oracles for both edge types.
The total number of slots is at most $5k$.

For each nonloop parallel bundle, simplicity forbids assigning the
unique empty-word orbit to two of its edges. In a fixed signed weak
type, if its first nonloop edge block contains two such edges,
exclude the empty orbit from that block's interval. Every other
block is already strictly greater than it. Positive equal words
remain allowed. Loop-edge words are handled by their separate
alphabet, so no weight-only surrogate for the length restriction
is used.

The signed theorem now indexes precisely the admissible
decorations, and Lemma~\ref{lem:undirected-kernel} identifies their
orbits with the required graph isomorphism classes. Sum counts
over the finite kernel catalogue to rank/unrank globally.
For ranking an actual graph, extract its decorated kernel and choose an
isomorphism to the canonical representative in that catalogue. Transport
both vertex decorations and oriented edge words along this isomorphism,
reversing words when the chosen edge orientations disagree. Two choices
of transport differ by an element of the signed kernel group, so the
tuple minimization in Theorem~\ref{thm:signed-index} makes the returned
rank independent of this choice. Enumerating the finite kernel maps has
only the stated parameter cost.
All expansions and extractions have polynomial cost in the
explicit graph size; their parameter dependence is absorbed in
the stated bound.
\end{proof}

\paragraph{A small symmetry example.}
A one-vertex multikernel with two loops has excess one.
Both loop sequences must have length at least two.
The group can exchange the two loops and independently reverse
each sequence. Counting two ordered sequences and dividing by
$2!\,2^2$ would be wrong when a sequence is palindromic or the two
sequence orbits agree. The signed weak types instead distinguish
fixed and paired sequence orbits and whether their orbit values
are equal; every stabilizer is handled without division.

\paragraph{What this application does not assert.}
The multikernel decomposition and its vertex/edge symmetries are
classical. This theorem is a quantitative indexing composition.
Its statement alone does not include tree or unicyclic backgrounds.
Appendix~\ref{sec:undirected-background-index} supplies that extension,
using explicit free-tree, weighted-bracelet and multiset indexing oracles.
The parameter is the sum of positive component excesses, equivalently
net excess plus the number of tree components. A tree contributes $-1$
to $m-n$, so fixing net excess alone would allow trees to cancel
arbitrarily large positive core excess. The following obstruction
concerns that different parameter, not the proved background extension.
It also gives no small-delay
generation or constant-time updating of adjacency lists.
The dependence on $n$ is polynomial in bit operations, not in a
unit-cost model for exponentially large counts.

\begin{proposition}[Fixed net excess with arbitrary backgrounds contains GI]
\label{prop:net-excess-gi}
For every fixed integer $k\ge0$, isomorphism of simple undirected
graphs satisfying $m-n=k$, with isolated vertices allowed, is at
least as hard as general graph isomorphism under polynomial-time
reductions. Consequently a polynomial-time isomorphism-class rank
algorithm for this unrestricted fixed-$k$ class would give a
polynomial-time algorithm for general graph isomorphism.
\end{proposition}
\begin{proof}
Take two GI inputs with the same number $r$ of vertices and the same
number of edges; unequal values already certify nonisomorphism.
For each input $G$, form its join $J=G\vee K_h$ with
$h=r+2k+4$. Write $n_J,m_J$ for its order and size, and adjoin
$m_J-n_J-k\ge0$ isolated vertices. The resulting graph $H$ has
net excess $k$ and polynomial size. Both inputs receive the same
padding.

An isomorphism of the padded graphs restricts to an isomorphism
of their unique nontrivial components $J$. The join has at least
$h$ universal vertices. Removing any $h$ of them leaves a graph
isomorphic to $G$, because all universal vertices are
interchangeable; this remains true if $G$ already had universal
vertices. Thus the original inputs are isomorphic exactly when
their padded outputs are. An isomorphism-class rank at their
common output size distinguishes precisely these two cases.
This is a direct reduction, not a claimed new GI hardness
framework. It says nothing about counting alone, and the
positive-component-excess theorem is unaffected.
\end{proof}

\begin{corollary}[An input maximum-degree bound]
The undirected indexing theorem remains valid with a prescribed
maximum degree $D$, with polynomial exponent independent of both
$k$ and $D$. The cap is supplied in the natural range $0\le D\le n-1$
or as an unbounded flag. Arbitrarily longer binary encodings require
their input-reading cost in addition; their values may then be
truncated to $n-1$.
\end{corollary}
\begin{proof}
If $D<3$ there are no positive-excess components. Otherwise discard
kernels with a vertex degree greater than $D$, counting loops
twice. Use rooted trees whose nonroot vertices have at most $D-1$
children. At a kernel vertex of degree $d$, allow at most $D-d$
children at the decoration root. At a path-internal vertex, allow
at most $D-2$ children at the decoration root. These conditions
are exactly the original graph's maximum-degree condition.

The kernel group preserves $d$, so its vertex slots split into
invariant types. Rooted-tree count/rank/unrank with separate
root and nonroot child caps follows from the multiset-tail
construction with one extra child-count coordinate, ranging only
from zero to $n$. It has polynomial bit cost uniformly in the
caps; the cap itself is not an additional dimension. Reversal
preserves the common path-letter alphabet. The signed theorem
therefore applies with the same $O(k)$ slots and a polynomial
alphabet-oracle cost. No enumeration over a vector of per-type
weight budgets is introduced.
\end{proof}

\begin{corollary}[Bipartite positive-excess graphs]
Counting, ranking and unranking remain possible in FPT polynomial
bit time for bipartite graphs in the stated positive-component-excess
class, optionally with the maximum-degree restriction.
One index order is kernel first, then an edge-parity-pattern
orbit, then its canonical decoration vector.
\end{corollary}
\begin{proof}
If edge $e$ receives a word of $\ell_e$ letters, its expanded
path has $\ell_e+1$ edges. Put
$\lambda_e=(\ell_e+1)\bmod2$. The expansion is bipartite exactly
when the kernel vertices admit bits $c_v$ satisfying
\[
                       c_u+c_v=\lambda_e\pmod2
\]
for every edge $e=uv$, including loops. All attached trees are
bipartite and extend the chosen root colour uniquely. We test
existence of these bits, not the number of their assignments.
Thus we do not multiply by the two choices per connected component.

Enumerate the at most $2^{3k}$ edge-parity patterns, retain those
satisfying these equations, and choose one representative of each
kernel-group orbit. For a fixed representative, use its stabilizer
as the signed slot group. Edge slots now have invariant types
specifying loop/nonloop status and prescribed word-length parity.
The word-reversal oracle merely sums the allowed lengths of that
parity; its polynomial bound is unchanged. The minimum loop
length and the parallel-empty restrictions still apply.

The standard homomorphism/split argument proves this is a
disjoint orbit decomposition: transport an input parity pattern
to its chosen representative, then rank the transported
decoration under that pattern's stabilizer. Different transports
differ by a stabilizer element and give the same rank.
The additional pattern and stabilizer work has parameter-only
cost $2^{O(k\log(k+1))}$.
\end{proof}

\subsection{A free-tree alphabet with an explicit index}
\label{sec:free-tree-index}

The tree components in the undirected background are \emph{free trees}:
their vertices are unlabelled and no root is distinguished.  The following
construction provides the count, rank and unrank operations needed by the
outer component multiset.  Its structural ingredient is classical.
Wilf~\cite[p.~204, properties (C1)--(C3)]{Wilf1981Free} already uses
centroids to separate free trees into one-centroid and two-centroid
classes.  Polynomial tree indexing also has direct older antecedents;
see the discussion and references in~\cite[Chapter~5]{Wilf1989Update}.
No novelty is claimed for free-tree indexing.  We give the details because
the degree cap, the order, and the prefix-completion oracle must agree
with the surrounding construction.

Fix a size limit $N\ge1$ and a maximum degree $\Delta\ge0$.
One may replace $\Delta$ by $\min(\Delta,N-1)$ for this alphabet;
reading its original binary encoding is an additional input cost.
When there is no degree restriction take $\Delta=N-1$.
For $\Delta=0$, the alphabet consists only of the singleton tree, so
suppose initially that $\Delta\ge1$.  Set $d=\Delta-1$ and let
\[
 \mathcal U_d=\mathcal Z\operatorname{MSET}_{\le d}(\mathcal U_d),
 \qquad a_w=|\mathcal U_{d,w}|.
\]
Thus every vertex of a rooted tree in $\mathcal U_d$ has at most $d$
children.  After its root is attached to an outside parent, every
undirected degree is at most $\Delta$.  The root of a whole free tree,
when chosen at its unique centroid, will instead have capacity
$\Delta$.  These two capacities must not be confused.
Order $\mathcal U_d$ first by size and then by the recursive
child-multiset order of Section~\ref{sec:indexing-composition}.
The child-count resource of Section~\ref{sec:forward-core-refinements}
supplies its capped count, rank and unrank operations.
More generally, for any nonnegative input root capacity $b$, the class
$\mathcal Z\operatorname{MSET}_{\le b}(\mathcal U_d)$ has the same
oracles: change only the outer multiset capacity from $d$ to $b$.
The nonroot capacity remains $d$.  In particular, an attached tree
whose root already has two cycle neighbours uses
$(b,d)=(\Delta-2,\Delta-1)$ when $\Delta\ge2$.

\paragraph{The canonical split.}
A centroid is a vertex for which every component left after its deletion
has at most half of the original vertices.  This is a size-balance
condition; a centroid is different from a \emph{centre}, which minimizes
the maximum distance to the other vertices.
Every tree has either a unique centroid, or two adjacent centroids.
In the first case each branch at that vertex has size at most
$h_n=\lfloor(n-1)/2\rfloor$.  In the second case the centroid edge
separates two halves of size $n/2$.

Here is a short justification sufficient for our use.  If deleting a
vertex leaves a component of more than $n/2$ vertices, move into that
component.  The largest component size strictly decreases, so this
process stops at a centroid.  At a centroid $c$, every component has
size at most $n/2$.  A vertex in a component of size less than $n/2$
cannot be another centroid, because its deletion leaves a component
containing $c$ of more than $n/2$ vertices.  A component of size exactly
$n/2$, if present, is unique.  Its neighbour of $c$ is also a centroid;
every vertex farther inside it again leaves a component larger than
$n/2$.  This proves the alternatives and the stated strict bound for
the unique-centroid case.

Consequently the unique-centroid trees on $n$ vertices are in bijection
with multisets of at most $\Delta$ letters from $\mathcal U_d$, each
of size at most $h_n$, having total size $n-1$.  Add a new vertex
adjacent to the roots of those letters.  The size restriction makes
that new vertex the unique centroid, so an isomorphism cannot move it.
The two-centroid trees, for even $n$, are in bijection with unordered
pairs of size-$n/2$ letters of $\mathcal U_d$, with repetition allowed.
Join their roots by an edge.  Its two sides have equal size and its
endpoints are precisely the centroids.  Isomorphisms may interchange
the halves but make no further identifications between distinct
unordered pairs.

Write $u_{n,\Delta}$ and $v_{n,\Delta}$ for the numbers in these two
classes.  The bijections give
\begin{align}
 u_{n,\Delta}
  &=\sum_{j=0}^{\Delta}[z^{n-1}y^j]
       \prod_{w=1}^{h_n}(1-yz^w)^{-a_w},
       \label{eq:free-unique-centroid-count}\\
 v_{n,\Delta}
  &=\begin{cases}
       \displaystyle\binom{a_{n/2}+1}{2},& n\text{ even},\\
       0,&n\text{ odd}.
     \end{cases}
       \label{eq:free-two-centroid-count}
\end{align}
The free-tree count is $f_{n,\Delta}=u_{n,\Delta}+v_{n,\Delta}$.
The empty product in~\eqref{eq:free-unique-centroid-count} gives
$u_{1,\Delta}=1$.  A zero-size tree is not a component, so
$f_{0,\Delta}=0$; empty graphs enter only through the outer multiset.

\paragraph{Order and prefix counts.}
Within size $n$, put the unique-centroid class first and the
two-centroid class second.  In the first class use lexicographic order
of the nondecreasing word of branch ordinals.  In the second use
lexicographic order of the pair $(i,j)$, where
$0\le i\le j<a_{n/2}$ are the two within-size rooted-tree ranks.
This defines a specific order on ordinary free-tree isomorphism
classes; no root is added to the object being indexed.

For a fixed original size $n$, let $h=h_n$ and
$q_h=\sum_{w=1}^{h}a_w$.  For an ordinal threshold
$0\le L\le q_h$, let $b_w(L)$ be the number of size-$w$ letters
with ordinal at least $L$.  The size-first order makes this a
subtraction of interval endpoints.  For a residual size $R$ and a
remaining child capacity $b$, define
\begin{equation}
 C_h(R,b,L)=\sum_{j=0}^{b}[z^Ry^j]
       \prod_{w=1}^{h}(1-yz^w)^{-b_w(L)}.
 \label{eq:free-centroid-tail}
\end{equation}
Set this value to zero if $R<0$ or $b<0$; for $b\ge0$ the empty
multiset gives $C_h(0,b,L)=1$.  For $R>0$ the sentinel threshold
$q_h$ has count zero.  Initially use $(R,b,L)=(n-1,\Delta,0)$.

If the next branch has ordinal $x\ge L$, the number of earlier
continuations is
\[
 C_h(R,b,L)-C_h(R,b,x).
\]
Remove that branch and continue with
$(R-\operatorname{wt}(x),b-1,x)$.  This ranks an actual tree after
its centroid and its rooted branches have been computed.  The
identity
\begin{equation}
 C_h(R,b,x)-C_h(R,b,x+1)
   =C_h(R-\operatorname{wt}(x),b-1,x)
 \label{eq:free-centroid-remove}
\end{equation}
follows by removing one copy of the minimum letter from the
multisets counted on the left.  It also proves unranking: for a
valid residual rank $r$, find the largest $x$ satisfying
\[
 C_h(R,b,L)-C_h(R,b,x)\le r
\]
by binary search.  The failing sentinel ensures that the selected
block has positive width.  Subtract its preceding count and use
\eqref{eq:free-centroid-remove} for the continuation.  Only numerical
letter tokens are needed during this search.  Decode the selected
rooted trees afterwards.

For a two-centroid tree put $m=a_{n/2}$.  There are $m-i$ pairs
whose first entry is $i$, and their starting offset is
\[
 D(i)=im-\frac{i(i-1)}2.
\]
The free-tree rank of $(i,j)$ is
\[
 u_{n,\Delta}+D(i)+(j-i).
\]
Conversely subtract $u_{n,\Delta}$, binary-search the largest
$i$ with $D(i)\le r$, and set $j=i+r-D(i)$.  Decode those two
rooted trees and join their roots.  Equal halves are included once;
dividing the number of ordered pairs by two would give the wrong
answer.

\paragraph{A small example.}
Take $n=6$ and $\Delta=3$.  The branch alphabet has at most two
children at each vertex, and $a_1=a_2=1$, $a_3=2$.
For a unique centroid the branches have size at most two and their
total size is five.  With at most three branches the only multiset
of sizes is $(1,2,2)$, so $u_{6,3}=1$.
The two-centroid class consists of the three pairs
$(0,0),(0,1),(1,1)$ of size-three rooted trees.
The four free trees therefore have ranks $0,1,2,3$, with rank zero
belonging to the unique-centroid tree.  Under $\Delta=2$ only the
six-vertex path remains.  This example displays both the cap at the
centroid and the unordered-pair correction.

\begin{lemma}[Free-tree oracle]
\label{lem:free-tree-index}
Unlabelled undirected trees of prescribed size, with an optional input
maximum degree $\Delta$, admit exact count, rank and unrank in
polynomial bit time and polynomial bit space, with exponent independent
of $\Delta$.  Their order is the centroid-first order specified above.
The algorithms accept an actual unrooted tree and do not enumerate an
alphabet of rooted trees.  Every such tree is bipartite.
\end{lemma}
\begin{proof}
The decomposition and the prefix identities prove correctness.
For completeness, the capped rooted counts are computed in increasing
size using
\[
 a_s=\sum_{j=0}^{d}[z^{s-1}y^j]
       \prod_{w=1}^{s-1}(1-yz^w)^{-a_w}.
\]
Only smaller sizes occur.  The two-resource version of the multiset
tail algorithm gives its recursive index, with root capacity $d$.
For both this recurrence and~\eqref{eq:free-centroid-tail}, truncate
the resources at $N$ and use
\[
 (1-yz^w)^{-b_w}
   =\sum_{t\ge0}\binom{b_w+t-1}{t}y^tz^{wt},
\]
where for $b_w=0$ only $t=0$ contributes.  There are $O(N^2)$
resource cells, $O(N)$ factors and $O(N)$ relevant terms per factor.
Thus even direct multiplication takes only $O(N^4)$ arithmetic
operations per tail query.  Counts satisfy $a_w\le4^w$, so
ordinals have $O(N)$ bits.  A generous common bound of $O(N^2)$
bits suffices for all truncated coefficient counts and intermediate
binomial computations, because a word has at most $N$ letters from
an alphabet of at most $\sum_{w\le N}4^w$ letters.  Exact binomial
evaluation with lower argument at most $N$ is polynomial-bit-time.

There are at most $N$ selected branches per multiset and $O(N)$
binary-search queries per selected branch.  Recursive decoding
occurs only on the selected, disjoint rooted subtrees; there are
at most $N$ actual vertices at which recursive work is done.
Centroid extraction, rooted-tree normalization and sorting their
numerical tokens also take polynomial time.  The two-centroid
pair calculation has polynomial bit cost.  All these bounds use
only the two resource axes, size and number of children, so their
polynomial exponents do not depend on $\Delta$.

Finally, if $\Delta=0$ there is only the singleton tree.  If
$\Delta=1$, the general construction with $d=0$ gives only the
singleton and the single edge.  Thus neither extreme needs a
negative child capacity, and all boundary cases are covered.
\end{proof}

\subsection{Weighted bracelets without enumerating the alphabet}
\label{sec:weighted-bracelet-oracle}

A bracelet is a word considered up to cyclic rotation and reversal.
Polynomial-time bracelet ranking and unranking are already known for an
explicit alphabet: Adamson, Gusev, Potapov, and Deligkas give a ranking
bound $O(q^2\ell^4)$ for alphabet size $q$ and word length $\ell$
\cite[p.~4:15, Lemma~29, Theorem~30 and the final proof of
Theorem~5]{AGPD2021}. Weighted necklace indexing is also studied in
Adamson's thesis~\cite[Chapter~7]{Adamson2021}. Thus weights and
arbitrary-threshold ranking are not, by themselves, new features.
That bound alone does not give polynomial time when letters are rooted
trees and $q$ is exponential in the total number of vertices. The purpose
of this appendix is to verify the precise oracle closure required here,
combining the dihedral quotient, positive weights, and polynomial
dependence on the bit lengths of implicit grade cardinalities. We claim
neither priority for bracelet indexing nor optimality of the complexity bound.
The published $q^2$ factor is not a novelty barrier: the detailed
comparison below gives a shared-transfer evaluation of the retained-letter
recurrence within the sparse numerical budget, conditional on its explicit
algebraic interface. A source-state counterexample separates that evaluation
claim from combinatorial correctness. The exact residual repair below
removes the counterexamples but requires exponentially many states
in the literal canonical-tail tree. A matching aggregate reformulation
must therefore change that interface. We do not claim a fully corrected
reimplementation of that algorithm or transfer its optimized bound.
The present proof independently verifies the required interface using
classical ingredients. The possible research contribution is assessed
at the level of the full uniform graph application.

\paragraph{Why a necklace oracle alone is insufficient.}
For letters $a<b<c$, the necklaces represented by $abc$ and $acb$ belong
to the same bracelet. The second necklace is at least the threshold $acb$,
but their bracelet representative $abc$ is smaller. Thus a bracelet
threshold must be enforced simultaneously in both orientations.
Nor can one count necklace representatives and divide by two: necklaces
fixed by reversal have orbit size one. The construction below handles
these two issues separately, by a matrix product and then Burnside's lemma.

\begin{theorem}[Implicit weighted bracelet closure]
\label{thm:weighted-bracelet-closure}
Let $\mathcal A=\bigsqcup_{j\ge1}\mathcal A_j$ satisfy the positive-weight
count/rank/unrank assumptions of Theorem~\ref{thm:weighted-cycle-closure}.
Nonempty bracelets over $\mathcal A$ of total weight $n\ge1$ have count, rank, and unrank
algorithms with polynomial bit time and space in $n$. The order first
compares letter counts and then compares lexicographically the least word
among all rotations of the word and its reversal, using the size-first
letter order. The algorithms never enumerate the alphabet.

More generally, for fixed $1\le\ell\le n$ and an arbitrary threshold
$w\in\Sigma_n^\ell$, they count representatives strictly below $w$.
The threshold need not be canonical or have weight $n$. Any specified
subset of the possible lengths can be retained with the same conclusion.
The bounds are polynomial in $n$, the ordinal bit length $B(n)$, and
the charged base-oracle costs. If these interface quantities and the
input/output encoding lengths have bounds $f(p)(n+1)^c$ with exponents
independent of a parameter $p$, the bracelet algorithms also have such
bounds. Polynomiality for each fixed $p$ alone is insufficient.
\end{theorem}

\paragraph{Reading this construction.}
Steps 1--5 prove the oracle statement: they enforce the threshold in both
directions, aggregate letters, count rotation and reflection fixed points,
and recover ranks. Section~\ref{sec:bracelet-sparse-refinement} then gives
the sharper numerical implementation used by the graph cost ledger.
The subsequent comparisons with older algorithms are separate from this
proof. In particular, the finite-word language analysis in
Section~\ref{sec:bracelet-source-formula-audit} is not a prerequisite for
using the oracle or its resource bounds.

Throughout this appendix a bracelet is nonempty, so its weight-zero class
is empty. An empty word could be adjoined separately; the formulas are
not evaluated at $\ell=0$. The background multiset's single empty object
is distinct from an empty component letter.

\paragraph{Step 1: test both directions with the same letters.}
Fix $w=w_1\cdots w_\ell$. Use the $\ell$-state threshold automaton of
Appendix~\ref{sec:weighted-cycle-oracle}. Let $D_a$ be its zero--one
transition matrix for the individual letter $a$: a nonrejecting transition
from $i$ to $j$ contributes $(D_a)_{ij}=1$. For any nonempty word
$u=u_1\cdots u_d$, put $D_u=D_{u_1}\cdots D_{u_d}$.
The unique-closed-path lemma proved there states that
\[
 \tr D_u=
 \begin{cases}
 1,&\text{every length-$\ell$ window of $u^\infty$ is at least $w$},\\
 0,&\text{otherwise}.
 \end{cases}
 \tag{WB1}
\]
This includes $d<\ell$; the threshold and automaton retain their full
length $\ell$.

Coefficientwise multiplication of recognizable word series is a
classical closure operation; see Reutenauer's survey
\cite[Section~6]{Reutenauer1994}. The following tensor and transpose
identities implement that principle with a reversed-word indicator.
Their algebraic ingredients are not claimed as new.
Define $\ell^2\times\ell^2$ matrices
\[
 Q_a=D_a\otimes D_a^{\mathsf T},\qquad
 Q_u=Q_{u_1}\cdots Q_{u_d},
 \tag{WB2}
\]
where $\otimes$ is the Kronecker product. The identities
$(X\otimes Y)(X'\otimes Y')=XX'\otimes YY'$ and
$\tr(X\otimes Y)=\tr X\,\tr Y$ give
\[
 Q_u=D_u\otimes D_{\operatorname{rev}u}^{\mathsf T},\qquad
 \tr Q_u=\tr D_u\,\tr D_{\operatorname{rev}u}\in\{0,1\}.
 \tag{WB3}
\]
Thus the trace is exactly the indicator that every forward and reverse
cyclic window of the periodic word is at least $w$. This is a numerical
indicator, not merely recognition by an automaton with possibly several
closed accepting paths. In particular, it introduces no stabilizer or
path multiplicity.

Set
\[
 A(z)=\sum_{a\in\Sigma_n}z^{\wt(a)}Q_a.
 \tag{WB4}
\]
The same actual letter occurs in both factors of $Q_a$. In general,
replacing (WB4) by a tensor product of two separately aggregated
transition matrices is incorrect: it would allow different letters in
the two orientations.

\paragraph{Step 2: aggregate an exponentially large alphabet.}
Write $a_j=|\mathcal A_j|$, $q=\sum_{j\le n}a_j$, and identify the
size-first alphabet with ordinals $0,\ldots,q-1$. Cut this ordinal interval
at all weight-class boundaries and at each threshold ordinal $w_i$ and
its successor $w_i+1$. There are at most $n+2\ell$ nonempty intervals.
On each interval $J$, weight is constant, say $j(J)$, and every comparison
with a threshold letter has constant outcome. Hence $D_a$ and $Q_a$ are
constant there; denote the latter matrix by $Q_J$ and set $c_J=|J|$.
Then the finite, directly computable expression
\[
 A(z)=\sum_J c_J z^{j(J)}Q_J
 \tag{WB5}
\]
has polynomially many summands. All cuts, interval cardinalities, and
representative ordinals are computed from class counts and the threshold
ordinals. No object in a large class is unranked to construct a matrix.

\paragraph{Step 3: rotation fixed points.}
Let $S$ be the set of labelled length-$\ell$, weight-$n$ words whose least
dihedral representative is at least $w$. This set is invariant under
the whole dihedral group. For a rotation with repetition number $r$,
a fixed word has the unique form $u^r$, where
$|u|=\ell/r$ and $\wt(u)=n/r$. Equation (WB3) therefore shows that the
sum of rotation fixed-point counts is
\[
 R=\sum_{r\mid\gcd(n,\ell)}\varphi(r)
       [z^{n/r}]\tr\bigl(A(z)^{\ell/r}\bigr).
 \tag{WB6}
\]
For each summand the matrices still use the original threshold $w$.
In particular, periodic words are included with their correct Burnside
multiplicity, without assuming that their minimal period is $\ell$.

\paragraph{Step 4: reflection fixed points.}
All polynomial matrices are now calculated modulo $z^{n+1}$. Define the
linear operator on such matrices
\[
 \mathcal T(X)=\sum_{a\in\Sigma_n}z^{2\wt(a)}Q_aXQ_a
             =\sum_J c_Jz^{2j(J)}Q_JXQ_J.
 \tag{WB7}
\]
It adds one equal letter at each end of a word. The multiplicity is
$c_J$, not $c_J^2$: the equal outer letters are chosen once.
Inductively, $\mathcal T^h(X)$ is the sum over all length-$h$ words $v$
of $z^{2\wt(v)}Q_vXQ_{\operatorname{rev}v}$.

If $\ell=2h+1$, a reflection has one fixed position. Choosing a suitable
starting position, its fixed words are exactly
$v\,a\,\operatorname{rev}v$, where $|v|=h$. Consequently each of the
$\ell$ reflections has fixed-point count
\[
 F_{\rm odd}=[z^n]\tr\bigl(\mathcal T^h(A(z))\bigr).
 \tag{WB8}
\]
If $\ell=2h$, half the reflections have no fixed position and half have
two. Their fixed words can respectively be written as
$v\operatorname{rev}v$, with $|v|=h$, and
$a\,v\,b\,\operatorname{rev}v$, with $|v|=h-1$. Thus their two
fixed-point counts are
\[
 \begin{split}
 F_0&=[z^n]\tr\bigl(\mathcal T^h(I)\bigr),\\
 F_2&=[z^n]\tr\bigl(A(z)\mathcal T^{h-1}(A(z))\bigr),
 \end{split}
 \tag{WB9}
\]
where $I$ is the $\ell^2\times\ell^2$ identity matrix.
The change of starting position causes no problem: membership in $S$
is rotation invariant. Conjugate reflections therefore have equal
fixed-point counts. Formulas (WB8)--(WB9) count labelled fixed words,
with the threshold indicator (WB3) applied to each word; they do not
count reflection orbits prematurely.

Burnside's lemma now gives the required threshold count:
\[
 B_{n,\ell}^{\ge w}=\frac{1}{2\ell}
 \begin{cases}
 R+\ell F_{\rm odd},&\ell\text{ odd},\\
 R+\dfrac{\ell}{2}(F_0+F_2),&\ell\text{ even}.
 \end{cases}
 \tag{WB10}
\]
All divisions are exact. The formulas also work at lengths one and two,
where the dihedral action need not be faithful: Burnside's lemma applies
to group actions with a kernel. The graph application below only uses
lengths at least three.

\paragraph{Step 5: actual indexing, not just counting.}
When $q>0$, $B_{n,\ell}=B_{n,\ell}^{\ge 0^\ell}$ is the total number
of length-$\ell$, weight-$n$ bracelets. The strictly-below function is
\[
 R_{n,\ell}(w)=B_{n,\ell}-B_{n,\ell}^{\ge w}.
 \tag{WB11}
\]
To rank an input, encode its letters by weight and within-grade rank,
take the least of its rotations and reversed rotations, and apply
(WB11). Trying all $2\ell$ words is already polynomial.

\paragraph{A weighted example with all three threshold types.}
Let $a<b<c$ have weights $1,1,2$, and fix $\ell=3$, $n=4$.
The three bracelet representatives are $aac,abc,bbc$. For threshold
$abc$, the rotation sum in (WB6) is $R=9$: six labelled words have
representative $abc$ and three have representative $bbc$; no word of
weight four is fixed by a nonidentity rotation of three positions.
Each reflection fixes exactly one of these nine words, so
\[
 B_{4,3}^{\ge abc}=\frac{9+3\cdot1}{6}=2,
 \qquad R_{4,3}(abc)=3-2=1.
\]
For the noncanonical threshold $acb$, only the bracelet $bbc$ remains:
$R=3$, $F_{\rm odd}=1$, and the strictly-below count is $2$.
The wrong-weight threshold $abb$ instead has the same strictly-below
count $1$ as $abc$. Thus the threshold operation cannot be replaced
by a rank routine defined only on valid canonical objects.

\paragraph{Unranking.}
For unranking a zero-based rank $r<B_{n,\ell}$, suppose the first
$i-1$ letters form the known prefix $p$. For each ordinal $a$, the word
$p\,a\,0^{\ell-i}$ is the least possible completion with that next
letter. The desired next letter is the largest $a$ satisfying
\[
 R_{n,\ell}(p\,a\,0^{\ell-i})\le r.
 \tag{WB12}
\]
Indeed, every such threshold up to the desired letter is at most the
target, whereas a larger next letter gives a threshold strictly above
the target and hence a strictly-below count at least $r+1$. Binary search
finds this largest ordinal, even across intervals containing no valid
completion. This argument explains why arbitrary, possibly noncanonical
and wrong-weight thresholds were included in the theorem. At the end,
unrank the selected letters with the base-class oracles. For the full
order, first select the length block using its total count. An empty
alphabet has no positive-weight objects and is handled separately.

\paragraph{Polynomial bit complexity.}
The transfer matrices above establish correctness, but a dense
implementation would pay for many zero entries. We now give one
implementation and its full interface costs. Its main device is to cut
walks at resets in the forward threshold automaton, while retaining the
reverse test. Transfer matrices and formal power-series identities are
classical tools~\cite{FS2009}; the purpose here is to verify the complete
weighted, implicit-alphabet interface, not to claim a new renewal principle
or an optimal complexity exponent.

\subsubsection{Bit costs for the implicit bracelet interface}
\label{sec:bracelet-sparse-refinement}
\label{sec:bracelet-matrix-renewal}
Let $n\ge1$, $1\le\ell\le n$, $q=|\Sigma_n|$, and
$B=\lceil\log_2(2+q)\rceil$. We use the prescribed size-first letter
order, so every weight grade is an ordinal interval. All series in $z$
are truncated after degree $n$. The case $q=0$ has count zero and is
handled separately.

Write $C_\Sigma(n)$ for the total bit cost of obtaining
$a_1,\ldots,a_n$ once. Let $R_{\rm in}$ be the cost of recovering the
weights and ranks of the input letters, and let $U_{\rm out}$ be the cost
of decoding the final output letters. A threshold supplied as actual
objects incurs its corresponding letter-encoding cost as well.

\begin{proposition}[Refined interface costs for this bracelet construction]
\label{prop:bracelet-refined-costs}
Using schoolbook integer arithmetic, the following bit bounds hold:
\[
\begin{array}{c|l}
\text{operation}&\text{bit time}\\\hline
\text{fixed-length ordinal threshold}&C_\Sigma(n)+O(n^6B^2)\\
\text{count over all lengths}&C_\Sigma(n)+O(n^4B^2)\\
\text{rank}&C_\Sigma(n)+R_{\rm in}+O(n^6B^2)\\
\text{unrank}&C_\Sigma(n)+U_{\rm out}+O(n^7B^3).
\end{array}
\tag{MR1}
\]
The same count bound supplies all nonempty-bracelet grade counts through
weight $n$ simultaneously. Working space is $O(n^4B)$ bits in addition
to base-oracle workspace and external encodings. The grade-count table
is reused across internal threshold queries.

If $a_j\le C^j$ for a fixed constant $C$, the numerical count, rank and
unrank costs specialize to $O(n^5)$, $O(n^7)$ and $O(n^8)$, respectively,
with $O(n^4)$ working bits. The same separately charged base-oracle and
input/output costs still apply.
\end{proposition}
\begin{proof}
For state $s$ of the threshold automaton, let $H_s$ be its rejection
barrier and $e_s$ its destination on the letter $H_s$. A letter below
$H_s$ is rejected, the letter $H_s$ goes to $e_s$, and every larger
letter resets the state to zero. A matrix $D_a$ therefore has at most
one nonzero entry per row. For every fixed word, the tensor product in
(WB2) has entries zero or one. Word counts of lengths at most $\ell$
give the coefficient-bit bound
\[
 \beta=O(\ell B+\log(\ell+1))=O(\ell B).
\]
We check below that the renewal intermediates retain this bound.
Multiplication of a $\beta$-bit count by a $B$-bit grade cardinality costs
$O(\beta B)$; an addition costs $O(\beta)$.

\paragraph{Separate equality steps from forward resets.}
Retain the arbitrary threshold $w$, its state barriers $H_s$ and equality
destinations $e_s$. In particular, we do not assume $H_s=w_s$ or replace
$w$ by a canonical word. The equality map $s\mapsto e_s$ is a functional
graph and may have cycles not containing state zero.

Let $A$ be the $\ell^2\times\ell^2$ tensor transfer matrix in (WB4).
Write
\[
 A=A_0+RJ.
 \tag{MR2}
\]
Here $A_0$ permits only the equality letter $H_s$ in the first coordinate:
its block from first state $s$ to first state $e_s$ is
$z^{\mathrm{wt}(H_s)}D_{H_s}^{\mathsf T}$.
The matrix $R$ has $\ell^2$ rows and $\ell$ columns; its block of rows
with first state $s$ is
$\sum_{a>H_s}z^{\mathrm{wt}(a)}D_a^{\mathsf T}$.
Finally the $\ell\times\ell^2$ matrix $J$ embeds a row vector in the
coordinates whose first state is zero:
$J_{u,(s,v)}=[s=0][u=v]$. Thus $RJ$ consists exactly of the forward
reset transitions, while both matrices still enforce the reverse test.

Introduce the formal length variable $t$ and define
\begin{align*}
 B_j(z)&=JA_0^{j-1}R,\qquad B(t,z)=\sum_{j\ge1}t^jB_j(z),\\
 K(t,z)&=(I-B(t,z))^{-1}=\sum_{d\ge0}t^dK_d(z).
 \tag{MR3}
\end{align*}
The block $B_j$ represents $j-1$ forward equality steps followed by one
forward reset, beginning and ending with first coordinate zero. The
remaining coordinate retains the reverse-window condition. Thus $K_d$
counts concatenations of these blocks of total length $d$, while $L_d$
below counts cycles with no forward reset. This is a smaller interface
than storing the whole tensor matrix.
The matrix determinant lemma, applied over the formal power-series ring,
gives
\[
 \det(I-tA)=\det(I-tA_0)\det(I-B(t,z)).
\]
Take the formal logarithmic derivative and use
$-t\,\partial_t\log\det(I-tA)=\sum_{d\ge1}t^d\operatorname{tr}(A^d)$.
This trace--determinant step is classical
\cite[Proposition~V.6(ii)]{FS2009}.
The resulting integer recurrences are
\[
 K_0=I,\qquad K_d=\sum_{j=1}^dB_jK_{d-j},
\]
\[
 T_d=L_d+\sum_{j=1}^d j\operatorname{tr}(B_jK_{d-j}),
 \tag{MR4}
\]
where $T_d=\operatorname{tr}(A^d)$ and $L_d=\operatorname{tr}(A_0^d)$.
No logarithm, determinant or division is computed by the algorithm;
(MR4) uses only nonnegative integer coefficients, additions and products.
The identity holds for every $d$, including $d$ not dividing $\ell$.

\paragraph{All equality cycles contribute to $L_d$.}
For a directed cycle $C$ of $s\mapsto e_s$, let $h_C$ be its length,
$v_C$ its word of equality labels in cycle order, and
$W_C=\mathrm{wt}(v_C)$. Traversing $C$ $r$ times gives a reverse factor
$(D_{\operatorname{rev}v_C})^r$. By the unique-closed-path lemma,
\[
 \operatorname{tr}(D_{\operatorname{rev}v_C}^{\,r})
 =\operatorname{tr}(D_{\operatorname{rev}v_C})
 =:\epsilon_C\in\{0,1\}\qquad(r\ge1):
\]
both sides test the same infinite periodic word. Different starting
states on $C$ cyclically permute the matrix product and leave its trace
unchanged. Consequently
\[
 L_d(z)=\sum_{C:\,h_C\mid d}
       h_C\epsilon_C z^{(d/h_C)W_C}.
 \tag{MR5}
\]
Decompose the equality functional graph and evaluate each $\epsilon_C$
by applying its reversed label word to every original DFA state.
The cycles have total length at most $\ell$, so this takes
$O(\ell^2)$ state transitions and is below the main bound.

For a small example, take the threshold $w=10$ over two unit-weight
letters $0<1$. Both barriers equal $1$ and both equality destinations are
state $1$. There are no forward reset transitions, yet the all-$1$ periodic
word passes the threshold. The equality cycle consisting of state $1$
contributes $L_d=z^d$. Omitting cycles away from state zero would lose
this entire contribution.

For a complementary example with resets, take $w=01$ over the same
unit-weight alphabet. Then $H=(0,1)$, $e=(1,0)$, and, through block
length two,
\[
 B_1=z\begin{pmatrix}1&1\\0&0\end{pmatrix},\qquad B_2=0,
 \qquad L_1=0,\quad L_2=2z^2.
\]
Therefore $K_1=B_1$, $T_1=z$, and
$T_2=L_2+\operatorname{tr}(B_1K_1)=3z^2$.
The three admissible labelled words are exactly $01,10,11$.
For the rotational Burnside sum at length two, the second term repeats
a one-letter word twice, giving
$([z^2]T_2+[z^2]T_1(z^2))/2=(3+1)/2=2$ rotation classes.
This small calculation separates equality-only paths, reset blocks and
the later symmetry quotient; none of these multiplicities is optional.

\paragraph{A block has one reset row and at most $\ell$ exceptions.}
Follow the equality map from $s_0=0$:
$s_{r+1}=e_{s_r}$ and $b_r=H_{s_r}$. For block length $j$, set
$u=b_0\cdots b_{j-2}$, $h=b_{j-1}$ and let $g$ be the partial
deterministic map represented by $D_{\operatorname{rev}u}$. For $j=1$,
the word $u$ is empty and $g$ is the identity map. Then
\[
 B_j=z^{\mathrm{wt}(u)}
        \left(\sum_{a>h}z^{\mathrm{wt}(a)}D_a
                                      D_{\operatorname{rev}u}\right)^{\mathsf T}.
 \tag{MR6}
\]
For an original state $s$, letters $a>\max(h,H_s)$ send it to $g(0)$,
when this state is defined. There is one additional transition at the
single letter $a=H_s$ if $H_s>h$ and $g(e_s)$ is defined. After transposing,
application to a polynomial column vector $x$ therefore consists of
\[
 (B_jx)_{g(0)}\mathrel{+}=
  z^{\mathrm{wt}(u)}\sum_s
     \left(\sum_{a>\max(h,H_s)}z^{\mathrm{wt}(a)}\right)x_s
 \tag{MR7}
\]
and at most $\ell$ unit-coefficient shifts from coordinate $s$ to
coordinate $g(e_s)$. Undefined destinations contribute nothing. The
common-row and exceptional contributions are added if they overlap.

Sort states by $H_s$. The clipped tails
$F_s=\sum_{a>\max(h,H_s)}z^{\mathrm{wt}(a)}$ are nested, and their
successive differences count disjoint ordinal intervals, with the final
tail forming the last interval. Refining these intervals by the at most
$n$ weight grades creates $O(n+\ell)$ nonempty pieces. Thus the total
support of all difference polynomials and the final tail is $O(n+\ell)$. With $P_i=\sum_{r\le i}x_{s_r}$,
\[
 \sum_iF_{s_i}x_{s_i}
   =F_{s_\ell}P_\ell+
      \sum_{i<\ell}(F_{s_i}-F_{s_{i+1}})P_i.
 \tag{MR8}
\]
Obtain the $P_i$ in descending order by subtraction, storing
only the current prefix. One block application takes
\[
 O\bigl(n(n+\ell)\beta B+\ell n\beta\bigr)
 \tag{MR9}
\]
bit operations. The first term multiplies a path count by a grade-interval
cardinality; the second covers the unit exceptions and array operations.
The partial maps $g$, equality prefixes and all sparse block data are
precomputed within the final bounds without enumerating alphabet letters.

\paragraph{Compute one column at a time.}
For each original state $c$, store only $K_d\mathrm{e}_c$ for $0\le d\le\ell$,
where $\mathrm{e}_c$ is a coordinate vector. Apply (MR4) for this column. Each
intermediate vector $B_jK_{d-j}\mathrm{e}_c$ both contributes to $K_d\mathrm{e}_c$ and,
through its coordinate $c$ multiplied by $j$, to the trace correction
in $T_d$. There are $O(\ell^3)$ block applications in total. Their coefficient-arithmetic cost is
\[
 O\bigl(\ell^3 n(n+\ell)\beta B+\ell^4n\beta\bigr).
 \tag{MR10}
\]
Under the same packed-array convention as the dense comparison,
budget and index control adds
$O(\ell^3 n(n+\ell)\log(n+2))$ bit operations.
This is $O(n^5\log(n+2))$, which fits the final $O(n^6B^2)$
bound even when $\beta=O(\ell B)$ is smaller than $\log(n+2)$.
Coefficient-offset costs depending on $B$ are absorbed by the
already charged coefficient arithmetic. Storing indices does not
exceed the final $O(n^4B)$ space bound.
The factor $j$ in (MR4) adds only
$O(\ell^3n\beta\log(\ell+1))$ bit time, which fits in (MR10) because
$\log(\ell+1)\le n+\ell$ and $B\ge1$.

For a fixed word and boundary start/end states, its forward reset positions
are uniquely determined. Hence a coefficient of $K_d$ counts a subset of
the original words, rather than all possible segmentations of those words.
Although the tensor machine need not be deterministic from its starting
pair alone, fixed endpoints admit at most one reverse path: the reversed
word matrix before transposition is a partial deterministic map.
The preceding word-count bound $\beta=O(\ell B)$ therefore still applies;
prefix sums and trace factors add only polynomial factors in $\ell$.
Formula (MR10) is $O(n^6B^2)$. Keeping the $\ell+1$ vectors for only one
column uses $O(\ell^2(n+1)\beta)=O(n^4B)$ bits. Block preprocessing and
the trace table are smaller. We next handle reflections and the scalar length totals.

\paragraph{Reflections need only the original DFA.}
Every reflection-fixed word $u$ satisfies
$\operatorname{rev}u=\operatorname{rot}_j(u)$ for some $j$.
Thus its forward and reversed cyclic windows form the same set.
For these words only, the indicator in (WB3) equals $\operatorname{tr}D_u$.
In particular $v a\operatorname{rev}v$ and $v\operatorname{rev}v$
are palindromes, while the reversal of $a v b\operatorname{rev}v$
is its one-position rotation.

Consequently (WB8)--(WB9) may use
\[
 M(z)=\sum_a z^{\mathrm{wt}(a)}D_a,
 \qquad
 \mathcal S(X)=\sum_J c_Jz^{2j(J)}D_JXD_J
 \tag{MR11}
\]
in place of $A$ and $\mathcal T$, with $\ell\times\ell$ matrices.
This replacement is not valid for the rotation terms of arbitrary words.
For example, a necklace represented by $acb$ can pass its forward
threshold while its reversed necklace $abc$ fails it.

A matrix $D_J$ has at most one nonzero entry in each row. To form
$D_JXD_J$, select the rows specified by the left factor and add columns
as specified by the right factor. This takes $O(\ell^2n)$ additions.
Scaling by $c_J$ and shifting degrees likewise uses
$O(\ell^2n)$ products with a $B$-bit factor. There are
$O(n+\ell)$ intervals and $O(\ell)$ required palindrome steps.
The total reflection cost is therefore
\[
 O\bigl(\ell^3n(n+\ell)\beta B\bigr)=O(n^6B^2).
\]
The final left multiplication by $M$ in the two-fixed-position formula
is evaluated through the same interval shifts and row selections.
It fits in this bound. The working space remains $O(n^4B)$ bits.
Neither reduction changes periodic words, noncanonical thresholds,
wrong-weight thresholds, or the nonfaithful actions at lengths one and two.

\paragraph{All length-block totals from scalar series.}
Let $F(z)=\sum_{j=1}^n a_jz^j$ and $P_d(z)=F(z)^d$, with $P_0=1$.
Compute $P_0,\ldots,P_n$ consecutively using multiplication by $F$.
This takes $O(n^3)$ products of an $O(nB)$-bit count and a
$B$-bit grade cardinality, hence $O(n^4B^2)$ bit time.
The table has $O(n^2)$ integer cells and $O(n^3B)$ bits.

For a length $\ell$, its unrestricted rotation sum is
\[
 R_\ell=\sum_{r\mid\gcd(n,\ell)}\varphi(r)
                   [z^{n/r}]P_{\ell/r}(z).
\]
For $\ell=2h+1$, the fixed-point series of one reflection is
$F(z)P_h(z^2)$. For $\ell=2h$, the two series are
$P_h(z^2)$ and $P_2(z)P_{h-1}(z^2)$. Extracting their degree-$n$
coefficients over every length requires only $O(n^2)$ further products.
The coefficients of $P_2$ have at most $2B$ bits. Totient factors and
the exact Burnside divisions have smaller cost than the displayed
coarse bound. This computes all length-block totals without making
$n$ zero-threshold calls.
If the caller needs all weight grades through $n$, reuse this same
power table and extract all degrees in all the reflection series.
There are $O(n^3)$ further products, again with a factor of at most
$2B$ bits, so the displayed total count bound remains valid.

Finally, rank needs one fixed-length threshold count after normalization
and the preceding length totals. Unrank needs at most $O(nB)$ threshold
counts as in (WB12), followed by the final base-letter decodings. No
table of all binary-search thresholds is retained: successive queries
reuse the workspace. The grade-count computation and input/output
oracles are charged separately as in (MR1).

\paragraph{Exponential weight grades give shorter path counts.}
Suppose $a_j\le C^j$ for a fixed $C\ge1$. The number of length-$d$
words of total weight $m$ is at most
\[
 \binom{m-1}{d-1}C^m\le(2C)^m\qquad(1\le d\le m).
\]
The tensor matrices and the renewal matrices count subsets of these
words for fixed endpoints, while the reflection matrices count words
of their specified palindromic forms. Prefix sums and traces introduce
only polynomial factors in $\ell$. Hence $\beta=O(n)$ throughout, and
summing the grade bounds gives $B=O(n)$. Substituting these bounds
directly in (MR10) gives $O(n^7)$ threshold time; the reflection calculation
has the same bound. The scalar table uses $O(n^3)$ products of
$O(n)$-bit integers, or $O(n^5)$ bit time. Apply
Lemma~\ref{lem:weight-aware-unrank} to locate the next letter's weight
before its ordinal within that grade. Since the selected weights sum to
$n$, only $O(n)$ threshold calls are needed. This gives $O(n^8)$ numerical
unrank time; output-letter decoding remains separately charged.
The stored column histories
use $O(n^4)$ bits. This proves the proposition.
\end{proof}

\paragraph{Why the interface must be uniform in the parameter.}
If $B(n,p)\le g(p)(n+1)^b$ and the required base-oracle time, space,
and encoding bounds have fixed polynomial exponents independent of $p$,
then (MR1) has polynomial exponents independent of $p$ too. Without
this uniform premise, the conclusion is only polynomiality for the
given base class.

For example, let $\mathcal A_m^{(p)}$ consist of all binary strings of
length $m^p$, each of weight $m$. Each fixed $p$ gives polynomial base
oracles and ordinal bit lengths, but unranking a one-letter bracelet of
weight $n$ outputs $n^p$ bits. No bound $f(p)n^C$ with a common constant
$C$ follows. The explicit interface bounds avoid that implication.
They establish uniform count/rank/unrank closure under its stated
premise; they do not by themselves give a small-delay generation theorem.

The preceding construction and interface bounds complete the proof of
Theorem~\ref{thm:weighted-bracelet-closure}.

\begin{corollary}[Unicyclic component oracle]
\label{cor:unicyclic-component-oracle}
Unlabelled connected simple undirected unicyclic graphs, with or without
a maximum-degree bound and with or without a bipartiteness restriction,
admit polynomial-bit count, rank, and unrank. The polynomial exponent
can be chosen independently of the degree bound, provided the rooted-tree
oracles are supplied with their uniform bounds.
\end{corollary}
\begin{proof}
The rooted-tree bracelet representation is classical and is used
explicitly for unicyclic graph generation by Karim, Sawada, Alamgir,
and Husnine~\cite{KSAH2013}. Delete the edges of the unique cycle.
Each cycle vertex becomes the root
of an attached tree, including that vertex itself. The cyclic list of
these rooted trees is determined up to rotation and reversal, and the
cycle length is at least three. Conversely every such bracelet reconstructs
one connected simple unicyclic graph. Thus this is a bijection of
isomorphism classes, preserving total vertex count.

For maximum degree $\Delta\ge2$, each root has at most $\Delta-2$
children and every other vertex has at most $\Delta-1$ children.
These are the capped rooted-tree alphabets already provided by the
recursive multiset oracles; the root condition differs because two
incident edges are reserved for the cycle. If $\Delta<2$, the class is
empty. Bipartiteness is equivalent to an even cycle length, so it is
enforced by keeping only even length blocks. The theorem provides the
count and rank of each bracelet and reconstructs its actual rooted-tree
letters on unranking. Reading the unique cycle and its attached trees
from an explicit graph is polynomial. Hence the result supplies actual
graph indexing oracles, rather than only a generating function.
\end{proof}

\subsubsection{How the explicit-alphabet predecessors can be compressed}
\label{sec:bracelet-prior-compression}

\paragraph{What the weighted predecessor states.}
Adamson considers an explicit alphabet of $q$ symbols and length-$\ell$
necklaces whose Parikh vector $P$ satisfies $AP=C$, with
$A\in\mathbb N^{m\times q}$. In his terminology, an
``$\ell$-weight Parikh vector'' has $\ell$ positions; its weighted
budget is supplied separately by $AP=C$. The stated operation bounds
for count, rank and unrank are, respectively,
\[
 O(q\ell C_*),\qquad O(q\ell^2 C_*),\qquad
 O(q\log q\,\ell^3 C_*),\qquad C_*=\prod_{i=1}^m C_i.
\]
These are Theorems~21--23 of Section~7.2, pp.~128--132
\cite{Adamson2021}. Their dynamic program ranges over the residual
budget box; including zero coordinates, its size is
$\prod_i(C_i+1)$. A fixed number $m$ of equations therefore does not
alone make this a polynomial bound in the binary input length.
For the positive scalar weight equation $\sum_a\wt(a)P_a=n$, however,
$m=1$ and $\ell\le n$. This is exactly the numerical-size regime needed
here, so weighted necklace indexing on an explicit alphabet is prior art.
The quoted operation counts are not transferred as bit-complexity bounds.

\paragraph{Which bracelet bound is being cited.}
The final CPM paper has an internal discrepancy: its abstract and detailed
proof on p.~4:15 give $O(q^2\ell^4)$, whereas the early statement of
Theorem~5 on p.~4:5 and the conclusion on p.~4:16 give
$O(q\ell^4)$ \cite{AGPD2021}. Thus the discrepancy is not confined
to arXiv:2104.04324v1. We use the conservative bound supported by the
detailed proof; the thesis also states it in Theorem~14, p.~96
\cite{Adamson2021}. No result here depends on choosing the better
alphabet exponent. Section~7.2 of the thesis concerns weighted
\emph{necklaces}; Chapter~6 concerns unweighted bracelets. Neither
statement alone supplies the present implicit weighted bracelet interface.

\paragraph{What can be derived from these predecessors.}
Scalar weight marking adds one budget coordinate. For the bracelet
recurrences, comparisons with fixed threshold letters permit grouping
by equal weight and equal comparison outcomes. Paired positions receive
twice the letter weight and only one factor for its choice. There is,
however, a retained free letter in the enclosing-bracelet recurrence,
so threshold intervals alone do not suffice. The following derivation
addresses that actual obstacle rather than just comparing displayed
complexity bounds.

\paragraph{Aggregating a fixed free letter.}
The alphabet-size issue in the enclosing-bracelet recurrence is slightly
stronger than grouping letters by their comparisons with a fixed threshold.
The initializer in Adamson's thesis, Lemma~27, p.~118, compares a newly
chosen letter $z$ with a letter of $v_{[1,i]}x$. That letter can be the
retained free letter $x$ itself. Consequently the number of possible $z$
need not be constant as $x$ varies inside one threshold interval.

Here is a sufficient elementary remedy. Partition the alphabet into
intervals of constant weight, splitting at each threshold letter and
immediately after it. There are $O(n+\ell)$ intervals. Fix one such
interval $J$, of weight $j$ and cardinality $c$, and write $r\in\{0,
\ldots,c-1\}$ for the ordinal of the retained letter $x$ inside $J$.
Every comparison between $x$ and a threshold letter is now constant.
A fresh letter in $J$ can be smaller than, equal to, or larger than $x$
in respectively
\[
 r,\qquad 1,\qquad c-1-r
\]
ways. Fresh letters in any other interval have a comparison with $x$
that is constant throughout that interval.

Consider a finite acyclic counting recurrence with $S$ control states
and depth at most $L$. Assume that its only persistent nonthreshold
letter is this fixed $x$: it is never replaced by a fresh letter.
For each fresh-letter step, suppose that its destination control state
and admissibility depend only on the old control state, comparisons
with fixed threshold letters, and the comparison with $x$. Repeated
occurrences of the same newly chosen letter are emitted together;
they do not constitute additional independent choices. Assume that
initial and terminal tests use the same comparisons. A constant-state
refinement can retain which comparison branch was taken, when needed.

For every control state $s$ and remaining/accumulated weight $b\le n$,
the corresponding count $F_{s,b}(r)$ is a polynomial in $r$ of degree
at most the number of independent fresh-letter choices on a path to
that state. Indeed the initial counts are constant, and every grouped
transition multiplies them by a constant or an affine polynomial in
$r$. Summation does not increase the degree. Marking $t$ occurrences of
a weight-$j'$ letter shifts the weight index by $tj'$; its multiplicity
is included once. Thus all the polynomials have degree at most $L$,
independently of $c$.
Using $y$ as the formal weight variable, the retained choice of $x$
itself is weighted once, by $y^j$ (or $y^{tj}$ if its fixed placement
occupies $t$ positions); summing over
$r$ then counts its possible identities once each.

There is no need to expand or visit the $c$ possible values of $x$.
For each polynomial $P$ use its Newton expansion
\[
 P(r)=\sum_{h=0}^{L}\Delta^hP(0)\binom rh,
 \qquad
 \sum_{r=0}^{c-1}P(r)
 =\sum_{h=0}^{L}\Delta^hP(0)\binom c{h+1}.
\]
The coefficients follow from evaluations at $r=0,\ldots,L$ and finite
differences. When $r\ge c$, these evaluations are formal polynomial
evaluations, not counts of actual choices; signed intermediate values
are permitted. Alternatively one can propagate coefficient vectors.
Each binomial coefficient is computed by an exact product with
$O(L)$ factors and exact divisions. Its bit length is
$O(L\log(c+L))$. If the underlying finite recurrence has polynomially
many states and steps, and all interval cardinalities have at most
$B$ bits, evaluation, differences, and summation therefore have
polynomial bit complexity in $n,\ell,B$. The degree of that polynomial
does not depend on $c$. In particular, a fixed free letter does not
force enumeration of an exponentially large alphabet.

This argument applies to the alphabet-dependent part of the published
enclosing-bracelet state format $(i,x,j,s)$, whose other labels are
integers or subwords of the fixed threshold. It does not certify every
printed recurrence in that source, and does not reproduce its optimized
$O(q^2\ell^4)$ bound. In particular, periodicity, equality conventions,
and the conversion from reflection-fixed words to necklace classes
must still be justified. The independent automaton/Burnside proof in
the note supplies those obligations without relying on the problematic
printed counting formulas. The elementary aggregation above is evidence
against treating the explicit $q^2$ factor, by itself, as a novelty barrier.

\subsubsection{Comparing the same bracelet contract}\label{sec:bracelet-same-contract}

\paragraph{The order and arbitrary thresholds.}
Use $N$ for the target weight, $q=\sum_{j\le N}a_j$, and
$B=\lceil\log_2(q+2)\rceil$, with base-oracle costs as above.
Inside a fixed length block, the order in \cite{AGPD2021} is
lexicographic order of the least dihedral representative, exactly as here
when its alphabet receives our size-first order. The outer increasing-length
order is obtained from block counts. Neither is a novelty distinction.
Noncanonical or wrong-weight thresholds also admit an elementary reduction.
Write $R_{N,\ell}(w)$ for the number of valid representatives strictly
below $w$. If $w$ is not the minimum word, let $w^-$ be its immediate
predecessor among all length-$\ell$ words, and let $v$ be the greatest
necklace representative not exceeding $w^-$. Then
\[
 R_{N,\ell}(w)=R_{N,\ell}(v)+
 \mathbf1\{v=\operatorname{can}_D(v),\ \operatorname{wt}(v)=N\}.
 \tag{SCB1}
\]
Indeed, every bracelet representative is a necklace representative, and
none lies strictly between $v$ and $w$. The indicator is not an
unconditional $+1$. The minimum-word case has rank zero.
Sawada--Williams' \texttt{LargestNecklace} algorithm uses
$O(\ell^2)$ ordinal operations: comparisons, decrements and assignments
of the maximum symbol~\cite[author version, pp.~3--4, Algorithm~1]{SW2017}.
It therefore takes $O(\ell^2B)$ bit time without listing the alphabet.
The weight of $v$ may differ from $N$; then its endpoint indicator is
zero. Threshold intervals are rebuilt at the actual letters of $v$.

\paragraph{Quantitative retained-letter compilation.}
The preceding polynomial aggregation can be given an explicit bound.
Consider a correct layered, linear counting recurrence of depth at most
$\ell$, with $S$ control states in total after removing its one retained
letter $x$. Assume that $x$ is chosen once and never replaced; fresh-letter
tests and initial/final state selectors use only comparisons with $x$
and fixed threshold letters. Other control labels are integers,
threshold subwords or bounded flags. A letter emitted in several
positions is chosen once but charged the weight of all its occurrences.
There is one budget coordinate $0,\ldots,N$.

Split at grade boundaries and each threshold ordinal and its successor,
obtaining $I\le N+2\ell$ nonempty intervals. On a retained interval
$[a,a+c)$ write $x=a+r$ formally. Choices in that interval have
multiplicities $r$, $1$, and $c-1-r$ according to their comparison
with $x$; choices in other intervals have a constant comparison.
After a comparison branch is fixed, its destination is independent of
$r$. Induction over the recurrence shows that each budget entry is a
polynomial of degree at most $\ell$. The choice of $x$ itself receives
its weight once, and its possible identities are summed by
\[
 \sum_{r=0}^{c-1}P(r)
 =\sum_{d=0}^{\ell}\Delta^dP(0)\binom c{d+1}.
 \tag{SCB2}
\]
For formal evaluations $r\ge c$, retain the comparison type of the
interval; do not look up the out-of-interval ordinal $a+r$.
Signed intermediates and exact divisions handle small intervals
and binary cardinalities.

Suppose each state has $O(I)$ comparison branches, with destination
computation using at most $O(\ell^2)$ elementary control operations.
There are
\[
 I\,(\ell+1)\,S\,(N+1)\,O(I\ell^2)=O(I^2SN\ell^3)
\]
recurrence and control operations. The factors count retained intervals,
formal evaluation points, control states, weight budgets, and comparison
branches with destination computation, respectively.
Their intermediates have
$O(\ell(B+\log(N+2)))$ bits: bound the branching by a polynomial in
$I,\ell$, each absolute multiplicity by $q+\ell$, and the depth by
$\ell$. Finite differences add at most $O(\ell)$ bits; the binomial
terms have the same bound. Thus schoolbook arithmetic gives
\[
 O\!\left(I^2SN\ell^5(B+\log(N+2))^2\right)
 \tag{SCB3}
\]
bit time. Computing one evaluation at a time uses
$O(SN\ell(B+\log(N+2)))$ working bits. With $S=O(\ell^4)$,
the control envelope of the published enclosure table after removing
$x$, these are at most $O(N^{12}(B+\log(N+2))^2)$ time and
$O(N^6(B+\log(N+2)))$ bits. These conservative compiler bounds do not
transfer the source's optimized explicit-alphabet exponent.

The printed alphabet-dependent operations meet the comparison
restriction (the sharper shared-transfer evaluation below avoids this
compiler's repeated interpolation): $XW/WX$ use threshold subwords, fresh symbols are compared
with $v_{[1,i]}x$, and the fixed-$x$ final selectors are constant
between threshold letters, with equality as a singleton case.
See \cite[pp.~4:3--4:4, 4:14--4:15]{AGPD2021} and its full
version, Section~5, pp.~19--21, Lemmas~15--16.
This proves the alphabet-compression step, conditional on a correct
recurrence with the stated invariant. It is not a full reimplementation:
the anchored state and the strictness, periodicity and reflection
corrections must still be made explicit. We do not infer an obstruction
or historical novelty from that limitation alone.
The separate Theorem~\ref{thm:enclosure-suffix-state-lower} below
does rule out a polynomial-state repair preserving the literal
canonical-tail tree; a different aggregate semantics remains possible.

\paragraph{A sharper shared-transfer compiler.}
\begin{proposition}[Shared-transfer evaluation of the printed enclosing recurrence]
\label{prop:shared-enclosing-compiler}
Let $v$ have length $1\le\ell\le N$ over a size-first implicit alphabet
of $q\ge1$ letters of positive weights at most $N$, and put
$B=\lceil\log_2(2+q)\rceil$. The empty alphabet is handled separately.
Consider a layered linear
recurrence with $O(\ell)$ layers and states $(j,s)$, where each coordinate
has $O(\ell)$ values. Assume the following explicit interface.
\begin{enumerate}
\item Every transfer $T_t$, including its barriers, equality destinations
and second-coordinate map, is common to all anchors $i$ and retained
letters $x$. Each barrier $h_j$ is a letter of $v$.
A fresh letter $y$ is rejected when $y<h_j$, increments a prescribed
equality state when $y=h_j$, and resets the first coordinate to zero when
$y>h_j$. The second destination is $g_t(s,y)$, possibly undefined, and is
independent of $j$, the anchor $i$, and the retained letter $x$. Its value
is constant on each ordinal interval cut by the letters of $v$.
\item The initial vector for $(i,x)$ is
\[
 f_{i,x}(j,s;z)=[xs>v]z^{\mathrm{wt}(x)}
       \sum_{y\ge c_{i,j}(x)}z^{\mathrm{wt}(y)},
 \tag{SCB4}
\]
where $s$ has length $\ell-1$ and, for every fixed $(i,j)$,
$c_{i,j}(x)$ is either always $x$ or always one fixed letter of $v$.
Any fixed prefix weight is charged later by a degree shift.
\item For each anchor $i$, the desired entry is selected at one prescribed
layer and state; its final selector and admissibility
depend on $x$ only through comparisons with letters of $v$. All these
selectors are explicitly available without enumerating the alphabet.
\end{enumerate}
Assume there are at most $O(\ell)$ anchors and that the destination and
selector tables are defined by lexicographic searches among the
$O(\ell^2)$ threshold subwords, as in the printed recurrence. Then the sum of the selected
entries, with their fixed prefix weights, can be evaluated in
$O(N^6B^2)$ bit time and $O(N^4B)$ bits of space, apart from the base
alphabet oracles. This is a theorem about evaluating the specified recurrence;
it does not identify its output with a bracelet rank.
\end{proposition}
\begin{proof}
Write $\mathcal J$ for the $O(\ell)$ singleton/open intervals cut by the
distinct letters of $v$, without splitting at weight boundaries. For
each such interval, all selectors in the hypothesis are constant.
There are only two nonzero profiles in the second initial coordinate:
\[
 [xs>v]=
 \begin{cases}
 0,&x<v_1,\\
 1,&x>v_1,\\
 [s>v_2\cdots v_\ell],&x=v_1.
 \end{cases}
 \tag{SCB5}
\]
Consequently every initial vector is a linear combination of
$O(\ell)$ fixed vectors
$b_{j_0,a}(j,s)=[j=j_0]p_a(s)$, where $p_0=1$ and
$p_1(s)=[s>v_2\cdots v_\ell]$. The coefficients are polynomials in $z$.
Linearity allows each basis vector to be advanced only once through all
layers. Process one basis vector at a time and retain just two successive
layers; final answers are accumulated when their requested layer occurs.

For a state $s$, order the first-coordinate states by $h_j$ and form
prefix sums of their current coefficient arrays. A letter $y$ that is
not an equality exception receives the sum over $h_j<y$ and sends it
to $(0,g_t(s,y))$. Intersecting the threshold intervals with weight
grades gives only $O(N+\ell)$ pieces for this sweep. At each piece,
multiply the appropriate prefix sum by its $B$-bit cardinality and
shift by the common positive weight. Treat $y=h_j$ individually; there
are $O(\ell)$ exceptions for each $s$. Thus one transfer of one basis
vector costs
\[
 O\bigl(\ell N(N+\ell)\beta B\bigr),\qquad
 \beta=O(\ell B+\log(\ell+1))=O(\ell B).
 \tag{SCB6}
\]
The coefficient bound follows because a deterministic/partial transition
gives at most one state path for each initial state and chosen word;
the $O(\ell)$ initial states in a basis vector add only $O(\log\ell)$
bits. The transpose orientation has the same cost, rather than being
assumed free. For each $s$, sweep the letter pieces in decreasing order,
maintaining the polynomial tail
$\sum_{y>h}z^{\mathrm{wt}(y)}X_{0,g_t(s,y)}$.
Sample it at each $h_j$ and add the single equality contribution
$z^{\mathrm{wt}(h_j)}X_{e_j,g_t(s,h_j)}$.
This is exactly the adjoint transition at $(j,s)$ and uses the same
number of interval shifts and cardinality products as the forward sweep.
There are $O(\ell^2)$ basis/layer pairs. Their work is therefore
$O(\ell^4N(N+\ell)B^2)$, bounded by $O(N^6B^2)$.
Budget/index operations add at most
$O(\ell^3N(N+\ell)\log(N+2))$, also within this bound.

It remains to reconstruct the initial coefficients without iterating
over $x$. For an interval $J$ and a pair $(i,j_0)$, form
\[
 F_{i,j_0,J}(z)=\sum_{x\in J}z^{\mathrm{wt}(x)}
          \sum_{y\ge c_{i,j_0}(x)}z^{\mathrm{wt}(y)}.
 \tag{SCB7}
\]
The mode is fixed by (SCB5), since $v_1$ is a singleton cut.
If the lower bound is a fixed threshold letter, this is the product
of two grade-count polynomials. If the lower bound is $x$, count
ordered pairs by their weights $a,b$: the count is zero for $b<a$,
the product $|J\cap\mathcal A_a|\,|\mathcal A_b|$ for $b>a$, and a triangular sum
within one grade for $b=a$. In the last case, if $J$ occupies offsets
$L,\ldots,U-1$ in a grade of cardinality $q_a$, the count is
\[
 (U-L)q_a-\frac{(L+U-1)(U-L)}2.
 \tag{SCB8}
\]
All divisions are exact. This constructs $F$ in $O(N^2B^2)$ bit time;
its coefficients count at most $q^2$ pairs and have $O(B)$ bits.
Contract $F$ with the selected propagated basis entry, extracting
the required total weight after the prefix shift. Even allowing a
full schoolbook polynomial product, each contraction costs
$O(N^2\beta B)$. There are $O(\ell^3)$ anchor/interval/basis
contractions. Hence their total work is
$O(\ell^4N^2B^2)\subseteq O(N^6B^2)$.

The rolling state vectors contain $O(\ell^2N)$ coefficients, hence
$O(\ell^3NB)\subseteq O(N^4B)$ bits. Construct one polynomial $F$
and apply one query at a time. Sorting threshold subwords and filling
the $O(\ell^3)$ triples $(t,s,J)$ by binary search with naive
$O(\ell B)$-bit word comparisons costs
$O(\ell^4\log(\ell+2)B)$ bit operations. Constructing the
$O(\ell^2)$ final anchor/interval selectors by naive searches takes
$O(\ell^4B)$ further bit operations. Their tables use
$O(\ell^3(B+\log(\ell+2)))$ bits, which fits $O(N^4B)$.
These costs are below $O(N^6B^2)$. The compiler computes the tables
specified by those searches, but does not silently certify their
combinatorial invariant, the source's indices, or its recurrence direction.
\end{proof}

\paragraph{Application boundary.}
The printed enclosing recurrence of Adamson--Gusev--Potapov--Deligkas
has the structural form behind this compiler: its transition rule does
not involve $i$ or $x$, its initializer uses the factor $[xs>v]$, and
its final selectors compare $x$ only with letters of $v$. Thus the
retained letter does not force the generic degree-$\ell$ interpolation
cost. To turn this observation into an old-method bracelet oracle, one
must still supply an unambiguous state invariant and prove that its
weighted recurrence, corrected boundaries, and final selectors count
each required bracelet exactly once. The present algebraic lemma
establishes no obstruction to matching the sparse oracle's exponents;
nor does it, by itself, establish that the full old algorithm matches.
The later residual lower bound concerns a different premise:
the literal tree cannot have such a polynomial-size deterministic
state quotient. Any matching correction must avoid that interface,
for example by changing the objects or aggregates being counted.

\paragraph{What a repaired recurrence would imply.}
If an explicit corrected anchored recurrence meets
Proposition~\ref{prop:shared-enclosing-compiler} and counts the intended
weighted enclosure classes, its evaluation matches the sparse threshold
bound. Combine it with the independently verified weighted necklace
counts, reflection fixed-point counts, the weak-right endpoint repair
below, and (SCB1). The resulting conditional old-method oracle would
have numerical threshold/rank time $O(N^6B^2)$, unrank time
$O(N^7B^3)$, and $O(N^4B)$ working bits, with the same base-oracle and
input/output costs separately charged. Thus the numerical exponents
are not an established advantage over such a repair. The premise is
substantive: the state-definition counterexample below prevents
identifying the printed tables with that corrected oracle as they stand.
Moreover, Theorem~\ref{thm:enclosure-suffix-state-lower} excludes
repairing their literal common-child semantics with polynomially many
states. This conditional implication is therefore a target for a
reformulated aggregate recurrence, not an unresolved claim about
adding a few match coordinates to the same suffix tree.

\paragraph{A complete baseline with the same interface.}
The elementary automaton/Burnside proof above gives an unconditional
baseline. Its required compatibility arguments are the finite-memory
$0/1$ trace indicator, the same-letter coupling in $Q_a$, and the
reflection multiplicity in (WB7). This is a derivation from classical
machinery, not a theorem quoted verbatim from the earlier paper.

\begin{proposition}[Elementary same-contract baseline]
\label{prop:bracelet-elementary-baseline}
Under the hypotheses of Theorem~\ref{thm:weighted-bracelet-closure},
an arbitrary fixed-length ordinal threshold can be counted in
\[
 C_\Sigma(N)+O\!\left(IN\ell^5(\ell B^2+\log(N+2))\right)
 \subseteq C_\Sigma(N)+O(N^8B^2)
\]
bit time, using $O(N\ell^5B)\subseteq O(N^6B)$ working bits in
addition to base-oracle workspace and external encodings. Count over
all lengths, rank, and unrank have respective bit-time bounds
$C_\Sigma+O(N^4B^2)$,
$C_\Sigma+R_{\rm in}+O(N^8B^2)$, and
$C_\Sigma+U_{\rm out}+O(N^9B^3)$.
\end{proposition}
\begin{proof}
Each $D_a$ has at most $\ell$ nonzeros, so the $\ell^2$-square matrix
$Q_a$ has at most $\ell^2$ nonzeros. Multiplying a dense polynomial
matrix by $Q_a$ on either side takes $O(\ell^4N)$ coefficient additions.
Apply the interval sum (WB5) successively to obtain powers through
$\ell$, and apply (WB7) successively for the reflection terms. The
final multiplication in (WB9) uses the same interval expansion.
Together these take $O(I\ell^5N)$ coefficient operations. Save only
the required diagonal coefficient sums and a constant number of
current polynomial matrices.

All coefficients count sums of word matrices having entries zero or
one. They have $O(\ell B)$ bits, including polynomial factors from
diagonal and Burnside sums. Multiplication by an interval cardinality
therefore costs $O(\ell B^2)$; additions cost no more. This proves the
threshold bound after additionally charging $O(\log(N+2))$ for budget
and index arithmetic per coefficient operation. Its control term is
at most $O(N^7\log(N+2))$, which fits the coarse $O(N^8B^2)$ bound.
The stored matrices have $O(\ell^4N)$ coefficients in contiguous packed
arrays, giving the stated space; a constant number of index counters
also fits that bound.

Totals require only scalar weighted cycle indices. Their length/weight
tables use $O(N^3)$ products of an $O(NB)$-bit count by a $B$-bit grade
cardinality, giving $O(N^4B^2)$ bit time for all blocks. Ranking adds
input encoding and canonicalization. Unranking uses $O(\ell B)$
ordinal threshold calls and then decodes its letters. The preceding
correctness proof already includes all periods, arbitrary thresholds,
lengths one and two, and empty grades. Keeping a specified subset of
length blocks changes none of these bounds.
\end{proof}

The comparison is therefore quantitative, not an alphabet-size
impossibility claim:
\[
\begin{array}{c|c|c}
 &\text{elementary baseline}&\text{sparse renewal implementation}\\\hline
\text{threshold/rank numerical time}&O(N^8B^2)&O(N^6B^2)\\
\text{count numerical time}&O(N^4B^2)&O(N^4B^2)\\
\text{unrank numerical time}&O(N^9B^3)&O(N^7B^3)\\
\text{working bits}&O(N^6B)&O(N^4B)
\end{array}
\]
Base-oracle and input/output costs are charged separately in both
columns. The sparse renewal argument saves two powers of $N$ over
this explicit baseline. This does not establish optimality or show
that an earlier method cannot be refined similarly. The qualitative
closure remains a supporting synthesis; the graph-level compatibility
and the stated quantitative guarantees are the contribution to assess.

\subsubsection{Notes on an older bracelet-ranking recurrence}
\label{sec:bracelet-source-formula-audit}
\label{sec:enclosure-residual-repair}

The preceding bracelet construction does not depend on the formulas
examined in this subsection. We distinguish local counting identities,
the literal suffix-only state partition, and an explicitly defined
property-list language. Their defects have different scopes: an error
in a displayed identity does not settle the intended semantics of a
different recurrence. After the local identities, we give two state
witnesses, characterize periodic omissions in the finite-word
property-list language, and give an exact residual repair with a
restricted state lower bound. None of these arguments rules out
polynomial-time bracelet indexing or an efficient aggregate repair.

\paragraph{An equality boundary.}
In \cite[pp.~4:2--4:5]{AGPD2021}, rank counts strictly smaller
representatives and a bracelet with two necklace representatives $l<r$
encloses $v$ when $l<v<r$. With these conventions, the identity in
Lemma~4 needs the missing case $v=r$. For example, over $a<b<c$,
$abc$ and $acb$ are necklace representatives of the same bracelet.
At $v=acb$, this bracelet contributes one to $RN$, zero to $RP$ and
the printed $RE$, but one to $RB$. The post-Lemma~4 assumption that
$v$ is a necklace representative does not exclude this example.
The identity becomes correct with
\[
 E_*(v)=\#\{\{l,r\}:l<v\le r\},\qquad
 RB(v)=\tfrac12\bigl(RN(v)+RP(v)+E_*(v)\bigr).
\]
Equivalently, add to the strict-enclosure count the indicator that $v$
is a necklace representative with $\operatorname{can}(v^R)<v$.
For a fixed-weight subfamily, this indicator also requires the correct
weight. The verification is immediate by the four possibilities
$v\le l$, $l<v\le r$, $r<v$, and a reversal-fixed necklace.

For the complete instance with alphabet $\{a,b,c\}$, length three,
and threshold $v=acb$, direct enumeration gives
$RN(v)=5$, $RP(v)=4$, $RE(v)=0$, and $RB(v)=5$.
Thus the printed right-hand side is $9/2$; the weak-right enclosure
count $E_*(v)=1$ restores the correct value~$5$.

\paragraph{Relation to the older three-rank decomposition.}
The present two-sided automaton also realizes the high-level decomposition
of Adamson--Gusev--Potapov--Deligkas; it is not a disjoint new orbit-counting
principle. Fix weight and length. Let $N_{\ge v}$ count necklace classes
whose representatives are at least $v$, and let $M_{\ge v}$ count necklace
classes for which both the class and its reversed class have
representatives at least $v$. Then the number $E_*(v)$ of apalindromic
pairs with representatives $l<v\le r$ is exactly
\[
 E_*(v)=N_{\ge v}-M_{\ge v}.
 \tag{SCB9}
\]
Indeed, a pair wholly above $v$ contributes twice to both terms, a
palindromic class above contributes once to both, and a crossing pair
contributes its right-hand necklace only to the first term. All other
classes contribute zero. The weak right boundary is essential.
Writing $P_{<v}$ for the palindromic-necklace count below $v$, the
correct strict bracelet rank is therefore
\[
 B_{<v}=\frac{N_{<v}+P_{<v}+E_*(v)}2.
 \tag{SCB10}
\]
The rotational sum (WB6) divided by $\ell$ is precisely $M_{\ge v}$.
The sum of reflection fixed-point counts divided by $\ell$ is the
palindromic-necklace count $P_{\ge v}$: every reversal-invariant
necklace orbit contributes exactly $\ell$ word/reflection pairs.
Consequently (SCB9)--(SCB10) simplify to the same count as (WB10).
These identities include periodic words and arbitrary thresholds.
Thus the corrected high-level three-rank decomposition has a complete
realization within the sparse bounds, including its weak-right endpoint
correction. What remains unrepaired is the older anchored-cell recurrence
as an independent route to these counts. Computing $M_{\ge v}$ here
already uses the present two-sided construction; it cannot also serve as
an independent correctness proof of those cells.

\paragraph{The even palindromic total.}
Here ``palindromic necklace'' means a rotation class fixed by reversal,
as in \cite[p.~4:3]{AGPD2021}. Proposition~17 on p.~4:11 gives
seven such classes for a binary alphabet and length four. There are only
six binary necklaces of that length,
\[
 0000,\quad0001,\quad0011,\quad0101,\quad0111,\quad1111,
\]
and all six are fixed by reversal. The same formula appears in
\cite[p.~111, Proposition~15]{Adamson2021}.

For completeness, the correct total has a short fixed-point proof.
Let $P_\ell$ denote the number of reversal-fixed rotation classes of
length $\ell$. If a rotation class has a stabilizer of order $h$, it
contains $\ell/h$ words. When that class is reversal-fixed, each word
is fixed by exactly $h$ reflections; otherwise none is. Thus each
reversal-fixed class contributes exactly $\ell$ pairs consisting of
a word and a reflection fixing it, including periodic classes. Hence
\[
 P_\ell=\frac1\ell\sum_{\tau\text{ a reflection}}
              |\operatorname{Fix}(\tau)|
 =\begin{cases}
 q^{(\ell+1)/2},&\ell\text{ odd},\\[2pt]
 \tfrac12\bigl(q^{\ell/2+1}+q^{\ell/2}\bigr),&\ell\text{ even}.
 \end{cases}
\]
The same pair-counting identity holds in any rotation-invariant subset
defined by weight and a canonical threshold. This is one reason to use
the direct reflection fixed-point calculation in the present proof.

\paragraph{Scaling the weighted budget under repetition.}
Let $Q(A,C,d)$ count length-$d$ words with $AP=C$.
The counting display on p.~127 of the thesis uses
$Q(A,C/d,d)$ inside the divisor sum
\cite[Section~7.2.1]{Adamson2021}. When $d$ denotes the base-word length,
the correct target is $dC/\ell$, since the base word is repeated
$\ell/d$ times. Equivalently, with $r$ denoting the repetition count,
Burnside's lemma gives
\[
 \#\mathcal N_q^\ell(A,C)
 =\frac1\ell\sum_{\substack{r\mid\ell\\ r\mid C_i\ \forall i}}
       \varphi(r)Q(A,C/r,\ell/r).
\]
For a one-letter alphabet of weight one, $\ell=2$ and $C=2$, the printed
display gives zero instead of the single necklace $aa$; the corrected
sum gives one. The thesis's ranking derivation in Lemma~32 uses the
correct scaling. This is a local counting-display repair, not an obstacle
to the weighted dynamic-programming approach or a reason to claim its
basic setting as new.

\paragraph{A state-definition issue in the enclosure recurrence.}\label{par:enclosure-state-counterexample}
There is a further reason to separate efficient evaluation of the
printed recurrence from a correct implementation of bracelet ranking.
The discussion and Lemma~28 in \cite[Section~5, pp.~4:14--4:15]{AGPD2021}
(full version, Section~5, p.~20, Lemma~15~\cite{AGPD2021full}; thesis,
pp.~117--118, Lemma~26~\cite{Adamson2021})
partitions suffixes \(u\) of the unknown tail of \(v_{[1,i]}x\phi\)
by a prefix-match length \(j\) of \(u^R\) against \(v\), and a cyclic
threshold subword \(s\) bounding \(u^R\). The ensuing proof instead
calls \(j\) a suffix-match length. Neither reading of this
\emph{suffix-only} state supports the asserted common-child property.

For an explicit example take \(a<b<c\),
\[
 v=acacacb,\qquad i=1,\qquad x=b,\qquad
 u_1=bbc,\quad u_2=bcc .
\]
Here \(v\) is a necklace representative. Both tails occur in enclosing
canonical representatives: \(abbbbbc\) and \(abbbbcc\), whose reversed
necklace representatives are respectively \(acbbbbb\) and \(accbbbb\).
The distinct cyclic length-three subwords of \(v\) are
\[
 aca,\quad acb,\quad bac,\quad cac,\quad cba.
\]
Both \(u_1^R=cbb\) and \(u_2^R=ccb\) are strictly bounded by \(cba\);
their longest common prefix with \(v\), and their longest suffix which
is a prefix of \(v\), both have length zero. Thus they share the
printed state even if its equality flag is retained and the prefix
wording is repaired to a suffix-match condition.

Prepending \(a\) to \(u_2\) is admissible: \(abcabcc\) is canonical,
has this enlarged suffix \(abcc\), and has reversed necklace
representative \(acbaccb>v\). Prepending \(a\) to \(u_1\) is not
admissible. Its only possible completions under the fixed prefix
\(ab\) have the following defects, where \(\operatorname{can}_C\)
denotes the least rotation:
\[
\begin{array}{c|c|l}
 z & ab\,z\,abbc & \text{reason for rejection}\\ \hline
 a & abaabbc & \operatorname{can}_C(abaabbc)=aabbcab\\
 b & abbabbc & \operatorname{can}_C((abbabbc)^R)=abbacbb<v\\
 c & abcabbc & \operatorname{can}_C(abcabbc)=abbcabc
\end{array}
\]
The first and last rows are not canonical; the middle row fails the
reversed-necklace threshold. Hence two suffixes in the same stated
part have different permitted children.

The issue is not avoided by requiring the threshold itself to be
a bracelet representative. Take instead \(v'=acacacc\), keep the
prefix \(ab\), and use tails \(bbc\) and \(cbc\). Their reversals are
strictly bounded by \(cac\), with both match lengths zero. The
enclosing words \(abbbbbc\) and \(abbbcbc\) witness their membership.
Prepending \(a\) to \(cbc\) permits \(abcacbc\), whose reversed
necklace representative is \(acbacbc>v'\). The same three failed
completions above exclude prepending \(a\) to \(bbc\).

This counterexample concerns the literal suffix-only partition.
The source also gives an earlier subword-length range \(t+i+1\),
in tension with the later length-\(t\) suffix description. A corrected
anchored state may therefore be intended. The finite examples alone do
not rule it out. The residual construction below supplies an exact repair and
proves a stronger, carefully limited obstruction: polynomially many
deterministic states cannot preserve the literal tree of canonical-tail
completions. This leaves other counting organizations and polynomial
bracelet ranking outside the lower bound's scope.

\paragraph{The property-list reading admits noncanonical words.}
The high-level description in \cite[Section~5, p.~19]{AGPD2021full}
suggests another reading: count $p\phi$, with $p=v_{[1,i]}x$ and
$x<v_{i+1}$, when every nonempty suffix of $\phi$ is at least $p$
and every rotation of $(p\phi)^R$ is above $v$.
For this analysis we complete that comparison to ordinary finite-word
lexicographic order, in which a proper prefix is smaller. The source
defines strict comparison by a first differing symbol and elsewhere
compares partial words with equal-length threshold prefixes
\cite[Sections~2.1 and~5]{AGPD2021full}; it does not resolve the
proper-prefix case of the displayed anchor inequality. The following
language is therefore an explicit interpretation, not a certified
executable reading of every printed cell recurrence.
These listed properties do not enforce that $p\phi$ is itself
canonical; their necessity also depends on the convention for comparing
unequal-length words, as the periodic example below shows. For $v=acacacb$, take $p=ab$ and $\phi=cabbc$.
Its nonempty suffixes are $cabbc,abbc,bbc,bc,c$, all at least $ab$
in ordinary finite-word lexicographic order. Moreover,
$\operatorname{can}_C((abcabbc)^R)=acbacbb>v$, but
$\operatorname{can}_C(abcabbc)=abbcabc<abcabbc$.
The source's Lyndon-prefix lower bound also holds: $i=1$, the
longest Lyndon prefix has length one, and $x=b>a$; the reflected
anchor comparison is $ba>ac$.

For a concrete count, use exactly the alphabet $\Sigma=\{a,b,c\}$,
with $a<b<c$. The two properties alone admit
32 words at this threshold, whereas there are 26 strictly enclosing
bracelets. Enforcing the source's additional Lyndon-prefix lower bound
reduces the former count to 28, still with two noncanonical words,
$abcabbc$ and $abccabc$. They duplicate the canonical representatives
$abbcabc$ and $abcabcc$, respectively. Requiring $i\ge1$ and applying
the equal-length reflected-anchor test does not remove them.
With the weak-right endpoint convention, the corresponding filtered
counts are 29 words versus 27 enclosing bracelets. These finite counts
concern the explicitly stated property-list language, with nonempty
suffixes and ordinary finite-word lexicographic order; they are not
claimed outputs of an executable interpretation of every printed
$SE$ formula. The single witness explains why treating this property list as a
sufficient language definition does not repair the count. Other aggregate
semantics remain outside this counterexample. The next observation also
shows why the finite-word interpretation cannot be called necessary
without qualification.

\paragraph{Finite-word order can also omit periodic representatives.}\label{par:enclosure-periodic-omission}
The preceding seven-letter counts do not imply that the finite-word
property list contains every true canonical representative.
Over $a<b<c$, take
\[
 w=abcabcabc=(abc)^3,\qquad v=abcbccccc.
\]
Both are bracelet representatives and
$w<v<\operatorname{can}_C(w^R)=acbacbacb$.
The unique first-difference anchor is $p=abca$, with tail
$\phi=bcabc$. Its Lyndon lower bound permits $x=a$, and its reflected
anchor satisfies $acba>abcb$. Nevertheless the tail has suffix $abc$,
a proper prefix of $abca$, so ordinary finite-word order rejects it.
This is a missing true representative under both right-endpoint
conventions. It is a defect of the explicitly defined finite-word
reading, not a claim that every possible interpretation of the source
uses that convention.

\paragraph{The classical border calculation.}
Let $w=q^r$ be any nonempty canonical necklace word of length $n$,
where $q$ is its primitive root and $d=|q|$. For any cut
$1\le t\le n$, write $w=p\phi$ with $|p|=t$.
The root $q$ is a Lyndon word. Every nonempty proper border of
$q^r$ is $q^j$ for some $1\le j<r$, a classical fact used explicitly
in \cite[full version, proof of Lemma~3.9, p.~6]{Koc2016}.
For completeness, $q$ is unbordered, so a border shorter than $d$
is impossible; a border of length at least $d$ not divisible by $d$
would identify $q$ with a nontrivial rotation. The possible lengths
are therefore exactly $d,2d,\ldots,(r-1)d$.

If a nonempty tail suffix $s$ has a first differing symbol smaller
than the corresponding symbol of $p$, the rotation of $w$ starting
at $s$ is smaller than $w$, a contradiction. Thus $s<p$ in ordinary
finite-word order is possible exactly when $s$ is a proper prefix
of $p$. Such an $s$ is a border of $w$ with length $j$ satisfying
$j<t$ and $j\le n-t$. Intersecting these two inequalities with the
classical border lengths gives
\[
 \exists\text{ nonempty suffix }s\text{ of }\phi\text{ with }s<p
 \quad\Longleftrightarrow\quad d<t\le n-d.
 \tag{PL0}
\]
This is a direct corollary of the classical border structure; it
does not require a reversal test or an enclosing threshold. The
application below additionally identifies the canonical image of
the specified property-list language.

There is a short exact description over any finite ordered alphabet
$\Sigma$, at fixed length $n$ and threshold $v\in\Sigma^n$. Fix either
right-endpoint convention and let $\mathcal E_v$ be its true canonical enclosing
representatives. Let $B_v$ be the filtered property-list language:
$i\ge1$, $x<v_{i+1}$, the stated Lyndon lower bound, the equal-length
reflected-anchor test, every nonempty tail suffix at least $p$ in
ordinary finite-word order, and the reverse-rotation threshold test.
In one-based notation the lower bound used here is
$x\ge v_{1+(i\bmod l)}$, where $l$ is the longest Lyndon-prefix
length of $v_1\cdots v_i$; the reflected-anchor test is
$x(v_1\cdots v_i)^R\ge v_1\cdots v_{i+1}$.
Write $\mathcal N$ for the canonical necklace words of length $n$.
For $w\in\mathcal E_v$, let $t(w)$ be its first-difference position
against $v$, hence its anchor length, and $d(w)$ its primitive period.
Then
\[
 \operatorname{can}_C(B_v)=B_v\cap\mathcal N
 =\{w\in\mathcal E_v:\ \neg(d(w)<t(w)\le n-d(w))\}.
 \tag{PL1}
\]
Here $\operatorname{can}_C(B_v)$ denotes the image of the set under
canonical rotation. Thus the accepted noncanonical words really do
duplicate accepted canonical words, but other true classes can be
absent altogether.

To prove (PL1), first take $w\in\mathcal E_v$. Its first symbol and
that of its reversed necklace are equal, so $w<v$ below the reversed
threshold forces $i\ge1$. Its prefix is a prenecklace; the classical
extension criterion gives the stated Lyndon lower bound
\cite[Theorem~2.1]{Cattell2000}. The reverse rotation beginning with
$x(v_1\cdots v_i)^R$ proves the reflected-anchor inequality.
All tests other than the suffix comparisons are therefore satisfied.
Applying (PL0) with the first-difference cut proves the formula for
$B_v\cap\mathcal N$.

For any $z\in B_v$, put $w=\operatorname{can}_C(z)$.
Then $w\le z<v$ and the reversed necklace is unchanged, so
$w\in\mathcal E_v$. If this $w$ were omitted, the proved criterion
would give $t(w)>d(w)$, and $v$ would share its first primitive block
$q$. Every noncanonical rotation $z$ then differs above $q$ within
those first $d(w)$ positions, forcing $z>v$, a contradiction.
Thus $w\in B_v$, proving the image equality in (PL1). This last
argument is needed: a missing canonical word alone would not exclude
acceptance of a different rotation of the same class.

The omission requires at least three copies of a primitive block:
$n\ge t+d>2d$. Periods one and two are reversal-fixed and cannot
enclose a threshold. Hence no such omission is possible below length
nine; the displayed ternary example attains this lower bound.
At prime lengths, the only nonprimitive necklace words are constant
and hence reversal-fixed, so tests restricted to prime lengths
cannot exhibit these omissions. Detecting them requires a composite
length of at least nine; not every fixed alphabet attains nine.
The numerical criterion is classical in the sense of (PL0), and
we make no historical priority claim for the language-specific
application (PL1). In particular, (PL1) does not itself demonstrate
an output error of the published recurrence.

For the displayed nine-letter threshold, direct enumeration over
$\{a,b,c\}$ gives 151 accepted words but only 141 represented classes,
whereas there are 142 true enclosing classes. Ten accepted words are
noncanonical and one entire class is missing. Thus even a total overcount
can hide an omission. These numbers hold for both endpoint conventions.

\paragraph{Changing the prefix convention repairs only the omissions.}\label{par:enclosure-prefix-compatible}
Define $B_v^*$ by allowing a suffix that is a proper prefix of $p$;
equivalently compare the two words only through their common length
and reject a strictly smaller first mismatch. The same proof gives
\[
 B_v^*\cap\mathcal N=\operatorname{can}_C(B_v^*)=\mathcal E_v.
 \tag{PL2}
\]
The seven-letter noncanonical witnesses remain accepted. Thus this
prefix-compatible reading is a surjective rooted-word description,
not a one-word-per-bracelet count. Orbit multiplicities still require
an argument and cost analysis; (PL2) does not validate the printed
cell recurrence or establish an independent sparse-bound oracle.
Neither (PL1) nor (PL2) changes the time or space bounds of the
independent bracelet construction. They also do not separate it from
every possible adaptation of the earlier algorithm: (PL2) removes
this particular omission by changing one local comparison, while
an efficient treatment of multiplicities remains to be supplied.

\paragraph{The remaining multiplicity is not uniformly bounded.}
For $w\in\mathcal E_v$, let $\mu_v^*(w)$ be the number of distinct
rotations of $w$ belonging to $B_v^*$. Equation (PL2) and the rotation
orbit size give the elementary bound
$1\le\mu_v^*(w)\le d(w)\le n$. This counts distinct rooted words,
not shift positions, and supplies no class-independent correction
factor. In fact, over $a<b<c<d$, take
\[
 w=(abd)^{r-1}abdd,\qquad v=ac^{3r},\qquad r\ge1.
\]
The unique cyclic occurrence of $dd$ makes $w$ primitive. Its least
rotation starts immediately after that longer block, so the displayed
$w$ is canonical. Every one of its $r$ rotations beginning with $a$
has anchor $ab$, passes the Lyndon and reflected-anchor tests, and has
every nonempty tail suffix at least $ab$. Each reversed rotation
beginning with $a$ starts with $ad>ac$; all other reversed rotations
start with $b$ or $d$. Thus these $r$ rotations belong to both $B_v$
and $B_v^*$, under either endpoint convention. All other rotations
exceed $v$, so $\mu_v^*(w)=r=(n-1)/3$. Even a linear upper bound on
the multiplicity does not by itself supply an efficient way to count
classes: that requires their individual multiplicities or another
valid symmetry correction. This example makes no algorithmic
impossibility or novelty claim.

\paragraph{An exact suffix invariant and its state cost.}

The missing invariant can be repaired exactly, but not within a
polynomial-size quotient of the literal suffix tree. This limitation is
stronger than a need to compare fresh letters with the retained letter:
it already occurs with a fixed anchor over a four-letter alphabet.
It does not exclude a different counting organization.
Residual equivalence and its reversed-trie minimization are classical
\cite{Nerode1958}; the linear corollary uses the standard
Hankel-rank factorization argument \cite{CarlylePaz1971,Balle2014}.
We give the proofs to expose their exact scope, without claiming
historical priority for this application.

Fix a threshold $v$ of length $\ell$ and an anchor
$p=v_{[1,i]}x$ with $x<v_{i+1}$; write $L=\ell-|p|$.
Use the weak-right enclosure convention required by (SCB9).
Let $\mathcal L_p$ consist of tails $\phi\in\Sigma^L$ such that
\[
 p\phi=\operatorname{can}_C(p\phi)<v
       \le \operatorname{can}_C((p\phi)^R).
\]
If a total weight is prescribed, impose that condition as well.
Since the forward representative is below $v$ and the reversed one
is at least $v$, these words are also the least representatives of
their bracelets. For a suffix $u$ with $|u|\le L$, define its
\emph{left-completion language}
\[
 \mathcal R_p(u)=
 \{h\in\Sigma^{L-|u|}:hu\in\mathcal L_p\}.
 \tag{ER1}
\]
The exact suffix tree contains precisely the $u$ for which
$\mathcal R_p(u)\ne\varnothing$.

\begin{proposition}[Exact residual-language repair]
\label{prop:enclosure-residual-repair}
At each depth, equality of $\mathcal R_p(u)$ is a correct state
equivalence for the literal enclosure suffix tree. It determines
the legal prepended letters, their successor states, and terminal
acceptance. The construction is effective over every finite explicit
alphabet, but no polynomial bound on its number of states is asserted.
\end{proposition}
\begin{proof}
For each letter $y$ and each $|u|<L$,
\[
 \mathcal R_p(yu)=
 \{h:hy\in\mathcal R_p(u)\}.
 \tag{ER2}
\]
This identity proves both common-child legality and equality of
successor classes whenever two current residuals agree. At depth $L$,
the residual is $\{\varepsilon\}$ for an accepted word and empty
otherwise. Every tail word is one path, so aggregating path counts by
these states counts accepted tails exactly once.
To construct the quotient without assuming any counting oracle, enumerate
the $q^L$ candidate tails, compute the two cyclic minima and the weight
test, and insert each accepted reversed tail into a trie. Merge trie
vertices bottom-up at equal depths when their labelled outgoing-child
signatures agree, with a common accepting signature at the last depth.
Induction from the leaves shows that these signatures identify exactly
equal residuals in (ER1). This is a complete algorithm for the repaired
finite-state table; its enumeration and materialized trie may be exponential.
Equation (ER2) is a right quotient by $y$ of the language of left
completions, not a left quotient.
\end{proof}

Both earlier seven-letter witnesses are separated by this repair.
For $v=acacacb$, $p=ab$, the completion $h=ca$ belongs to
$\mathcal R_p(bcc)$ but not to $\mathcal R_p(bbc)$:
$abcabcc$ is admissible whereas $abcabbc$ is not canonical.
For $v'=acacacc$, the same completion belongs to
$\mathcal R_p(cbc)$ but not to $\mathcal R_p(bbc)$.
After prepending $a$, the first child residual contains $c$ and the
second is empty, exactly matching the exhaustive completion checks.

\begin{theorem}[Exponential states for the literal suffix-tree repair]
\label{thm:enclosure-suffix-state-lower}
For every $m\ge1$, there is an instance of length
$\ell=2m+6$ over a fixed four-letter alphabet, with fixed prefix length
$i=1$ and retained letter $x=b$, for which any depth-indexed state
quotient of the exact enclosure suffix tree satisfying common-child
legality and deterministic successor classes, with terminal acceptance
determined by the state, needs at least $2^m$
states at one depth. The threshold can itself be a bracelet
representative, and all letters can have weight one.
\end{theorem}
\begin{proof}
Take $a<b<c<d$,
\[
 v=a c^{\,2m+5},\qquad p=ab,\qquad
 u_Y=d\,ab\,Y\,d\quad(Y\in\{b,c\}^m).
 \tag{ER3}
\]
For $X,Y\in\{b,c\}^m$, the completed word is
\[
 w_{X,Y}=pX u_Y=abX d\,abY d.
 \tag{ER4}
\]
It is below $v$, since its second letter is $b<c$.
The only two occurrences of $a$ both have predecessor $d$.
Hence the least rotation of its reversal begins with $ad$, and is
strictly above $v$, which begins with $ac$.
Among forward rotations, only the two beginning at an $a$ can be
minimal. Comparing these gives
\[
 w_{X,Y}=\operatorname{can}_C(w_{X,Y})
       \quad\Longleftrightarrow\quad X\le_{\rm lex}Y.
 \tag{ER5}
\]
Equality $X=Y$ is permitted: the word is periodic but still a valid
canonical representative. In particular, every $u_Y$ is a vertex of
the suffix tree, witnessed by the completion $X=Y$.

If $Y_1<Y_2$, choose $X=Y_2$.
Then $X\in\mathcal R_p(u_{Y_2})$ but
$X\notin\mathcal R_p(u_{Y_1})$. Thus the $2^m$ residuals are pairwise
distinct. Any quotient with common-child legality and deterministic
successor classes must distinguish them: prepending the letters of
$X$ in reverse order would otherwise produce the same terminal
acceptance from the two starting states, a contradiction.

The old coordinates do not separate this family. The reverse of $u_Y$
starts and ends with $d$, so its common prefix with $v$ and its longest
suffix matching a prefix of $v$ both have length zero. At depth
$t=m+4$, the largest cyclic length-$t$ subword of $v$ is $c^t$.
Every $u_Y^R$ is strictly above it. Thus all $2^m$ tails have the same
old match coordinate, strict-bound subword, and equality flag.
The threshold $a c^{2m+5}$ is itself the least representative of both
its necklace and its bracelet.
\end{proof}

\begin{corollary}[A scoped linear-interface obstruction]
\label{cor:enclosure-suffix-linear-rank}
At the cut in (ER4), a layered linear representation of individual
canonical-enclosure membership needs total scalar dimension at least
$2^m$, including any budget coordinates. This remains true if signed
coefficients are permitted. In this family, unit weights make the
weight at each fixed depth deterministic.
\end{corollary}
\begin{proof}
Index both rows and columns by $\{b,c\}^m$ in increasing order.
The completion matrix is
$M_{X,Y}=\mathbf 1\{X\le Y\}$. It is upper triangular with diagonal
entries one, hence has rank $2^m$ over the rationals.
If a common $D$-dimensional layered linear interface represented the
suffixes and their completion tests, there would be row vectors
$\alpha_X$ and column vectors $\beta_Y$ with
$M_{X,Y}=\alpha_X\beta_Y$. Consequently
$\operatorname{rank}M\le D$, proving the claim.
\end{proof}

\paragraph{What this does and does not rule out.}
With unit weights, $N=\ell$ and the ordinal bit bound $B$ is constant.
A materialized dynamic programme having one scalar entry for every
exact suffix-quotient state therefore has exponentially many entries;
it cannot be a polynomial-state repair inside the shared-transfer
compiler's $O(\ell^2)$-state interface. In particular, adding one or
any fixed number of $O(\ell)$-valued match coordinates cannot restore
that literal common-child semantics.

The conclusion is not an exponential-space lower bound for storing
one state, which may simply be a word of $O(\ell)$ bits, nor a lower
bound for every algorithm counting enclosing bracelets. It does not
exclude compressed aggregate states that do not represent individual
suffix continuation, nonlinear symbolic recurrences, counting
noncanonical rooted words with symmetry correction, or the independent
two-sided automaton/Burnside construction. Even a full-rank matrix can
have a succinct description and an easily computed sum. For the displayed family, the total is
$2^m(2^m+1)/2$ despite its full-rank completion matrix. The present
coupled automaton tests a rotation-invariant language against the
fixed threshold, rather than testing whether each word is its own
canonical representative. Thus the current sparse oracle remains valid; the obstructed target is a
polynomial-size deterministic or linear repair of the \emph{literal
canonical-suffix tree}, not polynomial bracelet indexing itself.

\paragraph{The prescribed order matters.}
The obstruction uses a cut at which the whole block $Y$ is known
before any of its left-completion block $X$ is exposed.
For the restricted family in (ER4), a different variable order
has a much smaller representation. Read the most-significant
symbols in the order
\[
 X_1,Y_1,X_2,Y_2,\ldots,X_m,Y_m.
\]
At a pair boundary retain only whether the prefixes read so far
satisfy $X<Y$, $X=Y$, or $X>Y$. If they are equal, the next
intermediate state also stores the one pending symbol $X_j$;
otherwise the established comparison persists. There are at most
three states at pair boundaries and four intermediate states,
so this ordered branching programme has constant width and
$O(m)$ total nodes. It accepts precisely $X\le Y$.

Thus the displayed comparison subfamily cannot establish an
exponential bound for every variable order. This observation
does not supply a small ordered branching programme for the
whole enclosing-word language, where the locations of competing
rotations are not fixed in advance. Nor does it preserve the
source's prescribed suffix-tree interface. The phrase
\emph{prescribed suffix-first order} is therefore essential to
the proved scope. As usual, the $2^m$ lower bound counts distinct
residual functions, including a constant accepting residual
on the restricted comparison inputs; a reduced OBDD may send
that case directly to a terminal rather than retain an internal
node at the next variable level.

\paragraph{The bound is not an exact state count.}
The theorem selects $2^m$ distinguished tails from the complete
anchored language. There can be other residuals at the same cut.
Exact finite enumeration gives the following numbers of
\emph{nonempty} residuals over all suffixes $u\in\Sigma^{m+4}$,
where $\Sigma=\{a,b,c,d\}$, $p=ab$, $v=ac^{2m+5}$ and
\[
 \mathcal R_p(u)=\{h\in\Sigma^m:
 phu=\operatorname{can}_C(phu)<v
 \le\operatorname{can}_C((phu)^R)\}.
\]
All letters have weight one, and the right enclosure boundary is weak.
The completion alphabet is the full $\Sigma$, not just $\{b,c\}$:
\[
\begin{array}{c|rrrr}
 m&1&2&3&4\\\hline
 \text{length }\ell&8&10&12&14\\
 \text{live suffixes}&220&780&2692&9220\\
 \text{distinct nonempty residuals}&4&15&72&302\\
 \text{proved subfamily lower bound}&2&4&8&16
\end{array}
\]
An empty residual is also present in every instance. These are
computed finite counts, not a general formula, an asymptotic
growth rate, or a strengthening of the theorem for all $m$.
They illustrate why the proof states a lower bound rather than
the size of the minimal full-language quotient.
If $C_m$ denotes this number of nonempty residuals, the elementary
general bounds are $2^m\le C_m\le4^{m+4}$: the lower bound is
the theorem's family, and the upper bound is the number of suffixes.
No sharper general formula is established here.

\paragraph{Classical finite-state ingredients and their limits.}
The reset-block structure already appears explicitly in
Kociumaka--Radoszewski--Rytter's necklace-ranking automaton
\cite[Section~4]{KRR2016}. The renewal calculation above lifts such
blocks to matrices so that the second orientation is retained;
the determinant and first-return identities themselves are classical.
Their Corollary~21 constructs a small automaton for a language defined
by comparison with a fixed self-minimal threshold. Fact~19 then relates
it to a cyclic threshold test by reading a doubled word. This does not
recognize the different condition that an arbitrary input word is
itself its least rotation, and does not contradict the residual lower
bound above. More generally, the dependence of decision-diagram size
on the order of the variables is already explicit in
\cite[Section~3.2]{Bryant1986}; that example uses paired conjunctions,
rather than this comparison predicate. Standard subfunction and
communication arguments are treated in \cite[Chapters~3--5]{Wegener2000}.
Small-width representations for bounded-coefficient comparisons also
predate this work \cite[Definition~4 and Lemma~2]{Sawitzki2007}; the
explicit paired-order construction above is self-contained. Our family
embeds an elementary lexicographic comparison into this particular
canonical-tail language; we make no claim of a new general
state-lower-bound technique.
Dihedral periodic-point counting from finite matrices also predates
bracelet ranking: Kim, Lee and Park give shift/flip fixed-point
formulas, with the odd and even reflection cases separated
\cite[Theorems~2.2 and~3.2]{KimLeePark2003}.
Their general block representation does not control the state count
for the present implicit threshold alphabet, so it is contextual
prior art rather than a quoted algorithm with the present bounds.
These precedents further restrict a possible contribution to the
complete oracle construction and its proved resource accounting.

\subsubsection{Further graph and generation precedents}
\label{sec:bracelet-graph-precedents}

\paragraph{The graph representation is also prior art.}
Karim--Sawada--Alamgir--Husnine explicitly represent a unicyclic graph as
a bracelet of rooted trees. Their introduction partitions the total size
into tree sizes, identifies repeated rooted-tree types with the same
symbol, and generates fixed-content bracelets
\cite[Introduction]{KSAH2013}. Their CAT bound is for the
fixed-content bracelet generator. This supplies the representation and
a generation antecedent, rather than the arbitrary-threshold implicit
index with bit costs used here. For our background application, the
remaining obligations are the degree-cap root capacities, the cycle-length
restriction for simplicity and bipartiteness, and composition with free
trees and component multisets. Their compatibility must be proved even
though the rooted-tree bracelet representation itself is classical.

\paragraph{A later generation result has a different contract.}
Gabri\'c and Sawada give constant-amortized-time colexicographic generation
of necklaces with a bound on the sum of numeric letters
\cite[Section~4.3, Corollary~18]{GS2026colex}. This is relevant to the
restricted-generation literature, but does not state weighted implicit
bracelet rank/unrank. It is not used as a premise of the present proof.

\subsection{Undirected indexing with arbitrary backgrounds}
\label{sec:undirected-background-index}

We now remove the positive-excess condition on each individual component.
Throughout this appendix graphs are finite, simple, undirected and
unlabelled. For a connected component $C$, write
$e(C)=|E(C)|-|V(C)|$, and define
\[
 \kappa(G)=\sum_{C\in\operatorname{Comp}(G)}\max(e(C),0).
\]
Every nonempty connected graph is a tree, a unicyclic graph, or has
positive excess. These are intrinsic, disjoint alternatives. Accordingly,
\begin{equation}
 G=G_+\mathbin{\dot\cup}H,
 \qquad H\in\mathcal B_\Delta
   :=\operatorname{MSET}(\mathcal F_\Delta+\mathcal U_\Delta),
 \label{eq:undirected-background-split}
\end{equation}
where $G_+$ consists of the positive-excess components,
$\mathcal F_\Delta$ consists of free trees, and $\mathcal U_\Delta$
consists of connected simple unicyclic graphs. A missing degree cap means
that all degrees are allowed. For the bipartite version use only even
cycle lengths in $\mathcal U_\Delta$. The plus sign between the component
classes is a disjoint union of alphabets, with a type tag.

\paragraph{The component alphabet and its order.}
Fix a size limit $N=\max(1,n)$. Lemma~\ref{lem:free-tree-index}
provides the size-$s$ tree count $f_s$ and its centroid-first index.
Corollary~\ref{cor:unicyclic-component-oracle} provides the unicyclic
count $u_s$ and its cycle-length-first, least-bracelet index. In particular,
the latter alphabet counts each rooted tree at a cycle vertex including
that vertex. Its root has capacity $\Delta-2$ and its other vertices
have capacity $\Delta-1$. This differs from the free-tree centroid,
whose capacity is $\Delta$.

Order the combined component alphabet first by size, then by the tag
``tree before unicyclic'', then by its within-type index. Its grade size
is $c_s=f_s+u_s$, for $s\ge1$, and $c_0=0$. A numerical token identifies
the size, type and rank by subtracting cumulative grade counts and $f_s$.
All its count, rank and unrank operations are polynomial-bit operations,
uniformly in an input degree cap normalized to $0\le\Delta\le N-1$.
Neither component alphabet is listed.

\paragraph{A background is one letter, not a growing vector of slots.}
For an ordinal threshold $L$ in this combined alphabet let $c_s(L)$
be the number of size-$s$ component letters with ordinal at least $L$.
Size-first order makes these counts simple interval intersections. Put
\begin{equation}
 H(R,L)=[z^R]\prod_{s=1}^{N}(1-z^s)^{-c_s(L)}.
 \label{eq:background-mset-tail}
\end{equation}
The count at size $R$ is $b_R=H(R,0)$. In particular $b_0=1$:
the empty graph is one background letter, whereas it is not a component
letter. This distinction is needed at $k=0$ and at empty background.

Within a fixed background size, use the lexicographic order of the
nondecreasing word of component ordinals. Lemma~\ref{lem:mset-index}
applies directly. More explicitly, if the residual weight is $R>0$,
the current lower bound is $L$, and the next letter is $a\ge L$, its
preceding-block count is
\[
 H(R,L)-H(R,a).
\]
Removing one copy of the minimum component proves the continuation identity
\[
 H(R,a)-H(R,a+1)=H(R-\wt(a),a).
\]
Binary search for the next ordinal and recursive subtraction therefore
rank and unrank the whole multiset. Components are decoded only after
their numerical tokens have been selected. Because each component has
positive size, there are at most $N$ selected components. There is no
division by a component factorial: repeated isomorphic components are
already counted by the multiset coefficients.

For clarity, the factor of weight $s$ in
\eqref{eq:background-mset-tail} is evaluated as
\[
 \sum_{t=0}^{\lfloor R/s\rfloor}
       \binom{c_s(L)+t-1}{t}z^{st},
\]
with only the constant term when $c_s(L)=0$. A one-dimensional
coefficient table suffices. The degree cap does not add resource axes,
and the number of graph components does not add slots to the outer
group action. The fixed number of child-count axes inside the rooted-tree
oracles was already charged in their uniform bounds.

\begin{theorem}[Undirected indexing with arbitrary tree and unicyclic backgrounds]
\label{thm:undirected-background-index}
For prescribed $n,k\ge0$, the isomorphism classes of simple undirected
graphs with $n$ vertices and $\kappa(G)=k$ admit count, rank and unrank in
\[
 2^{O(k\log(k+1))}\operatorname{poly}(n+1)
\]
bit time and bit space. The polynomial exponent is absolute and independent
of $k$. The same conclusion holds with an input maximum degree and with a
bipartiteness requirement, separately or together; the exponent is also
independent of that degree bound. Reading the original input encoding is
charged separately.

For the unrestricted or degree-capped version the order is canonical
positive-excess multikernel first, then lexicographic order of the canonical
signed decoration vector with the entire background as one fixed final
slot. Its background alphabet has the order just specified. For the
bipartite version an edge-parity-pattern orbit is inserted between the
kernel and the decoration vector, as in the earlier signed application.
These are prescribed orders on graph isomorphism classes.
\end{theorem}
\begin{proof}
For $k>0$, extract the multikernel of $G_+$ as in
Lemma~\ref{lem:undirected-kernel}. It has at most $2k$ vertices and
$3k$ edges. The sum of the positive component excesses is preserved by
deleting attached trees and suppressing degree-two paths. Hence its
catalogue, its signed incidence-compatible automorphism group, and its
vertex and edge decoration alphabets are exactly those used in
Theorem~\ref{thm:undirected-index}. The original graph is simple precisely
under the same conditions: loop words have length at least two and each
nonloop parallel bundle has at most one empty word. Adding disjoint
background components introduces no new collisions.

Adjoin one new slot, fixed pointwise by the kernel group, for $H$.
Give this slot a distinct type, alphabet $\mathcal B_\Delta$, and the
identity involution. Every background letter is therefore of fixed
kind $\mathrm F$, and there are no paired letters of kind $\mathrm P$.
Its grade counts are $(b_R,0)$. Its orbit-token rank and unrank are just
the multiset index above, including the unique weight-zero letter.
Thus all the hypotheses of Theorem~\ref{thm:signed-index} are supplied,
not merely the ability to recognize background isomorphism.
The total number of slots is at most $5k+1$.

The signed finite-slot prefix count now uses a single total-vertex
weight for the core decorations and background together. A separate
enumeration over all vectors of component sizes or slot weights is not
needed. In particular, the index is not implicitly reordered by background
size before the other decoration entries. The background grade is chosen
where its final slot occurs in the declared tuple order.

The decomposition \eqref{eq:undirected-background-split} is intrinsic:
an isomorphism preserves component size and edge count and cannot exchange
a positive-excess component with a tree or a unicyclic component.
Isomorphisms among the components of $G_+$ are already represented by
the possibly disconnected kernel's joint signed group. Isomorphisms among
the components of $H$ are exactly those of its multiset. These facts,
the kernel-decoration bijection, and the fixed last slot establish a
bijection between admissible signed tuple orbits and the graph classes
in the theorem.

To rank an actual graph, find its connected components and split them
by excess. Extract the decorated multikernel of $G_+$, transport it to
the canonical kernel representative, and normalize its decoration tuple
under the signed group. Find the centroid or the unique cycle of each
component of $H$, rank its tree or bracelet code, and sort the resulting
component tokens. The multiset oracle gives the background token.
Different kernel transports differ by a group element and do not alter
the canonical tuple. Unranking reverses these operations: unrank the
tuple, expand its kernel decorations, decode its background multiset,
and take their disjoint union. Both operations are defined on the actual
unrooted, unoriented graph class.

For a degree cap, use the capped alphabets of the positive-excess
application together with the capped background oracles proved above.
Every vertex degree is then checked in its own component construction.
For bipartiteness, use only even cycles in the background. In the positive
part use the feasible edge-parity-pattern orbits and their stabilizers
from the signed bipartite corollary. Append the same fixed background
slot after that split. Colouring feasibility is tested without counting
choices of colours, so there is no extra factor of two per component.
The additional parity-pattern work depends only on $k$.

If $k=0$, the positive part is empty and there is one empty kernel,
with the single background slot. Thus the same construction indexes
all unlabelled pseudoforests, including the empty graph at $n=0$.
For $\Delta=0$ its only connected background type is the singleton;
for $\Delta=1$ it consists of singletons and single edges. For
$\Delta=2$ it consists of paths and cycles of length at least three,
with only even cycles in the bipartite version. A positive-excess
component is impossible for every $\Delta\le2$, so when $k>0$
those inputs have count zero. At $n=0$ likewise only $k=0$ is possible.

It remains to verify that these compositions are uniform polynomial
operations. The capped rooted-tree tables have a fixed number of resource
axes, independent of the cap; their grade counts are at most $4^s$, since
each unlabelled rooted tree has a plane rooted-tree representation.
Thus the ordinal bit lengths are $O(N)$ and the time, space and encoding
bounds have fixed polynomial exponents independent of the degree cap.
These are the uniform premises required by the explicit interface-cost
ledger in Appendix~\ref{sec:weighted-bracelet-oracle}, not merely
polynomiality separately for each cap. The free-tree and bracelet
constructions, followed by the one-dimensional multiset formula, preserve
this uniformity. Every size-$s$ component or background
class is a class of simple graphs, so its count is at most
$2^{\binom{s}{2}}$ (with the harmless singleton convention at small
sizes). Consequently grade ordinals have $O((N+1)^2)$ bits.
Intermediate multiset coefficients and binomial arguments also have
polynomial bit length: a residual object contains at most $N$ positive
weight letters, each selected from an alphabet with polynomial-bit
cardinality. The number of coefficient-table resource axes is constant.
Binary search and final decoding make only polynomially many calls to
these oracles; recursive tree decoding visits only the selected vertices.

All further group and template work is bounded by
$2^{O((5k+1)\log(5k+2))}=2^{O(k\log(k+1))}$ for $k\ge1$,
with a constant bound at $k=0$. The signed theorem performs polynomial
weight convolutions over these parameter-bounded templates, rather than
a table with a separate weight dimension for each slot. Its polynomial
degree therefore remains independent of $k$. No exact degree $9$, $10$
or $12$ from the directed cost ledger is transferred to this construction:
the bracelet oracle has a different, deliberately conservative cost.
This proves the asserted time and space bounds.
\end{proof}

\paragraph{What has and has not been extended.}
If $t(G)$ is the number of tree components, then
\[
 |E(G)|-|V(G)|=\kappa(G)-t(G).
\]
Thus the parameter used here is net excess plus the number of tree
components; it is not net excess alone. Adding arbitrarily many isolated
vertices keeps $\kappa$ unchanged. Proposition~\ref{prop:net-excess-gi}
about fixing net excess therefore does not conflict with this theorem.
The theorem extends the graph class of the earlier signed application;
it asserts neither a linear-delay generator nor ordinary adjacency-array
lexicographic ranking.

Free-tree and bracelet indexing, multiset composition, graph substitution
and finite-group splitting have classical
antecedents~\cite{Wilf1989Update,AGPD2021,Adamson2021,Molinero2005,GJ2000};
see also Appendix~\ref{sec:e6-prior-derivation}. Once the tree and unicyclic
component oracles are available, adding the background as one fixed slot
is a short composition. The work verified here is the implicit weighted
dihedral oracle and its compatible signed index and uniform bit bounds.
The same-contract adaptation in Appendix~\ref{sec:old-method-graph-contract}
supplies a qualitative comparison. Historical priority and superiority
over optimized adaptations remain unestablished; the quantitative
comparison here is with the explicit dense baseline.

\subsection{Explicit bit costs for the full undirected application}
\label{sec:ref-undirected-cost}

We now account for the numerical costs of
Theorem~\ref{thm:undirected-background-index}, including its arbitrary
tree and unicyclic background. This calculation uses the actual free-tree,
word-reversal and bracelet oracles. It does not transfer the directed
application's exponents to different alphabets.

Put $x=n+2$ and $F(k)=2^{O(k\log(k+1))}$, allowing different absolute
constants in different occurrences. We use schoolbook integer arithmetic.
The input reading cost $\lambda$ is stated separately. A degree cap is
normalized to $0\le\Delta\le n-1$ when $n\ge1$; its original binary
encoding is included in $\lambda$. All estimates below concern bit time
and working bits, including a decoded output and excluding read-only input.

\begin{theorem}[A concrete uniform degree for undirected E6]
\label{thm:ref-undirected-explicit-cost}
For simple unlabelled undirected graphs on $n$ vertices with
\[
 \kappa(G)=\sum_{C\in\operatorname{Comp}(G)}
               \max(|E(C)|-|V(C)|,0)=k,
\]
fresh count, rank and unrank computations have respective bit-time bounds
\[
 O\bigl(\lambda+F(k)x^5\log x\bigr),\qquad
 O\bigl(\lambda+F(k)x^7\bigr),\qquad
 O\bigl(\lambda+F(k)x^8\bigr),
\]
and use $O(F(k)x^4)$ working bits. The same bounds hold with an input
maximum-degree cap and with a bipartiteness requirement, separately or
together. Their polynomial degrees are independent of $k$ and the cap.
The order is exactly the kernel/parity-pattern/signed-decoration order
of Theorem~\ref{thm:undirected-background-index}, with its specified
free-tree, bracelet and background orders.

For fixed $n,k$ and restrictions, the reusable preprocessing costs
$O(\lambda+F(k)x^5\log x)$ time. After it, a count computation costs
$O(F(k)x^4)$, a rank query costs $O(\lambda_G+F(k)x^7)$, and an unrank
query costs $O(\lambda_r+F(k)x^8)$. All kernel-block counts may also be
cached within the preprocessing bound; a repeated count then only reads
and writes that integer.
\end{theorem}

\paragraph{One common integer-length bound.}
Lemma~\ref{lem:weighted-bit-bound} applies here with absolute constants.
Unrestricted rooted-tree counts are at most $4^w$ at size $w$.
Words of such trees of total weight $w$ number at most $8^w$:
each composition of $w$ contributes at most $4^w$, and there are at
most $2^{w-1}$ compositions. Reversal and dihedral representatives
are subsets of these words. A free tree can be represented by a rooted
tree, so its count is also at most $4^w$. Thus $16^w$ bounds the
disjoint tree/unicyclic component alphabet, and $32^w$ bounds its
multisets by encoding each as its sorted component word.

Caps, parity restrictions, ordinal tails and partial nonnegative
products only select subsets of these classes. The word-transfer
intermediates have the same weight-based bound, with at most polynomial
factors for states or trace summands. Consequently all base-oracle counts,
ordinals and truncated intermediate coefficients have $O(x)$ bits.
Binomial coefficients are evaluated by interleaving multiplication and
exact division; the numerator immediately before a division adds only
the divisor's $O(\log x)$ bits. Actual graph or tree encodings need not
have linear length: we use the separate bound $E=O(x^2)$.

\paragraph{Reusable rooted-tree and free-tree counts.}
Assume first $\Delta\ge1$ and put $d=\Delta-1$. The common branch
alphabet is $\mathcal U_d$, with every vertex having at most $d$
children. Incrementally form
\[
 T_j(z,y)=\prod_{i=1}^{j}(1-yz^i)^{-a_i},
 \qquad a_i=|\mathcal U_{d,i}|,
\]
truncated at vertex and child counts at most $n$. Before inserting
factor $j$, its exponent is known from the coefficient of size $j-1$
in $T_{j-1}$ with at most $d$ children. Prefix sums in the child-count
coordinate of the completed table provide every root capacity at once.
These include capacity $\Delta-\deg_K(v)$ at a kernel vertex,
$\Delta-2$ at an internal path or cycle vertex, and $\Delta$ at a
free-tree centroid. The nonroot capacity remains $d$.

Each weight-$j$ binomial factor has at most $\lfloor n/j\rfloor$
nonconstant terms. The two-resource estimate of
Lemma~\ref{lem:harmonic-mset-cost} therefore gives
$O(x^3\log x)$ arithmetic operations, hence $O(x^5\log x)$ bit time
and $O(x^3)$ bits of storage. No separate Euler product is needed for
each root capacity.

The same stream of prefix products supplies all unique-centroid counts.
At stage $j$, extract the coefficients for total free-tree sizes
$2j+1$ and $2j+2$, summing child counts at most $\Delta$.
Indeed their allowed branch-size bound is exactly
$\lfloor(w-1)/2\rfloor=j$. Stage $j=0$, before inserting any factor,
supplies sizes one and two: their unique-centroid counts are one and
zero. For even $w$, add the bicentroid count
$\binom{a_{w/2}+1}{2}$. Keep only the current product and the extracted
counts. Thus all free-tree counts fit in the same $O(x^5\log x)$ time
bound; there is no extra factor of $n$ for separately constructing
the centroid product at every size.

\paragraph{Scalar totals for words and unicyclic components.}
Let $A(z)=\sum_{w\ge1}a'_wz^w$ count the attached rooted-tree alphabet
with capacities $(\Delta-2,\Delta-1)$, when $\Delta\ge2$.
Compute $A(z)^h$, $0\le h\le n$, once, truncated at degree $n$.
Repeated naive convolution costs $O(x^3)$ arithmetic operations and
$O(x^5)$ bit time. The all-word count at length $\ell$ is supplied
by $A(z)^\ell$. Palindrome counts at lengths $2h$ and $2h+1$ are
supplied respectively by
\[
 A(z^2)^h,\qquad A(z)A(z^2)^h.
\]
The number of two-element reversal orbits is half the difference
between all words and palindromes, coefficient by coefficient.
Store these counts by both total weight and letter length. Selecting
length at least two for loop words, or a prescribed length parity,
then only sums cached entries. In particular, a one-letter word with
a large tree is not accidentally admitted as a loop decoration.

The scalar dihedral Burnside calculation similarly gives every
unicyclic length block within $O(x^3)$ arithmetic operations and
$O(x^5)$ bits of time. It uses $A(z^2)^h$ and
$A(z)^2A(z^2)^{h-1}$ for the two even reflection types, and the odd
formula above. Retain lengths at least three, and only even lengths
for the bipartite version. None of these grade-count computations
calls a threshold-ranking algorithm.

After combining the free-tree and unicyclic counts, the one-resource
background Euler product costs $O(x^2\log x)$ arithmetic operations,
or $O(x^4\log x)$ bit time. Together with the finite kernel and signed
group catalogues, all reusable counts therefore fit in
$O(F(k)x^5\log x)$ preprocessing time.

\paragraph{Queries and decoding.}
The relevant bounds after those tables are available are
\[
\begin{array}{l|c|c}
 \text{alphabet or query}&\text{rank/query time}&\text{unrank time}\\\hline
 \text{two-resource tree tail}&O(x^5\log x)&\text{not applicable}\\
 \text{rooted-tree family or free tree}&O(x^6\log x)&O(x^7\log x)\\
 \text{fixed-length word interval query}&O(x^5)&\text{not applicable}\\
 \text{word reversal-orbit letter}&O(x^6\log x)&O(x^7\log x)\\
 \text{unicyclic component}&O(x^7)&O(x^8)\\
 \text{one-resource background tail}&O(x^4\log x)&\text{not applicable}\\
 \text{whole background letter}&O(x^7)&O(x^8).
\end{array}
\]
Here a rooted-tree family has total size at most $n$, rather than $n$
unrelated trees each of size $n$.

For tree multisets there are at most $n$ selected children across the
entire recursive forest. Ranking needs $O(n)$ tail queries, and unranking
needs $O(n^2)$, since the grade ordinals have $O(n)$ bits. We retain this
bound: even though there are only $n$ recursive child choices, their
subtree weights can sum to $\Theta(n^2)$ on a path. The flat-word
weight-aware lemma cannot simply replace that sum by $n$.
The same reasoning applies at the unique centroid; its branch-size
bound stays the one specified by the original free-tree size. The
bicentroid's unordered-pair calculation is smaller than these bounds.
Actual children are decoded only after their numerical tokens have
been selected.

For a reversal-word interval query, the two-state comparison recurrence
has $O(\ell)$ pair steps, each with $O(x^2)$ arithmetic work. The
$O(x)$-bit bound gives $O(x^5)$ bit time. A word rank needs $O(n)$
such queries. Lemma~\ref{lem:weight-aware-unrank} also bounds its
unranking by $O(n)$ interval queries, since its selected letter weights
sum to at most $n$ and each rooted-tree grade is exponentially bounded.
The numerical part costs $O(x^6)$; decoding the selected rooted-tree
family still costs $O(x^7\log x)$ and dominates it. Thus the displayed
word-orbit unrank row is unchanged. No unrelated worst-case tree is
charged separately at every word position.

For bracelets, the forward-reset renewal computation, including
its sparse tail-difference blocks, costs $O(x^7)$ bits for a fixed-length
threshold over this rooted-tree alphabet and $O(x^4)$ working bits.
The cycle recurrence~\eqref{eq:cycle-renewal-trace} treats one orientation;
the bracelet threshold used here enforces both orientations through
the tensor indicator and its separate reflection counts.
A component rank needs one such query after encoding its attached trees.
The selected letter weights sum to the component size, and
Lemma~\ref{lem:weight-aware-unrank} reduces unranking to $O(n)$
threshold queries. Hence its numerical cost is $O(x^8)$; the
$O(x^7\log x)$ selected-tree decoding is smaller. The length block
is chosen from cached scalar counts. This proves the unicyclic row,
including the two small reflection action cases in the oracle even
though the graph application only retains $\ell\ge3$. The refinement
uses exponential graph-alphabet grades; it does not change the
generic $B$-dependent weighted-bracelet bound.

The background's own multiset selection needs $O(n)$ tail queries for
rank and, by Lemma~\ref{lem:weight-aware-unrank}, also $O(n)$ for
unrank. Its components form a flat size-first word with exponentially
bounded grades and positive selected sizes $w_i$ satisfying
$\sum_iw_i\le n$. Empty grades are handled by cumulative ordinal
boundaries, so numerical selection never requires decoding a trial
component. Invoke each selected component oracle with its local size
cutoff $w_i$ and truncate redundant capacities to that local size.
The size-first ordinal order is unchanged by this truncation. For every
fixed $a\ge1$,
\[
 \sum_i w_i^a\le n^a,\qquad
 \sum_i w_i^a\log(w_i+2)\le n^a\log(n+2).
\]
Thus the total component rank and decoding costs are $O(x^7)$ and
$O(x^8)$, respectively. In particular one must not multiply the global
worst-case unicyclic cost by the number of selected components.

\paragraph{The signed finite-slot engine and space.}
The orbit alphabets now have cached grade-count cost $C_{\rm c}=O(x)$,
rank cost $C_{\rm r}=O(x^7)$, unrank cost $C_{\rm u}=O(x^8)$,
grade-count bit bound $L=O(x)$, and encoding bound $E=O(x^2)$.
The background involution is the identity, so all its letters have
fixed kind; its unique empty letter is included directly at weight zero.
There are at most $5k+1$ slots. The signed templates, signed group,
kernel catalogue and bipartite parity-pattern work contribute only
$F(k)$. Substitution into the explicit signed version of the finite-slot
bound gives $O(F(k)x^4)$ for one prefix count and $O(F(k)x^5)$ for
the numerical selections in tuple unranking. These are dominated by
the displayed base-oracle bounds and preprocessing.

The engine uses $O(F(k)x^3)$ bits, the rooted and scalar power tables
use $O(x^3)$ bits, and the background tail table uses $O(x^2)$ bits.
The bracelet working vectors use $O(x^4)$ bits. Reuse one temporary tail
table at a time and discard it before recursive decoding; the recursion
stack stores selected tokens, not a stack of full dynamic-programming
tables. Adding the decoded output and cached kernel-block counts gives
the stated $O(F(k)x^4)$ space bound.

For $\Delta=0$ only singleton background components are possible;
for $\Delta=1$ the only types are singletons and edges. For $\Delta=2$
there are paths and cycles, with even cycles in the bipartite case.
No positive-excess component exists at any of these caps, so $k>0$
is rejected directly. At $n=0$ only the empty graph with $k=0$ is
possible. These direct cases avoid negative child capacities and do
not affect the bounds. Out-of-range ranks are rejected after comparison
with the count. This proves Theorem~\ref{thm:ref-undirected-explicit-cost}.

\paragraph{Scope of the improvement.}
The result supplies explicit degrees for this complete undirected
interface, including the background. The scalar Burnside formulas,
centroid split, word comparison, multiset products and signed group
reduction are established ingredients. The bounds improve the deliberately
coarse evaluation previously given in this note; they assert neither
optimality nor historical priority for the resulting graph index.

\clearpage

\normalsize
\section{Further worked examples}
\label{app:examples}
\subsection{E4 in one family: every projected state already represents an output}
\label{sec:e4-projection-walkthrough}

The improvement is easiest to see in a family with positive excess and
all the optional restrictions present. Let $J(L,S)$, $L\ge S\ge1$, have
four distinguished vertices $b,b',r,r'$ and the five arcs
\[
 b\to b',\quad b'\to b,\quad b\to r,\quad
 r\to r',\quad r'\to r.
\]
Attach two disjoint directed paths of lengths $L$ and $S$ into $r$;
length counts their new vertices. Thus $J(L,S)$ has $4+L+S$ vertices,
is weakly connected and loopless, and satisfies
\[
 e_+(J(L,S))=1,\qquad \max d^-\le4,\qquad \max d^+\le2.
\]
Only $b$ has outdegree two. The two pendant paths are the only ordinary
source chains, and exchanging equal-length paths is an automorphism.

\paragraph{The ordinary forest contains long stretches below the target size.}
Use the connected parent $P$ and the capped preferred extension $E$ from
Appendix~\ref{sec:de4-capped-rays}, with caps $4$ and $2$. On this family,
$P$ deletes the tip of a longest source chain and $E$ prepends a vertex
to one. Consequently
\[
 P(J(L,S))\cong J(L-1,S)\quad(L>S),\qquad
 E(J(L,S))\cong J(L+1,S).
\]
The second formula also holds when $L=S$, because the two choices are
isomorphic. Put $B_s=J(s,s)$. For $s\ge2$,
\[
 P(B_s)\cong J(s,s-1)=E(B_{s-1}),\qquad
 E(P(B_s))\cong J(s+1,s-1)\not\cong B_s.
\]
Thus $B_s$ is a base, and its projected parent is $Q(B_s)=B_{s-1}$.
The same base property holds at $s=1$: deletion leaves one length-one
path, which $E$ lengthens rather than replacing by two paths.

For target size $n$, following the preferred ray from $B_s$ one step
at a time requires $n-4-2s$ extensions to reach its size-$n$ member.
The unique ordinary-forest path between $J(n-5,1)$ and $J(n-6,2)$,
for $n\ge8$, has $2n-14$ edges; its lowest common ancestor is $J(2,1)$,
of size seven. All its internal nodes have fewer than $n$ vertices.
This is a structural illustration, not a claim that these two graphs
are consecutive outputs in the full traversal or a lower bound on
every possible enumeration algorithm. It shows why correctness of a
canonical parent does not itself bound the work between target-size
outputs. Prolongability ensures that a target output exists below a
state; it does not turn that state into an output.

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.60\textwidth}\centering
\begin{tikzpicture}[>=Stealth,x=.94cm,y=.83cm,
 every node/.style={font=\small,inner sep=2pt}]
\node (b1) at (0,0) {$B_1$};
\node (e1) at (1.5,0) {$J(2,1)$};
\node (d1) at (3,0) {$\cdots$};
\node[draw,rounded corners] (o1) at (4.7,0) {$J(7,1)$};
\node (b2) at (0,-1.25) {$B_2$};
\node (e2) at (1.5,-1.25) {$J(3,2)$};
\node (d2) at (3,-1.25) {$\cdots$};
\node[draw,rounded corners] (o2) at (4.7,-1.25) {$J(6,2)$};
\node (b3) at (0,-2.5) {$B_3$};
\node (e3) at (1.5,-2.5) {$J(4,3)$};
\node[draw,rounded corners] (o3) at (4.7,-2.5) {$J(5,3)$};
\node[draw,rounded corners] (b4) at (0,-3.75) {$B_4=J(4,4)$};
\draw[->] (b1)--(e1); \draw[->] (e1)--(d1); \draw[->] (d1)--(o1);
\draw[->] (b2)--(e2); \draw[->] (e2)--(d2); \draw[->] (d2)--(o2);
\draw[->] (b3)--(e3); \draw[->] (e3)--(o3);
\draw[->] (e1)--(b2); \draw[->] (e2)--(b3); \draw[->] (e3)--(b4);
\end{tikzpicture}\\[1mm]
\small Ordinary forest: only the boxes have size twelve.
\end{minipage}\hfill
\begin{minipage}[t]{.37\textwidth}\centering
\begin{tikzpicture}[>=Stealth,x=1cm,y=.83cm,
 every node/.style={font=\small,inner sep=2pt}]
\node[draw] (b1) at (0,0) {$B_1$};
\node[draw] (b2) at (0,-1.25) {$B_2$};
\node[draw] (b3) at (0,-2.5) {$B_3$};
\node[draw] (b4) at (0,-3.75) {$B_4$};
\draw[->] (b1)--(b2); \draw[->] (b2)--(b3); \draw[->] (b3)--(b4);
\node[anchor=west] at (.45,0) {$\mapsto J(7,1)$};
\node[anchor=west] at (.45,-1.25) {$\mapsto J(6,2)$};
\node[anchor=west] at (.45,-2.5) {$\mapsto J(5,3)$};
\node[anchor=west] at (.45,-3.75) {$\mapsto J(4,4)$};
\end{tikzpicture}\\[1mm]
\small Projected forest: every box gives one size-twelve output.
\end{minipage}
\caption{A slice of the same excess-one search at target size twelve.
Arrows point from parent to child; horizontal arrows on the left follow
preferred extensions. Other children exist and are omitted in both panels.
The projected child list must also retain exits occurring late along a
contracted ray.}
\label{fig:e4-projection-walkthrough}
\end{figure}

\paragraph{Changing the search object removes the withheld outputs.}
The projected state is the base $B_s$, and its output is
\[
 \Phi_n(B_s)=E^{\,n-|V(B_s)|}(B_s)
            \cong J(n-4-s,s).
\]
It has exactly $n$ vertices and still satisfies excess one, looplessness,
connectedness and both degree caps. Distinct $s$ give different path-length
pairs and hence different outputs. In the general construction, the
identity $P\circ E=\mathrm{id}$ proves the corresponding bijection;
this family only makes it visible. The long ray is materialized in one
batch, not by repeating a full canonization after every inserted vertex.

Every visited projected node is now an output. Alternating output on
even-depth entry and odd-depth exit prevents an unreported climb through
many ancestors. On the four-node path shown on the right, if $B_1$ is
assigned even depth, the illustrative output order is
\[
 \Phi_n(B_1),\quad\Phi_n(B_3),\quad
 \Phi_n(B_4),\quad\Phi_n(B_2).
\]
This is the traversal of the displayed path alone, not four claimed
consecutive outputs of the complete forest. In the full forest,
Lemma~\ref{lem:e4-alternating-all-output} proves the relevant uniform
statement: at most two parent and two child queries separate outputs,
also accounting for entry and exhaustion within a tree.

\paragraph{Contraction alone would not prove quadratic delay.}
Finding the children leaving a long ray could require scanning a full
$O(n+k)$ inverse list at each of $O(n)$ levels. The late-child lemmas
prevent this extra factor: after a constant number of initial levels,
only one possible fork needs testing per source-ray level. Thus a
projected child query uses $O(n+k)$ candidate tests in total, each costing
$O_k(n)$ for construction, canonization and the parent test. This gives
$O_k(n^2)$ per query. Base selection and explicit output construction
cost $O_k(n)$; the finite root search has parameter-only cost.

Only the current base, a departing-child key, a constant number of
candidate buffers and one projected-depth parity bit are retained.
The traversal therefore uses $O_k(n)$ working words, rather than storing
the projected forest or all its children. These compatible bounds,
together with the output bijection, establish the full-delay claim.
They would not follow merely by filtering a general canonical listing
for exact size, exact excess or connectedness. Nor does the present
analysis remove the remaining quadratic candidate-testing cost to give
$O_k(n)$ delay.

\subsection{Worked examples of the two algorithmic interfaces}
\label{sec:worked-interfaces}

\paragraph{E4: which parent is being used?}
The reduction forest and its projections are different search objects.
The following names are explanatory; the appendices use $Q$ locally for
the appropriate projected parent. The reduction parent $P$ also has a
specified variant when both degree caps are imposed.
The connected maps concern nonempty graphs and, when degree caps are
imposed, positive caps; the zero-cap singleton cases are handled separately.
\begin{center}
\begin{tabular}{@{}P{.22\textwidth}P{.71\textwidth}@{}}
\toprule
Map & Domain and role \\
\midrule
$P$ & One canonical legal reduction of the current graph. It lowers
vertex count and preserves excess. \\
$Q_{\rm iso}$ & On isolate-free graphs: apply $P$, then remove isolated
sinks. This consists of one or two original parent steps. \\
$E$ & A preferred extension of a connected graph by one vertex,
chosen so that $P(E(H))=H$. \\
$\operatorname{Base}$ & Remove only preferred parent steps, in a
batch, until the first member of the preferred ray is reached. \\
$Q_{\rm ray}$ & On ray bases: $\operatorname{Base}(P(H))$.
It may skip many original levels. \\
\bottomrule
\end{tabular}
\end{center}
Each of these maps is computable in $O_k(m+1)$ time on an $m$-vertex
input. At target size $n$, an extremal child query in either projected
forest costs $O_k((n+1)^2)$; the isolate projection has the sharper
$O_k((m+1)^2)$ local bound.
The full-delay proof needs that child bound as well as a fast parent.
Projected depth counts projected edges, not removed vertices.

\begin{example}[Two skipped reductions are one projected edge]
Let $H$ be the two-vertex component $x\to y$, with $y$ a sink.
The original reductions first remove $x$, then the isolated $y$.
Thus $Q_{\rm iso}(H)$ is the empty graph: one projected edge removes
two vertices. At target size five, $H$ represents one directed edge
and three isolated sinks. The empty projected node represents five
isolated sinks. Both are outputs; neither is merely a waiting state.
This explains both the padding bijection and the need to maintain
projected depth parity separately from vertex count.
\end{example}

\begin{example}[Contracting a long connected extension ray]
Let $H(L,S)$ consist of one looped root and two directed pendant paths
leading into it, of lengths $L\ge S\ge1$. Length counts vertices
outside the root, so $|H(L,S)|=1+L+S$ and $e_+=0$.
Use the uncapped source-chain extension. Starting from $H(5,2)$,
batching reduces the uniquely longest chain to obtain $H(3,2)$.
One final preferred-parent step yields $H(2,2)$, whose tied longest
chains make it a base. Hence
\[
 \operatorname{Base}(H(5,2))=H(2,2),\qquad
 E^3(H(2,2))\cong H(5,2).
\]
Moreover, $P(H(2,2))\cong H(2,1)$ and its base is $H(1,1)$.
At target size eight these two bases represent different outputs:
\[
 H(2,2)\longmapsto H(5,2),\qquad
 H(1,1)\longmapsto H(6,1).
\]
Symmetry of the two attachments makes the final equality test succeed
in this example. In general a base can have a unique longest chain:
when the lead is one, the test against $E(P(G))$ is still necessary.
The projected search jumps between bases rather than walking all the
unreported intermediate sizes. The example is also valid with indegree
cap at least three; it does not illustrate the different cap-one branch.
\end{example}

\paragraph{E6: why a binomial coefficient replaces alphabet enumeration.}
\begin{example}[Eight orbits and one numerical rank]
Take two slots, with their swap acting on the tuple. Let the alphabet
have grades
\[
 \mathcal A_0=\{z\},\qquad \mathcal A_1=\{a,b,c\},\qquad
 \mathcal A_2=\{d,e\},
\]
ordered $z<a<b<c<d<e$. At total weight two the canonical tuples,
in slot-lex order, are
\[
 (z,d),(z,e),(a,a),(a,b),(a,c),(b,b),(b,c),(c,c).
\]
There are two weak types. Type $11$ uses one letter twice; its
multiplicity is two, so the letter must have weight one. It contributes
three choices. Type $12$ uses distinct increasing letters. Grades
zero and two contribute $1\cdot2$ choices; two letters from grade one
contribute $\binom32=3$. Thus the count is $3+2+3=8$.
The general interval DP makes the same choices segment by segment,
using $\binom br$ even when a segment has exponentially many letters.

To rank $(a,b)$, count first the two tuples with first letter below $a$,
then the one tuple with first letter $a$ and second letter below $b$.
Its rank is $2+1=3$. Unranking rank three chooses first letter $a$,
leaves residual rank one, then chooses $b$. No rank of an expanded
graph adjacency array is being computed here. Also, $(b,a)$ must first
be canonized to $(a,b)$ before this prefix calculation.
\end{example}

\begin{example}[Vertex and edge types cannot be sorted independently]
Use four binary slots, the first two of one type and the last two of
another. A letter $0$ has weight zero and $1$ has weight one. Let
\[
 \Gamma=\{1,(1\ 2)(3\ 4)\}.
\]
At total weight two the canonical tuples are
\[
 0011,\quad0101,\quad0110,\quad1100.
\]
The tuples $0101$ and $0110$ are inequivalent: swapping both pairs
sends them to $1010$ and $1001$, respectively. Independently sorting
each type would identify both with $0101$ and incorrectly lose one
orbit. This is why a single group element must act on the entire
joint weak type. It is precisely the coupling present between vertex
and arc decorations of a kernel.
\end{example}

\begin{example}[Reversal and the declared signed order]
Use the alphabet $\{a,b\}$, with $a<b$ and both weights one, and
consider words of weight two.
Reversal fixes $aa$ and $bb$ and interchanges $ab$ with $ba$.
There are three orbits, since $(4+2)/2=3$. The signed construction
orders fixed orbits before paired orbits within a weight grade.
Its actual-letter order is consequently
\[
 aa<bb<ab<ba,
\]
where the last two letters have the same orbit token and opposite
orientation bits. With one slot and a permitted reversal, the orbit
representatives occur as $aa,bb,ab$. Ordinary word-lex order would
instead give $aa,ab,bb$. Both are valid indexing orders, but they are
different. For a nonloop kernel edge a reversal is permitted only when
the same kernel automorphism reverses its endpoints; the slot cannot
in general be quotiented by reversal on its own.
\end{example}

\begin{example}[A prefix cuts through a weight grade]
\label{ex:prefix-grade-split}
Consider two slots with their swap action and the size-first alphabet
\[
 \mathcal A_0=\{z\},\qquad
 \mathcal A_1=\{a,b,c,d\},\qquad
 \mathcal A_2=\{e,f\},
 \qquad z<a<b<c<d<e<f.
\]
At total weight two there are twelve canonical tuples:
\[
 (z,e),(z,f),(a,a),(a,b),(a,c),(a,d),
 (b,b),(b,c),(b,d),(c,c),(c,d),(d,d).
\]
To rank $(b,d)$, first count tuples whose first letter lies in $[z,b)$.
For weak type $11$, the only choice is $(a,a)$, contributing one.
For type $12$, the weight-zero letter $z$ can be followed by $e$ or $f$,
contributing two. If the first letter has weight one, it must be $a$,
and the second can be $b,c$ or $d$, contributing three.
The first prefix query therefore returns $1+2+3=6$.

The cutoff at $b$ has split the weight-one grade into the two segments
$\{a\}$ and $\{b,c,d\}$. This is exactly the endpoint splitting in
Lemma~\ref{lem:interval-dp}: the DP uses their cardinalities, one and
three, without listing the grade. The second query fixes the first
letter to $b$ and restricts the second to $[z,d)$; it counts
$(b,b)$ and $(b,c)$. The zero-based rank is consequently $6+2=8$.
Conversely, unranking eight skips six tuples before the first-letter
block $b$ and two tuples within that block before choosing $d$.
The zero-weight letter is harmless here because the number of slots
is fixed; it is not a repeatable zero-weight component in a multiset.
\end{example}

\begin{example}[A prefix in the word-reversal oracle]
\label{ex:reversal-prefix}
Let $a<b$, both of weight one, and fix word length three with first
letter $a$. This example uses reversal alone, not rotations or the
bracelet quotient. In Lemma~\ref{lem:reversal-oracle}, the intervals
for the outer pair are $I_1=\{a\}$ and $I_3=\{a,b\}$.
There is one equal pair, $aa$, and one increasing pair, $ab$.
Starting from comparison states $E=1,L=0$, the outer-pair step gives
$E=z^2$ and $L=z^2$. The centre has two choices, so multiplying
by $2z$ gives $E=2z^3$ and $L=2z^3$.

The two fixed words are $aaa$ and $aba$. The two representatives of
two-element reversal orbits are $aab$ and $abb$, with mates $baa$
and $bba$. Thus the prescribed prefix yields two fixed letters and
two paired-orbit representatives. Once the outer pair has entered
state $L$, either centre letter is admissible: the first difference
has already decided the comparison with the reversal. This is why
the recurrence uses $LQ_{\rm all}+EQ_{\rm lt}$ rather than continuing
to require increasing pairs after the comparison is decided.
\end{example}

\subsection{Why the indexing exponent stays independent of the parameter}
\label{sec:oracle-guide}

The word ``polynomial'' is not enough if a separate polynomial degree
is allowed for every $k$. The following table records where the uniform
degree comes from. For the directed rows, let $\Delta$ be the global
indegree cap and $d$ a kernel vertex's indegree. Let $U_\Delta$ be the
rooted-tree alphabet with at most $\Delta$ children at every vertex,
and let $V_{\Delta,d}$ use this child alphabet but permit at most
$\Delta-d$ children at its root. A negative root allowance gives an
empty alphabet. The full constructions are in
Appendices~\ref{sec:restricted-indexing} and~\ref{sec:forward-core-refinements}.

\begin{center}
\begin{tabular}{@{}P{.28\textwidth}P{.65\textwidth}@{}}
\toprule
Alphabet or operation & Why no growing-dimensional budget table is needed \\
\midrule
$U_\Delta$ trees & Counts use smaller trees and two coordinates:
child weight and child count. Compute sizes in increasing order;
decode only selected subtrees. \\
$V_{\Delta,d}$ vertex letters & Varying $d$ changes a root cutoff,
not the number of DP coordinates. \\
$\operatorname{Seq}(V_{\Delta,1})$ arc letters & Sequence counting
uses one total-weight coordinate. Trial letters remain numeric tokens. \\
$\operatorname{Cyc}(V_{\Delta,1})$ components & The weighted threshold
automaton uses an implicit alphabet. Positive cycle length is an outer
loop of at most $n$ values; forbidding length one excludes loops. \\
Partial-functional background & Its resource vector is
(vertices, sinks, components), of constant dimension three.
An outdegree profile is a kernel filter plus the sink counter. \\
Undirected edge words & Reversal adds two comparison states.
Total weight and an outer length loop handle the permitted lengths;
the degree-capped tree alphabet is built separately. \\
\bottomrule
\end{tabular}
\end{center}
The $O(k)$ slot types are combined by sequential convolution of arrays
indexed by one total weight. Their individual weight budgets are never
stored as an $O(k)$-dimensional index. The group and weak-type searches
contribute the parameter-only factor. This explains the bound's form;
the numerical time and space estimates are proved in
Theorem~\ref{thm:slot-index} and the signed extension.

\subsection{A complete graph index: from four vertices to rank 27 and back}
\label{sec:e6-complete-example}

The earlier examples isolate individual mechanisms. Here we follow one
graph through the complete directed indexing construction, including the
counts of preceding kernels. All ranks in this example start at zero.
The indexed class consists of \emph{all} weakly connected simple digraphs
on four vertices with branching excess one; loops and sinks are permitted.
It has 82 isomorphism classes. The example does not restrict the class to
graphs having the chosen kernel.

\paragraph{The order, fixed before selecting the graph.}
Use the following permissible instance of the order in
Theorem~\mainref{thm:response-indexing} (see also
Theorem~\ref{thm:graph-explicit-cost} in this companion).
For every kernel in the excess-one
catalogue, minimize its row-major adjacency multiplicity array over
vertex permutations. Order kernels first by vertex count and then by
this array. This rule is independent of the target size; kernels whose
size-four decoration count is zero simply have empty index blocks.
Use the vertex slots in their canonical array order, followed by arc
slots in ordered-endpoint order, with consecutive slots for parallel
arcs. The final slot is the background, here necessarily empty.
Within each kernel block, minimize the entire typed decoration vector
under the kernel automorphism group and use ordinary slot-lex order.
In particular, joint weak types are used for counting; they are not
outer blocks of this order.

Let $T_1$ be the singleton rooted tree and $T_2$ the rooted tree with
one child. Introduce four sequence letters:
\[
 \epsilon=(),\qquad A=(T_1),\qquad
 B=(T_1,T_1),\qquad C=(T_2).
\]
Their weights are $0,1,2,2$, and their size-first sequence order is
$\epsilon<A<B<C$. Indeed, at weight two the first tree in $B$ is
smaller than the first tree in $C$. These are ordinal tokens
$0,1,2,3$ in the sequence alphabet truncated at weight two.

\paragraph{Extracting the kernel and transporting the decorations.}
Take the graph with vertices $a,b,x,y$ and arcs
\[
                 b\to a,\qquad b\to x,\qquad x\to a,\qquad y\to x.
\]
Only $b$ has outdegree two, so $e_+=1$. Its forward closure is
$R=\{a,b,x\}$; $y$ lies outside $R$. Within the induced graph on $R$,
$x$ has indegree and outdegree one, so suppression replaces the path
$b\to x\to a$ by a second arc from $b$ to $a$. Notice that $x$ has
indegree two in the whole graph. Suppression uses its degrees in $G[R]$,
as required by Appendix~\ref{sec:forward-core-indexing}.

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.43\textwidth}\centering
\begin{tikzpicture}[>=Stealth,every node/.style={circle,draw,inner sep=2pt}]
\node (b) at (0,0) {$b$};
\node (x) at (1.5,0) {$x$};
\node (a) at (3,0) {$a$};
\node (y) at (1.5,1.1) {$y$};
\draw[->] (b)--(x); \draw[->] (x)--(a); \draw[->] (y)--(x);
\draw[->] (b) to[bend right=30] (a);
\end{tikzpicture}\\[2mm]
\small The input graph, with $y$ outside the forward closure.
\end{minipage}\hfill
\begin{minipage}[t]{.43\textwidth}\centering
\begin{tikzpicture}[>=Stealth,every node/.style={circle,draw,inner sep=2pt}]
\node (b) at (0,0) {$b$}; \node (a) at (2.7,0) {$a$};
\draw[->] (b) to[bend left=30]
 node[above,draw=none,shape=rectangle] {$C=(T_2)$} (a);
\draw[->] (b) to[bend right=30]
 node[below,draw=none,shape=rectangle] {$\epsilon$} (a);
\end{tikzpicture}\\[2mm]
\small Each kernel vertex carries $T_1$; the arcs carry $C,\epsilon$.
\end{minipage}
\caption{The suppressed vertex $x$ and its incoming leaf $y$ become
one tree letter in an arc sequence. The drawings place $b$ on the left,
but the canonical vertex-slot order is $(a,b)$.}
\label{fig:e6-complete-example}
\end{figure}

The canonical kernel matrix, in vertex order $(a,b)$, is
\[
                    K=\begin{pmatrix}0&0\\2&0\end{pmatrix}.
\]
The vertices cannot be exchanged: one is a sink and the other has
outdegree two. The two parallel arc slots can be exchanged, so
$\Gamma_K\cong S_2$ fixes the vertex and background slots and swaps
the two arc slots. If path extraction happens to list the subdivided
path first, it produces
\[
              (T_1,T_1;C,\epsilon;\varnothing).
\]
Minimization under $\Gamma_K$ gives the canonical vector
\begin{equation}
              \boldsymbol{v}=(T_1,T_1;\epsilon,C;\varnothing).
\label{eq:e6-example-vector}
\end{equation}
Here $\varnothing$ denotes the empty background, a letter of weight
zero in its own type; it is not the sequence letter $\epsilon$.
The weights in \eqref{eq:e6-example-vector} sum to $1+1+0+2+0=4$.

\paragraph{Counting preceding kernels.}
Only two admissible kernels precede $K$ in the declared catalogue:
\[
 K_0=(2),\qquad
 K_1=\begin{pmatrix}0&0\\1&1\end{pmatrix}.
\]
For a one-vertex kernel, excess one forces two loops. For a two-vertex
matrix earlier than $(0,0,2,0)$, its first row must be zero and its second
row must sum to two. The possibility $(0,2)$ leaves the first vertex
unreachable from the branch vertex and is excluded; $(1,1)$ gives $K_1$.
There are no other preceding kernels.

These two counts can be checked without listing their expanded graphs.
Write
\[
 T(z)=z+z^2+2z^3+O(z^4),\qquad
 S(z)=\frac{1}{1-T(z)}=1+z+2z^2+5z^3+O(z^4).
\]
An unordered pair of sequence letters, other than two empty letters,
has generating function
\[
 P(z)=\frac{S(z)^2+S(z^2)}{2}-1
     =z+3z^2+7z^3+O(z^4).
\]
The subtraction enforces simplicity for parallel arcs. Kernel $K_0$
has one vertex decoration and an unordered pair of loop decorations,
whereas $K_1$ has two distinguished vertices and two distinguished arcs.
Consequently their size-four counts are
\[
 [z^4]T(z)P(z)=7+3+2=12,\qquad
 [z^4]T(z)^2S(z)^2=5+4+5=14.
\]
Thus the global offset of the $K$ block is $12+14=26$.
For $K$ itself, $[z^4]T(z)^2P(z)=3+2=5$.

\paragraph{The five canonical vectors and the prefix queries.}
The entire $K$ block is small enough to display. The background slot
is empty in every row and is omitted from this table only.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Local rank & Vertex slots $(a,b)$ & Arc slots & Global rank \\
\midrule
0 & $(T_1,T_1)$ & $(\epsilon,B)$ & 26 \\
1 & $(T_1,T_1)$ & $(\epsilon,C)$ & 27 \\
2 & $(T_1,T_1)$ & $(A,A)$ & 28 \\
3 & $(T_1,T_2)$ & $(\epsilon,A)$ & 29 \\
4 & $(T_2,T_1)$ & $(\epsilon,A)$ & 30 \\
\bottomrule
\end{tabular}
\end{center}
Each row has total weight four and at most one empty parallel path.
The $(A,A)$ row is one orbit fixed by the arc swap. Hence dividing the
number of all assignments by two would give an incorrect count.

For a prefix $p$, let $F(p)$ count the canonical size-four vectors in
this kernel block extending $p$. An additional condition $x_j<u$
means a strict ordinal threshold in the next slot. The prefix oracle
of Lemma~\ref{lem:prefix} gives, in this example,
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Constraint & Count \\
\midrule
No fixed prefix & 5 \\
First vertex $T_1$ & 4 \\
Both vertices $T_1$ & 3 \\
Both vertices $T_1$, first arc $<A$ & 2 \\
Both vertices $T_1$, first arc $\epsilon$ & 2 \\
Both vertices $T_1$, first arc $\epsilon$, second arc $<C$ & 1 \\
Both vertices $T_1$, arc pair $(\epsilon,C)$ & 1 \\
\bottomrule
\end{tabular}
\end{center}
These small counts can be read from the table, but the general algorithm
obtains them from the interval DP without materializing this table.
For example, after fixing both vertices to $T_1$, the remaining weight
is two. The arc weak type with equal entries contributes $(A,A)$ once;
the type with two distinct increasing entries contributes
$(\epsilon,B)$ and $(\epsilon,C)$. Fixing the first arc to $\epsilon$
eliminates the equal type. Imposing the second-arc threshold $<C$
leaves just $(\epsilon,B)$.

To rank \eqref{eq:e6-example-vector}, count smaller first differences
slot by slot. There is no smaller allowed tree than either vertex
letter $T_1$, and no smaller arc letter than $\epsilon$. With those
three slots fixed, the threshold $<C$ contributes one. The background
is already forced. The local rank is therefore one, and the
\emph{global} rank among all 82 graph classes is
\[
                          \rank(G)=12+14+1=27.
\]

\paragraph{Unranking and reconstruction.}
Given rank 27, subtract the first kernel block of size 12, leaving 15.
Subtract the next block of size 14, leaving local rank one in the
$K$ block. Its first-vertex $T_1$ block has size four, and its
second-vertex $T_1$ subblock has size three, so both vertex letters
are $T_1$ and the residual rank stays one. The first-arc $\epsilon$
block has size two, so it is selected. The second arc has successive
feasible letters $B,C$, each with one completion: skip $B$, subtract
one, and select $C$ at residual rank zero. Select the unique empty
background.

Expansion identifies the two vertex-tree roots with $a,b$. The empty
arc creates $b\to a$. The other arc contains the single tree $T_2$:
create its root $x$ on the path $b\to x\to a$, then attach its child
$y$ by $y\to x$. This recovers the input isomorphism class. Any initial
vertex labelling or order of extracted parallel paths gives the same
canonical vector and rank.

\clearpage

\normalsize
\section{Detailed source comparisons and local proof repairs}
\label{app:source-audit}
\subsection{Linear delay and the prescribed DPT representation}
\label{sec:linresp-baseline}

Two improvements should be kept separate. A generator can use less time
between outputs, and a supplied graph can be converted more efficiently
to a prescribed output representation. The latter is relevant here because
DPT's disconnected representation orders equal-sized components by their
\emph{generation order}, rather than by an ordinary lexicographic comparison
of their codes. Neither improvement establishes a new general principle of
constant-amortized-time generation.

Throughout this section, a word holds $\Theta(\log(n+2))$ bits. Time and
space bounds include preprocessing and temporary indices. \emph{Full delay}
includes the time before the first output, between successive outputs,
and from the last output to termination. An explicit output has $O(n)$
integer entries; its materialization is charged. The bounds below use
$O(n)$ \emph{words}, not $O(n)$ bits. The empty graph is handled directly.

\subsubsection{Fixing the order before comparing algorithms}

A rooted tree has DPT code
\[
 C(T)=\bigl(|T|,C(T_1),\ldots,C(T_d)\bigr),
 \qquad C(T_1)\le\cdots\le C(T_d),
\]
where comparison is numerical lexicographic comparison. The code has
exactly $|T|$ entries. Thus different tree codes cannot be proper prefixes
of one another. For example, the three-vertex star has code $(3,1,1)$,
which precedes the path code $(3,2,1)$. A connected functional digraph is
a directed cycle of such trees, represented by its least rotation.

For the \emph{original DPT order} we fix the convention of
Figure~2 in the supplied author version of~\cite{DPT2024}:
try left merges $L_i$ in increasing $i$,
then right merges $R_i$ in increasing $i$, retaining a child at its first
occurrence. The root is the pure directed cycle. The alternating traversal
outputs even-depth nodes on entry and odd-depth nodes on exit.
Its Definition~14 then orders components first by size and, within a size,
by this connected generation order, allowing repetitions.

This convention matters. The elementary linear child scan in
Section~\ref{sec:elementary-linear} uses a different, position-based child
order. Its delay guarantee does not alone identify the original stream.
Conversely, normalizing a graph's component representation does not reorder
the stream produced by a generator.

\subsubsection{A linear-word baseline from published string operations}
\label{sec:linresp-derived-baseline}

The broad linear-delay bound has a short alternative derivation from DPT
and an older string index. This is a \emph{derived combination}; neither
publication is being credited with explicitly stating the combined graph
theorem. Kociumaka's index preprocesses a length-$O(n)$ text over a
polynomial integer alphabet in $O(n)$ time and words. For words formed by
concatenating $h$ substrings of this text, it supports comparison in $O(h)$
time and minimum rotation in $O(h^2)$ time
\cite[CPM version, Theorem~1, Observation~18 and Theorem~23]{Koc2016}.

\begin{proposition}[Original-order linear queries and full delay]
\label{prop:linresp-original-delay}
The original DPT connected order admits first/last-child and
next/previous-child queries in $O(n)$ time and $O(n)$ words, with no
pre-existing index. Consequently its connected and disconnected listings
have $O(n)$ full delay. Connected successor and predecessor are stateless;
the same holds for disconnected inputs already in the corresponding
multiset-product representation.
\end{proposition}

\begin{proof}
Flatten a component into
$P=0C(T_1)0C(T_2)\cdots0C(T_q)$, of length at most $2n$.
The delimiter $0$ is smaller than every tree-code entry. Minimum rotations
start at delimiters, and their comparisons agree with comparisons of tree
sequences, by prefix-freeness. Append to $P$ all adjacent size sums, the
sizes of root remainders after deleting their last children, and the
supplied child code if this is a sibling query. This is one length-$O(n)$
text over $\{0,\ldots,n\}$. Record root intervals, last-child intervals,
and the first nontrivial root in linear time, then build the index once.

Merging adjacent trees $A,B$ replaces their codes by
$(|A|+|B|)\,C(A)[1:]\,C(B)$, or its right-merge analogue.
The complete candidate is therefore a constant number of indexed
fragments. Three constant-time tests suffice: the appended child must
follow the host's previous last child; the candidate must equal a minimum
rotation; and its DPT parent must equal $P$. Equality with a minimum
rotation, rather than a particular returned rotation index, handles
periodic ties. For the last test, the first nontrivial tree is either
the new merge or the old first nontrivial tree. Splitting its last child
uses only stored intervals and one stored remainder header. Ordering
the two parts and substituting them again gives a constant-fragment word.
The split is already canonical by Proposition~\ref{resp:parent-repair}.

Scan the $2(q-1)$ candidates in the specified order. An accepted merge
occurs at the child's first nontrivial root, so its position is unique;
the two orientations coincide only for $A=B$, when the left one is kept.
For a sibling query, constant-time equality tests locate the supplied
child and the adjacent accepted candidate. Only the selected result is
materialized. Thus both successful and unsuccessful queries cost $O(n)$.

Depth is $n-q$. The alternating successor/predecessor rule uses constantly
many parent and child queries (Lemma~\ref{lem:elem-alternating}). For
disconnected graphs, one product carry queries and resets components
whose total size is at most $n$. A partition change also costs $O(n)$;
every size partition has a nonempty product because every positive size
has a pure cycle. This covers initialization and exhaustion as well
(Proposition~\ref{prop:arbitrary-cursor}).
\end{proof}

This argument preserves the specified all-$L$-then-all-$R$ order, but its
linear background index prevents an $O(1)$-auxiliary-word or linear-bit
conclusion. The elementary scan has a separate role: its local structure
avoids that index. A string-index reduction and an elementary small-space
implementation should not be conflated.

\subsubsection{Linear normalization into the original component order}

\begin{theorem}[Prescribed-order normalization]
\label{thm:linresp-normalization}
An arbitrary supplied functional digraph on $n$ vertices can be converted
to the preceding version of DPT Definition~14 in deterministic $O(n)$ time
and $O(n)$ working words. The algorithm recovers the relative generation
order of its supplied components. It computes neither absolute generation
ranks nor intervening components.
\end{theorem}

\begin{proof}[Proof strategy and complete size bounds]
First convert the in-trees to DPT codes and assign integer ranks preserving
their exact order. This takes linear time by the depth-layer construction
of Lemma~\ref{lem:rl-dpt-forest-conversion}: compress subtree sizes within
each depth, then sort signatures consisting of the size rank followed by
the already ranked children. The total signature lengths and local
alphabet sizes sum to $O(n)$, so integer-string sorting is linear.
Least rotation of each cycle's tree-rank word fixes its starting point.

The remaining task is to compare components in a traversal order without
performing that traversal in full. Keep only their ancestor paths.
Three bounds make this operation linear.

\emph{First, tree forms need not be copied.}
For a vertex $v$ with sorted children $T_1,\ldots,T_d$, let $R(v,j)$
retain just its first $j$ children, $0\le j\le d$. Its code is a new
size header followed by a prefix of the original body at $v$; its split
is $(R(v,j-1),T_j)$. These forms contain every tree produced by repeated
DPT parent steps. If the supplied forest has $q$ roots, their number of
\emph{occurrences} is
\[
 \sum_v(\deg(v)+1)=2n-q\le2n.
\]
For the star code $(3,1,1)$, the forms are $(1),(2,1),(3,1,1)$:
the bodies are stored prefixes, not separate copied trees.

Concatenate the original code words and build a linear-time integer
suffix array, LCP array and constant-query range-minimum structure
\cite{KSB2006,BFC2000}. Sort forms by
$(\text{size},\text{body-suffix rank})$ using integer radix passes.
For equal sizes, consecutive equal bodies are detected by an LCP of
at least $\text{size}-1$. This assigns the exact DPT ranks in $O(n)$
time; comparisons are bounded by the stored body lengths, so a suffix
continuing into the next original tree causes no ambiguity.

\emph{Second, expand occurrences before identifying duplicates.}
Represent an ancestor by $(m,r,L)$: component size $m$, leading singleton
count $r$, and a persistent list $L$ of the remaining tree ranks.
Splitting the first nontrivial tree creates at most two list cells and
shares the unchanged tail. Remove leading singleton cells into $r$.
No rotation is required after a parent step. A component occurrence of
size $m$ and cycle length $q'$ has exactly $m-q'$ parent steps.
Summed over all supplied occurrences, there are at most $n$ steps,
at most $n$ initial cells and at most $2n$ new cells. Every removed cell
is charged to its insertion on that occurrence's path. Thus even
duplicate components cause only $O(n)$ raw work and storage.

Assign equal identifiers to equal persistent lists in a batch. Group
cells by their list lengths. One global radix sort of
$(\text{length},\text{head rank})$ compresses the head alphabet separately
within each length. At length $d$, counting-sort the pairs
$(\text{head rank},\text{tail equality rank})$.
If $N_d$ cells have length $d$, this costs
$O(N_d+N_{d-1}+1)$, summing to $O(n)$. Tails are shorter and already
identified. Finally identify equal state triples $(m,r,L)$ by radix
sorting. This is the offline equality lemma
\ref{lem:batch-cons-identification}; no expanded list strings, arbitrary
precision identifiers or hash-table assumptions are hidden in the bound.

\emph{Third, recover only the required traversal order.}
For a child with $r$ leading singleton trees, write its unmerge as
root remainder $A$ and last child $B$. Its inverse-edge key in the
original child order is $(0,r+1)$ if $A\le B$ and $(1,r+1)$ otherwise.
Sort retained edges by parent and this key, removing duplicate edges.
Traverse the retained ancestor closure in the alternating order,
emitting only supplied components, with their multiplicities. Pruning
subtrees without supplied components changes neither retained depth
parity nor their relative entry/exit order. All coordinates and all
collections are of size $O(n)$; radix sorting, traversal and final
serialization are linear. Full implementation details appear in
Theorem~\ref{thm:dpt-linear-original-normalization} and its preceding
ancestor construction.
\end{proof}

In particular, an arbitrary target-array input can first be normalized
and then passed to the \emph{original-order} stateless cursor, still in
$O(n)$ time and words. The same conclusion must not silently use the
different elementary child order. Nor does the theorem supply numerical
ranks: it orders only the components actually present in the input.

\subsubsection{What this improves, and what it does not}

Linear functional-graph isomorphism is old: Hedetniemi and Beyer's report
gives the unicyclic result and its functional-graph extension
\cite[Theorem~6 and Section~5]{HB1980}. Garc\'ia Zapata and
Rico-Gallego also state a linear-time complete conjugacy signature
\cite{GZRG2021}; this comparison uses its publisher abstract,
not its full proof, and infers no space bound or prescribed-order result
from it. The narrower issue addressed above is a particular enumerator's
relative order, not the first linear canonical signature.

Likewise, fixed-content necklace CAT generation and generic iteration
using cycles, multisets and products predate DPT
\cite{Sawada2003,MM2004,MM2005}. The natural
decomposition into cycles of rooted trees and multisets of components
is therefore not a new CAT principle. One must still state what an output
exposes, what state an iterator stores, and whether a bound concerns total
time or every gap. In particular, applying a linear normalizer afresh to
each of $F_n$ outputs costs $O(nF_n)$; it preserves linear full delay,
but does not by itself preserve CAT total time or linear-bit workspace.

The defensible contribution here is therefore a precise, independently
checkable implementation of the prescribed-order interface and its linear
resource bound, together with a clear comparison to the derived
string-index baseline. The literature review does not establish priority
for that exact interface. Succinct space and stronger maintained-output
bounds require additional representations and proofs; they do not follow
merely by converting every output.

\subsection{Local repairs to the original proof}
\label{resp:repairs}

This section repairs three local arguments in DPT without changing its
algorithms or its main bounds. We use the supplied thirteen-page author
version: Lemma~8 is on page~5, Lemma~11 on pages~6--7, and Lemma~12 on
page~7 \cite{DPT2024}. All statement numbers below refer to this checked
author version; they are not transferred to the journal's numbering.

A rooted tree has code $(|T|,\ldots)$ obtained by listing its children in
nondecreasing code order. Its first entry is its total code length. We write
$a=(1)$ for the singleton tree. A component code is a lexicographically
least rotation of its cyclic list of tree codes. Unmerging a nontrivial tree
detaches its last child, so both resulting trees have smaller size, and
hence smaller code, than the original tree.

\subsubsection{Lemma 8: the parent remains canonical}

The original proof lists three possible lengths for the initial singleton
block after a split. That list is incomplete: the split may join the old
initial block to another singleton block. For instance, put $b=(2,1)$.
The canonical component $(a,b,a,b)$ has its first nontrivial tree in position
$h=2$, but its parent is $(a,a,a,a,b)$, whose initial singleton block has
length four, greater than $h+1$. The conclusion of the lemma remains true.
The following proof needs only a lower bound for the enlarged block.

\begin{proposition}[Canonical parent]
\label{resp:parent-repair}
Let $C=(T_1,\ldots,T_K)$ be a least rotation containing a nontrivial tree.
Let $X=T_h$ be its first nontrivial tree, let $(U_1,U_2)$ be its unmerge,
and set $V_1=\min(U_1,U_2)$ and $V_2=\max(U_1,U_2)$. Replacing $X$ by
the consecutive pair $(V_1,V_2)$, without any further rotation, gives
another least rotation.
\end{proposition}
\begin{proof}
The split trees are valid and satisfy
\[
                     V_1\le V_2<X.
\]
The strict final inequality follows from their smaller sizes, not merely
from a weak comparison of their codes.

First suppose $h=1$. Every old tree is at least $X$, because $C$ is a
least rotation. Only the two new trees can therefore begin a minimum
rotation. If $V_1<V_2$, the displayed start wins immediately. If
$V_1=V_2$, a start at the second copy is worse at its next position, which
contains an old tree at least $X$, unless the whole new cycle consists
of these two equal copies. In that exception both rotations are equal.

Now suppose $h>1$ and write
\[
                   C=a^r XW,\qquad r=h-1\ge1.
\]
The last tree of $C$ is not $a$: otherwise a rotation beginning in the
trailing singleton block would have a longer initial block than $C$.
For the same reason, every circular block of $a$ in $C$ has length at
most $r$. Moreover, whenever another block has length $r$ and is followed
by a nontrivial tree $Y$, canonicality of $C$ implies $X\le Y$.

If $V_1>a$, the initial singleton block remains of length $r$.
All other singleton blocks are unchanged. A competing start with a shorter
block loses at the first non-singleton position. A competing block of
length $r$ is followed by $Y\ge X>V_1$, so it also loses. Starts at
non-singleton trees cannot win.

If $V_1=a<V_2$, the initial block has length $r+1$, strictly longer than
every other singleton block. Finally, if $V_1=V_2=a$, the initial block
has length $r+2+s$, where $s$ is the length of the initial singleton block
of $W$. All other blocks retain their old lengths, at most $r$. The new
initial block therefore determines a least rotation. If no nontrivial
tree remains, the result is simply an all-singleton cycle. These arguments
also cover $h=K$ and the empty suffix $W$.
\end{proof}

Thus the required invariant is domination of the other circular singleton
blocks, not membership in a three-element list of exact lengths. The same
proof makes explicit the strict inequality needed in the original proof's
second nontrivial-split subcase.

\subsubsection{Lemma 11: unchanged trees and the new child boundary}

A candidate merge need not consist only of singleton trees and the newly
merged tree. For example, merging the first two entries of
\[
                     ((1),(1),(3,2,1))
\]
leaves the last nontrivial tree unchanged. This contradicts a sentence in
the original proof, but creates no algorithmic difficulty: every unchanged
tree inherits validity from the input component.

Suppose the unique changed tree is $\operatorname{merge}(A,B)$. Its children
are the old children of $A$, followed by $B$. All those children are already
valid trees, and the old child list is already nondecreasing. Consequently
the only new ordering condition is
\[
            \operatorname{lastchild}(A)\le B,
\]
unless $A$ is a singleton, in which case there is no preceding child.
The sizes stored at subtree starts allow the last child to be found in
linear time; one code comparison also costs at most linear time. More
generally, checking consecutive child pairs remains linear because each
child code participates in at most two such comparisons.

After this tree check, the circular test in the original proof is sound.
Prepend a zero to each tree code and concatenate. The resulting integer
word has length $n+K\le2n$. A smallest rotation starts at a zero, hence at
a tree boundary. Two distinct valid tree codes cannot be proper prefixes
of one another: different sizes differ already at the first entry, and
equal sizes give equal lengths. Thus lexicographic comparison of boundary
rotations is exactly comparison of the corresponding tree sequences.
A linear minimum-rotation algorithm consequently gives the claimed
$O(n)$ candidate-validity test. Periodic words are accepted by equality
with a minimum rotation; one must not insist that a rotation routine return
the particular offset zero.

\subsubsection{Lemma 12: split order, merge direction, and duplicates}

The unmerge pair $(U_1,U_2)$ is ordered by its role in the operation:
\[
                  \operatorname{merge}(U_1,U_2)=X.
\]
This identity holds independently of which member is smaller. The parent,
however, contains the sorted pair $(V_1,V_2)$. Therefore the two cases
needed for child coverage are
\[
\begin{array}{ll}
U_1\le U_2:& X=\operatorname{merge}(V_1,V_2),\\
U_2<U_1:& X=\operatorname{merge}(V_2,V_1).
\end{array}
\]
This is the notational repair to the original argument. Every child is
recovered by one of the two merge directions at the position occupied by
its split pair. The pair is adjacent in the parent's canonical linear list,
so a separate last-to-first merge is not required for coverage.

Duplicate handling can also be justified locally. Merges at different
positions cannot give the same unrotated list: at the earlier position,
one list has the sum of two positive tree sizes and the other still has
the first of those sizes. At one position, if both directions give the
same valid tree, its unique unmerge recovers both ordered pairs. The two
input trees must therefore be equal. Skipping the second direction when
the adjacent trees are equal removes the only duplicate of this kind.
Rejected rotations are not canonically rotated into accepted candidates;
only already canonical lists are retained.

There are $O(n)$ trials. Construction, validity and the parent-equality
test each cost $O(n)$, and a constant number of component buffers suffice.
This proves the quadratic child-query bound, including the case of an
empty child set, with linear word space.

\subsubsection{What these repairs do, and do not, change}

The parent increases the number of cycle-root trees by one, so the search
depth is $n-K$. Alternating entry/exit output needs only a constant number
of tree edges between visits. Recomputing the parent and rescanning a child
list uses the current code, rather than a stack of complete components.
The corrected local arguments therefore preserve DPT's quadratic delay
and linear-word bound. In the disconnected construction every component
size has a pure cycle, so every integer-partition block is nonempty; no
new empty-block filtering cost arises from these repairs.

Unmerge should explicitly have nontrivial trees as its domain; the
algorithm already uses it only there. Repeated equal components require
weakly increasing order, and the component-multiplicity indexing has a
minor index-letter typo. These are interface or notation clarifications.
They should not be promoted into counterexamples to the main theorem.
Conversely, preserving that theorem does not excuse an inaccurate local
proof: the corrected arguments above make its actual invariants available
to subsequent algorithms.

\subsubsection{Two bibliographic corrections}

The first footnote of the checked author version~\cite{DPT2024} cites
Booth--Lueker's PQ-tree paper~\cite{BL1976} for linear-time planar
graph isomorphism. That paper gives consecutive-ones, interval-recognition,
and planarity algorithms; the appropriate planar-isomorphism reference is
Hopcroft--Wong~\cite{HW1974}. In DPT's Section~4 remark, the 1976
paper remains appropriate for the origin of PQ-trees, while their
interval-graph isomorphism application should be attributed to
Lueker--Booth~\cite{LB1979}. These citation corrections do not
affect the generation bounds. Directed isomorphism must, of course,
preserve arc orientations; simply forgetting them is not a valid test.

\subsubsection{Generation order, software versions, and experimental evidence}
\label{resp:dpt-versions}

An individual rooted-tree code and an individual connected-component code
are unchanged between the checked DPT versions. The \emph{generation
order} of connected components does change. This also affects a
disconnected graph's code, because equally sized components are sorted
by their generation order. The checked \texttt{funkdigen2} main revision
\texttt{51523d32db01} explicitly links its implemented algorithm to
arXiv v2, so it is not an oracle for the final-paper generation
order~\cite{funk-main,dpt-v2}.

The final paper defines its child candidates as a set; an exact output
order additionally requires a convention for traversing that set.
Here we take all left-attachment candidates in increasing pair position,
then all right-attachment candidates in increasing pair position,
retaining each child once. Output occurs on entry at even depth and on
exit at odd depth. These choices are explicit in the authors'
experimental \texttt{new-algorithms} revision
\texttt{1916718506bb}~\cite{funk-new}.

For a concrete example, let
\[
 S=((5,1,1,1,1)),\qquad
 C=((1),(1),(1),(2,1)).
\]
Among the twenty size-five connected components, $C$ and $S$ have
one-based positions $2$ and $20$ in the v2 order, but $20$ and $18$
under the stated final-paper convention. The graph $S\sqcup C$ therefore
has component list $(C,S)$ in the former convention and $(S,C)$ in the
latter. Neither individual component code changes. Conversion claims for individual
trees and components survive this version difference, while claims about
disconnected component order must specify the convention.

The repository's README benchmark compares \texttt{funkdigen2}~1.0.0,
released in April~2023, with \texttt{nauty \& Traces}~2.8.6 on an M1
MacBook Air using default output. It evaluates that earlier implementation,
not the final-paper algorithm or this note's
algorithms~\cite{funk-main,funk-v100}.
No practical speed advantage of the present algorithms is established here. A comparative experiment
must pin revisions, match graph classes and output formats, and distinguish
throughput from maximum output gaps. In particular, default
\texttt{digraph6} output has quadratic size; it cannot directly measure
a linear-delay bound stated for a linear-size representation.

\subsection{Later papers citing the original article}
\label{sec:response-citing-work}\label{sec:compact-later-literature}

Following citations is useful both for finding subsequent answers and for
understanding how a result is used. It does not by itself establish that
the cited questions are still open, or that the citing paper solves them.
The four works below were checked against their available primary texts
and version records on 28 November 2026. Two records for the tensor-product
manuscript are treated as versions, not independent confirmations. A
title-only record with a related title is not used as additional theorem
evidence without a recoverable text.

These papers mostly develop algebraic operations or counts of constrained
functions. Their objects, coefficient domains and cost models differ from
unlabelled generation. The distinctions below explain where the present
algorithms can support later work, and where a separate reduction or
complexity proof would still be needed.

\subsection{Cycle division and polynomial equations: later algebraic developments}
\label{sec:cit-alg-cycles}

Two later works address the algebraic motivation for functional-digraph
generation.  They concern equations under disjoint union and tensor
product, rather than a faster traversal of all isomorphism classes.
There are two works here, not three independent results:
the SSRN record 5316210 and HAL-05392325v1 have the same authors and
title and are treated as versions of one manuscript.
Our detailed reading uses the HAL copy, dated 7 June 2025 and deposited
on 2 December 2025; the SSRN record was posted on 23 June 2025.
Different page counts do not establish that these are different works.

\paragraph{A published fixed-divisor counting theorem.}
Bridoux, Crespelle, Phan and Richard~\cite{BCPR2026}
study nonempty sums of directed cycles.  If $L(A)$ is the set of cycle
lengths of $A$, their Theorem~1 counts the solutions of $AX=B$ in
\[
 O\!\left(|B|^3
 \left(\frac{|B|}{|A|}\right)^{d(\operatorname{lcm}L(A))}\right),
\]
where $d(t)$ counts the positive divisors of $t$ and $|A|,|B|$ count
vertices.  The exponent depends on $A$: this is polynomial for a fixed
divisor, not a uniform polynomial bound for arbitrary $A,B$.
Their decomposition lemma produces smaller instances in $O(|B|^3)$
time and reconstructs the solution count from them.
The inspected author version is arXiv:2504.11943v2,
3 March 2026; the journal article appeared on 19 February 2026 and
extends an AUTOMATA 2024 paper.
Section~3 explicitly cites DPT's quadratic-delay generator.
Section~6 records further questions about division and small supports
at that version's date; these are algebraic questions, distinct from
DPT's four generation directions.

\paragraph{A recursive treatment using prime-power cycle lengths.}
Crespelle, Phan and Richard~\cite{cpr2025}
organize cycle sums by the prime factors of their lengths.
Theorem~3.5 treats division when the target's lengths are powers of
one prime; describing the solution family and printing all its members
have different costs.  Theorem~3.8 gives the recursive general procedure,
whose branching can depend on the solution families.
Section~4 concerns $X^m=B$ and $P(X)=B$ for a univariate polynomial
$P\in\mathbb N[X]$, with coefficients representing multiples of the
one-vertex loop.  It does not cover arbitrary graph coefficients or
several unknown graphs.
Theorem~4.8 states $O(\operatorname{card}(B)\log N(B))$, where
$\operatorname{card}(B)$ is the number of distinct cycle lengths and
$N(B)$ is the number of vertices.
Its proof counts exact integer root extraction as constant time and
polynomial evaluation through arithmetic operations.
This is not, without further analysis, the same bound in bit operations;
prime-factor preprocessing and the recursive-call accounting also
require separate verification.  We therefore do not import the
abstract's logarithmic terminology into our delay or bit-complexity
tables.

\paragraph{Why these results are relevant, but not interchangeable.}
The common algebra is already visible in
\[
 C_aC_b=\gcd(a,b)\,C_{\operatorname{lcm}(a,b)}.
\]
For example, $C_2X=2C_2$ has both $X=C_2$ and $X=2C_1$ as
solutions.  A counting algorithm can return the number two without
providing a small-delay iterator for arbitrary functional graphs.
Moreover, extracting the periodic part is an information-losing map.
If $\tau(G)$ is the union of the directed cycles of $G$, then
\[
 \tau(G\mathbin{\sqcup}H)=\tau(G)\mathbin{\sqcup}\tau(H),
 \qquad \tau(GH)=\tau(G)\tau(H).
\]
Indeed, a state pair is periodic precisely when both coordinates are
periodic.  Thus $\tau(A)\tau(X)=\tau(B)$ is necessary for $AX=B$.
It does not determine the transient trees: a single loop and a loop
with one incoming leaf have identical periodic parts and different
functional-digraph types.  Even the trivial equation $C_1X=B$
illustrates why a valid cyclic part cannot replace the full solution.

These papers consequently strengthen the case for studying the
algebraic applications of enumeration.  They do not themselves supply
an improved full-delay bound, an ordinary-word-RAM CAT generator,
a simultaneous cycle-length/height iterator, or a generator beyond
outdegree one.  The potentially useful connection is more specific:
one may use algebraic support restrictions to define candidate families,
and use generation or indexing to explore their transient decorations.
That is a proposed application, not a proved speedup.  A polynomial
test applied to a stream can reject arbitrarily many consecutive
candidates; an efficient constrained solver needs its own feasibility
and delay analysis.

\subsection{Formal sums and injective partial transformations}
\label{sec:cit-endo-formal-sums}

Gadouleau and Johnson's preprint~\cite{GJ2026}, checked in
arXiv version~1, cites DPT in its introductory discussion of algorithms
on transformations (Section~1.1, p.~2). The citation is contextual: the
division results do not invoke DPT's quadratic-delay generator as a
subroutine. Theorem~3.9 (p.~13) characterizes division for formal sums of
cycles over $\mathbb F_2$ by Boolean-algebra intervals; Theorem~4.2
(p.~22) extends the characterization to sums of cycles and chains, which
represent injective partial transformations. Section~5 (p.~24) identifies
bounded-height transformations as a further algebraic direction.

This is a useful application setting, but the coefficient domain must
remain visible. In ordinary unlabelled graph enumeration, two copies of
a component form a different graph. In the formal-sum model over
$\mathbb F_2$, those two copies cancel. Consequently an index for ordinary
multisets of components cannot be reinterpreted as an index for these
formal sums without a new specification of the coefficient domain,
support restrictions and size parameter. Likewise, division is an
algebraic constraint, not merely an isomorphism-class generation problem.

A safe use of the present methods is to supply fixed-size, height-restricted
representatives for finite experiments on the underlying transformations.
For an explicitly bounded finite basis closed under multiplication, one
can also encode formal sums as coefficient vectors and test division by
finite linear algebra over $\mathbb F_2$. This is a separate, elementary
reduction; it neither solves the unbounded enumeration problem nor proves
a faster division algorithm for ordinary multiplicities over $\mathbb N$.
Thus the paper broadens the motivation for Q3--Q4, rather than replacing
the listing guarantees investigated in this note.

\subsection{Composition identities: replacing a generator is only one step}
\label{sec:cit-endo-identities}

Alekseyev's preprint~\cite{A2026}, checked in version~2 of
22 November 2026, counts \emph{labelled ordered pairs} of endofunctions.
Here ``enumerating'' primarily means evaluating exact counting formulas.
Theorem~4.1 gives a homomorphism recurrence, and Theorem~4.7 groups
equal-power pairs by the type of their common iterate. Unlabelled types
enter with the labelled class weight $n!/|\operatorname{Aut}(h)|$.
The DPT citations occur in Section~4.2 (p.~28) and Lemma~A.10
(pp.~58--59); the latter explicitly uses $O(n^2)$ generation delay and
$O(n)$ generation words.

Let $F_n$ denote the number of unlabelled functional-digraph types.
Replacing that generator by a linear-delay one reduces its own work
from $O(n^2F_n)$ to $O(nF_n)$. It does not change the remaining work.
Lemma~A.9 still evaluates one general homomorphism count in $O(n^2)$
integer operations. Corollary~A.12 additionally uses quadratic
canonicalization, comparison sorting and binary searches among type
codes. The arithmetic operands can have $O(n\log n)$ bits; they are
not the $O(\log n)$-bit structural words of a graph iterator.

The relevant comparison is therefore a pipeline, not a substitution of
one asymptotic bound. Type generation, automorphism weights,
canonicalization of prescribed iterates, dictionary lookup and the
identity-specific recurrence must each be charged. Original DPT
generation order is unnecessary for these typewise sums: any consistent
canonical representatives suffice. A prescribed-order normalizer has no
special advantage merely because DPT supplied the original iterator.

There is a concrete conditional opportunity for the equal-power
calculation. Suppose representatives and class weights are processed in
$O(n)$ operations per type and all original and iterate codes are grouped
in $O(nF_n)$ total work. Then, for fixed powers, the histogram accumulation
and final weighted sum also fit $O(nF_n)$ arithmetic operations. This
follows by charging one weight update per original type and one final
contribution per target type. Establishing the premises requires a full
batch dictionary and automorphism analysis, including its possibly
exponential storage and integer costs. We do not claim this improvement
from the generator theorem alone, and it would not remove the general
homomorphism recurrence's quadratic cost.

The same distinction limits applications of the indexing results in this
note. Graph ranks can organize or distribute a typewise computation, but
they do not directly count or rank solutions of a composition identity.
Those solutions have additional constraints and, for labelled counts,
nonuniform class weights. Filtering a fast graph stream supplies no
bound on gaps between accepted solutions. The checked results of these
two later papers therefore document substantive uses of functional
graphs without establishing the same full-delay, space or rank/unrank
contracts as the present refinements.

\subsection{Which original directions does the literature answer?}
\label{sec:literature-answer-map}

DPT's concluding section asks about smaller delay, CAT generation,
cycle/tree restrictions, and extensions beyond uniform outdegree one
\cite[Section~5]{DPT2024}. The labels Q1--Q4 are ours. Three statuses
must be distinguished: an \emph{explicit earlier result}; a
\emph{deduction proved here from earlier results}; and a
\emph{contract not settled by the sources and arguments compared here}.
The last status limits this comparison; it does not establish absence
from the literature.

\subsubsection{What is missing from the original account?}
\label{sec:original-bibliography-coverage}

The inspected DPT manuscript has thirteen pages and twenty-nine
bibliographic entries. Its introduction presents efficient generation
of functional-digraph isomorphism classes as a previously untreated
direction. Its bibliography does cite Beyer--Hedetniemi, Booth,
McKay, Meir--Moon and Uno. It therefore already covers
tree generation, rotations and canonical enumeration. The specific
omission is the earlier algorithmic work of Mart\'inez--Molinero on
unlabelled cycles and mapping patterns, together with the recursive
generation literature needed to compare the computational contracts
\cite{MM2003,MM2004,MM2005,Molinero2005}. Mapping patterns are the
same isomorphism classes as functional digraphs, not a neighbouring
labelled problem.

That omission makes a broad claim that efficient generation had not
been studied too strong. It does \emph{not} by itself disprove DPT's
specific quadratic-delay theorem, its workspace bound, or a priority
claim restricted to that simultaneous contract and listing order.
CAT and polynomial worst-case delay are different statements.
Appendix~\ref{sec:clsresp-classical} identifies what the older cost
models charge, rather than treating a shared combinatorial
specification as proof of every algorithmic bound.

The original list also lacks Kociumaka's internal-string result,
Li--Ruskey's restricted-tree generation line, and fixed-content or
fixed-density necklace generators. These are relevant missing
comparisons, but their graph-level consequences still require the
reductions below. We do not describe those consequences as theorems
already explicitly stated by their authors. Nor does bibliographic
absence tell us what DPT's authors knew. Later work is distinguished
from pre-existing work: in particular, the 2024 all-rotation Lyndon
factorization used for our actual-array theorem is not treated as an
omission from the original May 2024 manuscript. The 2025--2026 citing
papers are discussed separately in
Appendix~\ref{sec:compact-later-literature}.

\begin{longtable}{@{}P{.23\textwidth}P{.35\textwidth}P{.34\textwidth}@{}}
\toprule
Earlier source & What it supplies & What it does not supply by itself\\
\midrule\endhead
Mart\'inez--Molinero, 2003--2005 & Weighted cycles and recursive
mapping-pattern generation & Our simultaneous full-delay, bit-space
or actual-array contracts.\\[1ex]
Kociumaka, 2016 & Constant-fragment rotation and comparison after
linear preprocessing & The graph reduction, output order, or linear
\emph{bit} workspace.\\[1ex]
Li--Ruskey and fixed-density necklaces & Restricted trees and specific
restricted cyclic words & Arbitrary intersections of restrictions
without empty search blocks.\\[1ex]
Ramon--Nijssen, 2009 & Polynomial delay under a suitable group action;
exact excess follows by the seed specialization below & Small space,
exact outdegree two, or the sharper quadratic/near-linear bounds.\\[1ex]
Phylogenetic generators and binary mappings & Degree balance, finite
cores and classical enumeration & The collision-pair condition for
\emph{all} $4k$ equality cases of the five stated reductions.\\
\bottomrule
\end{longtable}

\subsubsection{Derivations and computational boundaries}

\paragraph{Q1: Can the quadratic delay be reduced?}
\emph{Deduction from published tools.}
Kociumaka's theorem gives linear preprocessing and linear-size storage
for a text, followed by $O(h^2)$ minimum-rotation queries on a word
specified as $h$ substrings; comparisons take $O(h)$ time
\cite[CPM version, Theorem~23 and Observation~18]{Koc2016}. The algorithms are
deterministic on a word RAM with a polynomially bounded integer alphabet.
Each DPT candidate and its proposed parent can be described by a
constant number of fragments of one $O(n)$-length text. Thus one index
serves all $O(n)$ candidates: preprocessing plus their tests costs
$O(n)$, instead of performing a fresh linear test for every candidate.
Appendix~\ref{sec:koc-dpt-comparison} proves this reduction, including
the original child order and the disconnected component product.
The resulting bound is $O(n)$ full delay and $O(n)$ working words,
with stateless linear-time successor/predecessor. Neither source is
being credited with explicitly stating this combined graph theorem.
Earlier tree and necklace algorithms also yield a separate quadratic
composition, proved in Proposition~\ref{prop:clsresp-old-quadratic};
that construction does not preserve DPT's order. Neither comparison
alone proves CAT or a linear-bit space bound.

For clarity, the shared text is not the list of all fully copied
candidates. It contains the original delimited tree codes and the
short headers needed for merging adjacent roots. A candidate is
described by constantly many intervals, and so is the code obtained
by undoing its proposed parent step. The index is built once for the
current graph; each query reuses it. Scanning the original left-merge
and right-merge positions preserves DPT's order. This is the missing
algorithmic bridge between the string theorem and Q1; merely citing
a fast minimum-rotation algorithm would leave the quadratic product
of number of candidates and length of each test unchanged.

The linear-bit result has a different proof obligation.
Compact labels for functional-graph structure already occur in
\cite{Konyagin2016}, and succinct representations of functions in
\cite{Munro2012}. Static succinct tree navigation, including linear-bit
construction workspace, is available from Navarro--Sadakane
\cite{NS2014}. Combining such navigation with the unreduced DPT
candidate scan already gives a derived quadratic-delay, linear-bit
baseline. Theorem~\ref{thm:linear-bit-functional} combines a bounded
number of candidate tests with a packed current state, reusable
temporary indices, and stack-free traversal to obtain linear delay.
It does not obtain a linear-bit bound by counting linear \emph{words}
as bits. Nor does it include an ordinary $n$-word adjacency array in
that bound. Its fixed-tree-multiset corollary uses the in-place
support in Appendix~\ref{sec:inplace-necklaces}. Rytter's older
constant-space KMP already yields the relevant maximum-prefix scan
after the reduction proved in Lemma~\ref{lem:rytter-prefix-maximum};
the specialized scan is therefore not a new general string theorem.

\paragraph{Q2: Is constant amortized time possible?}
\emph{Explicit antecedent, with a representation qualification.}
Mart\'inez--Molinero's cycle algorithm generates cycles of objects from
an admissible class at prescribed total weight in CAT. Their 2003
report explicitly lists mapping patterns as
$\operatorname{MSET}(\operatorname{Cyc}(\mathcal T))$, with $\mathcal T$
the rooted-tree class \cite[Table~2, p.~5]{MM2003}; the published
chapter is \cite{MM2004}. This antecedent concerns algorithms, not only
counting. However, the generic
report excludes count-table preprocessing and first-state construction
from its iteration cost model \cite[Section~2.2]{MMGeneric2003}.
The thesis discusses conventional representations and implements cycles
through component pools and ordering words
\cite[pp.~131--132, 144--146]{Molinero2005}.

Consequently one must state what a visit exposes. The word-code
construction proved here in Proposition~\ref{prop:clsresp-cfl-code}
has $O(n+F_n)$ total work, $O(n)$ full delay and $O(n)$ working words;
these simultaneous bounds are not quoted verbatim from the older
framework. Decoding a complete adjacency array costs $O(n)$ per object.
Copying such an array at every visit therefore cannot be CAT, whereas
maintaining a mutable array in CAT requires a separate update
analysis. The older antecedent answers the broad iteration question;
it does not automatically settle each stronger output contract.

The distinction can be seen directly from the specification. A
connected functional graph is a cycle of rooted trees; an arbitrary
one is a multiset of such cycles. Generation must handle unequal
tree weights, repeated components and periodic cycle words. These
operations are within the old framework, which is why a claim that
functional-digraph CAT itself is new would be untenable. But a
generic iterator may expose an ordering word and component objects.
It remains to show how the outgoing target of every physical vertex
is maintained, how a copy or reset of a nested iterator is charged,
and how initial and terminal gaps are bounded. An earlier framework
may admit such an implementation; the absence of that implementation
from the compared statements is not an impossibility result.

Appendix~\ref{sec:rotation-adjacency-cat} supplies the complete
additional analysis. Within one necklace it sweeps the distinct
rotations, updates the Chen--Fox--Lyndon factors through static Lyndon
trees, and rewires only the affected tree roots. The word--cycle
correspondence and all-rotation factorization are credited to their
sources. Three separate charges are essential: root assignments
within a rotation block, initialization over all forest contents,
and replication over all repetition exponents and component products.
The final bound is $O(n+F_n)$ work with a single actual target array,
$O(n)$ working words and $O(n)$ full delay. No large table of ranks
or counts is stored. This establishes the stronger contract here;
historical priority of that combination remains unproved.

The result concerns \emph{all} functional graphs. Rotation cuts can
change the number of components, so discarding disconnected visits
does not establish connected-only CAT. Nor does the result say that
an observer can copy $n$ target entries in constant time.
Corollary~\ref{cor:partial-adjacency-cat} gives the corresponding
partial-function result by maintaining a sink-forest block beside
the functional block and charging every restart. The structural
decomposition itself is again classical.

\paragraph{Q3: What about prescribed cycles and tree heights?}
\emph{Explicit ingredients and some direct special-case deductions.}
Li's thesis treats exact height and height bounds in Section~3.4,
and a bound on the number of children in Section~3.5; Li--Ruskey's
published summary also describes these extensions \cite{Li1996,LR1999}.
The child-bound proof uses a jump to a suitable ancestor, not just
rejection of an arbitrary tree iterator. We credit these explicit
CAT results, without silently adding simultaneous arbitrary
restrictions. Fixed-density necklace
generation is also classical \cite{RS1999,SW2013}. For example, a
connected functional digraph of depth at most one and cycle length
$K$ is a cyclic sequence of rooted stars of sizes $s_1,\ldots,s_K$.
Encoding it as $10^{s_1-1}\cdots10^{s_K-1}$ gives a binary necklace
of length $n$ and density $K$.
The old necklace algorithms therefore give code-level CAT for this
graph subclass. This application is our deduction, not an asserted
graph theorem in the necklace papers.

In this example a one marks a cycle vertex and the following zeros
count its incoming leaves. Rotating a binary representative to a one
recovers the cyclic star sequence uniquely up to rotation. There is
no reflection quotient: reversing a directed cycle is not an allowed
change of its cyclic orientation while holding its decorations fixed.
Thus binary fixed-density necklaces of length $n$ and density $K$
answer this subclass directly. Ruskey--Sawada prove the CAT bound
in their Theorem~4.7 \cite{RS1999}. When $n=K$, the graph is the pure
cycle and has depth zero; for $n>K$, the subclass has exact depth one.
This also shows why the meanings of ``height'', ``exact'' and
``maximum'' matter in a graph application.

The simultaneous, input-uniform statement needs more. The results in
Appendix~\ref{rl:section} supply linear full delay and linear working
words for exact cycle length and maximum distance to the cycle, and
for the stated combinations of global resources. Their feasibility,
restart and empty-class analyses are part of the proof. Maximum depth
does not mean that every attached tree has that height. Nor can one
intersect separate generators by rejection and retain their delay:
arbitrarily many intervening outputs might be rejected. An arbitrary
common predicate $P(\ell,h)$ has a separate $O(N^2)$ preprocessing
contract for targets at most $N$, with its input storage additional.
Uniform CAT under all these supplied restrictions is not established
by this comparison.

\paragraph{Q4: Can one move beyond functional digraphs?}
The rooted-tree family of Nakano--Uno is an additional explicit
canonical-parent antecedent: its constant-amortized, linear-space
bound concerns trees of size at most $n$ and change output
\cite[Sections~3--4, Theorem~1]{NakanoUno2003}.
\emph{A partial response requiring the constructions in this note.}
Ramon--Nijssen's framework~\cite{RN2009} yields polynomial-delay
listing for $d^+(v)\le2$, with potentially exponential storage;
Corollary~\ref{cor:outdegree-two-large-space} proves the directed
application. Exact outdegree two is a different, nonmonotone condition.
Here is why the application is legitimate and also limited. Fix the
vertex set, start with its edgeless graph, and add one absent ordered
pair at a time. Relabelling acts through the symmetric group. An arc
has support of size at most two, and the property $d^+(v)\le2$ survives
arc deletion. These facts meet the group-action and monotonicity
conditions in the dense-augmentation framework
\cite[Theorem~1 and Section~5.1]{RN2009}. This is our directed
specialization, not a claim that that paper states the particular
digraph corollary. Its retention of previously generated objects
allows exponential storage. It therefore does not subsume our
linear-space exact-excess result.

Deleting an arc need not preserve $d^+(v)=2$. Filtering a monotone
listing for equality is not an adequate repair: the level-order
schedule analysed in Appendix~\ref{sec:monotone-outdegree} already visits
exponentially many nonqualifying functional classes before reaching
the required arc count. That example refutes the delay argument for
that schedule, not the existence of a different efficient algorithm.
Weak connectedness likewise is not monotone under deletion on a fixed
vertex set. Such changes of contract require a new traversal proof.
Exact excess has a stronger classical comparison: the intrinsic
branch-arc seed gives a dense-augmentation specialization, and
canonical seed traversal gives $O_k(n^3)$ full delay with $O_k(n)$
working words (Propositions~\ref{prop:e4-rn-exact-seeds}
and~\ref{prop:e4-cubic-seed-baseline}). A two-reduction positive-core
construction with a loose $7k$ root bound and nonempty background
fibres improves this to $O_k(n^2)$ full delay and $O_k(n)$ words
(Proposition~\ref{prop:e4-quadratic-classical-baseline}). These
deductions preserve the loop option and both degree caps, without
requiring connectedness. Thus the disconnected quadratic guarantee
is a short explicit adaptation of established methods. The residual
comparisons are the nearly linear bound and the connected quadratic case.
Theorems~\mainref{thm:response-quadratic} and
\mainref{thm:response-nearlinear} provide the stated generation contracts
(proved here as Theorems~\ref{thm:de4-both-caps-quadratic} and
\ref{thm:e4-general-heavy-fibres}, respectively);
Theorem~\mainref{thm:response-indexing} adds direct numerical access.
The undirected result is a further application, not a separately
posed question in DPT. All these claims retain a parameter dependence.
If every vertex has outdegree $d\ge2$, then $e_+(G)=(d-1)n$.
Outdegree two means $k=n$; a fixed-parameter bound $F(k)n^c$
need not be polynomial when $k=n$. Thus bounded-excess results give
a precise extension of the functional setting, but do not settle
efficient generation of the entire uniform-outdegree-two class.
DPT's actual question is the broader extension direction; outdegree
two is a useful boundary example, not a question quoted from DPT.

The remaining work in E4 is concrete: a permitted reduction must
preserve the target class; a canonical parent must be recoverable;
the search at an exact size and exact excess must not follow long
unreported paths; and the parent, child, initialization and exhaustion
costs must fit the claimed resources. The projected-ray and
nonempty-background-fibre constructions solve different parts of
this problem. Dynamic strings, persistent comparisons and dynamic
tree-isomorphism methods precede our nearly linear batch
\cite{MSU1997,ABR1998,ABR2000,GKKLS2016}. The claim is their graph-specific
compatibility, including the actual selected source leaf, not the
invention of a dynamic-tree primitive. Appendix~\ref{sec:e4-heavy-rooted-batch}
retains the conservative MSU implementation and supplies
Proposition~\ref{prop:e4-abr-rooted-batch}, a deterministic specialization
of the older ABR interface. This gives $O_k(n\log^3(n+2))$ full delay
and $O_k(n\log^2(n+2))$ words for the possibly disconnected class.
Signature dictionaries and all temporary versions are charged.
This improvement is a use of earlier machinery, not a new dynamic-string
principle or a proof of priority for the complete graph theorem.

\subsubsection{What survives in the equality classification?}

The E5 theorem is not another answer to Q4 for an entire
unbounded-degree class. It describes the finite terminal roots of
one particular reduction system. The elementary degree argument
behind $4k$ has close antecedents in phylogenetic generator
kernelization \cite{KS2014,CycleKiller2012,KLM2023}. Some of that
literature explicitly permits cycles, so acyclicity alone is not a
correct dividing line. After reversing arcs and suppressing every
$(1,1)$ vertex in the \emph{multigraph} category, an E5 equality graph
has $3k$ vertices and $4k$ arcs with the familiar binary degree balance.
The arithmetic and the use of a finite kernel are not novel claims.

What the degree arithmetic does not force is a parallel pair into
every reticulation sink of that suppressed graph. Such pairs are
forced here because a shortcut collision prevents suppression in the
original simple digraph. The equality proof identifies every retained
vertex, not merely one extremal family. It recovers an intrinsic
$k$-vertex functional graph $F$ of indegree at most two and exactly
$2-d^-_F(a)$ gadgets at each anchor $a$. The extraction is inverse to
expansion up to isomorphism and preserves components. The explicit
six-vertex counterexample in Appendix~\ref{sec:four-k-equality}
shows why saturating the old degree equations alone is insufficient.
This reduction-specific characterization is the appropriate residual
claim; it does not establish an optimal kernel among all reductions.

The resulting strict-binary mapping class and its labelled enumeration
are old. We use the formulas recorded by Cloutier--Holden, which credit
earlier enumeration, rather than claiming new counts
\cite{CloutierHolden2010}. The transfer requires care: the gadget
expansion introduces permutations of identical deficits, so
$\Aut(G)$ is generally not $\Aut(F)$. The appendix proves the
factor $\prod_a(2-d^-_F(a))!$ and uses an intermediate strict-binary
mapping for the labelled formulas. Its direct capped functional
generator gives an efficient equality-stratum subcatalogue; it does
not improve the parameter factor of the full E4 root enumeration.

\subsubsection{Indexing is an additional question, not a hidden answer to Q1}

DPT's conclusion asks about generation, not arbitrary numerical
ranking and unranking. E6 extends that programme. Counting identities,
Burnside's lemma, finite group actions and count-guided prefix search
are classical. A generating function or a CAT iterator alone does
not provide a polynomial-time rank: counting all smaller objects in
the chosen order is an additional task. Conversely an index may use
polynomially many bits with a high degree, and therefore need not
improve a small-space sequential generator.

For bracelets the closest comparison is especially important.
Explicit-alphabet bracelet ranking and weighted-necklace ranking
already occur in Adamson's work; the note does not claim their
principles as new. The source audit in
Appendix~\ref{sec:weighted-bracelet-oracle} identifies the exact
published versions, their alphabet-size factors, and the product of
numeric budgets in the weighted algorithm. A fixed number of weight
coordinates alone does not turn a pseudopolynomial budget dependence
into polynomial time in binary input length. On the other hand,
one positive size weight with target $N$ is precisely a setting in
which the older numeric-budget bound is relevant. That antecedent
must not be dismissed using the general binary-input caveat.

In the graph application, letters are rooted trees or other recursive
objects, and there can be exponentially many letters of weight at
most $N$. A literal execution of an algorithm that loops over that
alphabet would incur exponential work. The alphabet-size factor alone
does not preclude aggregating those operations, as the earlier-recursion
comparison in Appendix~\ref{sec:bracelet-prior-compression} explains.
The required interface computes weight counts and
rank intervals without listing the alphabet. Reversal must respect
incidences, reflections of length one and two must be interpreted
correctly, and component multisets must combine with free trees and
unicyclic components under $\kappa$. These are the proof interfaces
and bit costs audited in Appendices~\ref{app:weighted}--\ref{app:undirected-index}.
The positive prefix conversion in Appendix~\ref{sec:old-method-graph-contract}
and the elementary bracelet baseline in
Proposition~\ref{prop:bracelet-elementary-baseline} now give the
qualitative graph index by an explicit standard-method composition.
The residual content lies in the complete graph specialization and
its quantified bounds, particularly the sparse improvement over the
stated dense baseline. This does not establish superiority over every
optimized older-method adaptation or historical priority.

\subsubsection{How to interpret the comparison}

The original literature account can thus be improved substantially
without declaring the original paper or this response redundant.
The broad CAT direction already has an algorithmic antecedent;
linear delay has a short derivation from older string machinery;
restricted generation has explicit old ingredients and direct
subclasses; the extension direction has exact-excess seed adaptations
and the quantitatively sharper parameterized contracts proved here.
What remains potentially new must be tested at the level of an exact
statement: output representation, allowed graph class, initialization
and terminal gaps, memory model, input-uniform restrictions, and
parameter dependence. A changed constant, a renamed classical
primitive, or absence of a citation is not sufficient evidence.

This is a documented comparison of the cited primary sources and
the deductions shown here, not an exhaustive priority certification.
In particular, older generic iterators might admit further adapters,
and other reduction conventions might imply related equality classes.

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\label{sec:supplement-references}

\end{document}